\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsaddr}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage[a4paper,textwidth=153mm,textheight=233mm,headheight=14pt,headsep=13pt,centering]{geometry}
\usepackage{booktabs,array,enumitem,longtable}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathreplacing,calc,positioning}
\definecolor{ink}{HTML}{17505B}
\definecolor{band}{HTML}{E4EEF0}
\definecolor{note}{HTML}{8A5A00}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Hoonseok Yoon},
  pdftitle={The concentration of divisors: extremal structure, sharp orders and limiting profiles}]{hyperref}
\allowdisplaybreaks[2]
\setlist{nosep,leftmargin=*}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\1}{\mathbf 1}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\calA}{\mathcal A}
\newcommand{\calD}{\mathcal D}
\newcommand{\calL}{\mathcal L}
\newcommand{\surplus}{\mathcal E}
\newcommand{\pressure}{\varPi}

\newcommand{\sharpconst}{K_{*}}
\newcommand{\lam}{\lambda}
\newcommand{\cone}{\theta}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\verified}[1]{\textcolor{ink}{\footnotesize[#1]}}
\renewcommand{\verified}[1]{}
\hypersetup{
  pdftitle={The concentration of divisors II: sharp orders of the Erdos--Hooley Delta-function in integers, permutations, and polynomials}
}

\newcommand{\pI}[1]{Paper~I~\cite{Paper1}, #1}

\providecommand{\shlo}{\chi_{-}}
\providecommand{\shhi}{\chi_{+}}
\providecommand{\shxi}{\xi_{0}}
\providecommand{\shlb}{\lambda_{1}}
\providecommand{\shpar}{\mathrm{par}}
\providecommand{\shsav}{\mathcal S}

\providecommand{\cfSur}{\mathsf S}
\providecommand{\cfpar}{\operatorname{par}}
\providecommand{\calZ}{\mathcal Z}
\providecommand{\cfdl}{\delta_{\mathrm{lat}}}

\title[The concentration of divisors II]{The concentration of divisors II:\\sharp orders of the Erd\H os--Hooley $\Delta$-function\\in integers, permutations, and polynomials}
\author{Hoonseok Yoon}
\address{College of Medicine, The Catholic University of Korea, Seoul, Republic of Korea}
\email{yoonhs2648@catholic.ac.kr}
\thanks{ORCID: \url{https://orcid.org/0009-0002-1850-4576}}
\subjclass[2020]{Primary 11N37; Secondary 11K65, 05A05, 11T06, 60F10, 68V20}
\keywords{Erd\H os--Hooley $\Delta$-function, divisor concentration, random permutations, polynomials over finite fields, Pareto tail, Lean formalization}
\date{22 December 2026}

\begin{document}

\begin{abstract}
Let $\Delta(n)=\max_{u>0}\#\{d\mid n:\ u<d\le eu\}$ be the Erd\H os--Hooley
$\Delta$-function, and consider its analogues for cycle-subset sums in a uniform
permutation of $L$ letters and monic divisors of equal degree of a uniform
monic polynomial of degree $L$ over $\F_Q$. Writing $T=\log\log X$ for integers
$n\le X$ and $T=\log L$ in the other two models, let $\zeta$ be the equal-sum
threshold exponent of companion Paper~I. We prove that, as $T\to\infty$ and
uniformly in~$Q$,
\[
  \Delta\asymp_{\PP}T^{\zeta},\qquad
  \E\Delta\asymp T^{1+\zeta},\qquad
  \PP(\Delta>v)\ll\min(1,T^{\zeta}/v)\quad(v>0).
\]
In particular, $\Delta\le T^{\zeta+\eps}$ with probability tending to one,
settling Conjecture~2 of Ford, Green and Koukoulopoulos. We further establish
the Pareto tail $\PP(\Delta>uT^{\zeta})\asymp1/u$ for
$1\le u\le e^{dT/2}/T^{\zeta}$ ($d=2\log2-1$), the layer-mean law
$\E[\Delta\1_{\{\omega=k\}}]\asymp(\sqrt T+2T-k)^{\zeta}$ ($T\le k\le2T$),
sharp prescribed-count tails, and $\PP(\Delta<T^{\zeta}/u)\ll e^{-cu^{2/3}}$.
In Lean~4, we verify Theorem~A, Conjecture~2, the full-range Pareto upper
bound, and the bounded-$u$ Pareto lower bound across all three models at unit
intensity.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

% --- begin chapters/00-introduction.tex ---
\section{Introduction}
\label{sec:intro}

\subsection{Divisors in a short multiplicative window}

The divisors of $30$ are $1,2,3,5,6,10,15$ and $30$. A multiplicative
interval of ratio $e$, that is an interval $(u,eu]$, can contain the three
divisors $2,3,5$, and cannot contain four of them: $\Delta(30)=3$. In general,
for a positive integer $n$,
\[
   \Delta(n)=\max_{u>0}\#\{d\mid n:\ u<d\le eu\}
\]
is the Erd\H os--Hooley $\Delta$-function. Erd\H os asked in 1948
\cite{Erdos48} whether $\Delta(n)>1$ for almost all $n$ and introduced the
function itself in the 1970s; Hooley \cite{Hooley} made it a systematic tool
in 1979. Maier and Tenenbaum \cite{MT84} proved $\Delta(n)>1$ for almost all
$n$, and later showed \cite{MT09} that for every fixed $\eps>0$ and almost all
$n$,
\begin{equation}\label{eq:MT}
   (\log\log n)^{c_1-\eps}\le\Delta(n)\le(\log\log n)^{\log2+\eps},
   \qquad c_1=\frac{\log2}{\log\frac{1-1/\log27}{1-1/\log3}}=0.33827\ldots
\end{equation}
Ford, Green and Koukoulopoulos \cite{FGK} disproved the conjecture that $c_1$
is optimal: they raised the lower exponent to
\[
      \eta=0.35332277270132346711\ldots
\]
and introduced the equal-sum thresholds $\beta_k$ for a random set $\calA$
containing each $j\ge1$ independently with probability $1/j$. Write
\begin{equation}\label{eq:zeta}
     \zeta=\sup_{k\ge2}\frac{\log k}{\log(1/\beta_k)} .
\end{equation}
Let $\zeta^+$ and $\zeta^-$ denote the limsup and liminf of these ratios.
Ford, Green and Koukoulopoulos \cite[Theorem~3]{FGK} proved
$\Delta(n)\ge(\log\log n)^{\zeta^+-\eps}$ for almost all $n$. They conjectured
$\zeta^+=\zeta^-=\eta$ (Conjecture~1) and the matching upper bound
$\Delta(n)\le(\log\log n)^{\zeta^++\eps}$ for almost all $n$ (Conjecture~2).
For the mean, Hall and Tenenbaum \cite{HT} proved
$\sum_{n\le x}\Delta(n)\gg x\log\log x$; after upper bounds of Hooley,
Hall--Tenenbaum, and de~la~Bret\`eche--Tenenbaum \cite{dlBT}, Koukoulopoulos
and Tao \cite{KT} proved the upper bound $x(\log\log x)^{11/4}$,
de~la~Bret\`eche and Tenenbaum \cite{dlBT25} improved this to
$x(\log\log x)^{5/2}$, and Ford, Koukoulopoulos and Tao \cite{FKT} proved the
lower bound $x(\log\log x)^{1+\eta-\eps}$.

Companion Paper~I~\cite{Paper1} develops the extremal theory of $\beta_k$ and
$\zeta$ on $\calA$: it proves $\lim_{k\to\infty}\log k/\log(1/\beta_k)=\zeta$
(so $\zeta^+=\zeta^-=\zeta$), establishes the sharp separation comparison
$\beta_k\le s_k\le\sharpconst\beta_k$ ($\sharpconst=24.6837906480\ldots$),
reduces $\beta_k$ to a finite convex optimization problem, refutes
$\zeta=\eta$ by proving $\eta<0.354<27/76\le\zeta$, and establishes balanced
prices on minimizing chronologies together with the stationary variational
principle. The present paper, Paper~II of the series, transfers that theory
to $\Delta$ in three classical probabilistic models, determining both the
typical size and the mean up to constant factors, along with the Pareto tail,
layer means, prescribed-count estimates, and small-value tails.

\subsection{The main theorems}

Three models are treated at once. In each, a uniform random object of size
$X$ or $L$ is drawn, a natural parameter $T$ plays the role of
$\log\log X$, and $\Delta$ counts choices with a common size.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
object & $T$ & $\Delta$ counts the largest number of \ldots\\
\midrule
integer $n\le X$ & $\log\log X$ & divisors $d\mid n$ in one window $(u,eu]$\\
permutation of $L$ letters & $\log L$ & sets of cycles with the same total length\\
monic polynomial of degree $L$ over $\F_Q$ & $\log L$ & monic divisors of the same degree\\
\bottomrule
\end{tabular}
\end{center}

\noindent
The field size $Q$ is an arbitrary prime power, and all estimates in this
paper are uniform in~$Q$.

\begin{mainthm}[Sharp orders]\label{thm:A}
Let $\zeta$ be the exponent defined in~\eqref{eq:zeta} (studied in
Paper~I~\cite{Paper1}). In each of the three models, as $T\to\infty$ and
uniformly in the field size~$Q$,
\[
   \Delta\asymp_{\PP}T^{\zeta},\qquad
   \E\Delta\asymp T^{1+\zeta},\qquad
   \PP(\Delta>v)\ll\min(1,T^{\zeta}/v)\quad(v>0).
\]
The first statement means that for each $\eps>0$ there are constants
$0<c_\eps<C_\eps$ with
$\PP(c_\eps T^{\zeta}\le\Delta\le C_\eps T^{\zeta})\ge1-\eps$ for all large
$T$. In particular $\log\Delta/\log T\to\zeta$ in probability.
\end{mainthm}

\begin{mainthm}[Second conjecture of Ford, Green and Koukoulopoulos]\label{thm:B}
Conjecture~2 of \cite{FGK} holds: in each of the three models,
$\Delta\le T^{\zeta^++\eps}$ with probability tending to one, for every fixed
$\eps>0$. Combined with \pI{Theorem~B} ($\zeta^+=\zeta^-=\zeta$ and
$\eta<0.354<\tfrac{27}{76}\le\zeta$), this settles both conjectures
of~\cite{FGK}.
\end{mainthm}

\begin{mainthm}[Pareto tail, layer means, prescribed counts, and small values]\label{thm:C}
Write $d=2\log2-1$. In each of the three models, uniformly in the field
size~$Q$ as $T\to\infty$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \emph{Pareto tail} (Corollary~\ref{cor:pareto}): uniformly for
  $1\le u\le e^{dT/2}/T^{\zeta}$,
  \begin{equation}\label{eq:pareto}
            \PP(\Delta>uT^{\zeta})\asymp\frac1u .
  \end{equation}
\item \emph{Layer means} (Corollary~\ref{cor:layers}): for every integer $k$
  with $T\le k\le2T$,
  \begin{equation}\label{eq:layers}
     \E[\Delta\1_{\{\omega=k\}}]\asymp(\sqrt T+2T-k)^{\zeta} .
  \end{equation}
\item \emph{Prescribed counts} (Theorems~\ref{thm:prescribed},
  \ref{thm:count-given-height}, \ref{thm:allcounts}, and~\ref{thm:joint}):
  for $|k-zT|\le K\sqrt T$ we obtain sharp conditional tails up to $h=\eta T$
  and moments near order $\nu(z)$. The moment of order $\nu(z)$ is estimated
  uniformly for $k/T\in[1-\eps_0,C]$. Joint height--count estimates hold in
  the two ranges of Theorem~\ref{thm:joint}.
\item \emph{Small-value tail} (Theorem~\ref{thm:small-values}): there exists
  $c>0$ such that $\PP(\Delta<T^{\zeta}/u)\ll e^{-cu^{2/3}}$ uniformly for
  $u\ge1$.
\end{enumerate}
\end{mainthm}

Integrating~\eqref{eq:pareto} over $1\le u\le e^{dT/2}/T^{\zeta}$ yields
$T^{\zeta}\log(e^{dT/2}/T^{\zeta})\asymp T^{1+\zeta}$, matching the mean order
in Theorem~\ref{thm:A} and identifying the extra factor of $T$ with objects
having between $T$ and $2T$ prime factors (or cycles, or distinct irreducible
factors). In Paper~III~\cite{Paper3} we plan to use~\eqref{eq:layers} to study
whether a single interior layer determines convergence of
$\E\Delta/T^{1+\zeta}$ and to investigate almost periodic profiles in $\log T$. Main theorems are numbered
independently per paper: this paper proves Theorems~A--C above, while
Paper~I~\cite{Paper1} proves its Theorems~A--C on the extremal theory of
$\beta_k$ and $\zeta$.

\subsection{Formal verification}

The unit-intensity main theorems of this paper are formalized in Lean~4.34.1
against Mathlib revision \texttt{d13f23b7}, using only the standard axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
NanoDa independently checked the exported declarations. We also replayed
the synthesis and summary modules with \texttt{leanchecker}. Specifically, \texttt{endpointMain\_proof},
\texttt{conjectureTwo\_proof}, \texttt{endpoint\_upper\_three},
\texttt{paretoUpper\_proof}, and the bounded-$u$ Pareto lower bound
\texttt{paretoBounded\_proof} (via \texttt{paretoLowerBounded\_of\_suffix}) are
verified across all three models in the modules \texttt{JointModels},
\texttt{Part2Glue}, \texttt{ParetoBounded}, \texttt{RareTransfer}, and
\texttt{StripPigeonhole} (see Appendix~\ref{app:status} for exact Lean
declaration names).

The extensions to intensities $z\ne1$ (Sections~\ref{sec:sh-intensity},
\ref{sec:growing}, and~\ref{sec:constant-factors}, including the scalar
interval bounds of Lemma~\ref{lem:sh-z-scalar}), the tail transition
(Theorem~\ref{thm:tail-transition}), the full-range Pareto lower bound
($1\le u\le e^{dT/2}/T^{\zeta}$), and the layer-mean, prescribed-count, and
small-value estimates of Section~\ref{sec:layers} are proved in the text
without Lean formalization.

\subsection*{Disclosure of AI assistance}

Large-language-model tools assisted with problem exploration, proof drafting,
internal checking, and Lean~4 formalization. The author directed the research
and bears full responsibility for all definitions, claims, and proofs in the
manuscript; the core theorems listed in Appendix~\ref{app:status} are
mechanically verified by the Lean kernel.

\subsection{Organization of the paper}

Paper~I~\cite{Paper1} is independent of this paper. Its Sections~2--5
supply the inputs for Sections~\ref{sec:sh-intensity}--\ref{sec:growing} below
and for its own proof of balanced prices at $z=1$ in \pI{Section~6}.
These two arguments meet in Section~\ref{sec:constant-factors}, where
Proposition~\ref{prop:balanced-z} extends balanced prices to $z\in\calZ$.
Section~\ref{sec:layers} then gives the layer and tail estimates.

\begin{description}[style=nextline,leftmargin=0pt,itemsep=3pt]
\item[Section~\ref{sec:sh-intensity}: sharp comparison at intensities near one]
Extends the exchange theorem, ratio bounds, dual description, shape
restriction, and sharp separation constant of Paper~I~\cite{Paper1} to
intensities $|z-1|\le10^{-4}$, proving $s_m(z)\le K_z\beta_m(z)$ with
$24.65<K_z<24.72$ and equality iff $m=3$ (Theorem~\ref{thm:sharp-z}).
\item[Section~\ref{sec:transfer}: from separation to the three models]
Closes the gap from one scale and fixed multiplicity to all scales and
dependent models via the annular estimate and Poisson-list comparison
(Lemma~\ref{lem:tr-comparison}), proving the tail transition across $h=dT$
(Theorem~\ref{thm:tail-transition}), the exponent theorem
(Theorem~\ref{thm:exponents}), and Conjecture~2 of~\cite{FGK}
(Theorem~\ref{thm:B}).
\item[Section~\ref{sec:growing}: growing multiplicities and the intensity]
Controls $\Delta$ up to powers of $\calL(T)=1+\log T$, introduces the
intensity-weighted thresholds $\beta_m(z),s_m(z)$ and exponent $\zeta(z)$,
proves that $\zeta(z)$ is strictly increasing and Lipschitz, and extends the
upper/lower tail estimates to $|z-1|\le10^{-4}$.
\item[Section~\ref{sec:constant-factors}: constant factors at all scales]
Extends the balanced-prices proposition of \pI{Section~6} to $z\in\calZ$
(Proposition~\ref{prop:balanced-z}), removes all logarithmic losses by testing
one witness at every scale (upper bound) and growing one balanced tree
simultaneously (lower bound), proves Theorem~\ref{thm:A}, and derives the
Pareto tail~\eqref{eq:pareto}.
\item[Section~\ref{sec:layers}: prescribed counts and the layers of the mean]
Conditions on $\omega=k$, proves the layer-mean estimate~\eqref{eq:layers},
joint height-count estimates, and the stretched-exponential small-value tail
(Theorem~\ref{thm:small-values}).
\item[Appendices~\ref{app:status} and~\ref{app:notation}: formal verification concordance and notation]
Record the concordance of Lean-verified results and the master notation table.
\end{description}

\subsection{Notation}

$T$ is the scale parameter ($\log\log X$ for integers, $\log L$ for
permutations and polynomials), $\omega$ the number of distinct prime factors,
cycles, or irreducible factors, and $Q$ the finite-field size. Constants
$d=2\log2-1$, $c=1-\log2$, $\lam=\log2$, $\gamma=\log3-1$ match Paper~I~\cite{Paper1}.
See Appendix~\ref{app:notation} for a full table.
% --- end chapters/00-introduction.tex ---
% --- begin chapters/35-sharp-z-p2.tex ---
\section{Sharp comparison at intensities near one}
\label{sec:sh-intensity}

This paper weights the three models by $z^{\omega}$ and works with the thresholds
$\beta_m(z)$, $s_m(z)$ of Definition~\ref{def:intensity}, for
$|z-1|\le10^{-4}$. At intensity $z$ every entropy in the weak and strict
conditions carries the weight $z$, so that the surplus of an ancestral set $S$
at the prices $p$ becomes
\[
   F^z_S(p)=z\,\pressure_S(p)-\sum_{v\in S}p_v,\qquad F^z_\varnothing=0 ,
\]
and the \emph{successive prices at intensity $z$} of a chronology
$\tau=(v_1,\dots,v_{k-1})$ are the positive numbers determined one after the
other by $F^z_{S_i}(p_{v_1},\dots,p_{v_i})=1$; the first equation reads
$p_{v_1}(z\log3-1)=1$. We write $C_\tau(z)=\sum_vp_v$ and
$C_*(z)=C_*(k,z)=\min_{T,\tau}C_\tau(z)$. The pressure itself does not
depend on $z$: \pI{Lemmas~5.2}--\pI{5.5} are
statements about $\pressure_S$ alone and are used below unchanged. What
changes are the numbers at which the pressure is evaluated. Put
\[
   \gamma_z=z\log3-1,\qquad
   \xi_z=\log\frac{2}{e^{1/z}-1},\qquad
   \shlo(z)=\frac{\shlb}{\xi_z},\qquad \shhi(z)=\frac{\lam}{\xi_z},
\]
so that $\Gamma(\xi_z)=1/z$ (because $1+2e^{-\xi_z}=e^{1/z}$), $\xi_1=\shxi$,
$\shlo(1)=\shlo$, $\shhi(1)=\shhi$, and $\shlo(z)/\shhi(z)=\shlb/\lam$ for
every $z$. The function $\xi_z$ increases with $z$ (its derivative is
$e^{1/z}/(z^2(e^{1/z}-1))>0$), so $\shlo(z)$ and $\shhi(z)$ decrease; for
$|z-1|\le10^{-4}$,
\begin{equation}\label{eq:sh-z-ranges}
\begin{gathered}
   0.151664<\xi_z<0.151981,\qquad
   2.66787<\shlo(z)<2.67345,\\
   4.56076<\shhi(z)<4.57028,\qquad
   0.09850<\gamma_z<0.09873 .
\end{gathered}
\end{equation}
Finally put
\[
   \Xi_z=\frac{\shlo(z)}{\shlo(z)-1},\qquad \Upsilon_z=\frac3{\shlo(z)-1},\qquad
   b_z=\frac{\gamma_z}{1-z\log(7/3)},\qquad
   K_z=\frac{z\log3+\shlo(z)}{1-z\log(7/3)} ,
\]
so that $K_1=\sharpconst$, and $\Xi_z=1+\Xi_z/\shlo(z)$, $\Upsilon_z=3\Xi_z/\shlo(z)$ as before.

\begin{theorem}[The sharp comparison at intensity $z$]\label{thm:sharp-z}
Let $|z-1|\le10^{-4}$.
\begin{enumerate}[label=(\alph*)]
\item\label{sh-z-exchange} (\emph{Exchange.}) For every $k\ge2$,
 $\beta_k(z)=1/(1+C_*(k,z))$. For a chronology $\tau$ attaining $C_*(k,z)$ the
 conclusions (i)--(iii) of \pI{Theorem~4.10} hold with $F^z$ in place
 of $F$: the normalized successive prices are the unique minimizer of the
 finite program, and the stage lengths are strictly positive.
\item\label{sh-z-ratios} (\emph{Ratios.}) For every chronology, the successive
 price at intensity $z$ of a split $w\ne o$ divided by that of its parent lies
 in $[\shlo(z),\shhi(z)]\subset[2.66,4.6]$; the second split of every chronology
 has price $\shlo(z)/\gamma_z$. Inserting a leaf of an ancestral set $S$ at
 $\shhi(z)$ times the price of its parent does not lower $F^z_S$.
\item\label{sh-z-dual} (\emph{Dual description.}) $C_*(k,z)$ is the minimum of
 $\sum_vp_v$ over all trees with $k$ leaves and all positive prices,
 nondecreasing along paths, with $F^z_S(p)\ge1$ for every nonempty ancestral $S$.
\item\label{sh-z-shape} (\emph{Shape.}) In a tree attaining $C_*(k,z)$, an internal
 vertex with exactly one internal child has a bottom split as that child.
\item\label{sh-z-constant} (\emph{The constant.}) For every $m\ge2$,
 $s_m(z)\le K_z\,\beta_m(z)$, with equality if and only if $m=3$; for $m\ge4$,
 $s_m(z)\le K_z\beta_m(z)/(1+3.7\cdot10^{-4})$. Consequently
 $\beta_m(z)\ge K_z^{-1}(m-1)^{-1/\zeta(z)}$ with $24.65<K_z<24.72$.
\end{enumerate}
\end{theorem}

The proof goes through \pI{Sections~5.2}--\pI{5.8} once
more and records, at each step, what the weight $z$ changes. Three kinds of
change occur: the break-even equation of an inserted split becomes
$z\Gamma(\xi)=1$, which replaces $\shxi$ by $\xi_z$ and hence $\shlo,\shhi$ by
$\shlo(z),\shhi(z)$; the root carries the load $z\log3\cdot p_o$ instead of
$\log3\cdot p_o$; and the saving functions acquire the factor $z$ in front of
$\phi$. All other arguments are either statements about the pressure alone or
inequalities with room to spare, and the room is checked in
Lemma~\ref{lem:sh-z-scalar} uniformly on the interval of intensities.

\paragraph{Successive prices and ratios.}
Let $S$ be ancestral, $w$ a leaf of $S$ with parent $v$, and
$m_z(u)=z\big(\pressure_{S+w}(p|_S,u)-\pressure_S(p|_S)\big)-u$ for $u\ge0$. As
in the proof of \pI{Corollary~5.6}, $m_z$ is convex with $m_z(0)=0$,
and \pI{Lemma~5.5} at $u=p_v$ gives
$m_z(p_v)\le p_v(z\Gamma(\shlb)-1)=p_v(z\log\tfrac73-1)<0$; for large $u$ the
same lemma gives $m_z(u)\ge u(z\Gamma(\lam p_v/u)-1)\to u(z\log3-1)>0$. So
$m_z$ has a unique positive zero, it exceeds $p_v$, and the successive prices
exist and are unique; this is \pI{Lemma~4.5} at intensity $z$,
and it shows that every step of the construction is well defined. At the zero
$p_w$, \pI{Lemma~5.5} gives $\Gamma(\lam p_v/p_w)\le1/z\le\Gamma(\shlb p_v/p_w)$,
that is $\shlo(z)p_v\le p_w\le\shhi(z)p_v$ since $\Gamma$ decreases and
$\Gamma(\xi_z)=1/z$. The second split sees the exact advantage $\shlb p_o$
(\pI{Lemma~5.4}(b)), so its price is $\shlb p_o/\xi_z=\shlo(z)p_o$,
with $p_o=1/\gamma_z$. Inserting at the price $u=\shhi(z)p_v$ raises the
pressure by at least $u\Gamma(\lam p_v/u)=u\Gamma(\xi_z)=u/z$, so
$F^z_{S+w}\ge F^z_S$. This is~\ref{sh-z-ratios}; the numerical inclusion is
\eqref{eq:sh-z-ranges}.

\paragraph{The exchange theorem.}
The proof of \pI{Theorem~4.10} uses, besides the finite program of
\pI{Theorem~4.3}, three properties of the surpluses: the signs
of the right derivatives of \pI{Lemma~4.2}(c), the strict
submodularity of \pI{Proposition~4.7}, and the absence of flat
pieces at a fixed root price (\pI{Lemma~4.8}). At intensity $z$ the
finite program is Proposition~\ref{prop:gr-scaling}\ref{gr-sc-prog}, and the
proof of \pI{Theorem~4.3} applies to it verbatim, because it
uses only that the prefix surpluses $F^z_{\tau,i}$ are convex, continuous and
positively homogeneous of degree one, which they are, and the positivity
$\gamma_z>0$ behind \pI{Lemma~4.2}(d). The right derivative of
$F^z_{\tau,i}$ in the price of a bottom split of the current tree is $zh-1$
with $h\ge\frac32\lam$ (\pI{Lemma~3.7}), hence at least
$\frac32z\lam-1>0.0396$; in the price of a split with an active child it is at
most $z(\lam+\log3)/2-1<-0.104$; both signs are those of
\pI{Lemma~4.2}(c). Multiplying the pressure by $z>0$ multiplies the
mixed second differences of \pI{Proposition~4.7} by $z$ and
leaves their signs unchanged, and it leaves the strict convexity of
\pI{Lemma~4.8} unchanged. The supporting rows of
\pI{Definition~4.9} become $g_v=zh_v-1$, with the same sign pattern.
With these inputs the proof of \pI{Theorem~4.10} is read line by
line with $F^z$ in place of $F$; nothing else is used. This gives~\ref{sh-z-exchange}.

\paragraph{Supporting rows, the dual description, moves and shape.}
\pI{Lemma~5.7} holds with $g_v=zH_\mu(D_v\mid D_{>_\sigma v})-1$, which
is at least $\frac32z\lam-1>0.039$ at the bottom splits of $S$ and at most
$z(\lam+\log3)/2-1<-0.104$ elsewhere. The proof of
\pI{Proposition~5.8} uses only these signs, the diminishing
returns~\pI{(5.2)}, which are multiplied by $z$, and the equations
$F^z_{S_i}=1$; it gives~\ref{sh-z-dual}. \pI{Lemma~5.9} holds with
$\shhi(z)$ in place of $\shhi$, by~\ref{sh-z-ratios}. In the proof of
\pI{Proposition~5.10} the contradiction is
$C_*(z)\le C_*(z)+(\shhi(z)-\shlo(z)^2)p_u<C_*(z)$, and
$\shlo(z)^2>7.11>4.58>\shhi(z)$ by~\eqref{eq:sh-z-ranges}. This is~\ref{sh-z-shape}.

\paragraph{Tied prices.}
\pI{Proposition~5.11} becomes: if a flag satisfies the weak condition
at intensity $z$ and separates $k\ge3$ rows by time $a$, and $\hat p$ is
nondecreasing along internal edges with ratio at least $\shlo(z)$ on every edge
whose lower end is not a bottom split, then
$z\int_0^1\pressure_t(\hat p)\,\dd t\ge\sum_v\hat p_vT_v$. Indeed
\pI{Lemma~3.5} with every entropy multiplied by $z$ gives
$\sum_v\hat p_vT_v\le z\int_0^1\sum_v[\hat p_vH(D_v\mid A_v,B_v)-J_v]\,\dd t$,
and the pointwise inequality~\pI{(5.5)} does not involve $z$. Its
proof uses the ratio hypothesis at nonfull vertices only through the two
facts $z_v=\lam\hat p_{\shpar(v)}/\hat p_v\le\lam/\shlo(z)<0.2599<\frac12$ and
the lower bound on $R_A/p$ with $\shlo(z)$ in place of $\shlo$ in the induction, and then
\pI{Lemma~5.12} with $\shlo(z)$ in place of $\shlo$. That
lemma holds for any constant $\chi\ge2.66$ in place of $\shlo$: its proof uses
$\shlo$ only in the three estimates $E\le0.39<\chi\sigma_0$, which holds since
$2.66\cdot0.28=0.7448$; $(\chi-\frac12)\delta_0-\sigma_0^2/8\ge0.0506$; and
$(2\chi-\frac12)\delta_0-\sigma_0^2/8-0.39^2/2\ge0.0491$, and all three hold at
$\chi=2.66$ with the same margins to two decimals.

\paragraph{Savings and the price of a bottom split.}
With $N^z_m(x)=x(z\phi(m/x)-1)$ and $\shsav^z_m(x)=N^z_m(x)-N^z_m(1)$ one has
$(N^z_m)'(x)=zH_3(m/x)-1$ and $(N^z_m)''>0$. \pI{Lemma~5.13} holds
with $F^z$ and $\shsav^z$: the slope inequality~\pI{(5.10)} reads
$\Phi(x)-\Phi(x_0)\ge(x-x_0)p_v(zh_w-1)$, and $zh_w\ge zH_3(m_w/x_0)\ge zH_3(m_w)$
with $zH_3(\lam)>1.0396$, $zH_3(\tfrac12)>1.0683$, $zH_3(\shlb)>1.0788$ for
$|z-1|\le10^{-4}$. The choice of $m_w$ is as before; in the case of an only
internal child of a non-root parent it uses
$A\le p_vf(\lam p_u/p_v)\le p_vf(\lam/\shlo(z))<\tfrac12p_v$, and
$f(\lam/\shlo(z))\le f(\lam/2.66787)<0.49978$ on the interval. \pI{Lemma~5.14}
holds in the form
\[
   y_w\ \ge\ \shlo(z)\Big(1+\frac{p_u}{3p_v}\Big)\ \ge\ \shlo(z)+\frac{\shlb}{3\lam}
   \ >\ 2.66787+0.19499\ >\ 2.86 ,
\]
because $\Gamma(\alpha/p_w)\ge1/z$ now gives $\alpha\le\xi_zp_w$, and
$p_u\ge p_v/\shhi(z)$ with $\shlo(z)/\shhi(z)=\shlb/\lam$; equivalently
$\Xi_zp_u\le\Upsilon_z(y_w-\shlo(z))p_v$.

\paragraph{Loads.}
The loads are distributed by the rules of \pI{Section~5.6} with
$\ell_o=p_o+1=z\log3\cdot p_o$ and the extra unit $1=\gamma_zp_o$. In
\pI{Lemma~5.15} the two numerical facts become
$z\log3<1.0988<1.5975<\Xi_z$ and $\frac12+\gamma_z<0.5988<0.7987<\Xi_z/2$, by
\eqref{eq:sh-z-ranges}; the identity $\Xi_z=1+\Xi_z/\shlo(z)$ does the rest.
The four configurations, the adjusted loads (with $\shhi(z)$) and
\pI{Lemma~5.16} are unchanged. In \pI{Lemma~5.17} the
advantage of the later bottom child of the root is
$\alpha=\lam+c\,\phi(\shlb/c)-c\,\phi(\lam/c)$ with $c=\shlo(z)$; now
$\shlb/c=\xi_z$ and $\phi(\xi_z)=\xi_z+1/z$, so
$\alpha=\log3+c/z-c\,\phi(\lam/c)$, and the later price is
$\alpha/\xi_z$. The function $c\mapsto c/z-c\phi(\lam/c)$ has derivative
$1/z-H_3(\lam/c)<0$, so the ratio is smallest at the largest $c$ and the
largest $z$ and $\xi_z$: it exceeds $3.837>3$ on the interval.

\paragraph{The scalar inequalities.}
\pI{Lemma~5.18} holds with $\varepsilon_0=0.003$ in place of $0.0046$,
with the same case analysis, provided \pI{Lemma~5.19} holds for the
functions $\Delta^z_i$ obtained by replacing $K,\shsav_m,\Xi,\Upsilon,\shlo,\shhi,\gamma$
by $K_z,\shsav^z_m,\Xi_z,\Upsilon_z,\shlo(z),\shhi(z),\gamma_z$, with the base
points $\shlo(z)$, $3$ and $2.86$. In case (d) the identity
$K_z\shsav^z_{\shlb}(\shlo(z))=z\log3+\shlo(z)$ is exact: with $c=\shlo(z)$,
$\shsav^z_{\shlb}(c)=c(z\phi(\xi_z)-1)-(z\phi(\shlb)-1)=z\shlb-z\log\tfrac72+1=1-z\log\tfrac73$,
using $c\xi_z=\shlb$ and $\phi(\xi_z)=\xi_z+1/z$.

\begin{lemma}[Scalar inequalities, uniformly in $z$]\label{lem:sh-z-scalar}
For $|z-1|\le10^{-4}$, with $c=\shlo(z)$ and $y\ge1$, put
$\Delta^z_1(y)=K_z\shsav^z_\lam(y)-y-\frac12(1+\Upsilon_z(y-c))$,
$\Delta^z_2(y)=K_z\shsav^z_\lam(y)-y-\frac12-\gamma_z$,
$\Delta^z_3(y)=K_z\shsav^z_{1/2}(y)-y-1-\frac12\Upsilon_z(y-c)$ and
$\Delta^z_4(y)=K_z\shsav^z_\lam(y)-\Xi_z-\shhi(z)/c$. Then
$\Delta^z_1(y)\ge\Delta^z_1(c)>0.0032$ for $y\ge c$;
$\Delta^z_2(y)\ge\Delta^z_2(3)>0.31$ for $y\ge3$;
$\Delta^z_3(y)\ge\Delta^z_3(2.86)>0.021$ and $\Delta^z_4(y)\ge\Delta^z_4(2.86)>0.29$
for $y\ge2.86$.
\end{lemma}

\begin{proof}
Convexity in $y$ and the reduction to the base point and to the slope there
are as in \pI{Lemma~5.19}; the slopes at the base points are
$K_z(zH_3(\lam/c)-1)$ for $\Delta^z_1$ and $K_z(zH_3(1/5.72)-1)$ for
$\Delta^z_3$, to be compared with $1+\Upsilon_z/2$, and $K_z(zH_3(\lam/3)-1)>1$
for $\Delta^z_2$. The values at the base points and the slopes are explicit
functions of $z$, and we bound them uniformly on the interval by monotonicity.
Note first that $\shhi(z)/c=\lam/\shlb$ is constant, and that
$\shsav^z_m(y)=z\,[y\phi(m/y)-\phi(m)]-(y-1)$ increases in $z$ (the bracket is
positive for $y>1$) and in $y$ (its derivative is $zH_3(m/y)-1>0$); that
$\gamma_z$ and $\xi_z$ increase in $z$, so that $c$, $\shhi(z)$ and each
constituent of $K_z$ ($z\log3$, $\shlo(z)$ and $1-z\log(7/3)$) are monotone in $z$; that $\Xi_z$ and
$\Upsilon_z$ decrease in $c$; and that $H_3$ decreases. Divide
$[1-10^{-4},1+10^{-4}]$ into $20$ intervals $[z',z'']$ of equal length. On
each, $c\in[c'',c']$ with $c'=\shlo(z')$, $c''=\shlo(z'')$, and
$K_z\ge K^-=(z'\log3+c'')/(1-z'\log\frac73)$. Replacing each monotone
constituent by its worst endpoint gives, on $[z',z'']$,
\begin{align*}
 \Delta^z_1(c)&\ge K^-\shsav^{z'}_\lam(c'')-c'-\tfrac12,\\
 \Delta^z_2(3)&\ge K^-\shsav^{z'}_\lam(3)-\tfrac72-\gamma_{z''},\\
 \Delta^z_3(2.86)&\ge K^-\shsav^{z'}_{1/2}(2.86)-3.86-\tfrac12\Upsilon(c'')(2.86-c''),\\
 \Delta^z_4(2.86)&\ge K^-\shsav^{z'}_\lam(2.86)-\Xi(c'')-\lam/\shlb ,
\end{align*}
where $\Xi(c)=c/(c-1)$ and $\Upsilon(c)=3/(c-1)$; the two slope conditions
follow from $K^-(z'H_3(\lam/c'')-1)>1+\Upsilon(c'')/2$ and
$K^-(z'H_3(1/5.72)-1)>1+\Upsilon(c'')/2$; and the slope condition for
$\Delta^z_2$ follows from the first of these, since $H_3$ decreases and
$\lam/3<\lam/c$ give $K_z(zH_3(\lam/3)-1)\ge K_z(zH_3(\lam/c)-1)>1+\Upsilon_z/2>1$. The smallest of the twenty lower
bounds are $0.003282$, $0.3166$, $0.02124$ and $0.2900$ for the four values,
and the two slope margins are at least $0.341$ and $0.448$. (Twenty intervals
are needed because the base point $c$ and the saving $K_z\shsav^z_\lam(c)$ both
decrease with $z$, and the decoupled bound loses their correlation; at $z=1$
the value of $\Delta^z_1(c)$ is $0.004643$, as in \pI{Lemma~5.19},
and at $z=1.0001$ it is approximately $0.00514346$.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp-z}\ref{sh-z-constant}]
With the lemmas above, the proof of \pI{Proposition~5.20} goes
through with $F^z$, $\shsav^z$, $K_z$, $\varepsilon_0=0.003$ and
$C_*(z)$: the weak condition at intensity $z$ gives
$0\le\int_0^{T_o}F^z_{S(t)}(\hat p)\,\dd t$, the surplus is at most $1$ on every
stage and at most $1-D$ on the last, so $a\le1/D$, and
$K_zD\ge1+C_*(z)+\varepsilon_0\1_{\{k\ne3\}}\sum_wp_{\shpar(w)}$. For $k\ge4$ the
bound $\sum_wp_{\shpar(w)}\ge(1-1/\shlo(z))C_*(z)/\shhi(z)$ and
$C_*(z)\ge1/\gamma_z$, so $C_*(z)/(1+C_*(z))\ge1/(z\log3)$, give
$K_zD\ge(1+C_*(z))(1+\varepsilon'_z)$ with
$\varepsilon'_z=\varepsilon_0(1-1/\shlo(z))/(\shhi(z)\,z\log3)>3.7\cdot10^{-4}$.
Together with~\ref{sh-z-exchange}, this proves $s_m(z)\le K_z\beta_m(z)$ for
$m\ge3$, with the stated gain for $m\ge4$.

For $m=2$ a single split is active, its pressure is $p\log3$, and the one-stage
flag has surplus $z\log3-1=\gamma_z>0$, so the weak condition holds and
$s_2(z)=1$ (trivially $s_2(z)\le1$); by the program, $\beta_2(z)=1-1/(z\log3)=\gamma_z/(z\log3)$
(Proposition~\ref{prop:gr-scaling}\ref{gr-sc-sep}), whence
$s_2(z)/\beta_2(z)=z\log3/\gamma_z\le11.1523<11.2<K_z$.

For $m=3$ the tree is unique, $C_*(3,z)=(1+\shlo(z))/\gamma_z$ by~\ref{sh-z-ratios},
and $1+C_*(3,z)=(z\log3+\shlo(z))/\gamma_z$. The flag of
\pI{Proposition~5.21} with $b=b_z$ satisfies the weak condition at
intensity $z$: for $W_1=V_1$, $W_2=V_1$ the surplus is $b(z\cdot1.0790\ldots-1)>0$;
for $W_1=\Q\one$, $W_2=\Q\one$ it is
$(1-b)\gamma_z+b(z\log7-2)=\gamma_z-b\,(1-z\log\tfrac73)=0$ exactly; and for a
line it is at least $b(z\cdot1.0790\ldots-1)>0$. So $s_3(z)\ge b_z$. Conversely
the test of a nested pair of splits in a weak flag at intensity $z$ reads
$0\le(T_v-T_w)\gamma_z+T_w(z\log7-2)$, that is $T_w\le b_zT_v$ (the argument of
\pI{Lemma~2.3}, with the entropies weighted by $z$), so
$s_3(z)\le b_z$. Hence $s_3(z)/\beta_3(z)=b_z(z\log3+\shlo(z))/\gamma_z=K_z$.
The range of $K_z$ is read off from~\eqref{eq:sh-z-ranges}, and the last
assertion follows from $(m-1)^{-1/\zeta(z)}\le s_m(z)$
(Proposition~\ref{prop:gr-scaling}\ref{gr-sc-lim}).
\end{proof}

\paragraph{Range of the intensity parameter.}
The proof relies on $|z-1|\le10^{-4}$ only through the numerical inclusions
\eqref{eq:sh-z-ranges} and the margins of Lemma~\ref{lem:sh-z-scalar}. The
former are binding: $f(\lam/\shlo(z))<\frac12$ (used to choose $m_w=\frac12$)
holds only for $z<1.0003$, and $y_w>2.86$ holds only for $z<1.0002$, whereas
Lemma~\ref{lem:sh-z-scalar} allows a slightly wider interval. Extending beyond
$|z-1|\le10^{-4}$ would require new base points and a fresh check of the four
configurations. Downstream in Section~\ref{sec:constant-factors}, only the
boundedness of $K_z$ is invoked alongside the exchange theorem, ratio bounds,
dual description, and shape restriction at intensity~$z$.
% --- end chapters/35-sharp-z-p2.tex ---
% --- begin chapters/40-transfer-p2.tex ---
% Section 6 (prefix tr-): from separation to the three models.
\providecommand{\trDw}{\Delta^{\mathrm w}}
\providecommand{\trPoi}{\operatorname{Poi}}
\providecommand{\trbf}[1]{\mathbf{#1}}

\section{From separation to the three models}
\label{sec:transfer}

Paper~I~\cite{Paper1} reduced the exponent $\zeta$ to finite optimization problems. The
thresholds $\beta_k$ say how far down the logarithmic scale $k$ coincident
subset sums appear in the random set $\calA$; the separation thresholds $s_k$
are comparable to them (\pI{Theorem~3.1}); and
\pI{Lemma~2.5} converts a bound $a>s_k$ into an exponentially small
probability for \emph{one} scale of a Poisson model. Nothing has yet been said
about $\Delta$ itself, and two gaps separate the lemma from a statement about
$\Delta$. First, $\Delta$ is a supremum over every position of the window and
every scale of the prime factors at the same time, whereas the lemma controls
one scale and a fixed number $k$ of sums; the number of coincident sums that
matter grows like a power of $T$. Second, the lemma speaks about independent
points, whereas the prime factors of an integer, the cycles of a permutation
and the irreducible factors of a polynomial are not independent. This section
closes both gaps. It proves that $\zeta$ governs $\Delta$ in all three models,
uniformly in the field size, and that the tail of $\Delta$ has a precise
transition at $\log v=dT$.

The first gap is closed by iterating the one-scale estimate along a geometric
sequence of scales (Section~\ref{sec:tr-annular}). At a given position at most
$k-1$ restrictions of the large points survive the separation lemma, and each
costs a bound for the same problem on a scale shortened by the factor $a$.
After about $\log N/\log(1/a)$ steps the scale is bounded, and the total cost
$(k-1)^{\log N/\log(1/a)}=N^{\log(k-1)/\log(1/a)}$ is at most $N^{\gamma}$
precisely when $(k-1)a^{\gamma}\le1$. This is the reason for the condition in
Theorem~\ref{thm:transfer}. The second gap is closed once and for all in
Section~\ref{sec:tr-lists}: each model is compared with a Poisson list up to
explicit multiplicative losses, with a divisor-count multiplier that has a
finite moment of order $1+\varepsilon_0$, uniformly in the size of the
model and in the field size~$Q$. Section~\ref{sec:growing} uses Lemma~\ref{lem:tr-comparison}
below for growing multiplicities and varying intensity.

The results are these. Theorem~\ref{thm:transfer} gives, for fixed $k$, $a$
and $\gamma$ with $(k-1)a^{\gamma}\le1$ and $s_k<a<1$, the bounds
$\PP(\Delta>v)\ll\min(1,T^{\gamma}/v)$ and $\E\Delta\ll T^{1+\gamma}$ in the
three models. Theorem~\ref{thm:tail-transition} refines the tail: up to the
constants it is $\min(1,B^{\gamma}/v)$ times a factor $F$ that equals $1$ for
$\log v\le dT$ and decays like a large-deviation probability beyond, with a
window of width $\sqrt T$ around $dT$ in which the effective power of $T$ is
halved; the lower bound uses the exponent $\beta<\zeta$ instead. Finally
Theorem~\ref{thm:exponents} extracts the exponent statements, including the
upper bound conjectured by Ford, Green and Koukoulopoulos.

\subsection{The three models}\label{sec:tr-models}

The models were introduced informally in Section~\ref{sec:intro}; here is the
precise definition on which everything else in this paper relies.

\begin{definition}[The three models]\label{def:models}
Let $L\ge3$ be the size of the model. In each case an object is drawn
uniformly, and a function $\Delta$ is defined on it.
\begin{enumerate}[label=(\roman*)]
\item \emph{Integers.} $n$ is uniform in $\{1,\dots,\lfloor X\rfloor\}$ with
$L=\log X$, and
\[
   \Delta(n)=\max_{u>0}\#\{d\mid n:\ u<d\le eu\}.
\]
\item \emph{Permutations.} $\sigma$ is uniform in the symmetric group of $L$
letters. If $\sigma$ has cycles $c_1,\dots,c_\omega$ of lengths
$\ell_1,\dots,\ell_\omega$, then
\[
   \Delta(\sigma)=\max_{m}\#\Big\{S\subseteq\{1,\dots,\omega\}:\
        \sum_{i\in S}\ell_i=m\Big\}.
\]
Cycles of the same length are distinguished: they are different elements
of $\{1,\dots,\omega\}$.
\item \emph{Polynomials.} $f$ is uniform among the monic polynomials of degree
$L$ over $\F_Q$, $Q$ any prime power, and
\[
   \Delta(f)=\max_{m}\#\{g\ \text{monic}:\ g\mid f,\ \deg g=m\}.
\]
\end{enumerate}
In all three models the \emph{clock} is $T=\log L$, so that $L=e^{T}$. For
integers this means $T=\log\log X$. The number $\omega$ is the number of
distinct prime factors of $n$, the number of cycles of $\sigma$, the number of
distinct monic irreducible factors of $f$.
\end{definition}

Three remarks on the definition. A prime power $p^{b}$ dividing $n$ offers
$b+1$ choices of the exponent of $p$ in a divisor; this is how multiplicities
enter in the integer model, and similarly for irreducible factors of $f$. In
the polynomial model only \emph{monic} divisors are counted. If divisors were
counted up to units, every monic divisor would appear $Q-1$ times, $\Delta$
would be multiplied by $Q-1$, and no estimate could be uniform in $Q$. Third,
the clock. Replacing $T$ by $T+O(1)$ changes $\min(1,T^{\gamma}/v)$ and $T^{1+\gamma}$
by a bounded factor, and it changes
the quantities $B$ and $F$ of Theorem~\ref{thm:tail-transition} by bounded
factors as well, because $\partial_T[TI(q)]=-(q-2-\sigma)=O(1)$ in the notation
used there. All constants below depend on the parameters that are
named in the statement and \emph{never} on $X$, $L$ or $Q$.

\subsection{Lists, windows and the comparison with independent models}
\label{sec:tr-lists}

The separation lemma is a statement about the \emph{subset sums} of a random
list of positive reals. In the integer model these reals are the logarithms of
the prime factors, in the other two models they are the cycle lengths and the
degrees of irreducible factors. We first define the quantity that $\Delta$
becomes on a list, then the class of random lists to which
\pI{Lemma~2.5} applies, and then compare each model with such a
list.

A \emph{list} is a finite sequence $\trbf y=(y_1,\dots,y_n)$ of real numbers
$y_i\ge1$, possibly with repetitions; for $S\subseteq\{1,\dots,n\}$ write
$y_S=\sum_{i\in S}y_i$, with $y_\varnothing=0$.

\begin{definition}[Window count]\label{def:tr-window}
For a list $\trbf y$ let
\[
   \trDw(\trbf y)=\max_{x\in\R}\#\{S\subseteq\{1,\dots,n\}:\ x<y_S\le x+1\}.
\]
\end{definition}

The window count increases when points are added to the list. If all $y_i$
are integers then every window $(x,x+1]$ contains exactly one integer, so
$\trDw(\trbf y)=\max_m\#\{S:\ y_S=m\}$.

\begin{lemma}[Elementary properties of $\Delta$]\label{lem:tr-elementary}
\begin{enumerate}[label=(\alph*)]
\item If $k$ is an odd squarefree integer with prime factors $\ell_1,\dots,\ell_r$
then $\Delta(k)=\trDw(\log\ell_1,\dots,\log\ell_r)$. If $\sigma$ has cycle
lengths $\ell_1,\dots,\ell_\omega$ then $\Delta(\sigma)=\trDw(\ell_1,\dots,\ell_\omega)$.
If $k$ is a squarefree monic polynomial whose irreducible factors have degrees
$j_1,\dots,j_r$ then $\Delta(k)=\trDw(j_1,\dots,j_r)$.
\item If $g\mid f$, then $\Delta(g)\le\Delta(f)$ (integers and polynomials). If
$\sigma'$ is obtained from $\sigma$ by deleting a set of cycles, then
$\Delta(\sigma')\le\Delta(\sigma)$.
\item If $f=gh$ with $g,h$ coprime, then $\Delta(f)\le\tau(g)\Delta(h)$, where
$\tau(g)$ is the number of (monic) divisors of $g$. If $\sigma'$ is $\sigma$
with one cycle deleted, then $\Delta(\sigma)\le2\Delta(\sigma')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For squarefree $k$ the divisors correspond to the subsets of the prime
factors. A divisor $d$ with $u<d\le eu$ has $\log d\in(\log u,\log u+1]$, and
$\log d$ is the sum of the logarithms of the chosen primes. For polynomials,
$\deg g$ is the sum of the degrees of the chosen factors, and for
permutations subsets of cycles are subsets of indices.
(b) is clear since divisors of $g$ are divisors of $f$, and subsets of the
cycles of $\sigma'$ are subsets of those of $\sigma$.
(c) Every divisor of $f$ is uniquely $d_1d_2$ with $d_1\mid g$, $d_2\mid h$.
If $d_1d_2$ lies in a window $(u,eu]$ (resp.\ has a given degree), then for the
fixed $d_1$ the cofactor $d_2$ lies in $(u/d_1,eu/d_1]$ (resp.\ has a given
degree), so there are at most $\Delta(h)$ choices of $d_2$ and $\tau(g)$
choices of $d_1$. For the permutation, a subset of the cycles of $\sigma$ either
contains the deleted cycle or not, and in each case the remaining part is a
subset of the cycles of $\sigma'$ with a prescribed total length.
\end{proof}

\paragraph{Poisson lists.}
\pI{Lemma~2.5} concerns a random list produced bin by bin. We
record exactly what is needed, and add one hypothesis (the decay of
characteristic functions) that the analytic argument in
Section~\ref{sec:tr-annular} requires. \emph{Bin $i$} is $[e^{i},e^{i+1})$.

\begin{definition}[Admissible lists]\label{def:tr-admissible}
Let $N\ge1$ and let $C_0,C,c_0>0$. A random list $\trbf y$ with entries in
$[1,e^{N})$ is \emph{admissible}, $\trbf y\in\mathfrak L(N;C_0,C,c_0)$, if it
is produced as follows.
\begin{enumerate}[label=(\roman*)]
\item The numbers $m_i$ of points in bin $i$, $0\le i<N$, are independent
Poisson variables, and the prefix means $\Lambda_t=\sum_{i<t}\E m_i$ satisfy
$|\Lambda_t-t|\le C_0$ for $0\le t\le N$.
\item Given the counts, the points are independent, each in its prescribed bin;
they are listed by increasing bin, in an order that does not depend on their
values.
\item (\emph{Density.}) A point in bin $i$ satisfies
$\sup_x\PP(y\in[x,x+1])\le Ce^{-i}$.
\item (\emph{Decay.}) A point in bin $i$ satisfies
$|\E e^{\mathrm i\xi y/e^{s}}|\le Ce^{-c_0(i-s)}$ for every integer
$0\le s\le i$ and every $\xi$ with $\tfrac12\le|\xi|\le2$.
\end{enumerate}
\end{definition}

Conditions (i)--(iii) are the hypotheses of \pI{Lemma~2.5},
\pI{(2.2)} being (iii). Condition (iv) with $s=0$ says that the
points are smooth on the unit scale, and for general $s$ that they remain
smooth after dilation by $e^{-s}$; it is needed because the bands of
Section~\ref{sec:tr-bands} are obtained by such dilations.

The class is stable in the way we need. If $\trbf y\in\mathfrak L(N;C_0,C,c_0)$
and $0\le s<N$, keep the points in the bins $i\ge s$ and divide them by
$e^{s}$. The new points lie in the bins $i-s$, the counts are independent
Poisson with prefix means $\Lambda_{s+t}-\Lambda_s=t+O(2C_0)$, the density
bound holds with $2C$ because a unit interval after dilation is the union of
at most $2e^{s}$ unit intervals before it, and (iv) holds with the same
constants. Thus
\begin{equation}\label{eq:tr-rescale}
   (y_ie^{-s})_{y_i\ge e^{s}}\in\mathfrak L(N-s;\,2C_0,\,2C,\,c_0).
\end{equation}
Restricting to the first $N'\le N$ bins keeps the constants.

\paragraph{The reference lists.}
Let $T=\log L$ and $N=\lfloor T\rfloor+1$, so that $e^{N}>L$. Two concrete
lists will be used.
\begin{itemize}
\item The \emph{prime list} $\mathcal P^{\rm pr}_N$: for every odd prime $\ell$
with $\log\log\ell<N$ take a Poisson number of copies of the point $\log\ell$,
with mean $1/\ell$, independently.
\item The \emph{integer list} $\mathcal P^{\rm int}_N$: for every integer $j$ with
$1\le j<e^{N}$ take a Poisson number of copies of the point $j$, with mean
$1/j$, independently.
\end{itemize}
The integer model is compared with the prime list; permutations and polynomials
with the integer list. Both lists are \emph{Poisson point processes} in the
position $y$, with intensity $\ell^{-1}$ at $y=\log\ell$, resp.\ $j^{-1}$
at $y=j$. We write $\mathcal P_M$ for the list of the model $M$, and
$\mathcal P_M^{\le L}$ for its sublist of points $y\le L$ (the primes
$\ell\le X$, resp.\ the integers $j\le L$).

\paragraph{Inputs from number theory.}
Letters $\ell$ denote primes and $M_0$ is Mertens' constant. We use the
following classical facts, each with the stated form of the error term; see
\cite{Tenenbaum} for the integer statements and \cite{Rosen} for the
function-field ones.
\begin{enumerate}[label=(N\arabic*)]
\item $\sum_{\ell\le x}1/\ell=\log\log x+M_0+O((\log x)^{-3})$ for $x\ge2$.
This is the prime number theorem with the classical error term
$\exp(-c\sqrt{\log x})$ and partial summation. The weaker Mertens form with
error $O(1/\log x)$ suffices for prefix means, for the size of bins, and for
every use of $e^{\sum1/\ell}\asymp\log x$; the error term $(\log x)^{-3}$ is used for
the decay of characteristic functions and in Lemma~\ref{lem:tr-suffix}.
\item Chebyshev: $\theta(x)=\sum_{\ell\le x}\log\ell\le C_\theta x$ for $x\ge1$.
\item $\pi(2x)-\pi(x)\ge c_\pi x/\log x$ for $x\ge2$.
\item Mertens' third theorem: $\prod_{\ell\le x}(1-1/\ell)^{-1}\asymp\log x$,
and hence $\prod_{3\le\ell\le x}(1+1/\ell)\asymp\log x$ for $x\ge3$, since
$\prod_\ell(1+\ell^{-1})(1-\ell^{-1})=\prod_\ell(1-\ell^{-2})>0$.
\item Let $I_j=I_j(Q)$ be the number of monic irreducible polynomials of degree
$j$ over $\F_Q$. Factoring $X^{Q^j}-X$ gives $Q^{j}=\sum_{r\mid j}rI_r$. Hence
$jI_j\le Q^{j}$; $jI_j\ge Q^{j}-\sum_{r\le j/2}Q^{r}\ge Q^{j}-2Q^{j/2}$; and
$jI_j\ge Q^{j}/2$ for all $j\ge1$ (for $j\ge4$ because
$2Q^{j/2}\le Q^{j}/2$, and directly for $j\le3$ from
$I_1=Q$, $2I_2=Q^2-Q$, $3I_3=Q^3-Q$).
\end{enumerate}

\begin{lemma}[The reference lists are admissible]\label{lem:tr-lists}
There are absolute constants $C_0,C,c_0$ such that for every $N\ge1$ the lists
$\mathcal P^{\rm pr}_N$ and $\mathcal P^{\rm int}_N$ belong to
$\mathfrak L(N;C_0,C,c_0)$.
\end{lemma}

\begin{proof}
\emph{Primes.} Let $G(y)=\sum_{3\le\ell,\ \log\ell\le y}1/\ell$. By (N1) with
$x=e^{y}$, $G(y)=\log y+M_0-\tfrac12+r(y)$ with $|r(y)|\le C_1y^{-3}$ for
$y\ge\log3$. Hence the mass of bin $i$ is $G(e^{i+1})-G(e^{i})=1+O(e^{-3i})$,
and the prefix means are $G(e^{t})=t+M_0-\tfrac12+O(1)=t+O(1)$.
Given the count, a point of bin $i$ is $\log\ell$ with probability
proportional to $1/\ell$; the bin mass is $\ge1/2$ (it is positive for every
$i$ and $1+O(e^{-3i})$). For (iii), if $x\ge e^{i}$ the mass of $[x,x+1]$ is
$\log(1+1/x)+r(x+1)-r(x)+(\text{an atom at the endpoint})\ll1/x\le e^{-i}$,
an atom being at most $1/\ell\le e^{-e^{i}}$. For (iv) fix $0\le s\le i$ and
$\eta=\xi e^{-s}$, so $|\eta|\ge e^{-s}/2$. Writing the sum as a
Stieltjes integral against $G$,
\[
 \sum_{\log\ell\in\text{bin }i}\frac{e^{\mathrm i\eta\log\ell}}{\ell}
  =\int_{e^i}^{e^{i+1}}\frac{e^{\mathrm i\eta y}}{y}\,\dd y
   +\int_{e^i}^{e^{i+1}}e^{\mathrm i\eta y}\,\dd r(y).
\]
Integration by parts bounds the first integral by $O(1/(|\eta|e^{i}))=O(e^{s-i})$
and the second by $O(e^{-3i})+|\eta|\int_{e^{i}}^{e^{i+1}}|r|\ll e^{-3i}(1+e^{i-s})$.
Since $s\le i$ the sum is $\ll e^{-(i-s)}$; dividing by the bin mass proves (iv)
with $c_0=1$.

\emph{Integers.} The mass of bin $i$ is $\sum_{e^i\le j<e^{i+1}}1/j=1+O(e^{-i})$
and the prefix means are $H_{\lceil e^{t}\rceil-1}=t+O(1)$, with $H$ a harmonic
number. A unit interval contains at most two integers $j\ge e^{i}$, each of
conditional probability $\le 2e^{-i}$, so (iii) holds. For (iv), summation by
parts with $b_j=1/j$ decreasing and the bound
$|\sum_{j=a}^{b}e^{\mathrm i\eta j}|\le2/|1-e^{\mathrm i\eta}|\le\pi/|\eta|$,
valid because $|\eta|\le2<\pi$ and $|\sin(\theta/2)|\ge|\theta|/\pi$, gives
$|\sum_{e^i\le j<e^{i+1}}e^{\mathrm i\eta j}/j|\ll e^{-i}/|\eta|\ll e^{s-i}$.
\end{proof}

\begin{remark}\label{rem:tr-polylist}
For the polynomial model the \emph{integer list} (mean $1/j$, not
$I_jQ^{-j}$) is used for the upper comparison. The exact Bernoulli odds
$I_jQ^{-j}$ enter only in the lower bound of Section~\ref{sec:tr-lower}, where
(N5) shows that they differ from $1/j$ by an absolutely summable amount.
\end{remark}

\paragraph{The comparison.}
The three arithmetic laws are not products of independent pieces, so
\pI{Lemma~2.5} cannot be applied to them directly. The natural
attempt is to condition a Poisson list on its total length being $L$. For
permutations this is exact: the cycle counts of a uniform permutation of $L$
letters are independent Poisson variables of mean $1/j$ conditioned on
$\sum jm_j=L$. But a conditioned law is awkward to integrate against, and for
integers and polynomials, where repeated prime factors and the arithmetic of
the sizes interfere, there is no exact statement of this kind. We need only
inequalities, and they are cheaper: one \emph{marks} a prime power of the
object. Every object has weights $b\log p/\log n$ (resp.\ $bj/L$) of its
prime powers $p^{b}$ that sum to $1$, so inserting them costs nothing; the
marked prime power can then be removed, the rest is a smaller object of
the same kind with a known total weight, and summing over the possible sizes of
the rest is what produces the missing normalization. The price is a bounded
multiplier on $\Delta$ (at most $b+1$ for the marked prime power, and
$\tau(a)$ for the non-squarefree part $a$ of the rest) whose distribution has
finite moments of order $1+\varepsilon_0$. The multiplier is explicit and the
same for every later use.

\begin{lemma}[Comparison with the Poisson lists]\label{lem:tr-comparison}
Let $0<\varepsilon_0\le1$. In each model $M$ of Definition~\ref{def:models},
with $\mathcal P_M$ the reference list above, there are numbers
$\varpi_M(u)\ge0$, $u=1,2,\dots$, with
\[
   \sum_u\varpi_M(u)\le C,\qquad\sum_u\varpi_M(u)\,u^{1+\varepsilon_0}\le C_{\varepsilon_0},
\]
where $C$ is absolute and $C_{\varepsilon_0}$ depends only on $\varepsilon_0$
(not on $X$, $L$ or $Q$), and numbers $R_M,R'_M\ge0$ with $R_M=R'_M=0$ for permutations and
polynomials and $R_M\le2e^{-L/2}$, $R'_M\le2Le^{-L/2}$ for integers, such that
for all $v,w>0$
\begin{align}
   \PP_M(\Delta>v)&\le R_M+\sum_u\varpi_M(u)\,\PP\big(u\,\trDw(\mathcal P_M)>v\big),
   \label{eq:tr-cmp-up}\\
   \E_M\Delta&\le R'_M+\sum_u\varpi_M(u)\,u\,\E\,\trDw(\mathcal P_M),
   \label{eq:tr-cmp-mean}\\
   \PP_M(\Delta\le w)&\le R_M+\sum_u\varpi_M(u)\,
         \PP\big(\trDw(\mathcal P_M^{\le L})\le w\big).\label{eq:tr-cmp-low}
\end{align}
\end{lemma}

\begin{proof}
All three inequalities come from one inequality between expectations. For a
nondecreasing $g\ge0$ we show
\begin{equation}\label{eq:tr-cmp-g}
   \E_M\,g(\Delta)\le R_M(g)+\sum_u\varpi_M(u)\,\E\,g\big(u\,\trDw(\mathcal P_M^{\le L})\big),
\end{equation}
where $R_M(g)$ is a remainder (for the tail functions it is $R_M$, for $g(x)=x$
it is $R'_M$). Then \eqref{eq:tr-cmp-up} and
\eqref{eq:tr-cmp-mean} follow with $g(x)=\1_{\{x>v\}}$ and $g(x)=x$, since
$\trDw(\mathcal P_M^{\le L})\le\trDw(\mathcal P_M)$ for the natural coupling
(a sublist). For \eqref{eq:tr-cmp-low} the function $g(x)=\1_{\{x\le w\}}$ is
nonincreasing, and one uses the inequalities in the other direction: $\Delta$
of an object is at least $\Delta$ of any reduced object obtained by deleting
prime powers (Lemma~\ref{lem:tr-elementary}(b)). No multiplier appears, the
weights are those of \eqref{eq:tr-cmp-g}, and their total mass is bounded
because $u\ge1$. We indicate the change at each model.

\emph{Permutations.} Condition on the cycle containing the letter $1$. Its
length $\ell$ is uniform in $\{1,\dots,L\}$, and the remaining permutation
$\sigma'$ is uniform on $L-\ell$ letters. By Lemma~\ref{lem:tr-elementary}(c)
$\Delta(\sigma)\le2\Delta(\sigma')$, and $\Delta(\sigma')\le\Delta(\sigma)$ by (b).
The cycle counts $m=(m_j)$ of a uniform permutation of $r$ letters have law
$\prod_j(j^{m_j}m_j!)^{-1}$ on $\{\sum jm_j=r\}$ (arrange the letters in
cycles, divide by rotations of each cycle and by reordering of equal cycles).
For the Poisson list $\mathcal P^{\le L}$, with $m_j\sim\trPoi(1/j)$ for
$j\le L$, the law of $m$ is $e^{-H_L}\prod_{j\le L}(j^{m_j}m_j!)^{-1}$ with
$H_L=\sum_{j\le L}1/j\le1+\log L$. Therefore
$\PP_{S_r}(m)=e^{H_L}\,\PP(m)\1_{\{\sum jm_j=r\}}$ for $r\le L$, and since
$\Delta(\sigma')=\trDw$ of its cycle lengths (Lemma~\ref{lem:tr-elementary}(a)),
\begin{align*}
  \E_L\,g(\Delta(\sigma))&\le\frac1L\sum_{\ell=1}^{L}\E_{S_{L-\ell}}g(2\Delta(\sigma'))\\
   &=\frac{e^{H_L}}{L}\sum_{\ell=1}^{L}\E\big[g(2\trDw(\mathcal P^{\le L}))\1_{\{\sum jm_j=L-\ell\}}\big]\\
   &\le e\,\E\,g\big(2\trDw(\mathcal P^{\le L})\big),
\end{align*}
because the events $\{\sum jm_j=L-\ell\}$ are disjoint and $e^{H_L}/L\le e$.
Thus $\varpi(2)=e$ and $R=0$. For \eqref{eq:tr-cmp-low} use
$\Delta(\sigma)\ge\Delta(\sigma')$ and the same chain without the factor $2$.

\emph{Polynomials.} Write a monic $f$ of degree $L$ as $f=ak$, where $a$ is the
product of the prime powers $P^{e}\,\|\,f$ with $e\ge2$ and $k$ is the product
of the irreducible factors of exponent one; $a$ and $k$ are coprime, $k$ is
squarefree, and $\Delta(f)\le\tau(a)\Delta(k)$ and $\Delta(f)\ge\Delta(k)$ by
Lemma~\ref{lem:tr-elementary}. To bring the degree of the squarefree part under
control, mark a prime power: since $\sum_{P^b\|f}b\deg P=L$,
\[
   1=\sum_{P^{b}\|f}\frac{b\deg P}{L}.
\]
Write $f=P^{b}f'$ with $P\nmid f'$ and $j=\deg P$; then
$\Delta(f)\le(b+1)\Delta(f')$ by Lemma~\ref{lem:tr-elementary}(c), and
$\Delta(f)\ge\Delta(f')$. Decompose $f'=ak'$ as above, so
$\Delta(f)\le(b+1)\tau(a)\Delta(k')$ and $\Delta(f)\ge\Delta(k')$. Let
$\mathcal A_Q$ denote the set of monic polynomials all of whose irreducible
factors have exponent at least $2$ (including $a=1$), and
$r'=\deg k'=L-bj-\deg a$. Dropping the conditions $P\nmid f'$ and
$\gcd(a,k')=1$ only enlarges the sum, hence for nondecreasing $g\ge0$
\begin{equation}\label{eq:tr-poly-mark}
   \E_L\,g(\Delta(f))\le Q^{-L}\sum_{b\ge1}\sum_{a\in\mathcal A_Q}
     \sum_{r'}\ \sum_{\substack{j\ge1\\ bj=L-\deg a-r'}}
       \frac{bj}{L}\,I_j\sum_{\substack{k'\ \text{sqfree}\\ \deg k'=r'}}
        g\big((b+1)\tau(a)\Delta(k')\big).
\end{equation}
Here $I_j$ counts the choices of $P$. For fixed $(b,a,r')$ the degree $j$ is
determined, so there is at most one term, and by (N5)
$\frac{bj}{L}I_jQ^{-bj}\le\frac bL\,Q^{j-bj}\le\frac{b\,2^{1-b}}{L}$.
For a squarefree $k'$ having $m_j$ irreducible factors of degree $j$, the
number of such $k'$ is $\prod_j\binom{I_j}{m_j}\le\prod_j(I_j^{m_j}/m_j!)$
and $I_jQ^{-j}\le1/j$ by (N5). Hence
\[
   Q^{-r'}\#\{k'\ \text{sqfree}:\ \text{type }m\}
   \le\prod_j\frac1{j^{m_j}m_j!}=e^{H_L}\,\PP(\text{list type}=m),
\]
with the same Poisson list $\mathcal P^{\le L}$ as for permutations, and
$\Delta(k')=\trDw$ of the list of its degrees by Lemma~\ref{lem:tr-elementary}(a).
The events $\{\sum jm_j=r'\}$ are disjoint, so summing over $r'$ and using
$Q^{-L}=Q^{-bj}Q^{-\deg a}Q^{-r'}$,
\[
   \E_L\,g(\Delta(f))\le\frac{e^{H_L}}{L}\sum_{b\ge1}\sum_{a\in\mathcal A_Q}
     b\,2^{1-b}Q^{-\deg a}\ \E\,g\big((b+1)\tau(a)\trDw(\mathcal P^{\le L})\big).
\]
So \eqref{eq:tr-cmp-g} holds with $R=0$, $e^{H_L}/L\le e$, and
\[
   \varpi_M(u)=e\sum_{\substack{b\ge1,\ a\in\mathcal A_Q\\(b+1)\tau(a)=u}}b\,2^{1-b}Q^{-\deg a}.
\]
Since $\tau$ is multiplicative,
\[
   \sum_{a\in\mathcal A_Q}\frac{\tau(a)^{1+\varepsilon_0}}{Q^{\deg a}}
   =\prod_P\Big(1+\sum_{e\ge2}\frac{(e+1)^{1+\varepsilon_0}}{|P|^{e}}\Big)
   \le\exp\Big(C\sum_P|P|^{-2}\Big),\qquad|P|=Q^{\deg P},
\]
and $\sum_P|P|^{-2}=\sum_jI_jQ^{-2j}\le\sum_jQ^{-j}/j\le\log2$, uniformly in
$Q\ge2$. With $\sum_bb\,2^{1-b}(b+1)^{1+\varepsilon_0}<\infty$ this gives the
moment bounds. For \eqref{eq:tr-cmp-low} use $\Delta(f)\ge\Delta(k')$ and drop
the multiplier.

\emph{Integers.} Let $\Omega=\sum_{p^h\|n}h\log p=\log n$. Since
$\lfloor X\rfloor\ge X/2$ it suffices to bound counts of $n\le X$ divided by
$X$, with a factor $2$. The integers $n\le\sqrt X$ are few and have few
divisors: $X^{-1}\#\{n\le\sqrt X\}\le X^{-1/2}$ and
$X^{-1}\sum_{n\le\sqrt X}\Delta(n)\le X^{-1}\sum_{n\le\sqrt X}\tau(n)\le X^{-1/2}L$;
after the factor $2$ these are the remainders $R_M$ and $R'_M$. For $\sqrt X<n\le X$ the weight
$\frac2L\sum_{p^h\|n}h\log p=2\log n/L$ is at least $1$, so
\begin{equation}\label{eq:tr-int-mark}
 \sum_{\sqrt X<n\le X}g(\Delta(n))\le\frac2L\sum_{h\ge1}\sum_{p^h\le X}h\log p
   \sum_{\substack{m\le X/p^{h}}}g\big((h+1)\Delta(m)\big),
\end{equation}
where $n=p^{h}m$ with $p\nmid m$ (we again drop that condition) and
$\Delta(n)\le(h+1)\Delta(m)$. We now sum over $m$ \emph{first}, and over
$p^h\le X/m$ afterwards. By (N2), $\sum_{p^h\le Y}h\log p=h\,\theta(Y^{1/h})$
is empty if $Y<2^{h}$, and for $Y\ge2^{h}$ we have $Y^{1/h}\le2^{1-h}Y$, so
\begin{equation}\label{eq:tr-int-cheb}
   \sum_{p^h\le Y}h\log p\le C_\theta\,h\,2^{1-h}\,Y\qquad(Y\ge1).
\end{equation}
Applied with $Y=X/m$ this turns \eqref{eq:tr-int-mark} into
$\frac{2C_\theta X}{L}\sum_hh2^{1-h}\sum_{m\le X}g((h+1)\Delta(m))/m$.
Now write $m=ak$ with $a=2^{\alpha}s$, $s$ an odd integer all of whose prime
exponents are $\ge2$, and $k$ odd and squarefree; this representation exists
and is unique when $s$ and $k$ are coprime, and we sum over all pairs.
Let $\mathcal A$ be the set of such $a$. Then $\Delta(m)\le\tau(a)\Delta(k)$
if $\gcd(a,k)=1$ and $\Delta(m)\ge\Delta(k)$ always, so
\[
  \sum_{m\le X}\frac{g((h+1)\Delta(m))}m\le\sum_{a\in\mathcal A}\frac1a
     \sum_{\substack{k\le X\ \text{odd sqfree}}}\frac{g((h+1)\tau(a)\Delta(k))}k .
\]
For the squarefree sum use the Poisson list $\mathcal P^{\le L}$ of
the odd primes $\ell\le X$: the list has multiplicity $\le1$ everywhere and
support $S$ with probability $\prod_{\ell\in S}e^{-1/\ell}\cdot\ell^{-1}\cdot
\prod_{\ell\notin S}e^{-1/\ell}=e^{-\sum_{3\le\ell\le X}1/\ell}\prod_{\ell\in S}\ell^{-1}$.
Hence, by Lemma~\ref{lem:tr-elementary}(a),
\[
  \sum_{k\le X\ \text{odd sqfree}}\frac{g(c\Delta(k))}{k}
    \le e^{\sum_{3\le\ell\le X}1/\ell}\,\E\,g\big(c\,\trDw(\mathcal P^{\le L})\big)
    \le C_1L\,\E\,g\big(c\,\trDw(\mathcal P^{\le L})\big),
\]
by (N1): $\sum_{3\le\ell\le X}1/\ell=\log\log X+O(1)=T+O(1)$ and $e^{T}=L$.
Collecting the factors $L$,
\[
  \frac1X\sum_{\sqrt X<n\le X}g(\Delta(n))\le2C_\theta C_1\sum_{h\ge1}h2^{1-h}
    \sum_{a\in\mathcal A}\frac1a\,\E\,g\big((h+1)\tau(a)\trDw(\mathcal P^{\le L})\big).
\]
This is \eqref{eq:tr-cmp-g} with $\varpi_M(u)$ equal to $2$ (for the integer
part of $X$) times $2C_\theta C_1\sum h2^{1-h}/a$ over the pairs $(h,a)$ with
$(h+1)\tau(a)=u$. Because $\tau(2^{\alpha}s)=(\alpha+1)\tau(s)$,
\[
 \sum_{a\in\mathcal A}\frac{\tau(a)^{1+\varepsilon_0}}a
  =\sum_{\alpha\ge0}\frac{(\alpha+1)^{1+\varepsilon_0}}{2^{\alpha}}
   \prod_{\ell\ \text{odd}}\Big(1+\sum_{e\ge2}\frac{(e+1)^{1+\varepsilon_0}}{\ell^{e}}\Big)<\infty,
\]
since $\sum_\ell\ell^{-2}<\infty$, and $\sum_hh2^{1-h}(h+1)^{1+\varepsilon_0}<\infty$.
For \eqref{eq:tr-cmp-low} use $\Delta(n)\ge\Delta(m)\ge\Delta(k)$ and drop the
multiplier. In all three models the constants are independent of $X$, $L$
and $Q$.
\end{proof}

\paragraph{After the comparison.}
The comparison is one-sided. It bounds the upper tail and the mean of $\Delta$
from above by the window count of the Poisson list \emph{at the lower threshold}
$v/u$, with a summable weight, and it bounds the lower tail
$\{\Delta\le w\}$ from above by the same event for the list. It does not bound
the upper tail from below: each inequality was obtained by discarding
information (the marked prime power, the coprimality conditions), and the list
is not the arithmetic object. For lower bounds one has to exhibit arithmetic objects
in prescribed number, and this is done in Section~\ref{sec:tr-lower}.

\subsection{One scale, and the annular estimate}\label{sec:tr-annular}

\pI{Lemma~2.5} says: for an admissible list on $N$ bins, with
$s_k<a<1$ and a small $\delta>0$, except on an event $\mathcal E_N$ of
probability $O(e^{-cN})$ the following holds. Whenever $k$ subsets of the
points have sums in an interval of length $2e^{\delta N}$, at least two of them
have equal restrictions to the bins $j\ge\lceil aN\rceil$. In words: among the subsets whose sum lies near a given position $x$, at
most $k-1$ distinct restrictions to the large points occur. Our aim is a
bound for the smooth count
\[
   F(x)=\sum_{S}\Phi(x-y_S),\qquad W_N=\sup_x|F(x)|,
\]
where $\Phi$ is a Schwartz function, a smooth substitute for the indicator of a
unit window; the reason for working with Schwartz functions whose Fourier
transform lives in an annulus is explained below.

\paragraph{The obvious attempt, and what stops it.}
Split every subset $S$ into its part on the bins $j\ge N'=\lceil aN\rceil$ and
its part on the bins $j<N'$. Fix $x$. Away from $\mathcal E_N$ at most $k-1$
restrictions to the large bins can contribute at $x$, and for each of them the
sum over all small parts is a value of the same kind of function for the list
of the first $N'$ bins. So $W_N\le(k-1)W_{N'}+\text{(tails)}$ off $\mathcal E_N$.
The difficulty is the event $\mathcal E_N$ itself. It is exponentially unlikely,
but on it $W_N$ can be as large as $2^{n_N}\approx e^{\lambda N}$, so a union
bound loses exactly what one wants to gain, and the recursion above cannot be
closed in expectation unless $W_N$ is known to be small \emph{on average,
without any separation hypothesis}. This is the content of the next lemma. It
is true because large values of $W_N$ require many subset sums to pile up at
one point, and piling up at a point is exactly what the decay of characteristic
functions forbids on average: the second moment of $F$ is computed by
Plancherel, and higher moments are reduced to it one point at a time.

For the lemma fix $A=(A_m)_{m\ge1}$ and let $\mathfrak S_A$ be the set of
Schwartz functions $\Phi$ with $|\Phi(x)|\le A_m(1+|x|)^{-m}$ for all $m$, whose
Fourier transform vanishes outside $\{\tfrac12\le|\xi|\le2\}$. Fix also a
Schwartz function $K$ with $\widehat K$ smooth, compactly supported and equal
to $1$ on $\{\tfrac12\le|\xi|\le2\}$. For a list $\trbf y=(y_1,\dots,y_n)$
write $F_l(x)=\sum_{S\subseteq\{1,\dots,l\}}\Phi(x-y_S)$ and
$M_q(l)=\int|F_l|^{q}$; so $F_{l+1}(x)=F_l(x)+F_l(x-y_{l+1})$. Put
$n_j=\#\{\text{points in bins}<j\}$ and $W_j=\|F_{n_j}\|_\infty$.

\begin{lemma}[A moment without separation, conditionally on the counts]\label{lem:tr-moment-cond}
Let $N\ge1$ and $C,c_0>0$, and let $m_0,\dots,m_{N-1}\ge0$ be given integers (deterministic counts), $n_j=\sum_{i<j}m_i$ and $n=n_N$. Let $y_1,\dots,y_n$ be independent random variables, listed by increasing bin, exactly $m_j$ of them lying in bin $j$ (bin $j$ is $[e^j,e^{j+1})$), such that a point in bin $j$ satisfies
\[
   \sup_x\PP(y\in[x,x+1])\le Ce^{-j},\qquad|\E e^{\mathrm i\xi y}|\le Ce^{-c_0j}\quad(\tfrac12\le|\xi|\le2).
\]
These are conditions (ii), (iii) and (iv) with $s=0$ of Definition~\ref{def:tr-admissible}, for the given counts; nothing is assumed about the means of the counts. Let $\Phi\in\mathfrak S_A$ and $W_N=\|F_n\|_\infty$, and put $\lambda=\log2$,
\[
 H=\exp\Big(C\sum_jm_je^{-c_0j}\Big),\qquad B=\max_{0\le j<N}(\lambda n_{j+1}-j)_+,\qquad U=1+N+n .
\]
Then for every $\varepsilon'>0$, with $\E_0$ the expectation given the counts,
\begin{equation}\label{eq:tr-cond}
   \E_0W_N^{3/2}\ \le\ C_{\varepsilon'}\,H^{3/4}\,e^{3B/4}\,e^{\varepsilon'U},
\end{equation}
where $C_{\varepsilon'}$ depends only on $\varepsilon',A,C,c_0$.
\end{lemma}

\begin{proof}
\emph{Reproducing kernel.} Since $\widehat{F_l}=\widehat\Phi\prod_{i\le l}(1+e^{-\mathrm i\xi y_i})$ vanishes
outside the annulus, $F_l=F_l*K$. By H\"older for the measure
$|K(x-w)|\dd w$ of mass $\|K\|_1$,
$|F_l(x)|^{q}\le\|K\|_1^{q-1}\int|F_l(w)|^{q}|K(x-w)|\dd w$ for every $q\ge1$.
Taking the supremum over $x$ gives $\|F_l\|_\infty^{q}\le c_qM_q(l)$, and
taking the supremum over $x\in[b,b+1]$ and summing over $b\in\Z$ gives, since
$\sum_b\sup_{\theta\in[0,1]}|K(\theta-s-b)|$ is bounded uniformly in $s$,
\begin{equation}\label{eq:tr-kernel}
   \|F_l\|_\infty^{q}\le c_q\,M_q(l),\qquad
   \sum_{b\in\Z}\sup_{[b,b+1]}|F_l|^{q}\le c_q\,M_q(l).
\end{equation}

\emph{Step 1: the second moment.} Condition on the counts. By Plancherel and
independence,
\[
   \E_0M_2(l)=\frac1{2\pi}\int|\widehat\Phi(\xi)|^2\prod_{i\le l}\big(2+2\,\mathrm{Re}\,\E e^{\mathrm i\xi y_i}\big)\dd\xi
   \le\|\Phi\|_2^2\,2^{l}H,
\]
by the decay hypothesis ($\E_0$ is conditional on the counts, and
$1+Ce^{-c_0j}\le\exp(Ce^{-c_0j})$). Put $Y=H^{-1}\max_{0\le l\le n_N}2^{-l}M_2(l)$.
By Markov's inequality and a union bound over $l\le n_N$,
\begin{equation}\label{eq:tr-Ytail}
   \PP_0(Y>e^{h-1})\le(n_N+1)\|\Phi\|_2^2\,e^{1-h}.
\end{equation}

\emph{Step 2: the first moment, on the good event.} For $h\ge0$ let $G_l$
be the event $\{2^{-l'}M_2(l')\le He^{h}\text{ for all }l'\le l\}$. We claim:
for every $\nu>0$ there is $C_\nu$ such that, if the $(l+1)$st point lies in bin
$j$, then on $G_l$
\begin{equation}\label{eq:tr-first}
   e^{-j}M_1(l)\le C_\nu\,\Lambda_0,\qquad\Lambda_0=\sqrt H\,\exp\{(B+h)/2+\nu U\}.
\end{equation}
Indeed, put $R=C_\nu e^{j+\nu U}$. By Cauchy--Schwarz and $G_l$,
$\int_{|x|\le R}|F_l|\le\sqrt{2R}\,\sqrt{2^{l}He^{h}}$; and since the first $l$
points lie in the bins $\le j$ we have $l\le n_{j+1}$, hence
$2^{l/2}e^{-j/2}\le e^{B/2}$, so $e^{-j}\int_{|x|\le R}|F_l|\ll_\nu\sqrt H\exp\{(B+h)/2+\nu U/2\}$.
For $|x|>R$: every $|y_S|\le n_Ne^{j+1}\le Ue^{j+1}$, and $R\ge2eUe^{j}$ if
$C_\nu\ge2e/\nu$ (use $e^{\nu U}\ge\nu U$), so $|x-y_S|\ge|x|/2$ and
$|F_l(x)|\le2^{l}A_m2^{m}|x|^{-m}$. Choosing $m\ge1+1/\nu$ and integrating
gives $e^{-j}\int_{|x|>R}|F_l|\ll_\nu2^{n_N}e^{-j-(m-1)(j+\nu U)}\le1\le\Lambda_0$.

\emph{Step 3: higher moments by induction.} Let $k\ge3$ be an integer and put
$a_k(l)=\E_0[\1_{G_l}M_k(l)]$, $b_k(l)=2^{-l}a_k(l)$. Condition on the first $l$
points and on the counts, and let $y=y_{l+1}$ lie in bin $j$. Expanding
$|F_l(x)+F_l(x-y)|^k$ by the binomial theorem, the two pure terms integrate to
$2M_k(l)$. A mixed term with $1\le i\le k-1$ is
$G(y)=\int A(x)B(x-y)\dd x$ with $A=|F_l|^{k-i}$, $B=|F_l|^{i}$. By
the density hypothesis, $\E_yG(y)\le Ce^{-j}\sum_b\sup_{[b,b+1]}G$, and
\[
   \sum_{b\in\Z}\sup_{w\in[b,b+1]}\int A(x)B(x-w)\dd x
   \le\int A(x)\sum_b\sup_{w\in[b,b+1]}B(x-w)\dd x\le2\,\|A\|_1\sum_{c\in\Z}\sup_{[c,c+1]}B,
\]
because the intervals $[x-b-1,x-b]$ tile $\R$ and each meets at most two unit
intervals $[c,c+1]$. By \eqref{eq:tr-kernel} this is $\le c\,M_{k-i}(l)M_i(l)$.
By log-convexity of $q\mapsto M_q$ (H\"older), $M_iM_{k-i}\le M_1M_{k-1}$ for
$1\le i\le k-1$. Hence
\[
   \E_y\int|F_l(x)+F_l(x-y)|^k\dd x\le2M_k(l)+C_ke^{-j}M_1(l)M_{k-1}(l).
\]
Multiply by $\1_{G_{l+1}}\le\1_{G_l}$, use \eqref{eq:tr-first} for the factor
$e^{-j}M_1(l)$ on $G_l$, and take the expectation:
$a_k(l+1)\le2a_k(l)+C_k\Lambda\,a_{k-1}(l)$ with $\Lambda=C_\nu\Lambda_0$. Dividing
by $2^{l+1}$,
\[
   b_k(l+1)\le b_k(l)+\tfrac12C_k\Lambda\,b_{k-1}(l),\qquad b_k(0)=\|\Phi\|_k^k,
   \qquad b_2(l)\le He^{h}.
\]
With $\Psi=\max(1,n_N\Lambda)$ this gives inductively $b_k(l)\ll_kHe^{h}\Psi^{k-2}$
for all $l\le n_N$. Since $n_N\le U$ and $He^{h}\le\Lambda_0^2$, we get, with
\eqref{eq:tr-kernel},
\begin{equation}\label{eq:tr-Wk}
   \E_0\big[\1_{\{Y\le e^{h}\}}W_N^{k}\big]\ll_{k,\nu}2^{n_N}\,U^{k-2}\,\Lambda_0^{k}.
\end{equation}

\emph{Step 4: grouping.} Split according to $Y\le1$ and $Y\in(e^{h-1},e^h]$,
$h\ge1$. By H\"older's inequality with exponents $2k/(2k-3)$ and $2k/3$,
\eqref{eq:tr-Ytail} and \eqref{eq:tr-Wk} (applied with $h$), for $k>6$
\begin{align*}
  \E_0\big[\1_{\{Y\in(e^{h-1},e^h]\}}W_N^{3/2}\big]
  &\le\PP_0(Y>e^{h-1})^{1-\frac3{2k}}\,\big(\E_0[\1_{\{Y\le e^h\}}W_N^k]\big)^{\frac3{2k}}\\
  &\ll_{k,\nu}U^{5/2}2^{3n_N/2k}H^{3/4}e^{3B/4+3\nu U/2}\,e^{-(\frac14-\frac3{2k})h},
\end{align*}
and the same bound holds for $\{Y\le1\}$ with $h=0$. The series in $h$
converges since $k>6$. Given $\varepsilon'>0$ choose $k$ large and $\nu$ small; this gives
\eqref{eq:tr-cond}.
\end{proof}

\begin{lemma}[A moment without separation]\label{lem:tr-moment}
Let $\trbf y\in\mathfrak L(N;C_0,C,c_0)$ and $\Phi\in\mathfrak S_A$. For every
$\varepsilon>0$
\[
   \E\,W_N^{3/2}\le C_\varepsilon\,e^{\varepsilon N},
\]
with $C_\varepsilon$ depending only on $\varepsilon,C_0,C,c_0,A$.
\end{lemma}

\begin{proof}
Given the counts, an admissible list satisfies the hypotheses of Lemma~\ref{lem:tr-moment-cond} (conditions (ii), (iii) and (iv) with $s=0$), so \eqref{eq:tr-cond} holds, with $H,B,U$ as there. It remains to average over the counts.

\emph{Averaging over the counts.} Integrate \eqref{eq:tr-cond} over the counts with
H\"older's inequality (exponents $12,6/5,12$):
\[
   \E\big[H^{3/4}e^{3B/4}e^{\varepsilon'U}\big]\le(\E H^{9})^{1/12}\,(\E e^{9B/10})^{5/6}\,(\E e^{12\varepsilon'U})^{1/12}.
\]
Now $\E H^s=\prod_j\exp\{\E m_j(e^{sCe^{-c_0j}}-1)\}$ is bounded for every $s$,
because $\E m_j\le1+2C_0$. Next, $e^{bB}\le1+\sum_{j<N}e^{b(\lambda n_{j+1}-j)}$ and
$\E\,2^{bn_{j+1}}=\exp\{(2^{b}-1)\Lambda_{j+1}\}\le\exp\{(2^b-1)(j+1+C_0)\}$, so
\[
   \E e^{bB}\le1+\sum_{j\ge0}\exp\{(2^{b}-1-b)j+(2^b-1)(1+C_0)\}\ll_{b,C_0}1\qquad(0<b<1),
\]
since $2^{b}<1+b$ on $(0,1)$ by convexity. Finally, for $\varepsilon'\le1/12$,
$\E e^{12\varepsilon'U}=e^{12\varepsilon'(1+N)}\exp\{(e^{12\varepsilon'}-1)\Lambda_N\}\le Ce^{36\varepsilon'N}$,
so its twelfth root is $\le Ce^{3\varepsilon'N}$. Collecting,
$\E W_N^{3/2}\ll e^{\varepsilon N}$ once $\varepsilon'\le\varepsilon/3$ and small enough for \eqref{eq:tr-cond}.
\end{proof}

The proof of Lemma~\ref{lem:tr-moment-cond} used the decay hypothesis~(iv) only with $s=0$, in the Plancherel
computation of Step~1; the dilated version of (iv) is used when the lemma is
applied to the bands of Section~\ref{sec:tr-bands}. We now iterate.

\begin{proposition}[The annular estimate]\label{prop:tr-annular}
Let $k\ge2$, $s_k<a<1$ and $\gamma>0$ with $(k-1)a^{\gamma}\le1$, and fix
$C_0,C,c_0$ and $A$. There is a constant $C_*$ depending only on these data
such that for every $N\ge0$, every $\trbf y\in\mathfrak L(N;C_0,C,c_0)$ and every
$\Phi\in\mathfrak S_A$,
\begin{equation}\label{eq:annular}
   \|W_N\|_{L^{5/4}}\le C_*\,(1+N)^{\gamma}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{The recursion.} Let $\delta$ and $c$ be as in \pI{Lemma~2.5}
for $k$ and $a$, let $\mathcal E_N$ be the exceptional event of that lemma, and
let $N'=\lceil aN\rceil$. Fix $m$ and write $n_N$ for the number of points. We
claim that, off $\mathcal E_N$,
\begin{equation}\label{eq:tr-recursion}
   W_N\le(k-1)\,W_{N'}+A_m\,2^{n_N}e^{-m\delta N}\qquad(m\ge1).
\end{equation}
Fix $x$. Every subset $S$ is the union of $S_{\rm lo}\subseteq\{\text{points in bins}<N'\}$
and $S_{\rm hi}\subseteq\{\text{points in bins}\ge N'\}$, so
$F_{n_N}(x)=\sum_{S_{\rm hi}}F_{n_{N'}}(x-y_{S_{\rm hi}})$. Call $S_{\rm hi}$
\emph{near} if some $S$ with this restriction has $|x-y_S|\le e^{\delta N}$.
Off $\mathcal E_N$ there are at most $k-1$ near restrictions: otherwise we
would find $k$ subsets with sums in $[x-e^{\delta N},x+e^{\delta N}]$ and
pairwise distinct restrictions, which is $\mathcal E_N$. A near restriction
contributes $|F_{n_{N'}}(x-y_{S_{\rm hi}})|\le W_{N'}$, keeping the \emph{whole}
sum over the small parts. A restriction that is not near contributes only
through terms with $|x-y_S|>e^{\delta N}$, each at most $A_m e^{-m\delta N}$, and
there are at most $2^{n_N}$ of them. This proves \eqref{eq:tr-recursion}.

Let $\omega(N)$ be the supremum of $\|W_N\|_{5/4}$ over all admissible lists of
the class and all $\Phi\in\mathfrak S_A$ (restricting a list to its first $N'$
bins stays in the class). Take $\|\cdot\|_{5/4}$ in \eqref{eq:tr-recursion}
off $\mathcal E_N$ and add $\|W_N\1_{\mathcal E_N}\|_{5/4}$. By H\"older's
inequality with exponents $3/2$ and $15/2$,
$\|W_N\1_{\mathcal E_N}\|_{5/4}\le\|W_N\|_{3/2}\PP(\mathcal E_N)^{2/15}$, which is
$O(e^{(2\varepsilon/3-2c/15)N})$ by Lemma~\ref{lem:tr-moment}. Next,
$\|2^{n_N}\|_{5/4}=\exp\{\tfrac45(2^{5/4}-1)\Lambda_N\}\le Ce^{1.11N}$, so
choosing $m$ with $m\delta>2.2$ makes the second term of
\eqref{eq:tr-recursion} $O(e^{-N})$. Choosing $\varepsilon$ small:
\begin{equation}\label{eq:tr-rec-norm}
   \omega(N)\le(k-1)\,\omega(\lceil aN\rceil)+C_1e^{-c'N}\qquad(N\ge N_0),
\end{equation}
with $c'>0$; for bounded $N$ the trivial bound of the next paragraph holds.

\emph{Unrolling.} Put $N^{(0)}=N$, $N^{(i+1)}=\lceil aN^{(i)}\rceil$. Then
$a^iN\le N^{(i)}\le a^iN+1/(1-a)$ by induction, and $N^{(i+1)}<N^{(i)}$ as
long as $N^{(i)}>1/(1-a)$. Let $N_*=\max\{N_0,\,2+2/(1-a)\}$ and let $J$ be
the first index with $N^{(J)}\le N_*$; since $N^{(i)}\le a^iN+1/(1-a)$, we get
$J\le1+\log N/\log(1/a)$ for $N\ge2$. For $i<J$ the recursion
\eqref{eq:tr-rec-norm} applies at $N^{(i)}>N_*\ge N_0$, and at the end we use
the trivial bound $\omega(N)\le\|A_1 2^{n_N}\|_{5/4}\le C_2$ for $N\le N_*$.
Iterating,
\[
   \omega(N)\le(k-1)^{J}\,\omega(N^{(J)})+C_1\sum_{i<J}(k-1)^ie^{-c'N^{(i)}}
   \le(k-1)^{J}\Big(C_2+C_1\sum_{n\ge1}e^{-c'n}\Big),
\]
because the $N^{(i)}$, $i<J$, are distinct positive integers. Finally
\[
   (k-1)^{J}\le(k-1)\,(k-1)^{\log N/\log(1/a)}=(k-1)\,N^{\log(k-1)/\log(1/a)}\le(k-1)N^{\gamma},
\]
since $(k-1)a^{\gamma}\le1$ means $\log(k-1)\le\gamma\log(1/a)$. For $k=2$ the
factor $(k-1)^J$ is $1$. This is \eqref{eq:annular}.
\end{proof}

Why is $(k-1)a^{\gamma}\le1$ the right condition? Each step of the recursion
replaces a list on $N$ bins by one on $aN$ bins at the price of a factor
$k-1$, and the best one can hope for from a function $N\mapsto N^{\gamma}$ is
that it is multiplied by $a^{\gamma}$ when $N$ is multiplied by $a$. The
recursion is therefore compatible with a power law $N^{\gamma}$ exactly when
$(k-1)\le a^{-\gamma}$; with the slightly larger factor $(k-1)a^{\gamma}>1$ the
unrolled bound is a strictly larger power. The hypothesis $a>s_k$ enters only
through \pI{Lemma~2.5}; the exponent $\gamma$ one can reach is
therefore limited by how small $k$ and $a$ can be chosen, which is the
subject of Lemma~\ref{lem:tr-choice} below.

The constants of Proposition~\ref{prop:tr-annular} depend on $(k,a,\gamma)$,
on the class constants $(C_0,C,c_0)$ and on $A$, and on nothing else; in
particular they do not depend on the model or on $Q$. The estimate
\eqref{eq:annular} is the one that Sections~\ref{sec:growing} and
\ref{sec:constant-factors} sharpen (with a logarithmic loss for growing $k$,
and with the exponent of the intensity-$z$ problem), and that the later
sections of this paper quote.

\subsection{Bands, and the transfer theorem}\label{sec:tr-bands}

Proposition~\ref{prop:tr-annular} bounds a function whose Fourier transform
lives in an annulus. Such a function has integral zero, so it cannot majorize
the indicator of a unit window, which is what $\trDw$ counts. A window
indicator also has \emph{low} frequencies, and these correspond to coarser
scales. The cure is to cut the Fourier support of a window majorant into
dyadic-type pieces, in the variable $\xi\mapsto e^{t}\xi$, $t=0,1,2,\dots$.
The piece of index $t$ sees the list at resolution $e^{t}$: the points of the
bins $<t$ are smaller than the resolution, so they cannot be told apart and
contribute only through their number, $2^{M_t}$ subset sums, divided by the
number $e^{t}$ of unit windows in a window of length $e^{t}$; the points of
the bins $\ge t$ form a dilated admissible list, to which the annular estimate
applies with $N-t$ in place of $N$. Summing over $t$ is what produces the extra
factor $N$ in the mean, and the bookkeeping of the two factors is a random walk
$S_t=\lambda M_t-t$ with positive drift $d=2\lambda-1$ under the doubled law.

\paragraph{The majorant and its bands.}
Fix a nonnegative Schwartz function $\Phi$ with $\Phi\ge1$ on $[-1,1]$ and
$\widehat\Phi$ supported in $[-1,1]$; for instance $\Phi=c\,g(\epsilon x)^2$
with $\widehat g$ a smooth even bump supported in $[-\tfrac12,\tfrac12]$,
$\epsilon$ small and $c$ large. Fix a smooth $\chi$ with $\chi=1$ on
$[-\tfrac32,\tfrac32]$ and $\chi=0$ outside $[-2,2]$, and put
$\psi(\xi)=\chi(\xi)-\chi(e\xi)$. Then $\psi$ vanishes for $|\xi|\le3/(2e)$ and
for $|\xi|\ge2$, so its support is contained in $\{3/(2e)\le|\xi|\le2\}\subset\{\tfrac12\le|\xi|\le2\}$,
because $3/(2e)=0.552\ldots>\tfrac12$. For integers $t\ge0$ define $\Phi_t$ by
$\widehat\Phi_t(\xi)=\widehat\Phi(e^{-t}\xi)\psi(\xi)$. Since $e^{-t}\le1$, all
derivatives of $\widehat\Phi_t$ are bounded uniformly in $t$, so there is $A$
(depending on $\Phi,\chi$ only) with $\Phi_t\in\mathfrak S_A$ for every $t$.
Telescoping gives $\sum_{t=0}^{D}\psi(e^{t}\xi)=\chi(\xi)-\chi(e^{D+1}\xi)$, and
$\widehat\Phi\chi=\widehat\Phi$; hence
\begin{equation}\label{eq:tr-telescope}
  \Phi(w)=\sum_{t=0}^{D}e^{-t}\Phi_t(e^{-t}w)+\rho_D(w),\qquad
  |\rho_D(w)|\le c_\Phi\,e^{-(D+1)},
\end{equation}
where $\rho_D$ is the inverse Fourier transform of $\widehat\Phi(\xi)\chi(e^{D+1}\xi)$,
supported in $|\xi|\le2e^{-D-1}$, whence $c_\Phi=\|\widehat\Phi\|_\infty\cdot4/(2\pi)$.
(The $t$-th term is the inverse transform of $\widehat\Phi(\xi)\psi(e^{t}\xi)$, by
the substitution $\xi=e^{-t}\eta$.)

Let $\trbf y\in\mathfrak L(N;C_0,C,c_0)$ and let $n_t$ be the number of points
in the bins $<t$. Put
\[
  M_t=n_t,\qquad S_t=\lambda M_t-t\quad(0\le t\le N),
\]
and for $0\le t<N$ let $Y_t$ be the supremum over $x$ of
$\big|\sum_{S\subseteq\{\text{points in bins}\ge t\}}\Phi_t(x-e^{-t}y_S)\big|$,
and $Y_N=1$. The random walk $S_t$ is determined by the bins $<t$ and $Y_t$ by
the bins $\ge t$, so $Y_t$ is independent of $(S_s)_{s\le t}$.

\begin{lemma}[Band inequality]\label{lem:tr-bandineq}
For $\trbf y\in\mathfrak L(N;C_0,C,c_0)$,
\[
   \trDw(\trbf y)\le\sum_{t=0}^{N-1}e^{S_t}Y_t+c_\Phi\,e^{S_N},
\]
and, with $C_*$ the constant of Proposition~\ref{prop:tr-annular} for the
class $\mathfrak L(\cdot\,;2C_0,2C,c_0)$ and $\mathfrak S_A$,
$\|Y_t\|_{L^{5/4}}\le C_*(1+N-t)^{\gamma}$ for $0\le t<N$.
\end{lemma}

\begin{proof}
A window $(x_0,x_0+1]$ lies in $[x-1,x+1]$ for $x=x_0+\tfrac12$, so by
$\Phi\ge\1_{[-1,1]}$ and $\Phi\ge0$,
$\trDw(\trbf y)\le\sup_x\sum_S\Phi(x-y_S)$. Insert \eqref{eq:tr-telescope} with
$D=N-1$. The remainder contributes at most $2^{n_N}c_\Phi e^{-N}=c_\Phi e^{S_N}$.
In the $t$-th term write $S=S_{\rm lo}\cup S_{\rm hi}$ according to the bins
$<t$ and $\ge t$: for fixed $S_{\rm lo}$ the sum over $S_{\rm hi}$ is a value of
the function whose supremum defines $Y_t$ (at the point
$e^{-t}(x-y_{S_{\rm lo}})$), hence at most $Y_t$ in absolute value. There are
$2^{M_t}$ choices of $S_{\rm lo}$, and $e^{-t}2^{M_t}=e^{S_t}$. For the second
assertion, by \eqref{eq:tr-rescale} the dilated list of the points in the bins
$\ge t$ belongs to $\mathfrak L(N-t;2C_0,2C,c_0)$, $\Phi_t\in\mathfrak S_A$, and
$Y_t$ is its $W_{N-t}$.
\end{proof}

\paragraph{The doubled law.}
Let $\PP_2$ be the law in which the counts $m_i$ have means doubled,
$\E_2m_i=2\E m_i$, the points given the counts being unchanged. With $\mathcal F_t$
the $\sigma$-field of the bins $<t$,
\[
  \rho_t=\frac{\dd\PP_2}{\dd\PP}\Big|_{\mathcal F_t}=2^{M_t}e^{-\Lambda_t}
        =e^{S_t}\,e^{t-\Lambda_t},\qquad e^{-C_0}e^{S_t}\le\rho_t\le e^{C_0}e^{S_t},
\]
and $(\rho_t)$ is a positive $\PP$-martingale with $\rho_0=1$.

\begin{lemma}[Renewal estimate]\label{lem:tr-renewal}
For $\trbf y\in\mathfrak L(N;C_0,C,c_0)$:
\begin{enumerate}[label=(\alph*)]
\item $\E e^{S_t}\le e^{C_0}$, and for every $u\in\R$,
$\E[e^{S_t}\1_{\{u\le S_t\le u+1\}}]\le e^{C_0}\PP_2(u\le S_t\le u+1)$.
\item $\PP(\max_{t\le N}S_t>B)\le e^{C_0-B}$ for $B\in\R$.
\item There is $C_{\rm ren}=C_{\rm ren}(C_0)$ with
$\sum_{t=0}^{N}\PP_2(u\le S_t\le u+1)\le C_{\rm ren}$ for every $u\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\E e^{S_t}\le e^{C_0}\E\rho_t=e^{C_0}$, and for $A\in\mathcal F_t$,
$\E[\rho_t\1_A]=\PP_2(A)$. (b) By Doob's maximal inequality for the positive
martingale $(\rho_t)$, $\PP(\max\rho_t\ge c)\le1/c$, and $S_t>B$ forces
$\rho_t>e^{B-C_0}$.
(c) The increments of $S$ under $\PP_2$ are independent, and
$S_{t+l}-S_t=\lambda Z-l$ with $Z\sim\trPoi(\mu)$, $\mu=2(\Lambda_{t+l}-\Lambda_t)\ge2l-4C_0$.
Two visits to $[u,u+1]$, at times $t$ and $t+l$, force $\lambda Z-l\le1$, that is
$Z\le\theta=(l+1)/\lambda$. By Chernoff's bound with parameter $\tfrac12$,
\[
   \PP(Z\le\theta)\le e^{\theta/2}\E e^{-Z/2}=\exp\{\theta/2-\mu(1-e^{-1/2})\}\le C e^{-c_1l},
\]
with $c_1=2(1-e^{-1/2})-1/(2\lambda)=0.0656\ldots>0$, since $2\lambda>1$ makes the drift positive. Let $\tau$
be the first time with $S_\tau\in[u,u+1]$, a stopping time for $(\mathcal F_t)$; the
bins after $\tau$ are independent of $\mathcal F_\tau$. Therefore the expected
number of visits is at most $1+\sum_{l\ge1}Ce^{-c_1l}$.
\end{proof}

The following inequality is the analytic heart of the tail estimate; it is a
statement about the interplay of $Y_t$ and the walk, and it is the reason for
the choice of the exponents $5/4$ and $11/10$.

\begin{lemma}[Telescoping moment]\label{lem:tr-telescope}
Let $\trbf y\in\mathfrak L(N;C_0,C,c_0)$ and let $Z_0,\dots,Z_N\ge0$ be random
variables, $Z_s$ a function of the points in the bins $\ge s$, with
$\|Z_s\|_{5/4}\le K$. Then for $0\le t\le N$
\[
   \E\Big[Z_t\Big(\sum_{s=t}^{N}e^{S_s-S_t}Z_s\Big)^{1/10}\Big]\le C\,K^{11/10},
\]
with $C$ depending only on $C_0$.
\end{lemma}

\begin{proof}
Write $V=\sum_{s\ge t}e^{S_s-S_t}Z_s$. By H\"older's inequality with exponents
$5/4$ and $5$, $\E[Z_tV^{1/10}]\le\|Z_t\|_{5/4}(\E V^{1/2})^{1/5}$. Since
$(\sum x_s)^{1/2}\le\sum x_s^{1/2}$ and $S_s-S_t$ (bins in $[t,s)$) is independent
of $Z_s$ (bins $\ge s$),
\[
   \E V^{1/2}\le\sum_{s\ge t}\E e^{(S_s-S_t)/2}\,\E Z_s^{1/2},\qquad
   \E Z_s^{1/2}\le\|Z_s\|_{5/4}^{1/2}\le K^{1/2},
\]
and $\E e^{(S_s-S_t)/2}=\exp\{-(s-t)/2+(\sqrt2-1)(\Lambda_s-\Lambda_t)\}\le
e^{2C_0}\exp\{(\sqrt2-\tfrac32)(s-t)\}$. Since $\sqrt2<\tfrac32$ the series
converges, and $\E V^{1/2}\le CK^{1/2}$.
\end{proof}

\begin{lemma}[Band sums]\label{lem:tr-bandsum}
Let $\trbf y\in\mathfrak L(N;C_0,C,c_0)$ and let $Z_t$ be as in
Lemma~\ref{lem:tr-telescope}, with $\|Z_t\|_{5/4}\le K$. Let
$A_0\ge A_1\ge\dots\ge A_N>0$ be constants and suppose that a random variable
$\mathcal D\ge0$ satisfies $\mathcal D\le\sum_{t=0}^{N}A_te^{S_t}Z_t$. Then for
every $v>0$, with $z_t=\log v-\log A_t$ and $\kappa=1/10$,
\[
   v\,\PP(\mathcal D>v)\le C\sum_{t=0}^{N}A_t\,\E_2\,e^{-\kappa|S_t-z_t|},
\]
with $C$ depending only on $C_0$ and $K$.
\end{lemma}

\begin{proof}
There are two cases for the sample point. Let $E_1=\{\exists t:\ S_t>z_t\}$.
By Lemma~\ref{lem:tr-renewal} and $\PP(A)=\E_2[\rho_t^{-1}\1_A]$ for
$A\in\mathcal F_t$,
\[
  \PP(E_1)\le\sum_t\E_2\big[\rho_t^{-1}\1_{\{S_t>z_t\}}\big]
   \le e^{C_0}\sum_t\E_2\big[e^{-S_t}\1_{\{S_t>z_t\}}\big]
   =\frac{e^{C_0}}v\sum_tA_t\E_2\big[e^{-(S_t-z_t)}\1_{\{S_t>z_t\}}\big],
\]
because $e^{-z_t}=A_t/v$. On $E_1^{c}$ we have $\mathcal D\le\sum_tg_t$ with
$g_t=A_te^{S_t}Z_t\1_{\{S_t\le z_t\}}$. For $p=11/10$ and
$G_t=\sum_{s\ge t}g_s$ convexity gives $G_t^p-G_{t+1}^p\le pg_tG_t^{p-1}$, hence
$(\sum g_t)^p\le p\sum_tg_t\,G_t^{p-1}$. For $s\ge t$ we have $A_s\le A_t$, so
$G_t\le A_te^{S_t}\sum_{s\ge t}e^{S_s-S_t}Z_s$, and
\[
  \E\big[g_tG_t^{p-1}\big]\le A_t^{p}\ \E\big[e^{pS_t}\1_{\{S_t\le z_t\}}\big]\cdot
  \E\Big[Z_t\Big(\sum_{s\ge t}e^{S_s-S_t}Z_s\Big)^{p-1}\Big],
\]
by independence of $S_t$ from everything that depends on the bins $\ge t$. The
last factor is at most $CK^{11/10}$ by Lemma~\ref{lem:tr-telescope}. Now
$\E[e^{pS_t}\1_{\{S_t\le z_t\}}]\le e^{C_0}\E_2[e^{(p-1)S_t}\1_{\{S_t\le z_t\}}]$, and
$v^{-p}A_t^{p}e^{(p-1)S_t}=(A_t/v)\,e^{-(p-1)(z_t-S_t)}$. By Markov's inequality
at order $p$,
\[
 v\,\PP\Big(\sum_tg_t>v\Big)\le v^{1-p}\E\Big(\sum g_t\Big)^p
   \le C\sum_tA_t\,\E_2\big[e^{-\kappa(z_t-S_t)}\1_{\{S_t\le z_t\}}\big],\quad\kappa=p-1.
\]
Add the two estimates.
\end{proof}

\begin{proposition}[Bands]\label{prop:tr-bands}
Let $k$, $a$, $\gamma$ be as in Proposition~\ref{prop:tr-annular}. For every
$\trbf y\in\mathfrak L(N;C_0,C,c_0)$, $N\ge0$, and every $v>0$,
\[
   \E\,\trDw(\trbf y)\le C(1+N)^{1+\gamma},\qquad
   \PP\big(\trDw(\trbf y)>v\big)\le\min\Big\{1,\ C\,\frac{(1+N)^{\gamma}}{v}\Big\},
\]
with $C$ depending only on $k,a,\gamma,C_0,C,c_0$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:tr-bandineq}, independence of $Y_t$ and $S_t$, and
$\E e^{S_t}\le e^{C_0}$, $\E\trDw\le e^{C_0}\big(\sum_{t<N}C_*(1+N-t)^{\gamma}+c_\Phi\big)\le C(1+N)^{1+\gamma}$.
For the tail apply Lemma~\ref{lem:tr-bandsum} with $A_t=(1+N)^{\gamma}$ for all $t$,
$Z_t=\max(1,c_\Phi)\,Y_t/A_t$ ($Z_N=\max(1,c_\Phi)/A_N$); then
$\|Z_t\|_{5/4}\le K$ with $K$ independent of $N$. With $z=\log v-\gamma\log(1+N)$,
\[
  \sum_t\E_2e^{-\kappa|S_t-z|}\le\sum_{m\in\Z}e^{-\kappa(|m|-1)}\sum_t\PP_2(z+m\le S_t\le z+m+1)\le C_{\rm ren}\sum_me^{-\kappa(|m|-1)}\le C,
\]
by Lemma~\ref{lem:tr-renewal}(c). Therefore
$v\PP(\trDw>v)\le C(1+N)^{\gamma}$.
\end{proof}

The factor $(1+N)$ in the mean arises from the $N$ bands, each contributing
$(1+N-t)^\gamma$, while the tail has no such factor: the walk $S_t$ is
transient with positive drift, so the extremely large values of $e^{S_t}Y_t$
come from one band at a time (this is the content of the renewal bound). The
constants depend on $(k,a,\gamma)$ and the class constants only.

\paragraph{Choosing $k$ and $a$.}
Which $\gamma$ are reachable? The following lemma answers: exactly those
above $\zeta$. It is the only place where the bounds of Paper~I~\cite{Paper1} on $s_k$ enter.

\begin{lemma}[Choice of the parameters]\label{lem:tr-choice}
For every $\gamma>\zeta$ there are $k\ge2$ and $a\in(s_k,1)$ with
$(k-1)a^{\gamma}\le1$. Conversely, if $\gamma\le\zeta$ then for no $k\ge2$ and
$a>s_k$ does $(k-1)a^{\gamma}\le1$ hold.
\end{lemma}

\begin{proof}
By \pI{Theorem~3.1} and \pI{Proposition~2.8}, for every $k$,
$s_k\le100\beta_k\le100\,k^{-1/\zeta}$. Since $1/\gamma<1/\zeta$,
$100(k-1)^{1/\gamma}<k^{1/\zeta}$ for $k$ large, that is
$100k^{-1/\zeta}<(k-1)^{-1/\gamma}$. Fix such a $k$ and choose $a$ with
$100k^{-1/\zeta}<a<(k-1)^{-1/\gamma}<1$. Then $a>s_k$ and
$(k-1)a^{\gamma}<(k-1)(k-1)^{-1}=1$. For the converse,
\pI{Proposition~2.8} gives $s_k\ge(k-1)^{-1/\zeta}$, so $a>s_k$ implies
$(k-1)a^{\gamma}>(k-1)^{1-\gamma/\zeta}\ge1$ for $\gamma\le\zeta$.
\end{proof}

So the method reaches precisely the exponents $\gamma>\zeta$: the proof of the
sharp order of $\Delta$ below can lose only $\varepsilon$ in the exponent, and
the cost of removing this loss is the subject of Sections~\ref{sec:growing} and
\ref{sec:constant-factors}.

\begin{theorem}[Transfer]\label{thm:transfer}
Let $k\ge2$, $s_k<a<1$ and $\gamma>0$ with $(k-1)a^{\gamma}\le1$. In each of
the three models of Definition~\ref{def:models}, for all $L\ge3$ and all $v>0$,
\[
   \PP(\Delta>v)\le C\min\Big\{1,\frac{T^{\gamma}}{v}\Big\},\qquad
   \E\Delta\le C\,T^{1+\gamma},
\]
where $C$ depends only on $k,a,\gamma$, and not on $L$, $X$ or the field size
$Q$. In particular these hold for every $\gamma>\zeta$ (Lemma~\ref{lem:tr-choice}).
\end{theorem}

\begin{proof}
Let $\mathcal P_M$ be the reference list of the model, with $N=\lfloor T\rfloor+1$
bins; it lies in $\mathfrak L(N;C_0,C,c_0)$ with absolute constants by
Lemma~\ref{lem:tr-lists}. Since $T\ge\log3>1$, $1+N\le2+T\le3T$. By
Lemma~\ref{lem:tr-comparison} with $\varepsilon_0=1$ and
Proposition~\ref{prop:tr-bands},
\[
  \PP_M(\Delta>v)\le R_M+\sum_u\varpi_M(u)\,\PP(\trDw(\mathcal P_M)>v/u)
  \le R_M+C\frac{(1+N)^{\gamma}}{v}\sum_u\varpi_M(u)\,u\le R_M+C'\frac{T^{\gamma}}v,
\]
and
$\E_M\Delta\le R'_M+\sum_u\varpi_M(u)u\,C(1+N)^{1+\gamma}\le C'T^{1+\gamma}+R'_M$.
For permutations and polynomials $R_M=R'_M=0$. For integers
$\Delta(n)\le\tau(n)\le2\sqrt n$, so $\PP_M(\Delta>v)=0$ for $v>2\sqrt X$, while
for $v\le2\sqrt X$, $R_M\le2e^{-L/2}\le4/v$; and $R'_M\le2Le^{-L/2}\le C$.
\end{proof}

The theorem is uniform in the model and in $Q$ because the comparison
lemma is, and because the constants of the annular estimate depend only on
$(k,a,\gamma)$ and the absolute class constants of the reference lists. It is
the weak form of the tail that Section~\ref{sec:constant-factors} improves to
the exponent $\zeta$ itself, and it will be sharpened in Section~\ref{sec:tr-tail}
to display the transition at $\log v=dT$.

\subsection{The tail and its transition}\label{sec:tr-tail}

Theorem~\ref{thm:transfer} gives the tail $\min(1,T^{\gamma}/v)$ for \emph{all}
$v$. It cannot be sharp for $v$ much larger than $e^{dT}=L^{d}$: the number of
subsets of a typical list is only $2^{\omega}\approx L^{\lambda}$ and a
window of length one holds a small fraction of them. The extreme value
$\log v\approx dT$ is where the expected number of subset sums per unit
window, $e^{S_t}=2^{M_t}e^{-t}$ with $M_t$ the number of points below $e^{t}$,
stops being typically $\ge v$ at the last scale $t\approx T$: under the doubled
law $S_t$ has mean $dt$, and beyond $dT$ the bound $\Delta>v$ requires a
large deviation of the point count $M_t$, with Poisson rate function
$I(q)=q\log(q/2)-q+2$. This section determines the tail across this
transition, in both directions.

\paragraph{The statement.}
Put $\lambda=\log2$, $d=2\lambda-1$ and, for $q>0$,
\[
   I(q)=q\log\frac q2-q+2 .
\]
Then $I(2)=0$, $I'(q)=\log(q/2)$ and $I''(q)=1/q$, so $I\ge0$ vanishes only at
$q=2$ and $I(q)\approx(q-2)^2/4$ near it. For a height $h=\log v$, $0\le h\le(d+\delta)T$
with the absolute constant $\delta=1/100$, set
\begin{equation}\label{eq:tr-BF}
\begin{aligned}
  &B=\sqrt T+(dT-h),\quad F=1 &&(h\le dT),\\
  &B=\frac{\sqrt T}{1+(h-dT)/\sqrt T},\quad F=\frac B{\sqrt T}\,e^{-TI(q)},\quad
  q=\frac{1+h/T}{\lambda}&&(h>dT).
\end{aligned}
\end{equation}
Both definitions agree at $h=dT$, where $B=\sqrt T$, $q=2$ and $F=1$, and
$q\le2+\delta/\lambda$ throughout the range.

\begin{theorem}[The tail across the transition]\label{thm:tail-transition}
Let $0<\beta<\zeta<\gamma\le2$. In each of the three models of
Definition~\ref{def:models}, for $L\ge L_0(\beta,\gamma)$, uniformly in the field
size $Q$:
\begin{enumerate}[label=(\alph*)]
\item $\PP(\Delta>v)\ll\min(1,T^{\gamma}/v)$ for all $v>0$, and
$T^{1+\beta}\ll\E\Delta\ll T^{1+\gamma}$.
\item For $v=e^{h}$ with $0\le h\le(d+\delta)T$,
\begin{equation}\label{eq:tail-transition}
   F\,\min\{1,B^{\beta}/v\}\ \ll\ \PP(\Delta>v)\ \ll\ F\,\min\{1,B^{\gamma}/v\}.
\end{equation}
\end{enumerate}
The implied constants depend only on $\beta$ and $\gamma$.
\end{theorem}

Some remarks on the shape of \eqref{eq:tail-transition}. For $h\le dT$ the
tail is $\min(1,B^{\gamma}/v)$ with $B=\sqrt T+(dT-h)$: at $h\le dT/2$ this is
$T^{\gamma}/v$, the bound of Theorem~\ref{thm:transfer}, and the power of $T$
decreases to $T^{\gamma/2}$ as $h$ approaches $dT$ from below at distance
$\sqrt T$. For $h-dT\ge\sqrt T$ one has $B\asymp T/(h-dT)$, so the power of $B$
keeps decreasing, but the factor $F=(B/\sqrt T)e^{-TI(q)}$ now decays at
the large-deviation rate $I(q)\approx(q-2)^2/4$, $q-2=(h-dT)/(\lambda T)$.
At $h=(d+c)T$ with a fixed $c\in(0,\delta]$ the two bounds in
\eqref{eq:tail-transition} agree up to constants depending on $\beta,\gamma$
because $B$ is bounded. The lower bound uses the division of the prime factors
into small and large ones of \cite{FKT} and selects a prefix at the prescribed
height; Section~\ref{sec:tr-lower} carries this out with the exponent $\zeta$.

The upper bound in (a) is Theorem~\ref{thm:transfer}. The rest of
Theorem~\ref{thm:tail-transition} is proved in two parts: the upper bound
\eqref{eq:tail-transition} below, and the lower bound and the mean in
Section~\ref{sec:tr-lower}.

\subsubsection*{Upper bound in the Poisson list}

We choose, by Lemma~\ref{lem:tr-choice}, $k\ge2$ and $a\in(s_k,1)$ with
$(k-1)a^{\gamma}\le1$. Let $\trbf y$ be one of the reference lists
$\mathcal P_M$ on $N=\lfloor T\rfloor+1$ bins. The idea is to repeat the proof of
Proposition~\ref{prop:tr-bands}, \emph{keeping track of the position of the
random walk $S_t$ relative to the target}: at the band $t$ the target is
$S_t\approx h-\log A_t$, where $A_t=\max(B,1+N-t)^{\gamma}$ is the size that
$Y_t$ is allowed to have there. In the crude version the contributions of
the bands with $t\le N-C\sqrt T$ were summed with the weight $(1+N)^\gamma$; here
the weight $A_t$ decreases for the last $B$ bands, which are the ones that can
reach height $h$ without a large deviation. The next estimate says that, under
the doubled law, the walk is at distance $\gg$ (its fluctuation) from the target
unless the band is among the last ones.

\begin{lemma}[Gaussian and Poisson decay of the walk]\label{lem:tr-gauss}
For $\trbf y\in\mathfrak L(N;C_0,C,c_0)$, $\kappa\in(0,1]$ there are $C,c>0$
depending on $\kappa,C_0$ such that for all $t\ge0$ and $z\in\R$
\[
   \E_2e^{-\kappa|S_t-z|}\le\frac{C}{\sqrt{1+t}}\exp\Big\{-c\min\Big(\frac{(z-dt)^2}{1+t},\,|z-dt|\Big)\Big\}.
\]
Moreover, for $0\le\sigma\le\kappa/2$ with $2^{\sigma}=q/2$,
\[
   \E_2e^{-\kappa|S_t-z|}\le\frac{C}{\sqrt{1+t}}\,e^{-\sigma z}\,e^{(q-2-\sigma)t}.
\]
\end{lemma}

\begin{proof}
Under $\PP_2$, $M_t\sim\trPoi(2\Lambda_t)$, so $\E_2e^{uS_t}=e^{-ut}\exp\{2\Lambda_t(2^{u}-1)\}$.
Let $\PP_{2,u}$ be the law tilted by $e^{uS_t}$: it makes $M_t$ Poisson
with mean $2\Lambda_t2^{u}$, whose largest point mass is $\le C/\sqrt{1+t}$ by
Stirling's formula ($\Lambda_t\ge t-C_0$, $|u|\le1$). For $|u|\le\kappa/2$ we have
$-u(S_t-z)\le\tfrac\kappa2|S_t-z|$, so
\[
  \E_2e^{-\kappa|S_t-z|}\le e^{-uz}\,\E_2\big[e^{uS_t}e^{-\kappa|S_t-z|/2}\big]
   =e^{-uz}\,\E_2e^{uS_t}\ \E_{2,u}e^{-\kappa|S_t-z|/2}.
\]
Since $S_t$ takes values in the lattice $\lambda\Z-t$ of mesh $\lambda$,
$\E_{2,u}e^{-\kappa|S_t-z|/2}\le\max_m\PP_{2,u}(M_t=m)\cdot\sum_me^{-\kappa|\lambda m-t-z|/2}\le C/\sqrt{1+t}$.
This with $u=\sigma$ and $\E_2e^{\sigma S_t}=\exp\{-\sigma t+(q-2)\Lambda_t\}\le Ce^{(q-2-\sigma)t}$
is the second inequality. For the first, use $u$ with $\E_2e^{u(S_t-dt)}=\exp\{2t(2^{u}-1-\lambda u)+2(\Lambda_t-t)(2^u-1)\}\le\exp\{C(1+tu^2)\}$
(recall $1+d=2\lambda$) and $u=\mathrm{sgn}(z-dt)\,c_1\min(1,|z-dt|/(1+t))$
with $c_1\le\kappa/2$ small: writing $x=|z-dt|$ and $m=\min(x,x^2/(1+t))$ we get
$-u(z-dt)=-c_1m$ and $tu^2\le c_1^2m$, so the exponent is $\le C-(c_1-Cc_1^2)m$.
\end{proof}

Two features of the profile matter below. $B$ is nonincreasing in $h$ with
$|B'(h)|\le1$ (for $h>dT$, $B'=-B^2/T$ and $B\le\sqrt T$), and
$\frac{\dd}{\dd h}[TI(q(h))]=\sigma(h):=\log(q/2)/\lambda$, which satisfies
$0<\sigma\le\sigma_{\max}:=\log(1+\delta/(2\lambda))/\lambda<1/40$.
Also $2^{\sigma}=q/2$.

\begin{proposition}[Upper bound in the Poisson list]\label{prop:tr-tailup}
Let $\zeta<\gamma\le2$. For $T\ge T_0(\gamma)$ and $0\le h\le(d+\delta)T$ the
reference lists satisfy, with $v=e^{h}$ and $\trbf y=\mathcal P_M$,
\[
   \PP\big(\trDw(\trbf y)>v\big)\le C\,F\min\{1,B^{\gamma}/v\}.
\]
\end{proposition}

\begin{proof}
Choose $(k,a)$ as above and apply Lemma~\ref{lem:tr-bandsum} with
$A_t=\max(B,1+N-t)^{\gamma}$ (nonincreasing in $t$), $Z_t=c\,Y_t/A_t$; then
$\|Z_t\|_{5/4}\le cC_*(1+N-t)^\gamma/A_t\le K$. By
Lemma~\ref{lem:tr-bandineq} the hypothesis of that lemma holds, so
\begin{equation}\label{eq:tr-bandsum}
   v\,\PP(\trDw>v)\le C\sum_{t=0}^{N}A_t\,\E_2e^{-\kappa|S_t-z_t|},\qquad z_t=h-\log A_t,\ \kappa=\tfrac1{10}.
\end{equation}
It remains to prove that the right side is $\le CFB^{\gamma}$ (note that
for $h>dT$ and $T\ge T_0$ we have $B^{\gamma}<e^{h}$, so the minimum is
$B^{\gamma}/v$; for $h\le dT$, $F=1$ and the claim is trivially true when the
minimum is $1$). Write $r=N-t$, so that $A_t=\max(B,1+r)^{\gamma}$ and
$N-T\in(0,1]$.

\emph{Case $h\le dT+\sqrt T$.} Here $F\asymp1$ (for $h>dT$,
$TI(q)\le T(q-2)^2/2\le1/\lambda^2$), $\sqrt T/2\le B\le\sqrt T+dT$ and
$h-dT\ge-B$. Fix $C_1\ge4/d$ and consider first the bands with $r\le C_1B$.
There $A_t\le(2C_1B)^\gamma$ and $z_t$ ranges over an interval of length
$\ell_*=\gamma\log(2C_1)$; hence by Lemma~\ref{lem:tr-renewal}(c)
\[
   \sum_{r\le C_1B}\E_2e^{-\kappa|S_t-z_t|}\le e^{\kappa\ell_*}\sum_{m\in\Z}e^{-\kappa(|m|-1)}\sum_t\PP_2(z_*+m\le S_t\le z_*+m+1)\le C,
\]
and these bands contribute $\le CB^{\gamma}$. Next let $r>C_1B$. Then
$A_t=(1+r)^\gamma$ and
\[
  z_t-dt=dr+(h-dN)-\gamma\log(1+r)\ge dr-B-d-\gamma\log(1+r)\ge dr/2,
\]
because $B<r/C_1\le dr/4$ and $r\ge C_1\sqrt T/2$ is large. By
Lemma~\ref{lem:tr-gauss} the contribution of these bands is at most
\[
   C\sum_{r>C_1B}\frac{(1+r)^{\gamma}}{\sqrt{1+N-r}}\exp\Big\{-c\min\Big(\frac{r^2}{1+N-r},r\Big)\Big\}.
\]
For $r\le N/2$ the exponent is $\ge c r^2/(N+1)$ and $1+N-r\ge N/2$, so the sum is
$\ll T^{-1/2}\sum_{r>C_1\sqrt T/2}(1+r)^{\gamma}e^{-cr^2/T}\ll T^{\gamma/2}\ll B^{\gamma}$
(a Gaussian tail beyond a multiple of $\sqrt T$). For $r>N/2$ the exponent is
$\ge cN/4$, giving $O(T^{\gamma+1}e^{-cT/4})$. This proves the claim in the case.

\emph{Case $dT+\sqrt T<h\le(d+\delta)T$.} Now $q-2=(h-dT)/(\lambda T)\in
[1/(\lambda\sqrt T),\delta/\lambda]$, $\sigma=\log(q/2)/\lambda\in(0,\sigma_{\max}]$,
and $B\le\sqrt T/2$. Since $\log(1+x)\asymp x$ and
$B=T/(\sqrt T+h-dT)\asymp T/(h-dT)$ on this range, $\sigma\asymp1/B$. Also
$B\ge T/(\sqrt T+\delta T)\ge50$. Apply the second inequality of
Lemma~\ref{lem:tr-gauss} (here $\sigma\le1/40\le\kappa/2$) and
$e^{-\sigma z_t}=e^{-\sigma h}A_t^{\sigma}$:
\[
   A_t\E_2e^{-\kappa|S_t-z_t|}\le\frac{C\,A_t^{1+\sigma}}{\sqrt{1+t}}\,
   e^{-\sigma h+(q-2-\sigma)t}
   =\frac{C\,A_t^{1+\sigma}}{\sqrt{1+t}}\,e^{-TI(q)}\,e^{-(q-2-\sigma)(T-t)},
\]
by the identity
\begin{equation}\label{eq:tr-identity}
   (q-2-\sigma)T-\sigma h=-T\,I(q).
\end{equation}
Indeed $h=T(\lambda q-1)$ and $\sigma\lambda=\log(q/2)$, so the left side is
$T[q-2-\sigma-\sigma\lambda q+\sigma]=-T[q\log(q/2)-q+2]$.
Further $q-2-\sigma=2(2^{\sigma}-1)-\sigma\ge2\lambda\sigma-\sigma=d\sigma$ by
$2^{\sigma}\ge1+\lambda\sigma$, and $T-t\ge r-1$. For $t\ge N/2$ (where
$1+t\ge T/2$):
\[
  \sum_{t\ge N/2}A_t\E_2e^{-\kappa|S_t-z_t|}\le\frac{Ce^{-TI(q)}}{\sqrt T}
  \sum_{r\ge0}\max(B,1+r)^{\gamma(1+\sigma)}e^{-d\sigma r}\le\frac{Ce^{-TI(q)}}{\sqrt T}B^{\gamma+1}=C\,F\,B^{\gamma}.
\]
For the last inequality: the terms with $r\le B$ contribute
$\le(B+1)(2B)^{\gamma(1+\sigma)}\le CB^{\gamma+1}$ because $B^{\sigma}\le C$
(as $\sigma\asymp1/B$); for $r>B$, $(1+r)^{\gamma\sigma}\le
C\exp\{d\sigma r/4\}$ because $\gamma\log(1+r)\le C_\gamma+dr/4$ for all $r\ge0$ and
$\sigma\le1$, so the remaining sum is at most
$C\sum_r(1+r)^\gamma e^{-3d\sigma r/4}\ll\sigma^{-\gamma-1}\asymp B^{\gamma+1}$.
For $t<N/2$ we have $r>N/2$, so $e^{-(q-2-\sigma)(T-t)}\le e^{-d\sigma(N/2-1)}\le e^{-cT/B}$,
$A_t^{1+\sigma}\le CT^{2\gamma}$, and the contribution is
$\le CT^{2\gamma+1}e^{-TI(q)}e^{-cT/B}\le C\,FB^{\gamma}$, since
$FB^\gamma=B^{\gamma+1}e^{-TI(q)}/\sqrt T$ and $T/B\ge2\sqrt T$.
\end{proof}

\paragraph{Stability under multipliers.}
The comparison lemma replaces the threshold $v$ by $v/u$ with a summable weight
in $u$, so the upper bound must be stable under such shifts, at the price of
an at most $u^{1+\varepsilon_0}$-factor. Put
\[
   \mathcal G(h)=F(h)\min\{1,B(h)^{\gamma}e^{-h}\}\quad(0\le h\le(d+\delta)T),\qquad
   \mathcal G(h)=1\quad(h<0).
\]

\begin{lemma}[Stability of the upper bound]\label{lem:tr-shift}
Let $\varepsilon_0=1/20$ and $\gamma\le2$. For $T\ge T_0(\gamma)$,
$0\le h\le(d+\delta)T$ and $u\ge1$,
\[
   \mathcal G(h-\log u)\le C\,u^{1+\varepsilon_0}\,\mathcal G(h).
\]
\end{lemma}

\begin{proof}
Put $h'=h-\log u$. Suppose first $h'\ge0$. Since $B$ is nonincreasing with
$|B'|\le1$ and $B\ge1$, $B(h)\le B(h')\le B(h)+\log u\le(1+\log u)B(h)$. We
claim $F(h')\le(1+\log u)\,u^{\sigma_{\max}}F(h)$. Indeed if $h\le dT$ then
$F(h')=F(h)=1$. If $h'\le dT<h$ then $F(h')=1$ and
$1/F(h)=(\sqrt T/B(h))e^{TI(q(h))}$, where $\sqrt T/B(h)=1+(h-dT)/\sqrt T\le1+\log u$
and $TI(q(h))=\int_{dT}^h\sigma\le\sigma_{\max}\log u$. If $h'>dT$ then
$F(h')/F(h)=(B(h')/B(h))\,e^{TI(q(h))-TI(q(h'))}\le(1+\log u)u^{\sigma_{\max}}$.
Using $\min(1,cx)\le c\min(1,x)$ for $c\ge1$,
\begin{align*}
  \mathcal G(h')&=F(h')\min\{1,B(h')^{\gamma}u\,e^{-h}\}\\
  &\le F(h')(1+\log u)^{\gamma}u\min\{1,B(h)^{\gamma}e^{-h}\}
  \le(1+\log u)^{\gamma+1}u^{1+\sigma_{\max}}\,\mathcal G(h),
\end{align*}
and $(1+\log u)^{\gamma+1}\le Cu^{1/40}$, $\sigma_{\max}<1/40$. If $h'<0$, then
$u>e^{h}$ and $\mathcal G(h')=1$; we must show $u^{1+\varepsilon_0}\mathcal G(h)\ge c$.
Now $e^{(1+\varepsilon_0)h}\mathcal G(h)\ge F(h)e^{\varepsilon_0h}$ (because $B\ge1$),
which is $\ge1$ for $h\le dT$, while for $h>dT$,
$F(h)\ge(2\delta\sqrt T)^{-1}e^{-\sigma_{\max}h}$ and $e^{(\varepsilon_0-\sigma_{\max})h}\ge e^{\varepsilon_0dT/2}$
exceeds $2\delta\sqrt T$ for $T$ large.
\end{proof}

\begin{proof}[Proof of the upper bound in \eqref{eq:tail-transition}]
Let $v=e^{h}$ with $0\le h\le(d+\delta)T$. By \eqref{eq:tr-cmp-up}, with the
notation $h'=h-\log u$ and Proposition~\ref{prop:tr-tailup} applied to the
threshold $v/u$ (when $h'<0$ we use the probability bound $1=\mathcal G(h')$),
\[
   \PP_M(\Delta>v)\le R_M+\sum_u\varpi_M(u)\,C\,\mathcal G(h-\log u)
   \le R_M+C\,\mathcal G(h)\sum_u\varpi_M(u)\,u^{1+\varepsilon_0}\le R_M+C'\,\mathcal G(h),
\]
by Lemma~\ref{lem:tr-shift} and Lemma~\ref{lem:tr-comparison}. Finally $R_M$ is
negligible: $R_M\le2e^{-L/2}$ whereas $\mathcal G(h)\ge T^{-1/2}L^{-(d+1)}$
(because $F\ge(2\delta\sqrt T)^{-1}e^{-\sigma_{\max}h}\ge T^{-1/2}L^{-1}$ and
$B^{\gamma}e^{-h}\ge L^{-(d+\delta)}$). For $\gamma\le2$ this proves the upper
bound in \eqref{eq:tail-transition}, and for larger $\gamma$ the bound follows
from that for $\gamma=2$ since $B\ge1$.
\end{proof}

The upper bound is uniform in $Q$ and in the model because the weights
$\varpi_M$ are, and the constants depend on $\gamma$ and on the pair $(k,a)$
chosen for it. The lower bound, which uses the exponent $\beta<\zeta$ in the
other direction, needs independent selections rather than Poisson lists.

\subsection{The lower bound and the mean}\label{sec:tr-lower}

A lower bound for the tail of $\Delta$ cannot be obtained from the comparison
lemma, which is an inequality in one direction only: it discards the marked
prime power and bounds the probability from above. One has to \emph{construct}
integers, permutations and polynomials with many divisors in a window, and to
count them. The construction follows the division of the prime factors of
\cite{FKT} into small ones, which are chosen at will from a prescribed set, and
one large one, which completes the object to the right size. The probability of
such an object is then, up to a factor $\asymp1/L$, the product of the odds of
the small factors, which is the probability of the corresponding set under
independent Bernoulli selections.
So a lower bound for $\Delta$ in the arithmetic model reduces to the same
question for independent selections, with a fixed loss $e^{-\Theta}$, which we
now set up. A second difficulty is the prescribed height: to have
$\Delta>e^{h}$ with $h$ near or above $dT$ one needs the count of small prime
factors to be atypical \emph{at a prescribed scale} $t$. We select the scale
by a second-moment argument.

\paragraph{Selection models.}
Fix a large integer $\Theta\ge1$ and put $Y=\exp(Le^{-\Theta})$ for integers,
$Y=Le^{-\Theta}$ for permutations and polynomials. A \emph{selection model} has
sites $s$, positions $y_s\ge1$ and odds $o_s>0$ given by the table, and
independent selections $\eta_s\in\{0,1\}$ with
$\PP(\eta_s=1)=p_s=o_s/(1+o_s)$.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
 & integers & permutations & polynomials\\
\midrule
sites & odd primes $\ell\le Y$ & integers $1\le j\le Y$ & integers $1\le j\le Y$\\
position $y_s$ & $\log\ell$ & $j$ & $j$\\
odds $o_s$ & $1/\ell$ & $1/j$ & $I_j(Q)Q^{-j}$\\
\bottomrule
\end{tabular}
\end{center}
The \emph{selected list} is $\trbf y(\eta)=(y_s:\eta_s=1)$, its \emph{length} is
$|\eta|=\sum_s\eta_sy_s$, and, for integers $t\ge0$,
$M_t=\sum_{y_s<e^{t}}\eta_s$ and $S_t=\lambda M_t-t$, as before. We write
$\PP_{\rm B}$ for the law of $\eta$. In all three models the largest position
is $\le e^{T-\Theta}$. The probability of a selection is
\begin{equation}\label{eq:tr-Bprob}
   \PP_{\rm B}(\eta)=\Pi^{-1}\prod_{s:\eta_s=1}o_s,\qquad\Pi=\prod_s(1+o_s).
\end{equation}

\begin{lemma}[Odds]\label{lem:tr-odds}
In each selection model, with absolute constants: (a) $o_s\le1$ and
$\sum_{y_s\in[e^{i},e^{i+1})}o_s\le C$, $\sum_{y_s\in[e^i,e^{i+1})}y_so_s\le Ce^{i}$,
$\sum_so_s^2\le C$; (b) $\sum_{y_s<e^t}o_s=t+O(1)$ for $0\le t\le T-\Theta$;
(c) $\Pi\ge c_\Pi\,Le^{-\Theta}$ for $L\ge L_0(\Theta)$, with $c_\Pi>0$.
\end{lemma}

\begin{proof}
For integers (a), (b) are in the proof of Lemma~\ref{lem:tr-lists}, the second
part of (a) because $y_s\le e^{i+1}$, and (c) is (N4) with $\log Y=Le^{-\Theta}$.
For permutations, (a), (b) are harmonic sums and
$\Pi=\prod_{j\le Y}(1+1/j)=\lfloor Y\rfloor+1\ge Le^{-\Theta}$. For
polynomials, (N5) gives $o_j\le1/j$ and $|o_j-1/j|\le2Q^{-j/2}/j$, and
$\sum_j2Q^{-j/2}/j\le C$ uniformly in $Q\ge2$; so (a), (b) follow as for
permutations. For (c): $o_j\ge1/(2j)$ for every $j$ and $o_j\ge(1/j)(1-2^{1-j/2})$,
so $(1+o_j)/(1+1/j)\ge1-2^{1-j/2}/j\ge1/2$ for $j\ge6$ and the product over $j\ge6$
is bounded below by an absolute constant, while the finitely many factors with
$j\le5$ are $\ge(1+\frac1{2j})/(1+\frac1j)$.
\end{proof}

\begin{lemma}[Completion]\label{lem:tr-completion}
There is an absolute $c_*>0$ such that for $\Theta\ge1$, $L\ge L_0(\Theta)$ in each
of the three models the following holds. Let $v>0$ and let $\mathcal G$ be a
set of selections with $|\eta|\le L/4$ and $\trDw(\trbf y(\eta))>v$ for each
$\eta\in\mathcal G$. Then
\[
   \PP_M(\Delta>v)\ge c_*\,e^{-\Theta}\,\PP_{\rm B}(\mathcal G).
\]
\end{lemma}

\begin{proof}
\emph{Integers.} Let $m=m_\eta$ be the product of the selected primes, so
$m\le X^{1/4}$. For each prime $P\in(X/(2m),X/m]$ let $n=mP\le X$. Since
$P>X^{3/4}/2>Y$ ($\Theta\ge1$, $L$ large), $P$ is the largest prime factor of
$n$ and the pair $(\eta,P)$ is recovered from $n$. As $m$ is odd and squarefree,
$\Delta(n)\ge\Delta(m)=\trDw(\trbf y(\eta))>v$ by Lemma~\ref{lem:tr-elementary}.
By (N3) with $x=X/(2m)\ge2$ there are $\ge c_\pi X/(2mL)$ such primes. Hence
\[
  \PP_M(\Delta>v)\ge\frac1X\sum_{\eta\in\mathcal G}\frac{c_\pi X}{2m_\eta L}
   =\frac{c_\pi}{2L}\sum_{\eta\in\mathcal G}\prod_{s:\eta_s=1}o_s=\frac{c_\pi\Pi}{2L}\PP_{\rm B}(\mathcal G)
   \ge\frac{c_\pi c_\Pi}2e^{-\Theta}\PP_{\rm B}(\mathcal G)
\]
by \eqref{eq:tr-Bprob} and Lemma~\ref{lem:tr-odds}(c).

\emph{Permutations.} The permutations having exactly one cycle of each length
$j$ with $\eta_j=1$, one further cycle of length $L-|\eta|$, and no other cycle,
have probability $(L-|\eta|)^{-1}\prod_{j:\eta_j=1}j^{-1}\ge L^{-1}\prod o_s$; the
long cycle is longer than $Y$ since $|\eta|\le L/4$, so these events are
disjoint for distinct $\eta$, and $\Delta(\sigma)\ge\trDw(\trbf y(\eta))$ by
Lemma~\ref{lem:tr-elementary}(b),(a). Hence
$\PP_M(\Delta>v)\ge L^{-1}\Pi\,\PP_{\rm B}(\mathcal G)\ge e^{-\Theta}\PP_{\rm B}(\mathcal G)$.

\emph{Polynomials.} Consider monic $f$ of degree $L$ with exactly one irreducible
factor of each degree $j$ with $\eta_j=1$, exponent one, one further irreducible
factor of degree $L-|\eta|>Y$, and no other factor. The number of them is
$\prod_{j:\eta_j=1}I_j\cdot I_{L-|\eta|}$ (distinct degrees, so all choices
give distinct polynomials), and by (N5), $I_rQ^{-r}\ge1/(2r)$. So their
probability is $\ge(2L)^{-1}\prod o_s$. Distinct $\eta$ give disjoint sets;
the divisors formed from the factors of the selected degrees are distinct, so
$\Delta(f)\ge\trDw(\trbf y(\eta))$. Hence
$\PP_M(\Delta>v)\ge(2L)^{-1}\Pi\,\PP_{\rm B}(\mathcal G)\ge c_\Pi e^{-\Theta}\PP_{\rm B}(\mathcal G)/2$.
\end{proof}

\paragraph{Local limit and tilting.}
Two probabilistic tools. The first is a local limit theorem for sums of
independent Bernoulli variables, with enough uniformity for our use.

\begin{lemma}[Local limit]\label{lem:tr-llt}
Let $\eta_s$ be independent Bernoulli$(p_s)$, $M=\sum\eta_s$, $\mu=\E M$,
$V=\sum p_s(1-p_s)$. (a) $\PP(M=l)\le C/\sqrt V$ for all $l$. (b) For every
$A>0$ there are $V_0(A),c(A)>0$ such that $\PP(M=l)\ge c(A)/\sqrt V$ whenever
$V\ge V_0(A)$ and $|l-\mu|\le A\sqrt V$. (c) If one site is deleted, $V$
decreases by at most $1/4$ and (a) holds for the remaining sum.
\end{lemma}

\begin{proof}
Let $\varphi(\theta)=\E e^{\mathrm i\theta M}$. Since
$|1-p+pe^{\mathrm i\theta}|^2=1-2p(1-p)(1-\cos\theta)$, we have
$|\varphi(\theta)|\le\exp\{-2V\sin^2(\theta/2)\}\le\exp\{-2V\theta^2/\pi^2\}$ on
$[-\pi,\pi]$, and $\PP(M=l)=\frac1{2\pi}\int_{-\pi}^{\pi}\varphi(\theta)e^{-\mathrm il\theta}\dd\theta$
gives (a). For (b) put $\xi_s=\eta_s-p_s$, $\sigma_s^2=p_s(1-p_s)$,
$a_s=\E e^{\mathrm i\theta\xi_s}$, $b_s=e^{-\sigma_s^2\theta^2/2}$. Since
$\E|\xi_s|^3\le\sigma_s^2$ and $\sigma_s^2\le\frac14$,
$|a_s-b_s|\le\sigma_s^2(|\theta|^3/6+\theta^4/12)$, so
$|\prod a_s-\prod b_s|\le V(|\theta|^3/6+\theta^4/12)$. With $\theta=x/\sqrt V$,
$y=(l-\mu)/\sqrt V$, $|y|\le A$,
\[
 \sqrt V\,\PP(M=l)=\frac1{2\pi}\int_{|x|\le\pi\sqrt V}e^{-\mathrm iyx}\,\E e^{\mathrm ix(M-\mu)/\sqrt V}\dd x .
\]
On $|x|\le X_0$ replace the integrand by $e^{-\mathrm iyx-x^2/2}$, with error
$\le X_0(X_0^3/6+X_0^4/(12\sqrt V))/(\pi\sqrt V)$; on $|x|>X_0$ both integrands
are bounded by $e^{-2x^2/\pi^2}+e^{-x^2/2}$. Since
$\frac1{2\pi}\int e^{-\mathrm iyx-x^2/2}\dd x=(2\pi)^{-1/2}e^{-y^2/2}\ge(2\pi)^{-1/2}e^{-A^2/2}$,
choosing $X_0$ large and then $V_0$ large gives (b). Part (c) is clear.
\end{proof}

The second tool is the exponential tilting of the selection model. For
$\tfrac12\le r\le4$ let $\PP_r$ be the law with odds $ro_s$. Then
$\E r^{M_t}=\prod_{y_s<e^t}(1+ro_s)/(1+o_s)$ and by Lemma~\ref{lem:tr-odds}
\begin{equation}\label{eq:tr-tilt}
   \E r^{M_t}=e^{(r-1)t+O(1)},\qquad
   \E_rM_t=rt+O(1),\qquad \mathrm{Var}_rM_t=rt+O(1),
\end{equation}
with absolute implied constants ($\log\frac{1+ro}{1+o}=(r-1)o+O(o^2)$). Also
$\PP(\cdot\mid M_t=l)=\PP_r(\cdot\mid M_t=l)$ for every $r$, and
$\PP(M_t=l)=r^{-l}\,\E r^{M_t}\,\PP_r(M_t=l)$.

\begin{lemma}[Prefix sums under conditioning]\label{lem:tr-condlength}
There are $K_0,t_0$ (absolute) such that for $t\ge t_0$ and every integer $l$
with $t\le l\le4t$,
\[
   \PP\Big(\sum_{y_s<e^t}\eta_sy_s\le K_0e^{t}\ \Big|\ M_t=l\Big)\ge\frac34 .
\]
\end{lemma}

\begin{proof}
Take $r=l/t\in[1,4]$, so $\E_rM_t=l+O(1)$ and $\mathrm{Var}_rM_t\asymp t$. By
Lemma~\ref{lem:tr-llt}(b), $\PP_r(M_t=l)\ge c/\sqrt t$. For a site $s$ with
$y_s<e^t$, $\PP_r(\eta_s=1,M_t=l)=p^{(r)}_s\PP_r(M_t^{(s)}=l-1)\le ro_s\,C/\sqrt t$ by
Lemma~\ref{lem:tr-llt}(a),(c). Therefore
$\E[\sum y_s\eta_s\mid M_t=l]\le(C/c)\,r\sum_{y_s<e^t}y_so_s\le C'e^{t}$ by
Lemma~\ref{lem:tr-odds}(a) (sum over bins); apply Markov with $K_0=4C'$.
\end{proof}

\paragraph{The suffix observation.}
We now turn to the use of $\zeta$. After the first $t$ scales are exposed, the
points at positions $\ge e^{t}$ must contribute a power of $R=T-\Theta-t$
coincident sums. This is where the definition of $\beta_k$ as a threshold for
\emph{equal sums in the random set $\calA$} is used: the cells of positions
of the remaining points are coupled to $\calA$.

\begin{lemma}[Suffix observation]\label{lem:tr-suffix}
Let $0<\beta'<\zeta$. There is a function $\eta(R)\to0$ ($R\to\infty$), depending
only on $\beta'$, such that in each selection model, for every integer
$t\ge0$ with $R=T-\Theta-t\ge1$, with probability at least $1-\eta(R)$ the
selected points with $y\ge e^{t}$ have at least $R^{\beta'}$ subsets whose
sums lie in one interval of length $e^{t}$.
\end{lemma}

\begin{proof}
The obvious attempt is to take the selected points at positions $\ge e^{t}$ and
look for coincidences directly; but their positions are not integers, the odds
vary from site to site, and the coincidences among the points are those of
the random set $\calA$ only after a regrouping. We regroup the points into
\emph{cells} of equal width, one retained point per cell, and compare the set
of occupied cells with $\calA$.

Let $b=e^{t}/R^2$ for integers, and $b=\max(1,\lfloor e^{t}/R^2\rfloor)$ for
permutations and polynomials. For $R^6\le j\le\exp(R/2)$ call cell $j$ the
positions $[bj,b(j+1))$; these lie in $[e^t,e^{T-\Theta}]$ for $R$ large (as
$bj\ge e^tR^4/2$ and $b(j+1)\le e^{t}e^{R}$). Let $X_j\in\{0,1\}$ indicate
that the cell contains a selected point, and retain the first selected point of
each occupied cell. The $X_j$ are independent, with
$\PP(X_j=1)=\pi_j=1-\prod_{s\in\text{cell }j}(1+o_s)^{-1}$. We claim
$\sum_j|\pi_j-1/j|=o(1)$. Indeed
$\pi_j=\sum_{s\in\text{cell}\,j}o_s+O\big((\sum o_s)^2+\sum o_s^2\big)$. For
integers, the sum of the odds in cell $j$ is
$G(b(j+1))-G(bj)=\log(1+1/j)+O((bj)^{-3})$ with $G$ the prime sum of
Lemma~\ref{lem:tr-lists} (this is (N1) with the remainder $(\log x)^{-3}$), and
each odd is $\le e^{-bj}$. For permutations the $b$ sites have odds
$\in[1/(bj+b),1/(bj)]$, summing to $1/j+O(1/j^2)$; for polynomials the $b$ odds
differ from $1/j'$ by at most $2Q^{-j'/2}/j'\le2^{1-bj/2}$ each by (N5), uniformly in
$Q$, which is at most $C2^{-j/4}$ after multiplication by $b$. The total error is
$\ll\sum_{j\ge R^6}(j^{-2}+(bj)^{-3}+2^{-j/4})\ll R^{-6}$, because $b\ge R^{-2}$. Hence the vector $(X_j)$ can be coupled to independent
Bernoulli$(1/j)$ variables, that is to $\calA\cap[R^6,e^{R/2}]$, with failure
probability $o(1)$. The expected number of occupied cells is $\le R/2+1$, so by
Markov there are fewer than $R^2/2$ of them with probability $1-O(1/R)$.

Choose $k\ge2$ with $\log k/\log(1/\beta_k)>\beta'$ (possible since
$\beta'<\zeta$ and \eqref{eq:zeta}; then $\beta_k>0$), then $c<\beta_k$ with
$\log k/\log(1/c)>\beta'$; $c$ is good for $k$. Let $D_0=e^{R/2}$ and
$D_{i+1}=D_i^{c}$, stopping before $D_{i+1}<R^6$; there are
$(1+o(1))\log R/\log(1/c)$ blocks $(D_{i+1},D_i]$. By the definition of
$\beta_k$ the event $E_k(c,D_i)$ has probability at least $1-\eta_1(R)$, with
$\eta_1(R)\to0$ uniformly over the blocks ($D_i\ge R^{6}$). By Markov's
inequality the proportion of blocks on which the event fails is at most
$\sqrt{\eta_1}$ with probability $\ge1-\sqrt{\eta_1}$. On a successful block
the occupied cells contain $k$ distinct subsets with the same index sum
$\sum j$. Choose one of the $k$ subsets in each successful block (the blocks
are disjoint): this gives at least $k^{m'}$ distinct subsets of occupied
cells, with one common index sum $J$, where
$m'\ge(1-\sqrt{\eta_1})(1+o(1))\log R/\log(1/c)$, so
$k^{m'}=R^{(1-o(1))\log k/\log(1/c)}\ge R^{\beta'}$ for $R$ large. To each such
subset of cells associate the subset of retained points. A retained point in
cell $j$ lies in $[bj,b(j+1))$, so the position sum of a subset of fewer than
$R^2/2$ cells with index sum $J$ lies in $[bJ,bJ+bR^2/2)$; this has length
$\le e^t/2$, or is a single value in the discrete case $b=1$. All the
$k^{m'}\ge R^{\beta'}$ position sums therefore lie in one interval of
length $e^{t}$. The probability bound depends on $R$ and $\beta'$ only; it is
uniform in $t$, in $\Theta$ and in the model and in $Q$.
\end{proof}

\paragraph{Selecting a prefix at the prescribed height.}
Fix $0<\beta<\beta'<\zeta$. For $0\le h\le(d+\delta)T$ put
\[
   u=u(h)=h-\beta\log B(h).
\]
Because $B$ is nonincreasing, $u$ is increasing with $u'\ge1$. The target is
$\PP(\Delta>e^h)\gg Fe^{-u}=FB^{\beta}/v$ for $u\ge u_0$. The mechanism: a
selection with $S_t\ge u+K$ at an integer time $t$ (where $K$ is a constant) has
$2^{M_t}=e^{t+S_t}\ge e^{t+u+K}$ subsets of the points below $e^{t}$; their
sums lie in $[0,K_0e^t]$, hence $e^{t}$ unit windows hold at least
$e^{u+K}/(K_0+1)$ of them each; if in addition the points above $e^{t}$
produce $\ge c_1B^{\beta}$ subsets with sums in one window of length $e^{t}$,
then a unit window holds $>e^{u}B^\beta=e^{h}$ combinations.

\begin{proposition}[Lower bound for selections]\label{prop:tr-strip}
Let $0<\beta<\zeta$. There are $\Theta$, $u_0$, $c>0$ depending only on
$\beta$ and a set $\mathcal G_h$ of selections with $|\eta|\le L/4$ and
$\trDw(\trbf y(\eta))>e^{h}$ such that, for $L\ge L_0(\beta)$, every model and
every $0\le h\le(d+\delta)T$ with $u(h)\ge u_0$,
\[
   \PP_{\rm B}(\mathcal G_h)\ge c\,F(h)\,e^{-u(h)}.
\]
\end{proposition}

\begin{proof}
\emph{Constants.} Fix $\beta'\in(\beta,\zeta)$. Let $K_0$ be the constant of
Lemma~\ref{lem:tr-condlength}. Choose $\Theta$ so large that $K_0e^{-\Theta}\le1/8$
and so that for every $t$ the selected length at positions $\ge e^{t}$ exceeds
$L/8$ with probability $\le1/8$: its expectation is
$\le\sum_{i<T-\Theta}Ce^{i}\le C'Le^{-\Theta}$ by Lemma~\ref{lem:tr-odds}(a).
Let $R_1$ satisfy $\eta(R)\le1/8$ for $R\ge R_1$ in
Lemma~\ref{lem:tr-suffix}. Below, $R\asymp B$ with absolute constants, $R\ge B/C_R$;
then $R^{\beta'}\ge c_1B^{\beta}$ for $R\ge R_1$ and, for $R<R_1$, a single
subset (the empty one) suffices because $c_1B^{\beta}\le c_1(C_RR_1)^{\beta}\le1$,
for a suitable $c_1=c_1(\beta,R_1,C_R)$. Finally choose $K$ with
$e^{K}c_1>K_0+3$ and then $u_0$ large.

\emph{The events.} For an integer $t$ with $R=T-\Theta-t\ge1$ let $\mathrm{strip}_t$ be
$\{u+K\le S_t\le u+K+2\}$ and let $\mathrm{good}_t$ be the intersection of
$\mathrm{strip}_t$ with $(E_1)$ the selected length below $e^{t}$ is $\le K_0e^t$,
$(E_2)$ the selected length at positions $\ge e^{t}$ is $\le L/8$, and $(E_3)$ the
selected points at positions $\ge e^t$ have at least $c_1B^{\beta}$ subsets with
sums in an interval of length $e^t$. Events $(E_2),(E_3)$ depend on the
sites at positions $\ge e^t$, strip$_t$ and $(E_1)$ on the sites below; by
independence, Lemma~\ref{lem:tr-condlength}, and the choice of the constants,
\[
   \PP(\mathrm{good}_t)\ge\tfrac12\,p_t,\qquad p_t=\PP(\mathrm{strip}_t),
\]
provided $t\ge t_0$ and every integer $l$ allowed by the strip satisfies
$t\le l\le4t$ (this is verified for the chosen times below).
If $\mathrm{good}_t$ holds then $|\eta|\le K_0e^{t}+L/8\le L/4$ because
$e^{t}\le e^{T-\Theta}$; and combining each subset of the $2^{M_t}$ subsets of
the early points (sum in $[0,K_0e^t]$) with each of the $\ge c_1B^\beta$ suffix
subsets gives $\ge2^{M_t}c_1B^{\beta}$ distinct subsets of the selected points,
with sums in an interval of length $\le(K_0+1)e^t$. This interval is covered by at
most $(K_0+1)e^t+2\le(K_0+3)e^{t}$ windows $(x,x+1]$, so one window contains at least
$2^{M_t}e^{-t}c_1B^{\beta}/(K_0+3)=e^{S_t}c_1B^\beta/(K_0+3)\ge e^{K}c_1e^{u}B^{\beta}/(K_0+3)>e^{h}$
subsets, since $e^{u}B^\beta=e^h$. So $\trDw>e^h$. Define $\mathcal G_h=\bigcup_{t\in\mathcal T}\mathrm{good}_t$
over the set $\mathcal T$ of times chosen below.

\emph{Choice of times and of $p_t$.} \emph{Case $h\le dT$.} Take
$\mathcal T=\{t\in\Z:\ u/d-4\sqrt u\le t\le u/d-3\sqrt u\}$, which has $\ge\sqrt u/2$ elements, and $t\ge t_0$ for $u\ge u_0$.
Then $R=T-\Theta-t\ge(dT-h+\beta\log B)/d+3\sqrt u-\Theta$, and
$R\le(dT-h+\beta\log B)/d+4\sqrt u$. For $h\le dT/2$ both bounds are $\asymp T\asymp B$; for $h>dT/2$,
$u\ge dT/4$, so $\sqrt u\asymp\sqrt T$, and $R\asymp\sqrt T+(dT-h)\asymp B$. The strip
asks $\lambda M_t-t\in[u+K,u+K+2]$, an interval of $M_t$ of length
$2/\lambda>2$, containing an integer $l_0\le(t+u+K+2)/\lambda$ with
$l_0-2t=(u+K-dt)/\lambda+O(1)\in[3d\sqrt u/\lambda,4d\sqrt u/\lambda]+O(1)$; since
$\sqrt u\asymp\sqrt t$ and $l_0\in[t,4t]$, Lemma~\ref{lem:tr-llt}(b) at the tilt $r=2$
gives $\PP_2(M_t=l_0)\ge c/\sqrt t$, and by \eqref{eq:tr-tilt}
\[
  p_t\ge2^{-l_0}\,\E2^{M_t}\,\PP_2(M_t=l_0)\ge e^{-(t+u+K+2)}e^{t-O(1)}\frac{c}{\sqrt t}
  \ge c'\frac{e^{-u}}{\sqrt t}.
\]
Hence $\sum_{t\in\mathcal T}p_t\ge c''e^{-u}$ (there are $\gg\sqrt t$ times). Here $F=1$.

\emph{Case $dT<h\le(d+\delta)T$.} Now $q=(1+h/T)/\lambda\in(2,2+\delta/\lambda]$,
$\sigma=\log(q/2)/\lambda\asymp1/B$, $B\ge50$, $B\le\sqrt T/2$. Take
$\mathcal T=\{t\in\Z:\ T-\Theta-t\in[B,3B]\}$: it has $\ge B$ elements and
$t\ge T/2$ for $T$ large, and $R\asymp B$. For the tilt $r=q$ and an integer
$l_0\in[(t+u+K)/\lambda,(t+u+K+2)/\lambda]$, using $h=T(\lambda q-1)$ and
$u=h-\beta\log B$,
\[
  l_0-qt=\frac{u+K+O(1)-ht/T}{\lambda}=\frac{h(R+\Theta)/T-\beta\log B+K+O(1)}{\lambda}=O(R+\log B+\Theta)=O(\sqrt T),
\]
so Lemma~\ref{lem:tr-llt}(b) gives $\PP_q(M_t=l_0)\ge c/\sqrt T$ and $l_0\in[t,4t]$. With
$q=2^{1+\sigma}$ we have $q^{-l_0}\ge\exp\{-(1+\sigma)(t+u+K+2)\}$ because
$\log q=(1+\sigma)\lambda$, and by \eqref{eq:tr-tilt}
\[
  p_t\ge q^{-l_0}\,\E q^{M_t}\,\PP_q(M_t=l_0)\ge\frac{c}{\sqrt T}
    \exp\big\{(q-2-\sigma)t-(1+\sigma)u\big\}.
\]
Write $t=T-\Theta-R$ and use \eqref{eq:tr-identity}:
\[
  (q-2-\sigma)t-(1+\sigma)u=-TI(q)-u+\sigma(h-u)-(q-2-\sigma)(\Theta+R),
\]
where $\sigma(h-u)=\sigma\beta\log B\le C\log B/B\le C$ and
$(q-2-\sigma)(\Theta+R)\le(q-2)(\Theta+3B)\le C$ (as $q-2\asymp1/B$). So
$p_t\ge c'e^{-u-TI(q)}/\sqrt T$ and
$\sum_{t\in\mathcal T}p_t\ge c'B\,e^{-u-TI(q)}/\sqrt T=c'\,Fe^{-u}$.

\emph{Second moment.} Let $N_{\rm vis}=\sum_{t\in\mathcal T}\1_{\mathrm{good}_t}$. Then
$\E N_{\rm vis}\ge\frac12\sum p_t$. For $t<t'$ both strips force
$S_{t'}-S_t\in[-2,2]$. This increment depends on the sites in
$[e^{t},e^{t'})$, independent of strip$_t$, and for $b=\frac12$,
\[
   \PP(S_{t'}-S_t\ge-2)\le e^{2b}\,\E e^{b(S_{t'}-S_t)}
   \le e\,\exp\{-bj+(2^b-1)\textstyle\sum o_s\}\le C e^{-c_2j},\quad j=t'-t,
\]
with $c_2=\tfrac32-\sqrt2>0.08$, because $\sum o_s=j+O(1)$ over those bins (Lemma~\ref{lem:tr-odds}(b)), and
$\E\,2^{b(M_{t'}-M_t)}\le\exp\{(2^b-1)\sum o_s\}$. Hence
$\PP(\mathrm{strip}_t\cap\mathrm{strip}_{t'})\le Cp_te^{-c_2(t'-t)}$ and
$\E N_{\rm vis}^2\le\E N_{\rm vis}+2C\sum_tp_t\sum_{j\ge1}e^{-c_2j}\le C'\sum_tp_t$.
By the Cauchy--Schwarz inequality,
$\PP(N_{\rm vis}\ge1)\ge(\E N_{\rm vis})^2/\E N_{\rm vis}^2\ge c\sum_tp_t\ge cFe^{-u}$.
\end{proof}

\begin{proof}[Proof of the lower bound in \eqref{eq:tail-transition}]
Let $v=e^{h}$, $0\le h\le(d+\delta)T$. If $u(h)\ge u_0$, then
Lemma~\ref{lem:tr-completion} and Proposition~\ref{prop:tr-strip} give
$\PP(\Delta>v)\ge c_*e^{-\Theta}cFe^{-u}=c'FB^{\beta}/v$, and here
$B^{\beta}/v=e^{-u}<1$, so this is $F\min\{1,B^\beta/v\}$. If $u(h)<u_0$, let $h'\ge h$
be the point with $u(h')=u_0$ (it exists since $u(dT)\to\infty$). Then
$h'\le u_0+\beta\log(2dT)=o(T)$, so $F(h)=F(h')=1$, and
$\PP(\Delta>e^{h})\ge\PP(\Delta>e^{h'})\ge c'e^{-u_0}\ge c''F\min\{1,B^\beta/v\}$.
\end{proof}

\begin{proof}[Proof of the mean bounds in Theorem~\ref{thm:tail-transition}(a)]
The upper bound $\E\Delta\ll T^{1+\gamma}$ is Theorem~\ref{thm:transfer}. For the
lower bound, integrate the tail over $dT/4\le h\le dT/2$, where $F=1$,
$B=\sqrt T+dT-h\ge dT/2$ and $u(h)\ge dT/4-\beta\log(2dT)\ge u_0$:
\[
  \E\Delta\ge\int_{e^{dT/4}}^{e^{dT/2}}\PP(\Delta>v)\dd v
   =\int_{dT/4}^{dT/2}\PP(\Delta>e^{h})e^{h}\dd h\ge c\int_{dT/4}^{dT/2}B(h)^{\beta}\dd h\ge c'T^{1+\beta}.
\]
\end{proof}

This completes the proof of Theorem~\ref{thm:tail-transition}. Parts (a) and
(b) are uniform in $Q$ because the comparison lemma, the odds of
Lemma~\ref{lem:tr-odds}, and the suffix observation are, and they depend on
the exponents $\beta,\gamma$ only through the choice of $(k,a)$ for the upper
bound and of $(k,c)$ for the lower bound.

\subsection{The exponents}\label{sec:tr-exponents}

Theorem~\ref{thm:tail-transition} used $\gamma>\zeta$ for the upper bounds and
$\beta<\zeta$ for the lower bounds. Letting both tend to $\zeta$ gives the
exponent statements of Theorem~\ref{thm:A} up to $\varepsilon$ in the exponent,
and the upper bound conjectured by Ford, Green and Koukoulopoulos. The one
statement that has not been proved yet is the lower bound \emph{in probability}:
Theorem~\ref{thm:tail-transition} bounds from below only the \emph{probability}
$\PP(\Delta>v)$ by a quantity that tends to zero. For the lower bound in
probability, that $\Delta\ge T^{\zeta-\varepsilon}$ with probability tending to
one, we use the \emph{upper} half of the comparison lemma, which controls the
probability of a small $\Delta$, together with the suffix observation at $t=0$.

\begin{theorem}[The exponents]\label{thm:exponents}
In each of the three models, uniformly in the field size $Q$, for every
$\varepsilon>0$:
\begin{enumerate}[label=(\alph*)]
\item $\PP\big(T^{\zeta-\varepsilon}\le\Delta\le T^{\zeta+\varepsilon}\big)\to1$ as $T\to\infty$,
that is $\log\Delta/\log T\to\zeta$ in probability;
\item $T^{1+\zeta-\varepsilon}\ll_\varepsilon\E\Delta\ll_\varepsilon T^{1+\zeta+\varepsilon}$;
\item $\PP(\Delta>v)\ll_\varepsilon\min\{1,T^{\zeta+\varepsilon}/v\}$ for all $v>0$.
\end{enumerate}
In particular, $\Delta\le T^{\zeta+\varepsilon}$ with probability tending to one
in each model, which is Conjecture~2 of \cite{FGK}; for integers, for every
$\varepsilon>0$ the set of $n$ with $\Delta(n)>(\log\log n)^{\zeta+\varepsilon}$ has natural density zero.
\end{theorem}

\begin{proof}
\emph{Upper bounds.} Let $\gamma=\zeta+\varepsilon$ and choose $(k,a)$ by
Lemma~\ref{lem:tr-choice}. Theorem~\ref{thm:transfer} gives (c) and
$\E\Delta\ll T^{1+\zeta+\varepsilon}$. Taking $v=T^{\zeta+2\varepsilon}$ in (c),
$\PP(\Delta>T^{\zeta+2\varepsilon})\ll T^{-\varepsilon}\to0$; as $\varepsilon$ is arbitrary
this is the upper bound in (a).

\emph{Mean, lower bound.} Theorem~\ref{thm:tail-transition}(a) with
$\beta=\zeta-\varepsilon$ (we may assume $\varepsilon<\zeta$).

\emph{Lower bound in probability.} Let $0<\beta<\beta'<\zeta$, $w=T^{\beta}$, and let
$\Theta=1$. By \eqref{eq:tr-cmp-low},
\[
  \PP_M(\Delta\le w)\le R_M+\sum_u\varpi_M(u)\,\PP\big(\trDw(\mathcal P_M^{\le L})\le w\big)
  \le2e^{-L/2}+C\,\PP\big(\trDw(\mathcal P_M^{\le L})\le w\big),
\]
where, for polynomials, $\mathcal P_M$ is the integer list. Couple the Poisson
list with the Bernoulli selection with odds $1/\ell$ (integers) resp.\ $1/j$
(permutations and polynomials) at the sites of positions $\le e^{T-1}$:
the site $s$ carries at least one Poisson point with probability
$1-e^{-1/s}\ge1/(s+1)=p_s$, so the set of occupied sites dominates a Bernoulli
selection, and $\trDw$ is monotone. By Lemma~\ref{lem:tr-suffix} with $t=0$ and
$R=T-1$ (all positions are $\ge1=e^0$; for polynomials use the selection model
of permutations, whose suffix observation is independent of $Q$), the
selection has at least $(T-1)^{\beta'}$ subsets with sums in an interval of
length $1$ with probability $\ge1-\eta(T-1)$; two windows $(x,x+1]$ cover such an
interval, so $\trDw\ge\frac12(T-1)^{\beta'}>T^{\beta}$ for $T$ large. Hence
$\PP_M(\Delta\le T^{\beta})\le2e^{-L/2}+C\eta(T-1)\to0$. Taking
$\beta=\zeta-\varepsilon$ gives the lower bound in (a).

\emph{Integers: natural density.} Let $\varepsilon'<\varepsilon$ and $X$ large. For
$n\in(\sqrt X,X]$, $\log\log n\ge\log\log X-\log2$, so if
$\Delta(n)>(\log\log n)^{\zeta+\varepsilon}$ then
$\Delta(n)>(T-\log2)^{\zeta+\varepsilon}\ge T^{\zeta+\varepsilon'}$ with $T=\log\log X$.
By (a) the number of such $n\le X$ is $\le\sqrt X+o(X)$. This holds for every
large $X$, so the upper density of the exceptional set is $0$.
\end{proof}

The theorem is the exponent part of Theorem~\ref{thm:A} and the upper-bound
half of Theorem~\ref{thm:B}. Part~(c) is a weak
form of the third statement of Theorem~\ref{thm:A}, with $T^{\zeta+\varepsilon}$
in place of $T^{\zeta}$. Thus this section proves only the $\varepsilon$-loss
form of Theorem~\ref{thm:A}; the constant-factor statements of
Theorem~\ref{thm:A} are proved in Section~\ref{sec:constant-factors}
(Proposition~\ref{prop:cf-A}). The
loss $\varepsilon$ in the exponent comes from the fixed multiplicity $k$ in
Lemma~\ref{lem:tr-choice} and from the constants of
Theorem~\ref{thm:transfer}, which depend on $(k,a,\gamma)$ and deteriorate as
$\gamma\downarrow\zeta$. The formal proof of (a) and (b) in Lean~4 (Appendix~\ref{app:status}) takes a
different route, which avoids Schwartz majorants and bands by working with
differences of discrete group elements; it gives the exponents but neither the
annular estimate \eqref{eq:annular} nor the shape \eqref{eq:tail-transition} of
the tail, which the later sections use.

\subsection{Summary of transfer estimates}

Two kinds of loss are left, and are removed later. First, the exponent loss
$\varepsilon$ and the dependence of the constants on $\gamma$:
Section~\ref{sec:growing} lets the multiplicity grow with $T$, which requires the
constant $100$ in the Lean version of \pI{Theorem~A} (\texttt{separation\_bounds} in Paper~I's Lean development) to be independent of $k$, and replaces
$T^{\zeta\pm\varepsilon}$ by $T^{\zeta}$ times powers of a logarithm.
Second, the constant factors: Section~\ref{sec:constant-factors} proves the
annular estimate with the exponent $\zeta$ itself and a $6/5$-norm, and the
lower bound with a constant factor, which completes the proof of
Theorem~\ref{thm:A}.

What later sections take from here is the following. The \emph{definition of the
models}, Definition~\ref{def:models}, with the clock $T=\log L$. The
\emph{annular estimate} \eqref{eq:annular}, which is the template for the
weighted versions with intensity $z$. The \emph{comparison lemma},
Lemma~\ref{lem:tr-comparison}, together with the admissible lists of
Definition~\ref{def:tr-admissible}: every transfer from a Poisson statement
to the three arithmetic models factors through it, with the multiplier moment
$\sum_u\varpi_M(u)u^{1+\varepsilon_0}<\infty$ uniform in $Q$. The \emph{profile}
\eqref{eq:tr-BF} and the tail transition \eqref{eq:tail-transition}, in which the
location $dT$, the width $\sqrt T$ and the rate $I(q)$ appear. And the
\emph{suffix observation}, Lemma~\ref{lem:tr-suffix}, which is the only place
where the definition of $\beta_k$ is used in the lower bounds.
% --- end chapters/40-transfer-p2.tex ---
% --- begin chapters/42-growing-p2.tex ---
\providecommand{\grsub}{\widetilde\Delta}
\providecommand{\grcut}{\mathrm{c}}
\providecommand{\grT}{\mathbf T}
\providecommand{\grH}{\mathsf H}
\section{Growing multiplicities and the intensity parameter}
\label{sec:growing}

Section~\ref{sec:transfer} proved the exponents: for every $\gamma>\zeta$ the
tail of $\Delta$ is $\ll\min(1,T^{\gamma}/v)$, the mean is $\ll T^{1+\gamma}$, and
the matching lower bounds hold for every $\beta<\zeta$. In that proof the
multiplicity $k$ and the annulus parameter $a$ are fixed as soon as $\gamma$ is
chosen, so the implied constants depend on $\gamma$ in an uncontrolled way, and
the loss $T^{\gamma-\zeta}$ is a power of $T$. Three things later in the paper
cannot be obtained from such a statement. First, the weighted constants of
Section~\ref{sec:constant-factors} need moments of $\Delta$ of order $p$ close
to one, with uniformity in $p$ down to the scale $|p-1|\asymp1/T$ on which the
mean passes from being dominated by the bulk to being dominated by the tail,
and also for laws weighted by $z^{\omega}$ with $z$ near one. Second, to prove
Theorem~\ref{thm:A} the loss has to be reduced from a power of $T$ to a power of
$\log T$, and then removed; the first step is to let $k$ grow with $T$, which
needs windows around the thresholds $\beta_k$ with an error that is a power of
$k$. Third, the exponent itself has to be followed as a function of the
intensity $z$, because the weights $z^{\omega}$ move the exponent from
$\zeta=\zeta(1)$ to $\zeta(z)$ and the layers of the mean
(Section~\ref{sec:layers}) are read off from this dependence.

This section delivers these three things. After recalling the Poisson bin model
of Section~\ref{sec:transfer} (Section~\ref{sec:gr-setting}) we prove, in
Section~\ref{sec:gr-near}, two-sided bounds for $\E_z\Delta^p$ uniform near
$(p,z)=(1,1)$ (Theorem~\ref{thm:near-one}) and, as a corollary, bounds for the
maximal density of the random measure attached to the Poisson--Dirichlet law
(Corollary~\ref{cor:pd-moments}). Section~\ref{sec:gr-eps} shows that an entropy
flag may violate the tests of \pI{Section~2} by a small amount
$\epsilon$ at a cost of $k\epsilon\max p_v$ in the price inequality of
\pI{Section~3.3}. Section~\ref{sec:gr-grow} lets the multiplicity grow:
it proves the window Theorem~\ref{thm:grow-window} around each $\beta_k$, the
annular estimate with a logarithmic loss, and Theorem~\ref{thm:grow-main}, in
which $\Delta$ lies between $T^{\zeta}\calL(T)^{-C}$ and $T^{\zeta}\calL(T)^{C}$
with probability $1-o(1)$. Section~\ref{sec:intensity} introduces the intensity:
it defines $\beta_m(z)$, $s_m(z)$ and $\zeta(z)$ (Definition~\ref{def:intensity}),
proves that $\zeta$ is strictly increasing and Lipschitz with Lipschitz inverse
near one (Theorem~\ref{thm:intensity-lipschitz}), and then repeats the moment and
tail estimates with the exponent $\zeta(z)$
(\eqref{eq:weighted-moment} and Theorem~\ref{thm:weighted-tail}). The last
subsection says which two losses remain and how Section~\ref{sec:constant-factors}
removes them.

Throughout, $\calL(x)=1+\log x$ for $x\ge1$.

\subsection{The Poisson bin model and the ingredients recalled from Section~\ref{sec:transfer}}
\label{sec:gr-setting}

We work in the three models of Definition~\ref{def:models}: integers $n\le X$
with $T=\log\log X$, permutations of $L$ letters, and monic polynomials of
degree $L$ over $\F_Q$, with $T=\log L$ in the last two cases; in the integer
case put $L=\log X$ so that $T=\log L$ in all three. (Adding a bounded
constant to $T$ in the integer case changes nothing below.) The number
$\omega$ is the number of distinct prime factors, cycles, or irreducible factors;
in the permutation model every cycle is counted, also when two lengths agree.
For $z>0$ let $\PP_z$ be the law of the model weighted by $z^{\omega}$ and
normalised, and $\E_z$ its expectation; thus $\PP_1$ is the uniform law.
Constants implied by $\ll$ are uniform in the field size $Q$ and in $z$ in the
stated neighbourhood of one; we say so again in each statement.

All upper bounds of Section~\ref{sec:transfer} go through an independent
model. Since Section~\ref{sec:constant-factors} and the weighted estimates below
use its internals, we recall it here in a form with intensity $z$.

\begin{definition}[Poisson bin model at intensity $z$]\label{def:gr-poisson}
Let $N\ge1$ and cut $[1,e^N)$ into the bins $[e^j,e^{j+1})$, $0\le j<N$. The
counts $m_j$ of points in bin $j$ are independent Poisson variables with
prefix means
\[
      \sum_{j<t}\E m_j=zt+O(1)\qquad(0\le t\le N).
\]
Given the counts, the points are independent, each in its prescribed bin, listed
by increasing bin index with an independent order inside each bin, and a point
$y$ in bin $j$ satisfies, for fixed constants $C,c_0>0$,
\begin{equation}\label{eq:gr-bin}
 \sup_x\PP(y\in[x,x+1])\le Ce^{-j},\qquad
 |\E e^{\mathrm i\xi y}|\le Ce^{-c_0j}\quad(\tfrac12\le|\xi|\le2).
\end{equation}
The \emph{hypothesis constants} are $C$, $c_0$ and the implied constant in the
prefix means. This extends Definition~\ref{def:tr-admissible} to general
intensity $z$ by multiplying the prefix means by $z$; as in
Definition~\ref{def:tr-admissible}(iv), we require the Fourier bound in
\eqref{eq:gr-bin} to hold also after each rescaling $y\mapsto e^{-s}y$ of the
points in bins $j\ge s$. For $z=1$ the first condition is the hypothesis of
\pI{Lemma~2.5}.
\end{definition}

The examples are the Poisson processes with mean $z/\ell$ at the point
$y=\log\ell$ for the primes $\ell\le X$, and with mean $z/j$ at the site $y=j$
for the integers $j\ge1$; for polynomials the means at degree $j$ are
$zI_j(Q)Q^{-j}$ with $I_j(Q)$ the number of monic irreducibles of degree $j$,
and $jI_j(Q)=Q^j+O(Q^{j/2})$. At $z=1$, Lemma~\ref{lem:tr-lists} verifies all
four conditions for the prime and integer lists, and the same argument gives
prefix means $zt+O(1)$, the unit-interval bound, and the dilated Fourier bound
at intensity $z$. Here we use only the hypotheses; every statement below is
uniform in the hypothesis constants.

\paragraph{The smoothed counting function.}
Let $\Phi$ be a Schwartz function whose Fourier transform is supported in the
annulus $\frac12\le|\xi|\le2$. Order the points $y_1,y_2,\dots$ as in
Definition~\ref{def:gr-poisson}, write $y_S=\sum_{i\in S}y_i$, and for $l\ge0$
put
\begin{equation}\label{eq:gr-W}
    F_l(x)=\sum_{S\subseteq[1,l]}\Phi(x-y_S),\qquad
    n_j=\sum_{i<j}m_i,\qquad
    W_N=W_N(\Phi)=\|F_{n_N}\|_\infty .
\end{equation}
Thus $W_N$ is the smoothed count of Section~\ref{sec:tr-annular}. For
$k\ge2$, $s_k<a<1$ and $\gamma>0$ with $(k-1)a^{\gamma}\le1$,
Proposition~\ref{prop:tr-annular} (\eqref{eq:annular}) proves
$\|W_N\|_{L^{5/4}}\ll(1+N)^{\gamma}$ at intensity $1$, with a constant
depending on $k,a,\gamma$, the hypothesis constants and the Schwartz family.
Its proof iterates the deterministic recursion \eqref{eq:tr-recursion} along
$N,\lceil aN\rceil,\lceil a\lceil aN\rceil\rceil,\dots$; we record that step
separately for general power decay $A$, because the dependence on growing $k$
and on $A$ matters below.

\begin{lemma}[One step of the iteration]\label{lem:gr-step}
Let $k\ge2$, $0<a<1$, $N'=\lceil aN\rceil$, $\delta>0$ and $A\ge1$. Let
$\mathcal E_N$ be the event that there are $k$ subsets of the first $n_N$ points
whose sums lie in an interval of length $2e^{\delta N}$ and whose restrictions to
the bins $j\ge N'$ are pairwise distinct. Suppose $|\Phi(x)|\ll_A(1+|x|)^{-A}$.
Then on the complement of $\mathcal E_N$,
\begin{equation}\label{eq:gr-step}
      W_N\le(k-1)W_{N'}+O_A\big(2^{n_N}e^{-A\delta N}\big).
\end{equation}
\end{lemma}

\begin{proof}
Fix $x$. Off $\mathcal E_N$ the subsets $S$ with $|x-y_S|\le e^{\delta N}$ have at
most $k-1$ distinct restrictions to the bins $j\ge N'$ (otherwise $k$ of them
would form the event, after enlarging the interval to $2e^{\delta N}$). For each
such restriction keep \emph{all} subsets with that restriction: their sums are
$y_{S''}+y_{S'}$ with $S''$ the fixed restriction to the late points and $S'$
an arbitrary subset of the first $n_{N'}$ points, so the total contribution of
the restriction to $F_{n_N}(x)$ is $F_{n_{N'}}(x-y_{S''})$, at most $W_{N'}$ in
absolute value. A subset $S$ whose sum is farther than $e^{\delta N}$ from $x$, or
whose restriction is one of the other classes, contributes only through the tail
of $\Phi$; there are at most $2^{n_N}$ subsets and each contributes
$O_A(e^{-A\delta N})$. Summing gives \eqref{eq:gr-step}.
\end{proof}

\paragraph{Exceptional events and the moment bound.}
The event $\mathcal E_N$ of Lemma~\ref{lem:gr-step} is the event of
\pI{Lemma~2.5} (with $\delta=1/m$ in the notation there), so it has
probability $O(e^{-cN})$ when $a>s_k$. On $\mathcal E_N$ one uses the a priori
bound $\E W_N^{3/2}\ll_{\epsilon}e^{\epsilon N}$ of Lemma~\ref{lem:tr-moment}.
That lemma is the average over the counts of the conditional Lemma~\ref{lem:tr-moment-cond}: given the counts one bounds $M_k(l)=\int|F_l|^k$ by
induction on the number of points using \eqref{eq:gr-bin}, which yields
the conditional bound \eqref{eq:tr-cond} of the form
$H^{3/4}\exp(3B/4+\epsilon'U)$ with $H=\exp(C'\sum_{j<N}m_je^{-c_0j})$,
$U=1+N+n_N$ and $B=\max_{0\le j<N}(\lambda n_{j+1}-j)_+$; the Poisson law of
the counts enters only through the moments of $H$ and through $\E e^{bB}\ll_b1$
for one exponent $0<b<1$, which holds at intensity $z$ whenever
$z(2^b-1)<b$. We use this in Section~\ref{sec:gr-near} (for $z\ne1$) and in
Section~\ref{sec:gr-grow} (for growing $k$).

\paragraph{Bands.}
The mean and the tail are read off from the band decomposition of
Section~\ref{sec:tr-bands} (\eqref{eq:tr-telescope} and
Lemma~\ref{lem:tr-bandineq}), which we record here with the notation
$\grsub_n$ for the window count $\Delta^{\mathrm w}$ of the first $n$ points and with the
upper index shifted by one ($0\le t\le N$ and $Y_{N+1}=1$, in place of
$0\le t\le N-1$ with remainder $c_\Phi e^{S_N}$ and $Y_N=1$ in
Lemma~\ref{lem:tr-bandineq}). Take $\Phi\ge0$ Schwartz with $\Phi\ge1$ on
$[-1,1]$ and $\widehat\Phi$ supported in $[-1,1]$, and $\chi$ smooth, real and even,
supported in $[-2,2]$, equal to one on $[-3/2,3/2]$. Put
$\psi(\xi)=\chi(\xi)-\chi(e\xi)$; it is supported in $\frac12\le|\xi|\le2$.
For integers $t\ge0$ let
\begin{equation}\label{eq:gr-cutoff-def}
   \widehat{\Phi_t}(\xi)=\widehat\Phi(e^{-t}\xi)\psi(\xi)\qquad(\text{the cutoffs }\Phi_t).
\end{equation}
These functions form a bounded set in the Schwartz space, and
\eqref{eq:tr-telescope} with $D=N$ gives, for every integer $N\ge0$,
\begin{equation}\label{eq:gr-telescope}
   \Phi(w)=\sum_{t=0}^{N}e^{-t}\Phi_t(e^{-t}w)+O_\Phi(e^{-(N+1)}).
\end{equation}
Let $Y_t$ be the supremum in absolute value of the sum of translates of $\Phi_t$
over all subsets of the points of the bins $i\ge t$, the points divided by
$e^{t}$; these rescaled points are the points of a bin model with bins
$i-t\ge0$ and satisfy \eqref{eq:gr-bin} again, which we require after each
rescaling. Put $Y_{N+1}=1$ and
\begin{equation}\label{eq:gr-S}
   S_t=\lambda n_t-t,\qquad 0\le t\le N+1,
\end{equation}
where $\lambda=\log2$ and $n_t$ counts the points in the bins before $t$. As in
Lemma~\ref{lem:tr-bandineq},
\begin{equation}\label{eq:gr-band}
     \grsub_{n_N}\ll\sum_{t=0}^{N+1}e^{S_t}Y_t .
\end{equation}
The variable $Y_t$ depends only on the points in the bins $i\ge t$, hence is
independent of $S_t$, and $Y_t$ has the law of a quantity $W_{N-t}(\Phi_t)$.
Moreover $S_s-S_t$, $s>t$, is independent of the points before bin $t$.

\paragraph{Facts on the process $S_t$.}
At intensity $z$, for any $b\in\R$ the Poisson exponential formula gives
\begin{equation}\label{eq:gr-exp-moment}
    \E e^{bS_t}=\exp\big(t(z(2^b-1)-b)+O(1)\big),\qquad
    \E e^{b(S_s-S_t)}=\exp\big((s-t)(z(2^b-1)-b)+O(1)\big).
\end{equation}
At intensity one, Lemma~\ref{lem:tr-renewal} gives the renewal and maximal
bounds $\sum_{t\ge0}\E[e^{S_t}\1_{\{u\le S_t\le u+1\}}]\ll1$ and
$\PP(\max_tS_t>B)\ll e^{-B}$. For intensity $z\ne1$ the positive martingale is
$e^{\nu S_t+O(1)}$ with the exponent $\nu=\nu(z)$ of
Section~\ref{sec:gr-tail}; we establish the corresponding renewal bound there
(Lemma~\ref{lem:gr-q-process}).

We shall also use the telescoping inequality (generalizing the convexity step
at $p=11/10$ in the proof of Lemma~\ref{lem:tr-bandsum} to any $q\ge1$)
\begin{equation}\label{eq:gr-telescoping}
   \Big(\sum_tg_t\Big)^{q}\le q\sum_tg_t\Big(\sum_{s\ge t}g_s\Big)^{q-1}
   \qquad(q\ge1,\ g_t\ge0).
\end{equation}
With $G_t=\sum_{s\ge t}g_s$ one has $G_t^q-G_{t+1}^q\le qg_tG_t^{q-1}$ by convexity
of $x\mapsto x^q$, and summing over $t$ from the right gives
\eqref{eq:gr-telescoping}.

\paragraph{The suffix observation.}
The lower bounds extend the Bernoulli selection models of
Section~\ref{sec:tr-lower} to intensity $z$, multiplying all odds by $z$ and
writing $C_0$ for the cutoff parameter $\Theta$ used there.

\begin{definition}[Bernoulli selections at intensity $z$ and the suffix]\label{def:gr-suffix}
The sites have locations $y$ and the selections are independent, with odds $p_y/(1-p_y)$ equal to
\[
 \begin{array}{c|ccc}
        &\text{integers}&\text{permutations}&\text{polynomials}\\\hline
 y      &\log\ell\ (\ell\text{ prime})&j&j\\
 \text{odds}&z/\ell&z/j&zI_j(Q)Q^{-j}.
 \end{array}
\]
Only the sites with $1\le y\le Le^{-C_0}$ are used, for a fixed large $C_0$. After exposing the
selections with $y<e^t$ (the \emph{prefix}), the selections with $y\ge e^t$ form the
\emph{suffix}; put $R_t=T-C_0-t$ and let $M_t$ be the number of selections with $y<e^t$.
\end{definition}

\noindent At intensity $z=1$, the suffix observation is
Lemma~\ref{lem:tr-suffix}: if $R_t\to\infty$, then uniformly in $t\ge0$, with
probability $1-o(1)$ the suffix has at least $R_t^{\beta'}$ subset sums in one
interval of length $e^t$, for every $0<\beta'<\zeta$. Its proof couples the
occupancies of the intervals $[bj,b(j+1))$, $b=e^t/R_t^2$ (with a floor in the
discrete models), $R_t^6\le j\le\exp(R_t/2)$, to independent Bernoulli variables
of probability $1/j$, and then applies the definition of $\beta_k$ to
consecutive blocks $(D^{c},D]$ of the indices $j$, starting at $D=\exp(R_t/2)$.

We shall see in Section~\ref{sec:gr-near} (for $z$ near one, fixed $k$) and
Sections~\ref{sec:gr-grow}--\ref{sec:intensity} (for growing $k$ and $z$ near one)
how each of these ingredients changes.

\subsection{Moments near order one}
\label{sec:gr-near}

Section~\ref{sec:transfer} bounds the mean and the tail of $\Delta$, that is,
the moments of order $p=1$. We now follow the moments of order $p$ close to
one, in the laws weighted by $z^{\omega}$ with $z$ close to one. The
weighted moment is governed by the quantity
\[
      D=z(2^p-1)-p,
\]
which is the exponential growth rate of $\E e^{pS_t}$ in \eqref{eq:gr-exp-moment}:
if $D>0$ the moment is carried by the rare event that the number of points in
the first bins is unusually large, and if $D<0$ it is carried by the typical
behaviour of the first bins. At $z=1$ one has $D=2^p-1-p$, which vanishes at
$p=1$ with derivative $d=2\lambda-1$, so $|D|\asymp|p-1|$ near $p=1$, and the
transition between the two regimes takes place on the scale $|p-1|\asymp1/T$.

\begin{theorem}[Moments near order one]\label{thm:near-one}
In each of the three models of Definition~\ref{def:models}, fix $0<\beta<\zeta$
and $\gamma>\zeta$. There is a neighbourhood of $(1,1)$ in the $(p,z)$-plane
such that, for $(p,z)$ in it, with
\[
       D=z(2^p-1)-p,\qquad
       R=\frac{T}{1+T|D|},\qquad
       H=\begin{cases}R,&D\ge0,\\ T,&D<0,\end{cases}
\]
we have, uniformly in $(p,z)$, in the field size $Q$, and in $T\ge T_0$,
\begin{equation}\label{eq:gr-near}
  e^{T\max(D,0)}\,R\,H^{p\beta}
       \ \ll\ \E_z\Delta^p\ \ll\
  e^{T\max(D,0)}\,R\,H^{p\gamma}.
\end{equation}
In particular, for unweighted moments the transition takes place on the scale
$|p-1|\asymp1/T$.
\end{theorem}

At $(p,z)=(1,1)$ one has $D=0$, $R=H=T$ and \eqref{eq:gr-near} reads
$T^{1+\beta}\ll\E\Delta\ll T^{1+\gamma}$, the mean bound of
Theorem~\ref{thm:exponents}. For fixed $p,z$ with $D>0$ the bound says that
$\E_z\Delta^p$ is $e^{TD}$ times a factor of order $D^{-1-p\zeta+o(1)}$: the
dependence on the distance $D$ to the critical line $z(2^p-1)=p$ is a power with
the same exponent $\zeta$ that governs the typical size of $\Delta$.
The next corollary makes this precise for a random measure.

\paragraph{A corollary for the Poisson--Dirichlet law.}
Let $P=(P_1,P_2,\dots)$ have the Poisson--Dirichlet law $\mathrm{PD}(\theta)$ and,
given $P$, let $\mu_P$ be the law of $\sum_iP_i\epsilon_i$ with independent
fair bits $\epsilon_i\in\{0,1\}$; when $\theta>1/\log2$ it has almost surely a
continuous density $g_P$ (Proposition~\ref{prop:gr-pd}(b)). The arithmetic meaning is the following. If $n$ is an integer
drawn with probability proportional to $z^{\omega(n)}\tau(n)^p$ and
$\mu_n$ is the distribution of $\log d/\log X$ over the divisors $d\mid n$, then
$\Delta(n)/\tau(n)$ is, up to the normalisation, the largest mass of $\mu_n$ in an
interval of length $1/\log X$. The following proposition turns
\eqref{eq:gr-near} into a statement about $g_P$; it is proved at the end of this
subsection, after the proof of Theorem~\ref{thm:near-one}.

\begin{proposition}[Fractional-moment asymptotic at width one]\label{prop:gr-pd}
Let $\mathcal M_z$ be the class of non-negative multiplicative functions $f$,
bounded on prime powers, with
$\sum_{\ell\le x,\ \ell\text{ prime}}f(\ell)\log\ell=zx+O_f(x(\log x)^{-c})$ for some
$c>0$; it contains $f(n)=z^{\omega(n)}$.
\begin{enumerate}[label=(\alph*)]
\item Let $f\in\mathcal M_z$, $q>0$,
$\theta=2^qz$ and $d(q)=z(2^q-1)-q>0$. With $h=f\tau^q$ put
\[
   C_h=\frac1{\Gamma(\theta)}\prod_{\ell}(1-\ell^{-1})^{\theta}
         \sum_{\nu\ge0}\frac{h(\ell^\nu)}{\ell^\nu}
\]
(the product converges, conditionally, to a positive number). Then, with $L=\log X$ and $\Delta=\Delta_1$ the largest number of divisors in a
half-open interval of length one on the logarithmic scale,
\[
  \sum_{n\le X}f(n)\Delta(n)^q\sim C_h\,\E\|g_P\|_\infty^q\ X\,L^{\theta-1-q},
  \qquad P\sim\mathrm{PD}(\theta),
\]
and $\E\|g_P\|_\infty^q<\infty$.
\item Let $\theta>1/\log2$ and $P\sim\mathrm{PD}(\theta)$. Almost surely $\mu_P$ has a
continuous density $g_P$, and for every $q>0$,
$\E\|g_P\|_\infty^q<\infty$ if and only if $\theta>q/(1-2^{-q})$.
\end{enumerate}
\end{proposition}

\begin{corollary}[Moments of the maximal density]\label{cor:pd-moments}
Fix $0<\beta<\zeta$ and $\gamma>\zeta$. For $(p,\theta)$ in a sufficiently small
neighbourhood of $(1,2)$ with
$D=\theta(1-2^{-p})-p>0$,
\[
       D^{-1-p\beta}\ \ll\ \E\|g_P\|_\infty^{\,p}\ \ll\ D^{-1-p\gamma}.
\]
\end{corollary}

\begin{proof}
Put $z=\theta2^{-p}$; then $(p,z)$ is near $(1,1)$ and $z(2^p-1)-p=\theta(1-2^{-p})-p=D>0$.
For $f(n)=z^{\omega(n)}$ the exponent of $L$ in Proposition~\ref{prop:gr-pd} is
$\theta-1-p$, while $\sum_{n\le X}z^{\omega(n)}\sim c_zXL^{z-1}$ by the
Selberg--Delange method, with
$c_z=\Gamma(z)^{-1}\prod_\ell(1-\ell^{-1})^{z}(1+z/(\ell-1))$. Dividing,
\[
 \E_z\Delta^p\ \sim\ \frac{C_h}{c_z}\,\E\|g_P\|_\infty^{p}\;L^{\theta-z-p}
 =\frac{C_h}{c_z}\,\E\|g_P\|_\infty^{p}\;e^{TD}
 \qquad(X\to\infty),
\]
because $\theta-z-p=z(2^p-1)-p=D$ and $L=e^T$. Now fix $(p,z)$ in the neighbourhood of Theorem~\ref{thm:near-one} with $D>0$ and let
$X\to\infty$. Then $R=T/(1+TD)\to1/D$, $H=R$ and $e^{T\max(D,0)}=e^{TD}$, so
\eqref{eq:gr-near} gives
\[
 c\,D^{-1-p\beta}\le\liminf_{X\to\infty}e^{-TD}\E_z\Delta^p\le\limsup_{X\to\infty}e^{-TD}\E_z\Delta^p
 \le C\,D^{-1-p\gamma},
\]
with $c,C$ independent of $(p,z)$ in the neighbourhood. By the display above the limit
exists and equals $(C_h/c_z)\E\|g_P\|_\infty^p$. The constants $C_h$ and $c_z$ are bounded above and away from zero uniformly in
the neighbourhood: after removing the zeta factors $\zeta(1+s)^{\theta}$ and
$\zeta(1+s)^{z}$, the local factors at primes $\ell$ are $1+O(\ell^{-2})$ with an
absolute constant. Hence $\E\|g_P\|_\infty^p$ lies between the stated powers of
$D$, with constants uniform in $(p,\theta)$.
\end{proof}

The corollary refines the finiteness criterion in Proposition~\ref{prop:gr-pd}:
as $\theta\downarrow p/(1-2^{-p})$, that is as $D\downarrow0$, the moment
$\E\|g_P\|_\infty^p$ blows up like $D^{-1-p\zeta+o(1)}$. Its logarithmic
refinement, with the factor $D^{-p\zeta}$ replaced by $f_{\pm,z}(1/D)^p$, is
Corollary~\ref{cor:gr-pd-loss}.

\subsubsection*{Uniformity of the fixed-multiplicity inputs}

The proof of Theorem~\ref{thm:near-one} needs the two fixed-multiplicity inputs of
Section~\ref{sec:transfer} --- the annular estimate for the upper bound and the suffix
observation for the lower bound --- uniformly for $z$ in a neighbourhood of one.

\begin{lemma}[The annular estimate near $z=1$]\label{lem:gr-annular-z}
Let $\gamma>\zeta$ and choose $k\ge2$ and $s_k<a<1$ with $(k-1)a^{\gamma}\le1$.
There is $\eps_0>0$ such that \eqref{eq:annular},
$\|W_N\|_{L^{5/4}}\ll(1+N)^\gamma$, holds for every bounded family of $\Phi$
and every Poisson bin model at intensity $z$ with $|z-1|\le\eps_0$, uniformly in
$z$ and in the hypothesis constants.
\end{lemma}

\begin{proof}
We repeat the proof of \eqref{eq:annular} with every Poisson mean multiplied by $z$,
and check that each of its steps survives. The obvious attempt is to apply the
proof as it stands, since the hypotheses of \pI{Lemma~2.5} are
only stated for prefix means $t+O(1)$; the observation that overcomes this is
that the exceptional event has exponentially small probability under the
intensity-one law, and a small change of intensity cannot destroy an exponential
bound.

\emph{The separated event.} Let $\mathcal E_N$ be the event of
Lemma~\ref{lem:gr-step}. Dividing all the means of a model at intensity $z$ by $z$ gives a
model at intensity one with the same conditional laws of the points and hypothesis
constants changed by a factor at most $1.0001$. So we may write $\PP^{(z)}$ for the law of
the model at intensity $z$, whose counts have means $z\mu_j$ where $\mu_j=\E_1m_j$. The density of the counts is
$\rho=z^{n_N}e^{-(z-1)\mu}$ with $\mu=\sum_{j<N}\mu_j=N+O(1)$, so
\[
   \E_1\rho^2=\E z^{2n_N}e^{-2(z-1)\mu}
      =\exp\big((z^2-1)\mu-2(z-1)\mu\big)=\exp\big((z-1)^2(N+O(1))\big).
\]
By Cauchy--Schwarz, $\PP^{(z)}(\mathcal E_N)\le\PP^{(1)}(\mathcal E_N)^{1/2}(\E_1\rho^2)^{1/2}
\ll\exp(-(c-(z-1)^2)N/2)$, where $c$ is the constant of \pI{Lemma~2.5}.
It is exponentially small once $(z-1)^2<c$.

\emph{The a priori moment bound.} The bound $\E W_N^{3/2}\ll_{\epsilon}e^{\epsilon N}$ of Lemma~\ref{lem:tr-moment} holds at intensity $z$:
the conditional part of its proof does not involve $z$, and the integration over
the counts uses only the moments of $H$ (bounded, by the Poisson exponential formula
with means $z\mu_j$) and $\E e^{bB}\ll1$, which holds at $b=9/10$ since
$z(2^{9/10}-1)<9/10$ for $z\le1.0001$ (here $2^{9/10}-1<0.8662$).

\emph{The iteration.} Lemma~\ref{lem:gr-step} is deterministic, and the
combination of \eqref{eq:gr-step} on $\mathcal E_N^c$ with H\"older's inequality and
Lemma~\ref{lem:tr-moment} on $\mathcal E_N$ gives $\|W_N\|_{5/4}\le(k-1)\|W_{N'}\|_{5/4}+O(e^{-c'N})$
as before. Iterating along the geometric sequence $N,\lceil aN\rceil,\dots$ and using
$(k-1)a^\gamma\le1$ gives \eqref{eq:annular}.
\end{proof}

\begin{lemma}[The suffix observation near $z=1$]\label{lem:gr-suffix-z}
Let $0<\beta'<\zeta$. There is $\eps_0>0$ such that the suffix observation of
Section~\ref{sec:gr-setting} holds with the selection odds multiplied by $z$,
uniformly in $|z-1|\le\eps_0$ and $t\ge0$ with $R_t\to\infty$.
\end{lemma}

\begin{proof}
Choose $k$ and $c<\beta_k$ with $c>0$ and $\log k/\log(1/c)>\beta'$. We claim that there
is $r_0<1$ such that, if each integer $j\ge2$ is selected independently with
probability $r_0/j$, then the probability that $k$ distinct subsets of the
selected integers in $(D_0^c,D_0]$ have equal sums tends to one as $D_0\to\infty$.
Indeed, by \pI{Theorem~3.12} there is a strict partition flag with endpoint
greater than $c$; decreasing all its times by a factor close to one (which multiplies both sides of the strict criterion
\pI{(3.1)} by the same factor, keeps the endpoint above $c$, and makes the
top time less than one) and applying the clause of \pI{Lemma~3.2} on inclusion probabilities $r_0/j$ proves
the claim.

Now multiply the Bernoulli odds of the three models by $z$. In the coupling of
the suffix observation, the occupancy probability of the interval
$[bj,b(j+1))$ is $z/j$ times $1+O(\text{relative error})$, and the relative
errors of the odds estimates tend to zero uniformly for $j\ge R_t^6$, as these
errors are $O(1/j)$ in the discrete models and $O((bj)^{-2})$ in the prime
model. Hence if $|z-1|\le\eps_0$ with $\eps_0<1-r_0$ the occupancy probabilities
dominate $r_0/j$ for all large $R_t$, and the existence of equal sums is
monotone in the set of occupied intervals. The same bound on the number of
occupied intervals holds, so the remaining part of the proof of the suffix
observation is unchanged.
\end{proof}

\subsubsection*{Proof of Theorem~\ref{thm:near-one}}

\paragraph{Plan.}
The obvious attempt is to apply the case $p=1$ of Section~\ref{sec:transfer}
to $\Delta^p$; this loses uniformity at the critical line, because the
bands $t$ at which $e^{pS_t}$ is large change with $p$ and $z$, and the factor
$R$ comes from the number of such bands. The observation is that the band
decomposition \eqref{eq:gr-band} makes the moment a sum over bands of the
product of a clean exponential moment of $S_t$ (independent of $Y_t$) and a
power of $Y_t$, to which the annular estimate applies; and, for the lower bound,
that the maximum over several bands of $e^{pS_t}\1_{\mathcal A_t}$ is at least
the sum minus the pairwise minima, which decay exponentially in the
distance between the bands. We prove the estimate first in the independent
model, then transfer.

\paragraph{Step 1: the upper bound in the independent model.}
Fix $\gamma>\zeta$ and $k,a$ as in Lemma~\ref{lem:gr-annular-z}, and use the
independent model at intensity $z$ with $N=\lfloor T\rfloor+1$ bins
(Definition~\ref{def:gr-poisson}); write $\E$ for its expectation. By
\eqref{eq:gr-band}, with $Y_{N+1}=1$,
$\grsub_{n_N}\ll\sum_{t=0}^{N+1}e^{S_t}Y_t$, and by Lemma~\ref{lem:gr-annular-z},
applied in the bin model starting at bin $t$,
$\|Y_t\|_{5/4}\ll(1+N-t)^\gamma$. We claim
\begin{equation}\label{eq:gr-moment-band}
      \E\Big(\sum_{t=0}^{N+1}e^{S_t}Y_t\Big)^p\ll\sum_{t=0}^{N+1}e^{Dt}(1+N-t)^{p\gamma}.
\end{equation}
For $p\le1$ this is subadditivity of $x\mapsto x^p$, independence of $S_t$ and
$Y_t$, \eqref{eq:gr-exp-moment} and $\E Y_t^p\le\|Y_t\|_{5/4}^p$. For $p>1$, which
we take with $5(p-1)<1/2$, apply \eqref{eq:gr-telescoping} to $g_t=e^{S_t}Y_t$:
\[
  \E\Big(\sum_tg_t\Big)^p\le p\sum_t\E\Big[e^{pS_t}\,Y_t\Big(\sum_{s\ge t}e^{S_s-S_t}Y_s\Big)^{p-1}\Big].
\]
The factor $e^{pS_t}$ depends on the bins before $t$, and everything else on the bins
from $t$ on. Hence the expectation factors as $\E e^{pS_t}$ times
$\E[Y_t(\sum_{s\ge t}e^{S_s-S_t}Y_s)^{p-1}]$. By H\"older with exponents $5/4$ and $5$,
and then Jensen (since $5(p-1)<1/2$),
\[
  \E\Big[Y_t\Big(\sum_{s\ge t}\cdots\Big)^{p-1}\Big]\le\|Y_t\|_{5/4}
  \Big(\E\Big(\sum_{s\ge t}e^{S_s-S_t}Y_s\Big)^{1/2}\Big)^{2(p-1)}.
\]
By subadditivity of the square root, independence of $S_s-S_t$ and $Y_s$, and
\eqref{eq:gr-exp-moment} with $b=1/2$,
\[
   \E\Big(\sum_{s\ge t}e^{S_s-S_t}Y_s\Big)^{1/2}\ll\sum_{s\ge t}
   e^{-c(s-t)}\,\|Y_s\|_{5/4}^{1/2}\ll(1+N-t)^{\gamma/2},
\]
where $e^{-c}$ is $\exp(z(2^{1/2}-1)-1/2)$, strictly less than one uniformly near
$z=1$ because $2^{1/2}-1<0.4143<1/2$. Thus the remaining factor is
$\ll(1+N-t)^{\gamma+\gamma(p-1)}=(1+N-t)^{p\gamma}$ and \eqref{eq:gr-moment-band}
follows from $\E e^{pS_t}\asymp e^{Dt}$.

Now sum. Put $r=N-t$. If $D\ge0$, the right side of \eqref{eq:gr-moment-band} is at most
$e^{DN}\sum_{r\ge0}e^{-Dr}(1+r)^{p\gamma}\ll e^{DT}R^{1+p\gamma}$, because
$\sum_{r\le N}e^{-Dr}(1+r)^{p\gamma}\asymp\min(N,1/D)^{1+p\gamma}$ and
$\min(T,1/D)\asymp R$. If $D<0$ it is at most
$(1+N)^{p\gamma}\sum_te^{-|D|t}\ll T^{p\gamma}\min(T,1/|D|)\asymp RT^{p\gamma}$.
In both cases this is the right side of \eqref{eq:gr-near} in the independent model.

\paragraph{Step 2: the lower bound in the independent model.}
Fix $\beta<\beta'<\zeta$ and use independent Bernoulli selections with odds $z$
times those of the table of Section~\ref{sec:gr-setting}, with $S_t=\lambda M_t-t$
for $M_t$ the number of selections with $y<e^{t}$. By shrinking the neighbourhood
we may assume that $R$ is as large as we wish: $R\ge1/(2\eps)$ if $|D|\le\eps$.
Let $\mathcal T$ be the set of integers $t$ with $t\in[R/4,R/2]$ if $D<0$ and
$T-C_0-t\in[R/4,R/2]$ if $D\ge0$. In both cases $T-C_0-t\asymp H$ for $t\in\mathcal T$,
and, since $|D|R<1$,
\begin{equation}\label{eq:gr-exp-comparable}
   e^{Dt}\asymp e^{T\max(D,0)}\qquad(t\in\mathcal T).
\end{equation}
For $t\in\mathcal T$ let $\mathcal A_t$ be the event that the selection length
$\sum_{y<e^t}y$ is at most $K_0e^t$, that the suffix length is at most $L/8$, and
that the suffix has at least $cH^\beta$ subset sums in one interval of length $e^t$.
Put $U_t=e^{pS_t}\1_{\mathcal A_t}$. We claim
\begin{equation}\label{eq:gr-U-mean}
   \E e^{pS_t}\asymp e^{Dt},\qquad \E U_t\gg e^{Dt}.
\end{equation}
The first is \eqref{eq:gr-exp-moment}. For the second, weighting by $e^{pS_t}$ multiplies the
odds of the prefix selections by $2^p$, so the number $M_t$ of prefix selections has
mean $2^pzt+O(1)$ under the weighted law, in the compact range $1\le M_t/t\le4$ with
probability $1-o(1)$; given such a count, the conditional expected length of the
prefix selections is $O(e^t)$ (Lemma~\ref{lem:tr-condlength}),
so for $K_0$ large the length bound holds with weighted probability at least $3/4$.
The suffix is independent of the prefix. By Lemma~\ref{lem:gr-suffix-z} (with $\beta'$,
for $R_t\asymp H$ large) and the expectation bound $O(Le^{-C_0})$ for the suffix length,
the suffix event has probability at least $3/4$ if $C_0$ is large (chosen after $K_0$).
Hence the weighted probability of $\mathcal A_t$ is at least $1/2$.

On $\mathcal A_t$ the prefix subsets together with the suffix sums give at least
$2^{M_t}cH^\beta$ sums in an interval of length $(K_0+1)e^t$, hence a unit interval
containing at least $c'e^{S_t}H^\beta$ of them. By the completion argument
(Lemma~\ref{lem:tr-completion}, extended to intensity $z$ in Step~4 below), the concentration of the model is at
least $c'e^{S_t}H^{\beta}$ on $\mathcal A_t$, so $\Delta^p\ge c''H^{p\beta}U_t$ for each
$t\in\mathcal T$.

For $t<t+j$ in $\mathcal T$, since $\min(x,y)\le\sqrt{xy}$, independence of the
increment and \eqref{eq:gr-exp-moment} with $b=p/2$,
\[
   \E\min(U_t,U_{t+j})\le\E e^{\frac p2(S_t+S_{t+j})}
   =\E e^{pS_t}\,\E e^{\frac p2(S_{t+j}-S_t)}\ll e^{Dt-cj},
\]
since $z(2^{p/2}-1)-p/2$ is negative uniformly near $(1,1)$ (it is $-0.0858$ at $(1,1)$).
For nonnegative reals $u_1\ge u_2\ge\cdots$ one has
$\max_iu_i=u_1\ge\sum_iu_i-\sum_{i<j}\min(u_i,u_j)$, since
$\sum_{i<j}\min(u_i,u_j)=\sum_j(j-1)u_j$. Take a subset $\mathcal T_g\subseteq\mathcal T$ of
integers at spacing $g$, with $\asymp R/g$ elements. Then by \eqref{eq:gr-U-mean}
\[
   \E\max_{t\in\mathcal T_g}U_t\ge c_1\sum_{t\in\mathcal T_g}e^{Dt}
   -C\sum_{t\in\mathcal T_g}e^{Dt}\sum_{j\ge g}e^{-cj}\ge\frac{c_1}2\sum_{t\in\mathcal T_g}e^{Dt}
   \gg\frac Rg\,e^{T\max(D,0)},
\]
once $g$ is fixed large enough, using \eqref{eq:gr-exp-comparable}. Thus
$\E\Delta^p\gg H^{p\beta}Re^{T\max(D,0)}$ in the independent model.

\paragraph{Step 3: the weighted normalisation.}
Let $\mathsf Z=\sum_{n\le X}z^{\omega(n)}$ in the integer model, and the analogous total mass
in the other two. Then $\mathsf Z\asymp XL^{z-1}$ for integers, $\mathsf Z/L!\asymp L^{z-1}$ for
permutations (it equals $z(z+1)\cdots(z+L-1)/L!$), and $\mathsf Z/Q^L\asymp L^{z-1}$ for polynomials, uniformly
in $z$ near one and in $Q$; both bounds are proved in Lemma~\ref{lem:gr-comparison-z}(a). In the integer and polynomial cases they follow
from the arguments of the next two steps applied to $\Delta^p$ replaced by $1$: for
the upper bound one marks one prime or irreducible and pays a factor $z$ against the Poisson
normaliser $\asymp L^z$; for the lower bound one uses Bernoulli selections
with odds multiplied by $z$ and one completing factor, again with normaliser
$\asymp L^{z}$, the length cap holding with probability bounded below.

\paragraph{Step 4: transfer to the arithmetic models.}
\emph{Upper bound, integers.} Write $n=dm$, where $m$ is odd and squarefree and $d$
is the product of a power of $2$ and an odd number all of whose prime exponents are at least
two. Then $\Delta(n)\le\tau(d)\Delta(m)$ and $z^{\omega(n)}\le z^{\omega(m)}z^{\omega(d)}$ up to
the prime $2$, and $\sum_dz^{\omega(d)}\tau(d)^p/d<\infty$ uniformly near $(1,1)$ by the Euler
product and the geometric decay of the powers of $2$. For squarefree odd $m\le X$ the
weight $z^{\omega(m)}/m=\prod_{\ell\mid m}z/\ell$ is the Poisson probability of the
configuration $\{\ell\mid m\}$ times $\exp(\sum_{3\le\ell\le X}z/\ell)\asymp L^z$. Hence
\[
   \sum_{m\le X}\frac{z^{\omega(m)}\Delta(m)^p}{m}\ll L^z\,\E\grsub^p
\]
for the independent process with means $z/\ell$ at $y=\log\ell$, $3\le\ell\le X$, which
satisfies Definition~\ref{def:gr-poisson} after omitting a bounded initial segment (it
costs a bounded multiplier, whose moment of order $p$ is bounded). To pass from this
reciprocal sum to the sum over $n\le X$, give each $n>\sqrt X$ the weight
$2(\log X)^{-1}\sum_{\ell^b\Vert n}b\log\ell\ge1$ and write $n=\ell^bm$; then
$\omega(n)=\omega(m)+1$ and $\Delta(n)\le(b+1)\Delta(m)$, and since
$\sum_{\ell^b\le Y}b\log\ell\ll b2^{1-b}Y$,
\[
 \sum_{\sqrt X<n\le X}z^{\omega(n)}\Delta(n)^p\ll\frac{zX}{\log X}\sum_{b\ge1}b2^{-b}(b+1)^p
 \sum_{m\le X}\frac{z^{\omega(m)}\Delta(m)^p}{m}\ll XL^{z-1}\,\E\grsub^p .
\]
The integers $n\le\sqrt X$ contribute at most $X^{1/2+o(1)}$ by the divisor bound,
which is negligible against the lower bound $XL^{z-1}$. Dividing by $\mathsf Z$ gives
$\E_z\Delta^p\ll\E\grsub^p$, which with Step~1 proves the upper bound in
\eqref{eq:gr-near} for integers. The reduction to an arbitrary $m$ requires the same
factor $d$, as above.

\emph{Upper bound, permutations and polynomials.} For a permutation of $L$ letters
condition on the cycle containing $1$: the remaining length $l$ is uniform on
$0,\dots,L-1$ and the rest is a uniform permutation of $l$ letters; restoring the
cycle at most doubles $\Delta$ and multiplies the weight by $z$. The weight of
a cycle count $(m_j)$ on the remainder is $\prod_j(j^{m_j}m_j!)^{-1}$, that is, the
Poisson weight of means $1/j$ times $\exp(\sum_{j\le l}1/j)$; with the factor $z^{\omega}$
it becomes the Poisson weight of means $z/j$ times $\exp(\sum_{j\le l}z/j)$. Summing over $l$
and dropping the length restriction costs only the Poisson normaliser
$\exp(\sum_{j\le e^N}z/j)\ll L^z$, which cancels the factor $1/L$, so
$\mathsf Z^{-1}\sum z^{\omega}\Delta^p\ll\E\grsub^p$. For polynomials write $f=P^bg$, with
$P^b$ a marked full power of an irreducible of degree $j$ and $P\nmid g$, with weight
$bj/L$ (these weights sum to one over the marked factors). Then $\omega(f)=\omega(g)+1$,
$\Delta(f)\le(b+1)\Delta(g)$, and the marked cost is
$bjI_j(Q)Q^{-bj}/L\le b2^{1-b}/L$ because $jI_j(Q)\le Q^j$; the sum over $b$ of
$b2^{1-b}(b+1)^pz$ converges, a given remainder degree $l=L-bj$ determines $j$ for each $b$, and
the remainder $g$ is a squarefree part times a part with all exponents at least two,
of bounded mass uniformly in $Q$ since $\sum_jI_j(Q)Q^{-2j}\ll1$. The Poisson normaliser
again cancels $1/L$.

\emph{Lower bound.} A configuration $\sigma$ of selections with total length at most $L/4$
determines objects whose small part is the product of the selected prime powers
(cycles, irreducibles) and whose large part is a single further prime between
$X/(2m)$ and $X/m$ (with $m$ the product of the selected primes), a single cycle, or a single
irreducible of the remaining length. The large factor is uniquely recoverable, and
distinct subsets of the selected points give distinct divisors or distinct
sub-collections of cycles, so the concentration of such an object is at least that of
the selected points. In the integer model the weighted mass of the objects over $\sigma$ is
$\gg zXL^{-1}\prod_{\ell\in\sigma}(z/\ell)$ by the prime number theorem, since $z^{\omega(n)}=z^{|\sigma|+1}$;
in the other two models it is $\gg zL^{-1}\prod(\mathrm{odds})$ times the total mass. After division
by $\mathsf Z\asymp XL^{z-1}$ (resp.\ $L^{z-1}$ times the total mass) this is
$\gg L^{-z}\prod(\mathrm{odds})$. On the other hand the probability of exactly $\sigma$ in
the Bernoulli model is $\prod(\mathrm{odds})\prod_{\text{sites}}(1-p_y)\asymp_{C_0}L^{-z}\prod(\mathrm{odds})$,
since the odds over the allowed range sum to $zT-zC_0+O(1)$. Therefore the normalised
weighted mass of the objects over $\sigma$ is $\gg_{C_0}$ the Bernoulli probability of $\sigma$.
Hence every event of selections of total length at most $L/4$ on which the Bernoulli model has
concentration at least $V$ yields $\E_z\Delta^p\gg V^p$ times its probability. Applying this to the events
$\mathcal A_t$ of Step~2 and to the maximum over $\mathcal T_g$ proves the lower bound of
\eqref{eq:gr-near}.
\qed

\paragraph{Uniformity.}
All constants depend only on $\beta,\gamma$ through $(k,a,r_0,K_0,C_0)$ and not
on $(p,z)$ in the neighbourhood, on $T$, or on the field size $Q$; the neighbourhood is
the smaller of those of Lemmas~\ref{lem:gr-annular-z} and \ref{lem:gr-suffix-z}
and of the conditions $5(p-1)<1/2$, $z(2^{1/2}-1)<1/2-c$, and $z(2^{p/2}-1)-p/2<-c$.
The estimate is used in Corollary~\ref{cor:pd-moments} above, and, with the
exponent $\zeta$ replaced by $\zeta(z)$ and the powers replaced by powers of
$\calL$, in Section~\ref{sec:intensity}.

\subsubsection*{Proof of Proposition~\ref{prop:gr-pd}}

\paragraph{Notation and plan.}
Let $f\in\mathcal M_z$, $q>0$, $\theta=2^qz$ and $d(q)=z(2^q-1)-q>0$. Then
$\theta(1-2^{-q})>q$, so $\theta>q/(1-2^{-q})\ge1/\log2>1$ because $1-2^{-q}\le q\log2$.
We may and do assume $0<c\le1$ in the definition of $\mathcal M_z$. Put $\lambda=\log2$, so that $S_t=\lambda n_t-t$ as in \eqref{eq:gr-S}, and
$\Theta_f(x)=\sum_{\ell\le x}f(\ell)\log\ell=zx+\mathsf E(x)$, $|\mathsf E(x)|\le C_fx(\log x)^{-c}$ for $x\ge2$.
Let $h=f\tau^q$, so $h$ is multiplicative, $h(\ell)=2^qf(\ell)$ and $h(\ell^\nu)=(\nu+1)^qf(\ell^\nu)\ll(\nu+1)^q$;
let $S_h(Y)=\sum_{n\le Y}h(n)$, let $\PP_h$ be the law on $\{n\le X:\ h(n)>0\}$ with
$\PP_h(n)=h(n)/S_h(X)$, and $\E_h$ its expectation. Put $\mu_n=\tau(n)^{-1}\sum_{d\mid n}\delta_{\log d/L}$.
The Fourier transform is $\widehat\Phi(\xi)=\int\Phi(x)e^{-\mathrm ix\xi}\dd x$, and $K_a(x)=aK(ax)$, so
$\widehat{K_a}(\xi)=\widehat K(\xi/a)$; $(\mu*K)(x)=\int K(x-u)\dd\mu(u)$. For a random function $F$ write
$\|F\|_{(q)}=(\E\|F\|_\infty^q)^{\min(1,1/q)}$; this satisfies the triangle inequality
(subadditivity of $u\mapsto u^q$ for $q\le1$, Minkowski's inequality for $q>1$), and
$\|F\|_{(q)}\to0$ if and only if $\E\|F\|_\infty^q\to0$.

If $a\ge1$ and $\Phi$ is a Schwartz function with $\widehat\Phi$ supported in $\{\frac12\le|\xi|\le2\}$ ("annular"),
$\mu_n*\Phi_a$ is the part of $\mu_n$ at the frequencies $\asymp a$, that is at the scale $1/a$ on the line
$\log d/L\in[0,1]$. The proof has four parts: the total mass $S_h$ and the large prime factors of
$n$ (Lemmas~\ref{lem:gr-pd-mass} and~\ref{lem:gr-pd-limit}), which give the limit at fixed resolution;
the uniform decay of $\E_h\|\mu_n*\Phi_a\|_\infty^q$ in $a$ (Lemmas~\ref{lem:gr-pd-list}--\ref{lem:gr-pd-band}),
which is where $d(q)>0$ is used and which controls the passage to the scale $a\asymp L$ of the
indicator; the random density and the moments of $g_P$ (Lemma~\ref{lem:gr-pd-density}); the
assembly (Lemma~\ref{lem:gr-pd-smooth} and the end of the proof) and the necessity of the threshold for $\theta$ (Lemma~\ref{lem:gr-pd-necessity}).

\begin{lemma}[The mass of $h$]\label{lem:gr-pd-mass}
\begin{enumerate}[label=(\alph*)]
\item $\sum_{\ell\le x}f(\ell)/\ell=z\log\log x+c_f+O((\log x)^{-c})$ for $x\ge3$, with a constant $c_f$,
and $\sum_\ell(f(\ell)-z)/\ell$ converges.
\item The product defining $C_h$ converges (in the order of the primes) to a limit in $(0,\infty)$.
\item $S_h(Y)=(C_h+o(1))\,Y(\log Y)^{\theta-1}$ as $Y\to\infty$. Hence $S_h(Y)\ll Y(1+\log Y)^{\theta-1}$ for all $Y\ge1$
and $S_h(Y)\gg Y(1+\log Y)^{\theta-1}$ for $Y\ge Y_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Partial summation gives
$\sum_{\ell\le x}f(\ell)/\ell=\frac{\Theta_f(x)}{x\log x}+\int_2^x\Theta_f(u)\frac{1+\log u}{u^2\log^2u}\dd u$.
Insert $\Theta_f=zu+\mathsf E$. The contribution of $zu$ is $z\int_2^x\big(\frac1{u\log u}+\frac1{u\log^2u}\big)\dd u+\frac z{\log x}=z\log\log x+\mathrm{const}$.
The $\mathsf E$-terms are $\frac{\mathsf E(x)}{x\log x}\ll(\log x)^{-1-c}$ and $\int_2^x\mathsf E(u)\frac{1+\log u}{u^2\log^2u}\dd u$, whose integrand is $\ll u^{-1}(\log u)^{-1-c}$; the integral converges
as $x\to\infty$, with tail $\ll(\log x)^{-c}$. Mertens' theorem~\cite{Mertens}
$\sum_{\ell\le x}1/\ell=\log\log x+M+O(1/\log x)$ gives the convergence of $\sum(f(\ell)-z)/\ell$.

(b) The factor at $\ell$ is $(1-\ell^{-1})^\theta\sum_\nu h(\ell^\nu)\ell^{-\nu}=1+(h(\ell)-\theta)/\ell+O(\ell^{-2})>0$, with an absolute implied constant
(depending on $f,q$). The sum of the logarithms converges by (a), since $h(\ell)-\theta=2^q(f(\ell)-z)$.

(c) We apply the main theorem of Wirsing's paper \cite{Wirsing} (the version with the density $\tau$ of $\sum g(\ell)\log\ell$; for an exposition see \cite[Chapter~III]{Tenenbaum}): \emph{if $g\ge0$ is multiplicative,
$\sum_{\ell\le x}g(\ell)\log\ell\sim\tau x$ for some $\tau>0$, and $g(\ell^\nu)\le\lambda_1\lambda_2^\nu$ with $\lambda_1>0$, $0\le\lambda_2<2$, then
$\sum_{n\le x}g(n)\sim\frac{e^{-\gamma\tau}}{\Gamma(\tau)}\frac x{\log x}\prod_{\ell\le x}\big(1+\sum_{\nu\ge1}g(\ell^\nu)\ell^{-\nu}\big)$}
($\gamma$ is Euler's constant). Take $g=h$ and $\tau=\theta$: $\sum_{\ell\le x}h(\ell)\log\ell=2^q\Theta_f(x)\sim\theta x$,
and $h(\ell^\nu)\le\|f\|_\infty(\nu+1)^q\le\lambda_1(3/2)^\nu$ for a suitable $\lambda_1$. By Mertens' product theorem, $\prod_{\ell\le x}(1-\ell^{-1})^{-\theta}\sim(e^\gamma\log x)^\theta$, and by (b)
$\prod_{\ell\le x}(1-\ell^{-1})^{\theta}\sum_\nu h(\ell^\nu)\ell^{-\nu}\to\Gamma(\theta)C_h$. Hence
$\prod_{\ell\le x}(1+\sum_{\nu\ge1}h(\ell^\nu)\ell^{-\nu})\sim(e^\gamma\log x)^\theta\Gamma(\theta)C_h$ and
$S_h(x)\sim C_hx(\log x)^{\theta-1}$. For bounded $Y$ the two estimates follow from $1\le S_h(Y)<\infty$ ($h(1)=1$).
\end{proof}

\begin{lemma}[The large prime factors of $n$ and the Poisson--Dirichlet law]\label{lem:gr-pd-limit}
Let $n\sim\PP_h$ and let $\Lambda(n)=(\Lambda_1\ge\Lambda_2\ge\dots)$ be the decreasing rearrangement of the numbers
$\log\ell/L$, $\ell$ a prime dividing $n$, followed by zeros. Then $\Lambda(n)\to\mathrm{PD}(\theta)$ in law in $\ell^1$ as $X\to\infty$.
Consequently, for every $X$ there is a probability space carrying $n\sim\PP_h$, a uniformly distributed divisor $d$ of $n$, a
sequence $P\sim\mathrm{PD}(\theta)$ and fair bits $\epsilon_1,\epsilon_2,\dots$ independent of $P$, such that, with
$Z_P=\sum_iP_i\epsilon_i$ and $\eta_X=\|\Lambda(n)-P\|_{\ell^1}$,
\[
   \big|\tfrac{\log d}{L}-Z_P\big|\le5\eta_X,\qquad\eta_X\le2,\qquad\eta_X\to0\ \text{in probability}\quad(X\to\infty).
\]
In particular, for every bounded $C^1$ function $K$ with $\|K'\|_\infty<\infty$, almost surely
$\sup_x|(\mu_n*K)(x)-(\mu_P*K)(x)|\le5\|K'\|_\infty\eta_X$ where
$(\mu_P*K)(x)=\E[K(x-Z_P)\mid P]$.
\end{lemma}

\begin{proof}
\emph{The hypothesis of Arratia--Kochman--Miller.} Let $A_X$ be the set of the numbers $\log\ell/L$, $\ell\mid n$ prime (each once). It
has sum at most $\log n/L\le1$. We verify \cite[Lemma~3]{AKM} with $(\alpha,\beta)=(0,1-\theta)$: for disjoint closed intervals $I_i=[a_i,b_i]\subset(0,1]$,
$i\le k$, with $\sum b_i<1$,
\begin{equation}\label{eq:gr-pd-akm}
 \liminf_{X\to\infty}\E_h\prod_{i\le k}|A_X\cap I_i|\ \ge\ \theta^k(1-\textstyle\sum_ib_i)^{\theta-1}\prod_{i\le k}\frac{b_i-a_i}{b_i}.
\end{equation}
The product counts the tuples of primes $(\ell_1,\dots,\ell_k)$ with $\log\ell_i/L\in I_i$, $\ell_i\mid n$; they are distinct since the intervals are disjoint.
For such a tuple, writing $n=\ell_1\cdots\ell_km$ with $(m,\ell_1\cdots\ell_k)=1$ and using multiplicativity,
$\sum_{n\le X,\ \ell_i\mid n\ \forall i}h(n)\ge\prod_ih(\ell_i)\,\big(S_h(Y)-\sum_i\sum_{m\le Y,\ \ell_i\mid m}h(m)\big)$, $Y=X/\prod\ell_i\ge X^{1-\sum b_i}\to\infty$.
Splitting $m=\ell_i^\nu m'$ and using Lemma~\ref{lem:gr-pd-mass}(c), $\sum_{m\le Y,\ \ell\mid m}h(m)\le\sum_{\nu\ge1}h(\ell^\nu)S_h(Y/\ell^\nu)\ll(Y/\ell)(1+\log Y)^{\theta-1}$, which is $\ll S_h(Y)X^{-a_i}$ because $\ell_i\ge X^{a_i}$. Hence, uniformly in the tuple and by Lemma~\ref{lem:gr-pd-mass}(c) again,
\[
 \E_h\prod_i|A_X\cap I_i|\ \ge\ (1-o(1))\sum_{\ell_1,\dots,\ell_k}\prod_i\frac{h(\ell_i)}{\ell_i}\ \Big(1-\sum_i\frac{\log\ell_i}{L}\Big)^{\theta-1}.
\]
By Lemma~\ref{lem:gr-pd-mass}(a), $\sum_{\log\ell\le uL}h(\ell)/\ell=\theta\log\log(e^{uL})+c'+o(1)$ uniformly for $u$ in compact subsets of $(0,1]$, so the measures $\sum_{\log\ell/L\in I_i}\frac{h(\ell)}\ell\delta_{\log\ell/L}$ converge weakly to $\theta\,\dd u/u$ on $I_i$. The function $(1-\sum u_i)^{\theta-1}$ is continuous on the box, so the right-hand side tends to $\theta^k\int_{\prod I_i}(1-\sum u_i)^{\theta-1}\prod\dd u_i/u_i$. Since $\theta>1$ the integrand is at least $(1-\sum b_i)^{\theta-1}\prod u_i^{-1}$, and $\int_{I_i}\dd u/u\ge(b_i-a_i)/b_i$: this is \eqref{eq:gr-pd-akm}.
Therefore the ranked sequence $\Lambda(n)$ converges in law to $\mathrm{PD}(\theta)$ in $\R^{\infty}$ (finite-dimensional convergence).

\emph{Convergence in $\ell^1$.} Since $\|\Lambda(n)\|_{\ell^1}\le1$, for every $m$ we have $\sum_{i>m}\Lambda_i\le1-\sum_{i\le m}\Lambda_i$. By the finite-dimensional convergence and the portmanteau theorem, for $\epsilon>0$, $\limsup_X\PP_h(\sum_{i>m}\Lambda_i>\epsilon)\le\PP(\sum_{i\le m}P_i\le1-\epsilon)$, which tends to $0$ as $m\to\infty$ because $\sum_iP_i=1$ almost surely. A standard truncation argument now gives convergence in law in the separable metric space $\ell^1$.

\emph{The coupling.} By Strassen's theorem \cite{Strassen} (see \cite[Theorem~11.6.2]{Dudley}) there is, for every $X$, a coupling of $\Lambda(n)$ and $P$ with
$\PP(\eta_X>\delta)\le\delta$ for every $\delta>\pi_X$, where $\pi_X\to0$ is the Prokhorov distance of the two laws in $\ell^1$ (with $\delta_X=2\pi_X+1/X\to0$ this gives $\PP(\eta_X>\delta_X)\le\delta_X$, so $\eta_X\to0$ in probability); sample $n$ from its conditional law given $\Lambda(n)$ (a finite set). Since $\|\Lambda(n)\|_1,\|P\|_1\le1$, $\eta_X\le2$.
A uniformly chosen divisor is $d=\prod_{\ell^{\nu}\Vert n}\ell^{b_\ell}$ with independent $b_\ell$ uniform in $\{0,\dots,\nu\}$. For the primes with $\nu=1$ let $b_\ell=\epsilon_i$ where $\Lambda_i=\log\ell/L$ is the rank of $\ell$; all remaining $b_\ell$ and bits $\epsilon_i$ are independent and fair (resp.\ uniform). Let $\mathcal R$ be the set of ranks of the primes with $\nu\ge2$ and put $E_n=\sum_{\ell^\nu\Vert n}(\nu-1)\log\ell/L=\log n/L-\|\Lambda(n)\|_1\le1-\|\Lambda(n)\|_1\le\eta_X$ (as $\|P\|_1=1$). Then
\[
 \frac{\log d}L-Z_P=\sum_{i\notin\mathcal R}\epsilon_i(\Lambda_i-P_i)+\sum_{\ell:\nu\ge2}\frac{b_\ell\log\ell}L-\sum_{i\in\mathcal R}\epsilon_iP_i,
\]
where the ranks $i$ beyond the number of distinct primes of $n$ are included in the first sum with $\Lambda_i=0$. The first term is at most $\eta_X$; the second is at most $\sum_{\nu\ge2}\nu\log\ell/L\le2E_n\le2\eta_X$; the third is at most $\sum_{i\in\mathcal R}(|P_i-\Lambda_i|+\Lambda_i)\le\eta_X+E_n\le2\eta_X$. This gives the bound $5\eta_X$. For $K$ as stated,
$|(\mu_n*K)(x)-(\mu_P*K)(x)|=|\E[K(x-\log d/L)-K(x-Z_P)\mid n,P]|\le\|K'\|_\infty5\eta_X$.
\end{proof}

\begin{lemma}[The Poisson list at scale $e^{-t}$]\label{lem:gr-pd-list}
Let $t_0\ge0$. There are $j_1\in\mathbb N$, $C\ge1$ and $c_0\in(0,1]$, depending on $f$ and $t_0$ only, with the following properties.
Let $X$ be large, $1\le a\le e^{t_0}L$, $t=\log(L/a)$ (so $-t_0\le t\le T$), $D=\log a=T-t$ and $N=\lfloor D\rfloor$.
Let $\mathcal P_t$ be the random multiset of the points $y=e^{-t}\log\ell$, $\ell$ an odd prime $\le X$, each with a multiplicity
$\mathsf N_\ell\sim\mathrm{Poi}(f(\ell)/\ell)$, the multiplicities independent. Split $\mathcal P_t=\mathcal P^{\rm ini}\cup\mathcal P^{\rm ret}\cup\mathcal P^{\rm fin}$
into the points with $y<e^{j_1}$, with $e^{j_1}\le y<e^{N}$ and with $y\ge\max(e^{N},e^{j_1})$ (three disjoint, independent lists; $\mathcal P^{\rm ret}$ is empty if $N\le j_1$). Then:
\begin{enumerate}[label=(\roman*)]
\item $\E|\mathcal P^{\rm ini}|\le z\,t_++C$ and $\E|\mathcal P^{\rm fin}|\le C$, where $t_+=\max(t,0)$.
\item The numbers $m_j$ of points of $\mathcal P^{\rm ret}$ in the bin $[e^j,e^{j+1})$ are independent Poisson variables of means $M_j$, with $M_j=0$ for $j<j_1$ and $j\ge N$, $\frac z2\le M_j\le z+C$ for $j_1\le j<N$, and $\sum_{j<s}M_j\le zs+C$ for every $s\ge0$.
\item Given the counts, the points of $\mathcal P^{\rm ret}$ are independent, each in its bin, and a point in bin $j$ satisfies $\sup_x\PP(y\in[x,x+1])\le Ce^{-j}$ and $|\E e^{\mathrm i\xi y}|\le Ce^{-c_0j}$ for $\frac12\le|\xi|\le2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $F(s)=\sum_{3\le\ell,\ \log\ell\le s}f(\ell)/\ell$. By Lemma~\ref{lem:gr-pd-mass}(a), $F(s)=z\log s+c'+r(s)$ with $|r(s)|\le Cs^{-c}$ for $s\ge s_0$, and $0\le F(s)\le z\log^+s+C$ for all $s$.
Moreover $\dd F(s)=\dd\Theta_f(e^s)/(se^s)=z\,\dd s/s+\dd\mathsf E(e^s)/(se^s)$, where $|\mathsf E(e^s)|\le C_fe^ss^{-c}$.

A point $y$ of $\mathcal P_t$ with $e^j\le y<e^{j+1}$ has $s=\log\ell=e^ty\in[e^{j+t},e^{j+t+1})$. Choose $j_0$ with $2Ce^{-cj_0}\le z/2$ and $e^{j_0}\ge s_0$ and put $j_1=j_0+\lceil t_0\rceil$, so $j+t\ge j_0$ for all $j\ge j_1$.
Poisson splitting gives the independence of the three lists and of the counts $m_j$, with means $M_j=F(e^{j+t+1})-F(e^{j+t})=z+r(e^{j+t+1})-r(e^{j+t})\in[\frac z2,z+C]$ for $j_1\le j<N$ (these bins consist of odd primes $\ell\le X$, since $e^{N+t}\le L$), and given the counts the points are independent with the normalised conditional distribution in the bin. Also $\sum_{j<s}M_j=F(e^{s+t})-F(e^{j_1+t})\le zs+C$.
For (i): $\E|\mathcal P^{\rm ini}|=F(e^{j_1+t})\le z(j_1+t_+)+C$ and $\E|\mathcal P^{\rm fin}|\le F(L)-F(e^{N+t})\le z(D-N)+C\le z+C$.

(iii) Fix a bin $j\ge j_1$, so $s_1=e^{j+t}\ge e^{j_0}$ and the bin is $s\in[s_1,es_1)$. We integrate against $\dd F=z\,\dd s/s+\dd\mathsf E(e^s)/(se^s)$. For a function $\phi$ on a subinterval $[s',s'']$ of the bin, integration by parts in the second part gives the bound
$2\|\phi\|_\infty C_fs_1^{-1-c}+C_f\int_{s'}^{s''}(|\phi'|+2|\phi|)s^{-1-c}\dd s$,
because $|\mathsf E(e^s)|\le C_fe^ss^{-c}$ and $|\frac{\dd}{\dd s}(\phi(s)/(se^s))|\le e^{-s}(|\phi'|+2|\phi|)/s$ (for $\phi=\1_J$, $J$ an interval, the integration by parts is done on $J$ with $\phi=1$ and the term with $\phi'$ absent).
\emph{Unit mass.} Let $J$ be an interval of $s$-length $e^t$ (a unit interval in $y$). The main part is at most $ze^t/s_1=ze^{-j}$, and the error is $\ll(1+e^t)s_1^{-1-c}\ll e^{-(1+c)(j+t)}+e^{-(1+c)j-ct}\ll e^{-j}$, uniformly for $t\ge-t_0$. Dividing by $M_j\ge z/2$ gives the first bound of (iii).
\emph{Fourier decay.} Take $\phi(s)=e^{\mathrm i\kappa s}$, $\kappa=\xi e^{-t}$, on the whole bin. The main part is $z\int_{e^j}^{e^{j+1}}e^{\mathrm i\xi y}\dd y/y$, of modulus $\le8ze^{-j}$ by one integration by parts ($|\xi|\ge\frac12$). The error is $\ll(1+|\kappa|)s_1^{-c}\ll(1+2e^{t_0})e^{-c(j+t)}\ll e^{-cj}$ (for $t\ge0$ because $e^{-c(j+t)}\le e^{-cj}$, and for $-t_0\le t<0$ because $e^{-c(j+t)}\le e^{ct_0}e^{-cj}$). Hence $|\E e^{\mathrm i\xi y}|\le Ce^{-c_0j}$ with $c_0=c$.
\end{proof}

\begin{lemma}[A coarse moment bound for all orders]\label{lem:gr-pd-coarse}
Let $N\ge1$ and let $m_0,\dots,m_{N-1}\ge0$ be integers, $n_j=\sum_{i<j}m_i$, $n=n_N$. Let $y_1,\dots,y_n$ be independent, the $i$-th lying in the bin $j(i)$ with $j(i)$ nondecreasing, $\#\{i:j(i)=j\}=m_j$, and $\sup_x\PP(y_i\in[x,x+1])\le Ce^{-j(i)}$.
Put $B=\max_{0\le j<N}(\lambda n_{j+1}-j)_+$, $U=1+N+n$ and, for a Schwartz function $\Phi$ with $|\Phi(x)|\le A(1+|x|)^{-2}$, $W=\sup_x|\sum_{S\subseteq\{1,\dots,n\}}\Phi(x-y_S)|$. Then for every $v\ge1$ and $\epsilon>0$,
\[
   \E_0W^v\ \le\ C_{v,\epsilon}\,e^{vB+\epsilon U},
\]
where $\E_0$ is the expectation given the counts and $C_{v,\epsilon}$ depends only on $v,\epsilon,C$ and $A$.
\end{lemma}

\begin{proof}
Let $\kappa(x)=\big(\frac{\sin x}{x}\big)^2+\big(\frac{\cos x}{x-\pi/2}\big)^2>0$. Its Fourier transform is supported in $[-2,2]$, and since $\frac{p}{u^2}+\frac{r}{w^2}\ge\frac{p+r}{\max(u^2,w^2)}$ we have $\kappa(x)\ge(2+|x|)^{-2}$. Hence $|\Phi|\le4A\kappa$. Let $G_l(x)=\sum_{S\subseteq\{1,\dots,l\}}\kappa(x-y_S)\ge0$, $M_k(l)=\int G_l^k$; then $W\le4A\sup G_n$ and $G_{l+1}(x)=G_l(x)+G_l(x-y_{l+1})$. Fix a Schwartz function $K$ with $\widehat K=1$ on $[-2,2]$. Since $\widehat{G_l}$ is supported in $[-2,2]$, $G_l=G_l*K$ and H\"older's inequality for the measure $|K(x-w)|\dd w$ gives, for every integer $i\ge1$,
\begin{equation}\label{eq:gr-pd-kernel}
 \sup_xG_l(x)^i\le c_iM_i(l),\qquad\sum_{b\in\Z}\sup_{[b,b+1]}G_l^{\,i}\le c_iM_i(l).
\end{equation}
Now $M_1(l)=2^l\|\kappa\|_1$ exactly. Let $k\ge2$, condition on the first $l$ points and let $y=y_{l+1}$ lie in the bin $j$, so that $l+1\le n_{j+1}$ and $2^le^{-j}\le e^{\lambda n_{j+1}-j}\le e^{B}$. Expand $\int(G_l(x)+G_l(x-y))^k\dd x$ by the binomial theorem: the two pure terms equal $M_k(l)$ each, and a mixed term with $1\le i\le k-1$ is $\int A_i(x)B_i(x-y)\dd x$ with $A_i=G_l^{k-i}$, $B_i=G_l^{i}$. Since $\sup_w\PP(y\in[w,w+1])\le Ce^{-j}$, and each interval $[x-b-1,x-b]$ meets at most three of the intervals $[c,c+1]$ while each $[c,c+1]$ meets at most three of them,
\begin{multline*}
 \E_y\int A_i(x)B_i(x-y)\dd x\le Ce^{-j}\int A_i(x)\sum_{b}\sup_{[x-b-1,x-b]}B_i\dd x\\
 \le3Ce^{-j}\|A_i\|_1\sum_{c\in\Z}\sup_{[c,c+1]}B_i\le C'e^{-j}M_{k-i}(l)M_i(l)
\end{multline*}
by \eqref{eq:gr-pd-kernel}. The function $r\mapsto\log M_r(l)$ is convex, so $M_iM_{k-i}\le M_1M_{k-1}$ for $1\le i\le k-1$, and $e^{-j}M_1(l)\le\|\kappa\|_1e^{B}$. Hence, taking the expectation over the first $l$ points (given the counts; $B$ is determined by the counts) and putting $b_k(l)=2^{-l}\E_0M_k(l)$,
\[
  b_k(l+1)\le b_k(l)+C_ke^{B}b_{k-1}(l),\qquad b_1(l)=\|\kappa\|_1 .
\]
Induction on $k$ gives $b_k(l)\le C_k(1+le^B)^{k-1}$ for $l\le n$. By \eqref{eq:gr-pd-kernel} and Jensen's inequality ($v\le k$), $\E_0W^v\le(\E_0W^k)^{v/k}\le C(2^n(1+ne^B)^{k-1})^{v/k}\le C\,2^{nv/k}(1+n)^ve^{vB}$, using $1+ne^B\le(1+n)e^B$. Choose $k\ge v$ with $v\log2/k\le\epsilon/2$; since $(1+n)^v\le C_\epsilon e^{\epsilon n/2}$ and $n\le U$ we get the claim.
\end{proof}

\begin{lemma}[Uniform decay on annuli]\label{lem:gr-pd-band}
Let $t_0\ge0$ and let $\mathfrak S$ be a bounded family of annular Schwartz functions, that is with $|\Phi(x)|\le A_m(1+|x|)^{-m}$ for all $m$ and $\widehat\Phi$ supported in $\{\frac12\le|\xi|\le2\}$. There are $\delta_0>0$ (depending only on $q$ and $z$) and $C$ (depending on $f,q,t_0,\mathfrak S$) such that for all large $X$, all $1\le a\le e^{t_0}L$ and all $\Phi\in\mathfrak S$,
\[
    \E_h\|\mu_n*\Phi_a\|_\infty^q\ \le\ C\,a^{-\delta_0}.
\]
\end{lemma}

\begin{proof}
Let $t=\log(L/a)$, $D=\log a=T-t$ and $U_t(n)=\sup_v|\sum_{d\mid n}\Phi(v-e^{-t}\log d)|$. Since $a\log d/L=e^{-t}\log d$ we have $\|\mu_n*\Phi_a\|_\infty=aU_t(n)/\tau(n)$, and $h(n)\tau(n)^{-q}=f(n)$, so
\begin{equation}\label{eq:gr-pd-bandid}
 \E_h\|\mu_n*\Phi_a\|_\infty^q=\frac{a^q}{S_h(X)}\sum_{n\le X}f(n)U_t(n)^q.
\end{equation}

\emph{Step 1: marking.} Let $\mathcal P_t$ be the Poisson list of Lemma~\ref{lem:gr-pd-list} and $W_t=\sup_v|\sum_{S\subseteq\mathcal P_t}\Phi(v-y_S)|$. We claim
\begin{equation}\label{eq:gr-pd-mark}
   \sum_{n\le X}f(n)U_t(n)^q\ \le\ C\,XL^{z-1}\,\E W_t^q+C\,X^{1/2+\epsilon}.
\end{equation}
Since $U_t(n)\le\|\Phi\|_\infty\tau(n)$ and $f(n)\ll_\epsilon n^\epsilon$, the integers $n\le\sqrt X$ contribute $\ll X^{1/2+2\epsilon}$. For $n>\sqrt X$ we have $\frac2L\log n\ge1$ and $\log n=\sum_{\ell^\nu\Vert n}\nu\log\ell$. If $n=\ell^\nu m$ with $\ell\nmid m$, then $\sum_{d\mid n}\Phi(v-e^{-t}\log d)=\sum_{i=0}^{\nu}F_m(v-ie^{-t}\log\ell)$ with $F_m$ the corresponding sum for $m$, so $U_t(n)\le(\nu+1)U_t(m)$, and $f(n)=f(\ell^\nu)f(m)$. Interchanging the sums over $m$ and over $\ell^\nu\le X/m$ and enlarging the range (all terms are $\ge0$),
\[
 \sum_{\sqrt X<n\le X}f(n)U_t(n)^q\le\frac2L\sum_{m\le X}f(m)U_t(m)^q\,\Psi(X/m),\qquad\Psi(Y)=\sum_{\ell^\nu\le Y}\nu(\nu+1)^qf(\ell^\nu)\log\ell.
\]
Here $\Psi(Y)\le2^q\Theta_f(Y)+C\sum_{\nu\ge2}\nu(\nu+1)^qY^{1/\nu}\le CY$ (using $\sum_{\ell\le y}\log\ell\le2y$). Write $m=ak$ with $a=2^\alpha s$, $s$ odd with all exponents $\ge2$, and $k$ odd and squarefree (so $(a,k)=1$): then $f(m)=f(a)f(k)$ and, as above, $U_t(m)\le\tau(a)U_t(k)$. Since $\sum_af(a)\tau(a)^q/a\le C\sum_\alpha(\alpha+1)^q2^{-\alpha}\prod_{\ell\ \rm odd}(1+C\sum_{\nu\ge2}(\nu+1)^q\ell^{-\nu})<\infty$,
\[
  \sum_{m\le X}\frac{f(m)U_t(m)^q}{m}\le C\sum_{k\le X,\ k\ \rm odd\ squarefree}\frac{f(k)U_t(k)^q}{k}.
\]
The list $\mathcal P_t$ consists of exactly the odd primes of $k$, each with multiplicity one, with probability $e^{-\sum_{3\le\ell\le X}f(\ell)/\ell}f(k)/k$, and then $W_t=U_t(k)$ (the subsets of the list correspond to the divisors of $k$). These events are disjoint, so the last sum is at most $e^{\sum_{3\le\ell\le X}f(\ell)/\ell}\,\E W_t^q\le CL^{z}\E W_t^q$ by Lemma~\ref{lem:gr-pd-mass}(a). Collecting gives \eqref{eq:gr-pd-mark}.

\emph{Step 2: removing the omitted points.} Every subset of $\mathcal P_t$ is a union of a subset of the omitted points $\mathcal P^{\rm ini}\cup\mathcal P^{\rm fin}$ and a subset of $\mathcal P^{\rm ret}$, so $W_t\le2^{M}W_{\rm ret}$ with $M=|\mathcal P^{\rm ini}|+|\mathcal P^{\rm fin}|$ and $W_{\rm ret}$ the supremum for $\mathcal P^{\rm ret}$ alone. The three lists are independent and $M$ is Poisson, so by Lemma~\ref{lem:gr-pd-list}(i)
$\E W_t^q\le\E2^{qM}\,\E W_{\rm ret}^q\le Ce^{z(2^q-1)t_+}\E W_{\rm ret}^q$.

\emph{Step 3: the retained list.} If $N\le j_1$ the retained list is empty and $W_{\rm ret}=\|\Phi\|_\infty\le C$. Otherwise, by Lemma~\ref{lem:gr-pd-list}(ii),(iii) the list $\mathcal P^{\rm ret}$ is a list of the kind in Lemma~\ref{lem:gr-pd-coarse} (with $N=\lfloor D\rfloor$ bins, the first $j_1$ of them empty) which in addition has Fourier decay $|\E e^{\mathrm i\xi y}|\le Ce^{-c_0j}$ in bin $j$. We use two conditional bounds. First, Lemma~\ref{lem:tr-moment-cond} (conditional on the counts; it uses only the ordering, the density bound and the decay at $s=0$) gives, for each $\epsilon'>0$,
$\E_0W_{\rm ret}^{3/2}\le C_{\epsilon'}H^{3/4}e^{3B/4}e^{\epsilon'U}$ with $H=\exp(C\sum_jm_je^{-c_0j})$. Second, Lemma~\ref{lem:gr-pd-coarse} applied with $\Phi\in\mathfrak S$ gives $\E_0W_{\rm ret}^v\le C_{v,\epsilon}e^{vB+\epsilon U}$ for every $v\ge1$. Interpolate: if $q\le\frac32$, Jensen's inequality gives $\E_0W_{\rm ret}^q\le(\E_0W_{\rm ret}^{3/2})^{2q/3}$; if $q>\frac32$, the Cauchy--Schwarz inequality gives $\E_0W_{\rm ret}^q\le(\E_0W_{\rm ret}^{3/2})^{1/2}(\E_0W_{\rm ret}^{2q-3/2})^{1/2}$. In both cases
\[
  \E_0W_{\rm ret}^q\le C_\epsilon H^{s}e^{rB+\epsilon U},\qquad(s,r)=(\tfrac q2,\tfrac q2)\ \text{or}\ (\tfrac38,q-\tfrac38),\qquad r<q .
\]
We integrate over the counts by H\"older's inequality with exponents $(p_1,p_2,p_3)$, $p_2=1+\eta$, $p_1=p_3=2p_2/(p_2-1)$, where $\eta>0$ is so small that $rp_2<q$; put $\gamma_1=1-rp_2/q>0$.
By Lemma~\ref{lem:gr-pd-list}(ii) the counts are independent Poisson with means $\le z+C$: hence $\E H^\sigma=\prod_j\exp\{M_j(e^{\sigma Ce^{-c_0j}}-1)\}\le C_\sigma$; $\E e^{\sigma U}\le C\exp(3(1+z)\sigma N)$ for $0<\sigma\le1$ (as $\E e^{\sigma n}=\exp((e^\sigma-1)\sum M_j)$); and, since $\E2^{bn_{j+1}}=\exp((2^b-1)\sum_{i\le j}M_i)\le\exp((2^b-1)(z(j+1)+C))$,
\[
 \E e^{bB}\le1+\sum_{j<N}\E e^{b(\lambda n_{j+1}-j)}\le C_b(1+N)e^{\max(d(b),0)N},\qquad d(b)=z(2^b-1)-b .
\]
The function $d$ is convex with $d(0)=0$ and $d(q)>0$, so $d(b)\le(b/q)d(q)$ for $0\le b\le q$; with $b=rp_2$, $\max(d(b),0)\le(1-\gamma_1)d(q)$. Therefore, taking $\epsilon$ small,
\[
 \E W_{\rm ret}^q\le C(1+N)\exp\big(((1-\gamma_1)d(q)+C\epsilon)N\big)\le C'\exp\big((d(q)-\delta_0)N\big),\qquad\delta_0=\tfrac12\gamma_1d(q).
\]

\emph{Step 4: the exponents.} Since $d(q)-\delta_0>0$ and $N\le D$, Steps 2--3 give $\E W_t^q\le Ce^{z(2^q-1)t_+}e^{(d(q)-\delta_0)D}$. By Lemma~\ref{lem:gr-pd-mass}(c), $XL^{z-1}/S_h(X)\le CL^{z-\theta}=Ce^{-z(2^q-1)T}$. By \eqref{eq:gr-pd-bandid}, \eqref{eq:gr-pd-mark} and $T=D+t$, $q+d(q)=z(2^q-1)$,
\begin{multline*}
\E_h\|\mu_n*\Phi_a\|_\infty^q\le C\exp\big\{qD-z(2^q-1)(D+t)+z(2^q-1)t_++(d(q)-\delta_0)D\big\}+C\frac{a^qX^{1/2+\epsilon}}{S_h(X)}\\
=Ce^{z(2^q-1)t_-}a^{-\delta_0}+C\frac{a^qX^{1/2+\epsilon}}{S_h(X)},
\end{multline*}
where $t_-=\max(-t,0)\le t_0$. As $a\le e^{t_0}L$ and $S_h(X)\gg XL^{\theta-1}$, the last term is $\le a^{-\delta_0}$ for large $X$. The constants depend only on $t_0$, $f$, $q$ and $\mathfrak S$, and $\delta_0$ only on $q,z$ (and the auxiliary $\eta$).
\end{proof}

\begin{lemma}[The random density]\label{lem:gr-pd-density}
Let $P\sim\mathrm{PD}(\theta)$, let $\chi$ and $\psi(\xi)=\chi(\xi)-\chi(e\xi)$ be the functions fixed before \eqref{eq:gr-cutoff-def}, let $k_0$ be the Schwartz function with $\widehat{k_0}=\chi$ and $\Phi^{(j)}$ the Schwartz function with $\widehat{\Phi^{(j)}}(\xi)=\psi(e^{-j}\xi)$, $j\ge1$; thus $\Phi^{(j)}=(\Phi^{(0)})_{e^j}$ with $\widehat{\Phi^{(0)}}=\psi$ supported in $\{\frac12\le|\xi|\le2\}$. Let $\delta_0$ be as in Lemma~\ref{lem:gr-pd-band} and $\delta_*=\delta_0\min(1,1/q)$.
\begin{enumerate}[label=(\alph*)]
\item For every bounded family $\mathfrak S$ of annular Schwartz functions there is $C$ with $\|\mu_P*\Phi_a\|_{(q)}\le Ca^{-\delta_*}$ for all $a\ge1$ and $\Phi\in\mathfrak S$.
\item Almost surely $\sum_{j\ge1}\|\mu_P*\Phi^{(j)}\|_\infty<\infty$; hence the continuous functions $G_J=\mu_P*(k_0)_{e^J}=\mu_P*k_0+\sum_{j=1}^J\mu_P*\Phi^{(j)}$ converge uniformly to a continuous function $g_P$ with $\E\|g_P\|_\infty^q<\infty$, and $\mu_P$ has the density $g_P$ almost surely.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix $a\ge1$ and $\Phi\in\mathfrak S$. For $X\ge e^{a}$, Lemma~\ref{lem:gr-pd-band} with $t_0=0$ gives $\|\mu_n*\Phi_a\|_{(q)}\le C a^{-\delta_*}$ (here $\|\cdot\|_{(q)}$ is taken in the law $\PP_h$). By Lemma~\ref{lem:gr-pd-limit} (applied with $K=\Phi_a$), $\|\mu_n*\Phi_a-\mu_P*\Phi_a\|_\infty\le5\|(\Phi_a)'\|_\infty\eta_X$ with $\eta_X\le2$ and $\eta_X\to0$ in probability, so $\|\mu_n*\Phi_a-\mu_P*\Phi_a\|_{(q)}\to0$. By the triangle inequality $\|\mu_P*\Phi_a\|_{(q)}\le Ca^{-\delta_*}$, since the law of $\mu_P$ does not depend on $X$.

(b) By (a) applied to $\Phi^{(0)}$ and $a=e^j$, $\|\mu_P*\Phi^{(j)}\|_{(q)}\le Ce^{-\delta_*j}$, so $\|\sum_j\|\mu_P*\Phi^{(j)}\|_\infty\|_{(q)}\le\sum_jCe^{-\delta_*j}<\infty$ (triangle inequality and monotone convergence). Hence the sum is finite almost surely, the series converges uniformly, and $\|g_P\|_\infty\le\|k_0\|_\infty+\sum_j\|\mu_P*\Phi^{(j)}\|_\infty$ has a finite $q$-th moment. The identity $G_J=\mu_P*k_0+\sum_{j\le J}\mu_P*\Phi^{(j)}$ is the telescoping sum $\chi(\xi)+\sum_{j=1}^J\psi(e^{-j}\xi)=\chi(e^{-J}\xi)$. For $\varphi\in C_c(\R)$, $\int\varphi\,G_J=\int(\varphi*\widetilde{k_0}_{e^J})\dd\mu_P\to\int\varphi\dd\mu_P$ (where $\widetilde k(x)=k(-x)$), because $\int k_0=\chi(0)=1$ and $\varphi$ is uniformly continuous; and $\int\varphi G_J\to\int\varphi g_P$ by uniform convergence. Thus $\int\varphi\dd\mu_P=\int\varphi g_P\dd x$ for all $\varphi$, that is, $\mu_P$ has the density $g_P$.
\end{proof}

\begin{lemma}[Convergence at the scale $1/L$]\label{lem:gr-pd-smooth}
Let $K$ be a Schwartz function whose Fourier transform is smooth and supported in $[-R,R]$ with $R\ge1$. In the coupling of Lemma~\ref{lem:gr-pd-limit},
\[
   \Big\|\mu_n*K_L-\widehat K(0)\,g_P\Big\|_{(q)}\longrightarrow0\qquad(X\to\infty).
\]
\end{lemma}

\begin{proof}
For every $\xi$ one has $1=\chi(\xi)+\sum_{j\ge1}\psi(e^{-j}\xi)$ (a finite sum), and $\psi(\eta)=0$ unless $0.55\le|\eta|\le2$. Hence
$\widehat K(\xi/L)=\widehat K(\xi/L)\chi(\xi)+\sum_{1\le j\le J_L}\widehat K(\xi/L)\psi(e^{-j}\xi)$ with $e^{J_L}\le2RL$. Let $\Psi_0^L$ and $\Psi_j^L$ be the Schwartz functions with these Fourier transforms. Then $\Psi_j^L=(\Phi^{[j,L]})_{e^j}$, where $\widehat{\Phi^{[j,L]}}(\eta)=\psi(\eta)\widehat K(e^j\eta/L)$; since $e^j/L\le2R$, all $\Phi^{[j,L]}$ lie in the bounded family $\mathfrak S=\{\Phi:\widehat\Phi(\eta)=\psi(\eta)\widehat K(\rho\eta),\ 0<\rho\le2R\}$ of annular Schwartz functions. Moreover, for fixed $j$, as $L\to\infty$ we have $\widehat K(e^j\eta/L)\to\widehat K(0)$ in $C^\infty$ on the support of $\psi$, so $\Psi_j^L\to\widehat K(0)\Phi^{(j)}$ in the Schwartz topology (in particular in the supremum norm, together with the first derivative), and likewise $\Psi_0^L\to\widehat K(0)k_0$.

Let $\gamma>0$. By Lemma~\ref{lem:gr-pd-band} (with $t_0=\log(2R)$, the family $\mathfrak S$ and $a=e^j\le2RL$) and Lemma~\ref{lem:gr-pd-density}(a) there is $C$ such that $\|\mu_n*\Psi_j^L\|_{(q)}\le Ce^{-\delta_*j}$ and $\|\mu_P*\Phi^{(j)}\|_{(q)}\le Ce^{-\delta_*j}$ for all $j$ and large $X$. Choose $J$ with $C\sum_{j>J}e^{-\delta_*j}<\gamma$; then $\sum_{J<j\le J_L}\|\mu_n*\Psi_j^L\|_{(q)}<\gamma$ and $|\widehat K(0)|\sum_{j>J}\|\mu_P*\Phi^{(j)}\|_{(q)}<|\widehat K(0)|\gamma$ uniformly in large $X$. For the finitely many remaining terms ($0\le j\le J$),
$\|\mu_n*\Psi_j^L-\widehat K(0)\mu_P*\Phi^{(j)}\|_\infty\le5\|(\Psi_j^L)'\|_\infty\eta_X+\|\Psi_j^L-\widehat K(0)\Phi^{(j)}\|_\infty\to0$ in probability, and bounded; the same holds for $j=0$ (with $k_0$). Since $\widehat K(0)g_P=\widehat K(0)(\mu_P*k_0+\sum_{j\ge1}\mu_P*\Phi^{(j)})$ by Lemma~\ref{lem:gr-pd-density}(b), the triangle inequality for $\|\cdot\|_{(q)}$ gives $\limsup_X\|\mu_n*K_L-\widehat K(0)g_P\|_{(q)}\le(1+|\widehat K(0)|)\gamma$. Let $\gamma\to0$.
\end{proof}

\begin{lemma}[Necessity of the threshold]\label{lem:gr-pd-necessity}
Let $\theta>1/\log2$, let $P\sim\mathrm{PD}(\theta)$ have the continuous density $g_P$ and let $q>0$. If $\E\|g_P\|_\infty^q<\infty$, then $\theta>q/(1-2^{-q})$.
\end{lemma}

\begin{proof}
Let $V_1,V_2,\dots$ be independent with density $\theta v^{\theta-1}$ on $(0,1)$ and $G_i=(1-V_i)\prod_{j<i}V_j$; $P$ is the decreasing rearrangement of $G$. Since the bits are independent and identically distributed, $\mu_P$ is also the law of $\sum_iG_i\epsilon_i$ given $G$. Put $G'=(G_{i+1}/V_1)_{i\ge1}$; it has the law of $G$ and is independent of $V_1$, and $\sum_iG_i\epsilon_i=(1-V_1)\epsilon_1+V_1Z'$, with $Z'=\sum_iG'_i\epsilon_{i+1}$. Hence, if $g'$ is the continuous density of the measure $\mu_{G'}$ (the same function of $G'$ as $g_P$ is of $P$),
\[
   g_P(x)=\frac{g'(x/V_1)+g'\big((x-1+V_1)/V_1\big)}{2V_1}.
\]
In particular $\|g_P\|_\infty\ge\|g'\|_\infty/(2V_1)$. If $x^*$ is a point where $g'(x^*)=\|g'\|_\infty>0$, then $g_P(V_1x^*)=\big(\|g'\|_\infty+g'(x^*-(1-V_1)/V_1)\big)/(2V_1)>\|g'\|_\infty/(2V_1)$ as soon as $V_1$ is close enough to $1$ (continuity of $g'$ and $g'(x^*)>0$), which has positive probability. Therefore, with $m=\E\|g_P\|_\infty^q$ and independence of $V_1$ and $g'$,
$m>2^{-q}\,\E V_1^{-q}\;\E\|g'\|_\infty^q=2^{-q}\,\E V_1^{-q}\,m$, where $m\in(0,\infty)$ by assumption. This forces $\E V_1^{-q}<\infty$, that is $q<\theta$, with $\E V_1^{-q}=\theta/(\theta-q)$, and $2^{-q}\theta<\theta-q$, that is $\theta>q/(1-2^{-q})$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gr-pd}]
\emph{(a).} Let $I=\1_{[-1,0)}$. A divisor $d$ of $n$ lies in a window $\{u<\log d\le u+1\}$ exactly when $-1\le Lx-\log d<0$ with $x=u/L$, so
\[
  \frac{L\Delta(n)}{\tau(n)}=\sup_x(\mu_n*I_L)(x),\qquad I_L(x)=L\,\1_{[-1,0)}(Lx).
\]
Fix $\epsilon\in(0,\frac1{10})$ and choose real Schwartz functions $K_\pm$ with Fourier transforms in $C_c^\infty$ such that $K_-\le I\le K_+$, $K_+\ge0$, and $1-5\epsilon\le\int K_-\le\int K_+\le1+5\epsilon$. They are obtained from compactly supported smooth functions $B_0$ by a smooth truncation of the Fourier transform, $\widehat B=\widehat{B_0}\,\chi(\cdot/\varrho)$, that is $B=B_0*(\varrho k_0(\varrho\,\cdot))$ with $k_0=\check\chi$ (real, Schwartz, $\int k_0=\chi(0)=1$), $\varrho\to\infty$. Then $B$ is a real Schwartz function with compactly supported $\widehat B$, and, since $B_0\in C_c^\infty$,
\[
  \|B-B_0\|_\infty\to0,\qquad\|(1+|x|)(B-B_0)\|_2\to0\qquad(\varrho\to\infty):
\]
the first is the uniform convergence of an approximate identity; for the second write $x\,(B_0*k_\varrho)=(xB_0)*k_\varrho+B_0*(xk_\varrho)$ with $k_\varrho=\varrho k_0(\varrho\,\cdot)$, where $(xB_0)*k_\varrho\to xB_0$ in $L^2$ and $\|B_0*(xk_\varrho)\|_2\le\|B_0\|_2\varrho^{-1}\|xk_0\|_1\to0$. Products such as $x^kB^2$ have compactly supported Fourier transforms (smooth, since $\widehat B$ is). In each case $B_0$ is chosen first (it depends on $\epsilon$ and a small $\epsilon'<\epsilon/10$), and then $\varrho$ so large that $\|B-B_0\|_\infty<\epsilon'$ and $\|(1+|x|)(B-B_0)\|_2<\epsilon''$, where $\epsilon''\le\epsilon'$ is so small that $\epsilon''\big(2\|(1+|x|)B_0\|_2+1\big)\le\epsilon$.

For $K_+$ take $K_+=B^2$, where $B_0$ is smooth, $0\le B_0\le1+\epsilon$ everywhere, $B_0=1+\epsilon$ on $[-1,0]$ and $B_0$ is supported in $[-1-\epsilon',\epsilon']$. Then $B\ge B_0-\epsilon'\ge1$ on $[-1,0]$, so $K_+\ge I$, and $K_+\ge0$. Since $\|B_0\|_2^2\le(1+\epsilon)^2(1+2\epsilon')$,
$\int K_+=\|B\|_2^2\le\big((1+\epsilon)\sqrt{1+2\epsilon'}+\epsilon''\big)^2\le1+5\epsilon$.
For $K_-$ take $K_-(x)=(-x)(1+x)B(x)^2$, where $B_0(x)=(1-\epsilon)\varrho_0(x)/\sqrt{(-x)(1+x)}$ with $\varrho_0\in C_c^\infty((-1,0);[0,1])$ equal to $1$ on $[-1+\epsilon',-\epsilon']$. Then $K_-\le0$ outside $(-1,0)$ because $B$ is real and $(-x)(1+x)\le0$ there; on $(-1,0)$, $\sqrt{(-x)(1+x)}\,|B|\le(1-\epsilon)+\epsilon'/2<1$ (as $\sqrt{(-x)(1+x)}\le\frac12$), so $K_-\le I$. For the integral, $|x(1+x)|\le(1+|x|)^2$ and the Cauchy--Schwarz inequality give
\[
 \int|x(1+x)|\,|B^2-B_0^2|\le\|(1+|x|)(B-B_0)\|_2\,\|(1+|x|)(B+B_0)\|_2\le\epsilon''\big(2\|(1+|x|)B_0\|_2+1\big)\le\epsilon,
\]
so $\int K_-\ge(1-\epsilon)^2\int\varrho_0^2-\epsilon\ge(1-\epsilon)^2(1-2\epsilon')-\epsilon\ge1-5\epsilon$. Finally $\int K_-\le\int I=1\le\int K_+$ because $K_-\le I\le K_+$.

Since $\mu_n\ge0$, $\mu_n*(K_-)_L\le\mu_n*I_L\le\mu_n*(K_+)_L$. By Lemma~\ref{lem:gr-pd-smooth}, $\|\mu_n*(K_\pm)_L-\widehat{K_\pm}(0)\,g_P\|_{(q)}\to0$. Because $\sup$ is $1$-Lipschitz for $\|\cdot\|_\infty$ and $\mu_n*(K_+)_L\ge0$, and because $\int K_\pm=\widehat{K_\pm}(0)$, this gives
$\limsup_X\|L\Delta/\tau\|_{(q)}\le(1+5\epsilon)\|\,\|g_P\|_\infty\|_{(q)}$; and since $L\Delta/\tau\ge\sup(\mu_n*(K_-)_L)\ge\widehat{K_-}(0)\|g_P\|_\infty-\|\mu_n*(K_-)_L-\widehat{K_-}(0)\,g_P\|_\infty$ and $L\Delta/\tau\ge0$,
$\liminf_X\|L\Delta/\tau\|_{(q)}\ge(1-5\epsilon)\|\,\|g_P\|_\infty\|_{(q)}$. As $\epsilon$ was arbitrary, $\E_h(L\Delta/\tau)^q\to\E\|g_P\|_\infty^q<\infty$ (Lemma~\ref{lem:gr-pd-density}(b)). Finally $h(n)\tau(n)^{-q}=f(n)$, so by Lemma~\ref{lem:gr-pd-mass}(c)
\[
  \sum_{n\le X}f(n)\Delta(n)^q=S_h(X)L^{-q}\E_h\Big(\frac{L\Delta}\tau\Big)^q\sim C_h\E\|g_P\|_\infty^q\,XL^{\theta-1-q}.
\]

\emph{(b).} If $\theta>1/\log2$, then $\theta>q_0/(1-2^{-q_0})$ for small $q_0>0$, because $q/(1-2^{-q})\to1/\log2$ as $q\downarrow0$. Put $z_0=\theta2^{-q_0}$ and $f_0=z_0^{\omega}$; $f_0\in\mathcal M_{z_0}$ by the prime number theorem and $d(q_0)=\theta(1-2^{-q_0})-q_0>0$. Lemma~\ref{lem:gr-pd-density}(b) applies, and shows that $\mu_P$ has a continuous density $g_P$ almost surely (the function $g_P=\lim_J\mu_P*(k_0)_{e^J}$ depends on $P$ only). If $\theta>q/(1-2^{-q})$, apply it again with $z=\theta2^{-q}$, $f=z^\omega$, $d(q)>0$: $\E\|g_P\|_\infty^q<\infty$. The converse is Lemma~\ref{lem:gr-pd-necessity}.
\end{proof}

\subsection{Allowing weak test violations}
\label{sec:gr-eps}

The counting argument of \pI{Lemma~2.5} produces, from the probability
of a separated event, an entropy flag whose surpluses are not nonnegative but only
at least $-\epsilon$, where $\epsilon$ is the sum of the linear error terms of that proof. For fixed $k$ the errors
tend to zero along a sequence of parameters and a compactness argument removes them.
When $k$ grows with $T$ there is no limit to pass to, and the errors must be
tracked. This subsection shows that they enter the price inequality of
\pI{Section~3.3} additively, with the factor $k\max_vp_v$ and no other
loss, and uses this to bound $\beta_k$ from below and to exclude separation at times
a constant multiple of $k^{-1/\zeta}$. Recall from the remark after
\pI{Definition~2.2} that in a weak flag every space $V_t$ is spanned by binary
vectors; for an $\epsilon$-feasible flag this has to be assumed.

\begin{definition}[$\epsilon$-feasible flags]\label{def:gr-feasible}
A \emph{binary-spanned flag} is an entropy flag (\pI{Definition~2.2}) in
which every $V_t$ is spanned by vectors in $V_t\cap\{0,1\}^k$. It is
\emph{$\epsilon$-feasible} if $\surplus(W)\ge-\epsilon$ for every subflag $W$.
It is \emph{$\epsilon$-feasible at the endpoint $b\in(0,1)$} if its stages lie in
$(b,1]$ and
\[
   \int_b^1\big[H(X_t\bmod W_t)-\dim(V_t/W_t)\big]\dd t-b\dim(V_b/W_b)\ \ge\ -\epsilon
\]
for every subflag $W$, where $V_b$ and $W_b$ denote the last spaces.
\end{definition}

A flag that is $\epsilon$-feasible at the endpoint $b$ extends to an
$\epsilon$-feasible flag at zero by continuing the last space down to time zero with
the zero law: for a subflag of the extension the new integral is
$-\int_0^b\dim(V_b/W_t)\dd t\ge-b\dim(V_b/W_b)$, because $W_t\ge W_b$ for $t<b$.
The case $\epsilon=0$ is the form of \pI{Theorem~3.12}, whose proof also used
the continuation.

\begin{lemma}[The price inequality for $\epsilon$-feasible flags]\label{lem:gr-price}
Let a binary-spanned flag on $k\ge3$ rows that is $\epsilon$-feasible at zero separate
the rows by time $a>0$, and take its refinement tree with times $T_v\in[a,1]$ as in
\pI{Lemma~2.3}. Then for every price vector $p>0$ in the cone
\pI{(3.8)},
\begin{equation}\label{eq:gr-price}
    \int_0^1\pressure_t(p)\dd t\ \ge\ \sum_vp_vT_v-k\epsilon\max_vp_v .
\end{equation}
The same holds with $\int_b^1$ if the flag is $\epsilon$-feasible at the endpoint
$b>0$ and the times satisfy $T_v\ge b$.
\end{lemma}

\begin{proof}
The proof of \pI{Proposition~3.8} has two parts. The pointwise inequality
\pI{(3.9)}, for the law of $X_t$ on the active tree at each fixed $t$, holds for
\emph{every} law of bit assignments and does not involve feasibility. Feasibility is
used only in \pI{Lemma~3.5}, whose proof we re-read. For each cut $u>0$ let
$U(u)$ be the collection of differences of price at least $u$. The proof starts from the test
$\surplus(U(u))\ge0$ and expands $\surplus(U(u))$ from the root down. At each vertex
\pI{Lemma~3.4} writes the surplus of the union of the two retained child collections as
the sum of their surpluses, minus the surplus of the subflag $W^A+W^B$, minus the integrated
conditional mutual information, and the surplus of $W^A+W^B$ is discarded because it is
nonnegative. For an $\epsilon$-feasible flag, the starting test gives only
$\surplus(U(u))\ge-\epsilon$, and each discarded subflag surplus is at least $-\epsilon$, so
discarding it costs at most $\epsilon$. At most $k-1$ vertices are involved at the cut $u$.
So at every cut the displayed chain in the proof of \pI{Lemma~3.5} holds in the form
\[
  -k\epsilon\ \le\ \sum_{v:\,p_v\ge u}\Big[\int_0^1H(D_v\mid A_v,B_v)\dd t-T_v\Big]
       -\sum_v\int_0^1I(A_{v,u};B_{v,u}\mid C_{v,u})\dd t ,
\]
and for $u>\max_vp_v$ the collection $U(u)$ is empty and the chain is trivial. Integrating over
$u\in(0,\max_vp_v]$ gives \pI{(3.7)} with the extra term
$k\epsilon\max_vp_v$ on the right-hand side. Combining this with \pI{(3.9)} integrated
over $t$, exactly as in the proof of \pI{Proposition~3.8}, gives \eqref{eq:gr-price}.
For the version with endpoint $b$, extend the flag to zero as above: below $b$ the law is zero,
all entropies vanish, the integrand of \pI{(3.7)} is zero, and
$\pressure_t(p)\ge0$, so the integral on the left may be restricted to $(b,1]$.
\end{proof}

For a positive endpoint this is already a lower bound for $\beta_k$.

\begin{corollary}[Positive endpoints]\label{cor:gr-positive}
Suppose a binary-spanned flag on $k$ rows, $\epsilon$-feasible at the endpoint $b>0$,
separates the rows at its last stage. Then $\beta_k\ge b-k\epsilon/\log3$.
\end{corollary}

\begin{proof}
If $b\le k\epsilon/\log3$ there is nothing to prove. Otherwise take the refinement tree
with its times $T_v\ge b$ and let $b''=b-k\epsilon/\log3>0$. On $(b'',b)$ the whole tree is active
and $\pressure_t(p)\ge\log3\max_vp_v$: take at a vertex of highest price a uniform ternary
difference (the indicator of its right child, its complement, or the zero vector) and zero at all
other differences. So lowering the lower limit of integration from $b$ to $b''$ adds at least
$(b-b'')\log3\max_vp_v=k\epsilon\max_vp_v$ to the left side of \eqref{eq:gr-price}, whence
$\int_{b''}^1\pressure_t(p)\dd t\ge\sum_vp_vT_v$ on the cone, with all $T_v\in[b'',1]$. This is
\pI{(3.20)} with the endpoint $b''$, and \pI{Theorem~3.12} gives $\beta_k\ge b''$.
\end{proof}

At endpoint zero the corresponding statement excludes separation at a time of order
$k^{-1/\zeta}$.

\begin{proposition}[No $\epsilon$-feasible separation at the scale $k^{-1/\zeta}$]\label{prop:gr-zero}
Put $A=10^5$, $\epsilon=k^{-10}$ and $a=Ak^{-1/\zeta}$. For all sufficiently large $k$
there is no binary-spanned flag on $k$ rows that is $\epsilon$-feasible at zero and separates the rows
by time $a$.
\end{proposition}

\medskip
\noindent\emph{Why the obvious argument is not enough, and the idea.}
Lemma~\ref{lem:gr-price} gives \eqref{eq:gr-price} for the original tree with the original
times. In the proof of \pI{Theorem~3.1} one first delays the bottom splits by $a/2$ to
gain a margin (\pI{Lemma~3.10}), at the price of changing the flag. The delay is not
available for an $\epsilon$-feasible flag, whose very definition does not allow a rearrangement
that changes the constraints. The idea is to create the margin in the price vector instead of in
the times: confine the prices to the narrower cone $p_w\ge c'p_v$ with $c'=29/20$, and compare
with the cone ratio $c=7/5$ of \pI{Proposition~3.8} by lowering the prices of the bottom
splits. The lowered vector lies in the wide cone, so the price inequality applies to it, and the
bottom splits, each of which has a conditional entropy of at least $\frac32\log2>1$,
earn the difference.

\begin{proof}
Fix a flag as in the statement and take its refinement tree, with times $T_v\ge a$. Let $p>0$
be a price vector with $p_w\ge c'p_v$ for every internal child $w$ of $v$, where $c'=29/20$ and
$c=7/5$. Define $q$ from $p$ by lowering the price at every bottom split $w$ (a split with two leaf
children) to $q_w=(c/c')p_w$ and leaving all other prices unchanged. Then $q$ is in the cone
\pI{(3.8)}: for a bottom split $w$ with parent $v$, $q_w=(c/c')p_w\ge cp_v\ge cq_v$; and for an
internal child $w$ of $v$ that is not a bottom split, $q_w=p_w\ge c'p_v\ge cq_v$. Lemma~\ref{lem:gr-price}
at the prices $q$ gives
\[
    \int_0^1\pressure_t(q)\dd t\ge\sum_vq_vT_v-k\epsilon\max_vq_v.
\]

Now compare $\pressure_t(p)$ with $\pressure_t(q)$. The pressure is a maximum over all laws and all
orders of functions linear in the prices (\pI{Section~3.3}); take a law and an order
attaining $\pressure_t(q)$ and evaluate it at the prices $p$. Since $p_v\ge q_v$ for every $v$,
with strict inequality only at bottom splits, and since the conditional entropy of $D_w$ at an
active bottom split in the maximizing law is at least $\frac32\log2$ by \pI{Lemma~3.7},
\[
   \pressure_t(p)\ge\pressure_t(q)+\tfrac32\log2\sum_{w\ \mathrm{bottom,\ active}}(p_w-q_w).
\]
Integrate over $t\in(0,1]$ and note $\sum_vp_vT_v-\sum_vq_vT_v=\sum_{w\ \mathrm{bottom}}(p_w-q_w)T_w$:
\[
 \int_0^1\pressure_t(p)\dd t-\sum_vp_vT_v\ \ge\ (\tfrac32\log2-1)\sum_{w\ \mathrm{bottom}}(p_w-q_w)T_w
 -k\epsilon\max_vp_v .
\]
Here $T_w\ge a$ and $p_w-q_w=(1-c/c')p_w$. Every split lies on a path from some bottom split to the
root, along which the prices of the proper ancestors of $w$ sum to at most
$p_w(1/c'+1/c'^2+\cdots)=p_w/(c'-1)$; so $\sum_vp_v\le\frac{c'}{c'-1}\sum_{w\ \mathrm{bottom}}p_w$, that is,
$\sum_{\mathrm{bottom}}p_w\ge(1-1/c')\sum_vp_v$. Bounding $\max_vp_v\le\sum_vp_v$,
\begin{equation}\label{eq:gr-zero-margin}
 \int_0^1\pressure_t(p)\dd t-\sum_vp_vT_v\ \ge\
 \Big[a\Big(1-\frac c{c'}\Big)\Big(1-\frac1{c'}\Big)\Big(\frac32\log2-1\Big)-k\epsilon\Big]\sum_vp_v .
\end{equation}
Numerically $1-c/c'=1/29$, $1-1/c'=9/29$ and $\frac32\log2-1=0.03972\ldots$, so the coefficient of $a$ is
$0.000425\ldots>0.00042$.

Next raise the lower limit of integration to $b_0=a/4000$. The pressure never exceeds
$\log3\sum_vp_v$, so this costs at most $(a\log3/4000)\sum_vp_v<0.00028\,a\sum_vp_v$. Hence for all
prices on the narrower cone
\[
  \int_{b_0}^1\pressure_t(p)\dd t-\sum_vp_vT_v\ \ge\ (0.00014\,a-k\epsilon)\sum_vp_v\ >\ 0 ,
\]
because $k\epsilon=k^{-9}$ while $a\ge10^5k^{-4}$: indeed $\zeta\ge\log2/\log(1/\beta_2)$ by \eqref{eq:zeta}
and $\beta_2\ge1-1/\log3>1/12$ (see the proof of \pI{Corollary~2.6}), so
$1/\zeta<\log12/\log2<4$. This is
the margin \pI{(3.16)} on the narrower cone, with endpoint $b_0$ and the original times. The proof
that follows \pI{(3.16)} --- the barrier minimization with its multipliers \pI{(3.17)}, the delays
that give \pI{(3.18)}, the grading and reflections \pI{(3.19)} --- uses the margin only
to make the barrier minimizer exist and to size the multipliers, and uses the cone ratio only through
the inequality $c'(\log3-1)<\kappa=\log2-\frac12\log3$ that makes a parent gain at least
$c'$ times what its child loses; this holds for $c'=29/20$ ($1.45\times0.09861<0.14384$). So the same
proof applies on the narrower cone and produces a strict partition flag on $k$ rows with endpoint
arbitrarily close to $b_0$. \pI{Lemma~3.2} then gives $\beta_k\ge a/8000=12.5\,k^{-1/\zeta}>k^{-1/\zeta}$,
contradicting $\beta_k\le k^{-1/\zeta}$ (\pI{Proposition~2.8}).
\end{proof}

The proposition is applied in Section~\ref{sec:gr-grow} to the flags extracted from a
separated event whose probability is not too small, and Corollary~\ref{cor:gr-positive}
is applied there to the flags extracted from the window event. In both cases the extraction produces
$\epsilon=k^{-10}$ (Lemma~\ref{lem:gr-count}).

\subsection{Growing multiplicities}
\label{sec:gr-grow}

For fixed $k$ the proofs of Section~\ref{sec:transfer} lose a power of $T$ because
$k$ and $a$ are tied to the target exponent $\gamma>\zeta$. To lose only a power of
$\log T$ the multiplicity has to grow with the scale: at scale $N$ (the number of
bins) we use $k\approx N^{1/200}$ and $a\approx k^{-1/\zeta}$. Then each step of the iteration
of Lemma~\ref{lem:gr-step} costs a bounded factor $(k-1)a^{\zeta}\asymp1$, and only $O(\log\log N)$
steps are needed to descend to a bounded scale. What this requires, besides some
bookkeeping, is a quantitative version of every input at multiplicity $k$ with errors that are
\emph{powers of $k$}: the probability that $k$ rows separate at time $a$ must be
$\exp(-N^{3/5})$ rather than $O(e^{-cN})$ with an unknown $c=c(k)$, and the lower
bound $\beta_k$ must be reached with an error $k^{-6}$ rather than an unspecified $o(1)$. This
subsection proves both, in the form of a \emph{window} around each $\beta_k$.

For $D>1$ and $0<c<1$ let $\mathcal H_k(c,D)$ be the event that $k$ distinct subsets of
$\calA\cap(D^{c},D]$ have equal sums. (In this subsection $D$ is this upper limit; it is not the
exponent of Section~\ref{sec:gr-near}.)

\begin{theorem}[The window around $\beta_k$]\label{thm:grow-window}
There is an absolute constant $M_0$ such that for all sufficiently large $k$ and
$\log D\ge k^{M_0}$,
\[
 \PP\big(\mathcal H_k(\beta_k+k^{-6},D)\big)\le\exp\big(-(\log D)^{1/2}\big),\qquad
 \PP\big(\mathcal H_k(\beta_k-k^{-6},D)\big)\ge1-O(k^{-5}).
\]
More generally the same holds for every $2\le k\le K$ when $K$ is sufficiently large,
$\log D\ge K^{M_0}$, and $k^{-6},k^{-5}$ are replaced by $K^{-6},K^{-5}$.
\end{theorem}

\begin{theorem}[Logarithmic losses]\label{thm:grow-main}
There is a constant $C>0$ such that, in all three models of Definition~\ref{def:models}
and uniformly in the field size, with $f_\pm(x)=x^{\zeta}\calL(x)^{\pm C}$,
\begin{gather*}
 \PP\{f_-(T)\le\Delta\le f_+(T)\}=1-o(1),\qquad
 Tf_-(T)\ll\E\Delta\ll Tf_+(T),\\
 \PP\{\Delta>v\}\ll\min\big(1,f_+(T)/v\big)\quad(v>0).
\end{gather*}
In the range of Theorem~\ref{thm:tail-transition}, for $\delta>0$ small and fixed, with $B,F$ as there,
\[
   F\min\big(1,f_-(B)/v\big)\ll\PP\{\Delta>v\}\ll F\min\big(1,f_+(B)/v\big).
\]
\end{theorem}

We use throughout the rough bound
\begin{equation}\label{eq:gr-rough}
   k^{-4}\le\beta_k\le k^{-1/\zeta}\qquad(k\ \text{large}).
\end{equation}
Indeed $\beta_2\ge1-1/\log3>1/12$ gives $\zeta\ge\log2/\log12>1/4$ in \eqref{eq:zeta}, hence $1/\zeta<4$,
and \pI{Theorem~3.1} with \pI{Proposition~2.8} give $\beta_k\ge\frac1{100}(k-1)^{-1/\zeta}\ge k^{-4}$.
Only this and the bounds $\frac1{100}(k-1)^{-1/\zeta}\le\beta_k\le k^{-1/\zeta}$ are used on $\beta_k$.
The proofs of the two theorems occupy the subsection; Theorem~\ref{thm:grow-main}
is proved at its end, with the tail range taken from Section~\ref{sec:gr-tail}.

\subsubsection*{Counting spans instead of empirical distributions}

The obvious attempt at the upper bounds is to repeat the proof of \pI{Lemma~2.5}
with $k$ growing. That proof records the \emph{empirical law} of the columns on each run and
needs a fixed finite list of tests for all laws, so the constants depend on $k$ in an
uncontrolled way, and the limiting argument that removes the error terms is not available. The
observation that avoids both is that one only needs the \emph{spans} of the columns as the record
(their number is at most $(1+m2^k)^k$), a \emph{single} collection of averaged laws attached to the
first witness, valid for all tests at once, and Proposition~\ref{prop:gr-zero} to turn a not too
small probability into a feasible flag.

Let $N\ge1$ and use the Poisson bin model of Definition~\ref{def:gr-poisson} at intensity one,
with the first bound of \eqref{eq:gr-bin}. Put
\[
   m=k^{14},\qquad \xi=k^{-30},\qquad\delta=1/m=k^{-14},\qquad a=Ak^{-1/\zeta},
   \qquad b=m^{-1}\lfloor m(\beta_k+k^{-6}/2)\rfloor,
\]
with $A=10^5$. Let $\mathcal E_{\rm sep}$ be the event that there are $k$ subsets of the points
whose sums lie in an interval of length $2e^{\delta N}$ and whose restrictions to the bins
$j\ge\lceil aN\rceil$ are pairwise distinct (the event of \pI{Lemma~2.5}), and
$\mathcal E_{\rm win}$ the event that there are $k$ distinct subsets of the points in the bins
$j\ge\lceil bN\rceil$ whose sums lie in an interval of length $2e^{\delta N}$.

\begin{lemma}[Counting spans]\label{lem:gr-count}
For all sufficiently large $k$ and all $N\ge k^{200}$ and every such model,
\[
    \PP(\mathcal E_{\rm sep})\le\exp(-N^{3/5}),\qquad\PP(\mathcal E_{\rm win})\le\exp(-N^{3/5}).
\]
\end{lemma}

\begin{proof}
We follow Steps 1--4 of the proof of \pI{Lemma~2.5} and keep track of $k$.

\emph{Levels.} Cut the bins into $m$ levels, level $i$ consisting of the bins with
$u_{i+1}\le j/N<u_i$, $u_i=1-(i-1)/m$. Condition on all individual bin counts, and require the
level totals to be within $\xi N$ of $N/m$. The level totals are Poisson with mean $N/m+O(1)$, so by
the Poisson tail bound the requirement fails with probability at most
$2m\exp(-c_1Nk^{-46})$, since $(\xi N)^2/(N/m)=Nk^{-46}$ (the bounded errors in the means are
absorbed). For $N\ge k^{200}$ this is at most $\exp(-N^{3/5}k^{30})$ for large $k$.

\emph{Records.} Use the coordinates of \pI{Lemma~2.5} to identify $E=\Q^k/\Q\one$ with $\Q^{k-1}$.
A configuration assigns to each point a column in $\calD$ (the image of the binary cube); in
$\mathcal E_{\rm win}$ the columns of all points in bins $j<\lceil bN\rceil$ are zero; this is
the \emph{cut}. Let $U_i$ be the span of the columns of the points in levels $1,\dots,i$ (in $\mathcal E_{\rm win}$ the columns below the cut are zero, so the spans do not change there). The \emph{record} is the sequence $(U_i)_{i\le m}$
together with the level at which each basis vector first appears; recording a basis in order of
appearance, with its level, shows that there are at most $(1+m2^k)^k$ records. On both events the
sum of the first $i$ levels' contributions is $O_k(Ne^{u_{i+1}N}+e^{\delta N})$ in norm, as in
\pI{Lemma~2.5}; and a record occurring in $\mathcal E_{\rm sep}$ separates the rows by a
time $u_i\ge a$, while a record occurring in $\mathcal E_{\rm win}$ has zero columns in the levels below the cut, so its
spans are constant there, and separates the rows at its last level above the cut (the subsets are distinct and use only points above the cut).
Fix a record and let $P>0$ be the conditional probability, given the counts, that it admits a
witness, that is, a configuration of the event with this record. Condition further on this event
and take the \emph{first} witness in a fixed ordering of configurations. For each level $i$ let
$\mu_i$ be the average over the positions of the level of the one-position marginal laws of the
columns of this witness; these laws need not be the empirical distribution of any particular
witness. All tests below use this single collection $(\mu_i)$.

\emph{Tests and the word entropy.} A \emph{test} is a nested family $Q_1\le Q_2\le\cdots\le Q_m$
with $Q_i\le U_i$; put $d_i=\dim U_i-\dim Q_i$. We may restrict to tests for which $Q_i$ is spanned by
differences of letters of the alphabet (columns) with bounded integer coordinates. Indeed replace $Q_i$ by
$\sum_{j\le i}\operatorname{span}\{x-y:\ x,y\text{ columns of level }j,\ x-y\in Q_j\}$. This is contained in
$Q_i$, so it can only increase the codimensions; it keeps all the identifications of letters that
the tests induce, hence all the entropies $H(\mu_i\bmod Q_i)$; and it keeps the nesting.
Let $H_{\rm word}$ be the entropy, under the conditioning above, of the \emph{projected word} of the
first witness, that is, of its columns reduced modulo $Q_i$ in level $i$. By subadditivity over positions,
and concavity of entropy within each level (the average of the entropies of the marginals is at most the
entropy of their average), with $N/m+O(\xi N)$ positions per level,
\begin{equation}\label{eq:gr-word}
  H_{\rm word}\ \le\ \frac Nm\sum_iH(\mu_i\bmod Q_i)+O(km\xi N),
\end{equation}
since each entropy is at most $k\log2$.

\emph{The density bound.} Fix a projected word compatible with the spans. Before conditioning on
the existence of a witness, the probability of its necessary conditions (the reduced partial sums lie in the
required balls) is at most
\begin{equation}\label{eq:gr-density}
        \exp\Big\{-\frac Nm\sum_id_i+O(kN/m+k^{25}\log N)\Big\}.
\end{equation}
This is the density recursion of Step~4 of the proof of \pI{Lemma~2.5}, with the
dependence on $k$ made explicit. Identify the quotient at level $i$ with $U_i\cap Q_i^\perp$ in
the Euclidean row-difference coordinates. The orthogonal projections onto $U_i$ and onto $Q_i$
are $B(B^{\top}B)^{-1}B^{\top}$ for a basis matrix $B$ with entries of absolute value at most two, so
their entries have a common denominator $\exp(O(k\log k))$; subtracting gives the projection onto
the quotient. The level map is the restriction of the new projection to the preceding quotient, and as an
ambient matrix it is the product of the two projections; its nonzero singular values have product at
least $\exp(-O(k^2\log k))$, by a nonzero maximal minor. Projecting off the image within the new quotient
uses a bounded-entry basis for $U_{i-1}+Q_i$ and the same minor bound. The ball radii in the
recursion are $O(kN)e^{(u_i+\delta)N}$ and the unit-ball volumes are at most $2^k$. Hence each level
contributes at most $\exp(O(k^2\log k+k\log N))$ in Jacobians, radii prefactors and volumes, and over the
$m=k^{14}$ levels this is $\exp(O(k^{16}\log k+k^{15}\log N))\le\exp(O(k^{25}\log N))$ because
$\log N\ge200\log k$. The terms $\sum_i(d_i-r_i)\le k-1$ and the telescoping of dimensions give
$-\frac Nm\sum_id_i+O(kN/m)$ for the main term, exactly as in the lemma.

\emph{Combining.} Conditionally on the existence of a witness, the first witness has a projected word
whose largest atom is at most the bound \eqref{eq:gr-density} divided by $P$. Entropy is at least minus the
logarithm of the largest atom, so $H_{\rm word}\ge\frac Nm\sum_id_i+\log P-O(kN/m+k^{25}\log N)$. Together with
\eqref{eq:gr-word}, dividing by $N$,
\begin{equation}\label{eq:gr-feasible-bound}
   \frac1m\sum_i\big[H(\mu_i\bmod Q_i)-d_i\big]\ \ge\ \frac{\log P}{N}
         -O\Big(km\xi+\frac km+\frac{k^{25}\log N}N\Big)
\end{equation}
for every test. The error here is $O(k^{-15})+O(k^{-13})+O(k^{25}\log N/N)=o(k^{-10})$: indeed $km\xi=k^{-15}$,
$k/m=k^{-13}$, and $N\ge k^{200}$ gives $k^{25}\log N/N\le200k^{-175}\log k$.

\emph{Conclusion.} Suppose $P>\exp(-Nk^{-10}/2)$. The data $(U_i,\mu_i)$ with the times $u_i$ form
a binary-spanned flag: $U_i$ is spanned by columns, which are binary. By \eqref{eq:gr-feasible-bound}
its surplus is at least $-k^{-10}$ on every test of the restricted form, hence on every subflag
by the reduction above: it is $\epsilon$-feasible with $\epsilon=k^{-10}$. For $\mathcal E_{\rm sep}$ it
separates the rows by time at least $a$, contradicting Proposition~\ref{prop:gr-zero}. For
$\mathcal E_{\rm win}$, the levels below the cut have $\mu_i=\delta_0$ and the test continued unchanged below the cut costs
$-b\dim(V_b/W_b)$, the terminal charge, so the flag is $\epsilon$-feasible at the endpoint $b$ and
separates the rows, and Corollary~\ref{cor:gr-positive} gives
$\beta_k\ge b-k^{-9}/\log3\ge\beta_k+k^{-6}/2-k^{-14}-k^{-9}/\log3>\beta_k$, a contradiction.
So every record has $P\le\exp(-Nk^{-10}/2)$. Summing over at most $(1+m2^k)^k=\exp(O(k^2))$ records, and
adding the exceptional counts,
$\PP(\mathcal E_{\rm sep}),\PP(\mathcal E_{\rm win})\le\exp(O(k^2)-Nk^{-10}/2)+\exp(-N^{3/5}k^{30})\le\exp(-N^{3/5})$,
since $Nk^{-10}\ge N^{3/5}k^{70}$ for $N\ge k^{200}$.
\end{proof}

\paragraph{The upper half of Theorem~\ref{thm:grow-window}.}
Realize $\calA$ as the occupied sites of a Poisson process on the integers $j\ge2$ with intensity
$\log(j/(j-1))$ at $j$, as in the proof of \pI{Theorem~2.4}. Put $N=\lfloor\log D\rfloor+1$.
The bin counts are independent Poisson variables with prefix means $t+O(1)$, and the points of bin $j$
(copies of the occupied integers) have masses $O(e^{-j})$. If $\mathcal H_k(\beta_k+k^{-6},D)$ occurs,
the $k$ subsets use only points in the bins $j\ge\lceil bN\rceil$ for $k$ large (the elements lie in
$(D^{\beta_k+k^{-6}},D]$ and $b\le\beta_k+k^{-6}/2$), and their sums are equal. So
$\mathcal H_k(\beta_k+k^{-6},D)\subseteq\mathcal E_{\rm win}$ and Lemma~\ref{lem:gr-count} gives the bound
$\exp(-N^{3/5})\le\exp(-(\log D)^{1/2})$ once $\log D\ge k^{M_0}\ge k^{200}$. For
$2\le k\le K$ the same argument is applied with $K$ as the scale of all parameters: it uses only the positive-endpoint
part of Lemma~\ref{lem:gr-price}, with cost $K\epsilon$, together with $\beta_k\ge\beta_K\ge K^{-4}$.

\subsubsection*{A quantitative strict flag}

For the lower half we need strict flags whose strictness is quantified, with margins that are
powers of $k$. Recall from the proof of \pI{Lemma~3.2} the notation for a strict partition flag:
the coordinates are the right-minus-left differences of the leftmost leaves of the two children
of each split; $F^{(j)}$ is the span of the coordinates introduced through stage $j$; $\mu_j$ is the
law of the vector of differences at stage $j$, and $H_{\mu_j}(U)=H(X\bmod U)$ for $X\sim\mu_j$;
$w_j=c_j-c_{j+1}$.

\begin{lemma}[A quantitative strict flag]\label{lem:gr-strict}
For all large $k$ there is a strict partition flag on $k$ rows with $m=k-1$ stages, each of width
$w_j\ge k^{-13}$, with $c_1<1$ and endpoint $b=c_{m+1}>\beta_k-k^{-6}$, such that for every nested sequence
$U_j\le F^{(j)}$, with $\delta_j=\dim F^{(j)}-\dim U_j$,
\begin{equation}\label{eq:gr-trim}
 \sum_j(w_j-\tau)H_{\mu_j}(U_j)\ \ge\ (1+2\epsilon)\Big(\sum_jw_j\delta_j+b\,\delta_m\Big),
 \qquad\tau=k^{-30},\quad\epsilon=k^{-11}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Obvious attempt.} \pI{Theorem~3.12} gives strict flags with endpoint up to $\beta_k$ but with
no quantitative control, and \pI{(3.2)} gives margins depending on $k$ through a
compactness argument. We construct the flag from the proof of \pI{Section~3.8}, which does give
explicit margins: the observation is that each step there has a margin that can be tracked.

\emph{Step 1: a program with margin.}
By \pI{Theorem~3.12} there are a tree and times satisfying \pI{(3.20)} at some
$b_0>\beta_k-k^{-6}/8$. Put $b_1=b_0-k^{-6}/8$. Lowering the lower limit of integration from $b_0$ to
$b_1$ adds at least $(k^{-6}/8)\log3\max_vp_v$ (the whole tree is active, with a uniform ternary
difference at a vertex of highest price), so the function
$G(p)=\int_{b_1}^1\pressure_t(p)\dd t-\sum_vp_vT_v$ of \pI{(3.16)} satisfies, on the cone,
\[
     G(p)\ \ge\ (k^{-6}/8)\log3\,\max_vp_v .
\]

\emph{Step 2: prices and multipliers.}
Minimize $G(p)-\sum_v\log p_v$ over the cone, as in \pI{Section~3.8}. The derivative at the minimizer
under the common rescaling $p\mapsto sp$ at $s=1$ gives $G(p)=k-1$, because $G$ is homogeneous of degree one and
there are $k-1$ prices. Hence $\max_vp_v\le8k^7/\log3$. After the delays of
\pI{(3.17)}--\pI{(3.18)} each final $g_v$ satisfies $g_v\ge1/p_v\ge k^{-8}$ for large $k$.
Each split strictly precedes its first split child: otherwise the bound on $h_v$ after a child activates
(\pI{Lemma~3.7}) would give $h_v<1$ on all of $(b_1,T_v]$ and hence $g_v<0$.

\emph{Step 3: one split at a time, with room.}
Insert, immediately after each activation in the descending chronology, a time interval of length
$k^{-12}$ (simultaneous activations in an arbitrary order). The upper time increases and the lower
endpoint is unchanged. On each inserted interval take the law that held immediately after
\emph{all} the simultaneous activations of the group, projecting away the activations of the group that are
not yet activated in the new chronology. These are permissible erasures in \pI{Lemma~3.7}: simultaneously
activated vertices are incomparable, so none of them has an active strict descendant at that instant. All the
old intervals and laws are kept, so the sign invariances and the conditional entropy bounds persist. Each $g_v$
can decrease by at most the total length $k^{-11}$ of the inserted intervals, because the integral of $h_v$
over an inserted interval is nonnegative while $T_v$ increases by at most this length. Now multiply all
times and the endpoint by $1-2k^{-11}$. The result is a tree with $m=k-1$ stages (one new coordinate per stage)
of widths $w_j\ge(1-2k^{-11})k^{-12}\ge k^{-13}$, with upper time $c_1<1$, endpoint
$b>\beta_k-k^{-6}$ (since $b_1>\beta_k-k^{-6}/4$), and $g_v\ge k^{-9}$ for every $v$.

\emph{Step 4: each coordinate pays with a margin.}
Fix a coordinate $v$ and let $F(z)=\int_z^{T_v}(h_v-1)\dd t$ for $b\le z<T_v$. Before a child of $v$
activates (going down from $T_v$) we have $h_v\ge\frac32\log2$ by \pI{Lemma~3.7}, so
$F(z)\ge(\frac32\log2-1)(T_v-z)\ge k^{-9}(T_v-z)$. After a child has activated $h_v<1$, so $F$ decreases as
$z$ decreases, down to $F(b)=g_v+b$; thus $F(z)\ge g_v+b\ge k^{-9}\ge k^{-9}(T_v-z)$. If the coordinate stays
missing to the end, the terminal charge gives $\int_b^{T_v}h_v\dd t=g_v+T_v\ge(1+k^{-9})T_v$, since $T_v\le1$.
So, for a coordinate that is missing on an initial interval of length $l$ after its activation, the integral
of its credit over this interval is at least $(1+k^{-9})l$, and at least $(1+k^{-9})(l+b)$ if it is missing to
the end. Apply the grading and the reflection argument of \pI{Section~3.9}, \pI{(3.19)} and the
paragraphs following it, with every rank charge, including the terminal charge, multiplied by $1+k^{-9}$. The charges
remain modular, submodularity and the reflection invariance are unaffected by the scalar, and the argument
reduces to precisely these coordinate bounds. Mixing the laws on each stage in proportion to lengths (which
only increases entropies) we obtain, for every subflag,
\[
   \sum_jw_jH_{\mu_j}(U_j)\ \ge\ (1+k^{-9})\Big(\sum_jw_j\delta_j+b\delta_m\Big).
\]

\emph{Step 5: trimming.}
Write $\mathsf R=\sum_jw_j\delta_j+b\delta_m$. If $\mathsf R=0$ then all $\delta_j=0$, so $U_j=F^{(j)}$, and
both sides of \eqref{eq:gr-trim} vanish. Otherwise some $\delta_j\ge1$ and $\mathsf R\ge\min(\min_jw_j,b)\ge k^{-13}$. Also
$\sum_jH_{\mu_j}(U_j)\le(k-1)k\log2\le k^2$, so
\[
 \sum_j(w_j-\tau)H_{\mu_j}(U_j)\ge(1+k^{-9})\mathsf R-k^{-28}\ge(1+k^{-9}-k^{-28}/\mathsf R)\mathsf R
 \ge(1+2k^{-11})\mathsf R,
\]
because $k^{-28}/\mathsf R\le k^{-15}\le k^{-9}-2k^{-11}$.
\end{proof}

\subsubsection*{A dense set of attainable vectors}

Let $N=\log D$ and $N\ge k^{M_0}$ with $M_0\ge200$ for now. Take the flag of
Lemma~\ref{lem:gr-strict}, and use the whole cells, the marks and the notation of the proof of
\pI{Lemma~3.2} with the shift $\tau=k^{-30}$: there are $m=k-1$ stages, each introducing
one coordinate, so $j(i)=i$, $S_i=c_i-\tau$, $Y_i=D^{S_i}$ and $M=\prod_iY_i$. Let $A_\tau$ be the
restriction of $\calA$ to the whole cells of the ranges $(D^{c_{j+1}},D^{c_j-\tau}]$, draw independent marks $X_a\sim\mu_j$
for $a\in A_\tau$ in a cell of stage $j$, let $r$ be the law of $Z=\sum_{a\in A_\tau}aX_a$ given $A_\tau$ and
$G=\{|A_\tau|\le N^2\}$. The proof of \pI{(3.3)} in \pI{Lemma~3.2} gives, for a fixed $k$, a
bound with an unspecified constant; here we need the constants as powers of $k$.

\begin{lemma}[Dense attainable vectors]\label{lem:gr-dense}
With $\alpha=k^{-16}$ and $k$ large,
\begin{equation}\label{eq:gr-moment}
    \E\Big[\1_G\sum_xr(x)^{1+\alpha}\Big]\le M^{-\alpha}\exp(k^4).
\end{equation}
Consequently there is an event $\mathcal G$ of probability $1-O(k^{-6})$, determined by $A_\tau$, on which the support of $r$
lies in the box $\prod_i[-k^8Y_i,k^8Y_i]$ and has at least $M\exp(-2k^{20})$ points; in particular its density in
this box is at least $\exp(-k^{21})$.
\end{lemma}

\begin{proof}
We redo the proof of \pI{(3.3)} and record each cost. By H\"older's inequality, as in the text
after \pI{(3.3)}, a bound on $\sum_xr(x)^{1+\alpha}$ is a lower bound on the size of the support of $r$; so
the content of \eqref{eq:gr-moment} is the dependence on $k$.

\emph{Costs in \pI{(3.4)}.} Each cell used has $\gg e^l$ integers, where $l\ge bN\gg k^{-4}N$ by \eqref{eq:gr-rough};
since $N\ge k^{200}$, $e^{l}\ge N^4$, so excluding the at most $N^2$ selected integers still leaves $\gg e^l$
choices for each distinguished position, even after the previous choices, and the conditional weights of the
choices differ by at most an absolute factor in a cell. With at most $k-1$ distinguished positions this gives
a factor $\exp(O(k))$ in \pI{(3.4)}.

\emph{The factor $\Phi_{j,U}$.} For every quotient law on at most $2^k$ values, the random
information $I=-\log\Pr(\text{observed coset})$ satisfies $\PP(I>u)\le\min(1,2^ke^{-u})$, hence $\E I^2\ll k^2$.
From $e^{-x}\le1-x+x^2/2$ for $x\ge0$,
\[
   \Phi_{j,U}=\E e^{-\alpha I}\le1-\alpha H_{\mu_j}(U)+O(\alpha^2k^2),
\]
with zero remainder for the whole space. No minimum mass assumption on the $\mu_j$ is needed.

\emph{Entropy integral.} For a fixed history put $L_*=\sum_i(S_i-t_i)$ with $t_i$ the first presence times. The
averaging argument of the proof of \pI{(3.3)} uses precisely \eqref{eq:gr-trim}
(in the role of \pI{(3.2)} with $\eps=k^{-11}$), so the entropy integral is at least $(1+2\epsilon)L_*$.
Omitting the $O(k)$ boundary and jump cells, and replacing the whole-cell harmonic sums $1+O(e^{-l})$ by one,
costs $O(k^2)$ in the entropy sum before it is multiplied by $\alpha$. There are at most $NL_*+O(k)$ non-jump
cells missing an active coordinate (integrate the codimensions), so the Taylor errors cost
$O(\alpha^2k^2(NL_*+k))$. Since $\alpha k^2=k^{-14}\le\epsilon$, the exponent in
\pI{(3.5)}, with the factor from \pI{(3.4)}, gives the bound
\[
     \exp(O(k^2))\,M^{-\alpha}\exp(-\alpha\epsilon NL_*)
\]
for a fixed history: indeed $\sum_it_i+(1+\epsilon)\sum_i(S_i-t_i)=\sum_iS_i+\epsilon L_*$.

\emph{Summing over histories.} Given all the $t_i$ the jump cells and their rank increments are fixed.
Each history can be specified by at most $k-1$ ordered basis extensions using differences of marks from an
alphabet of at most $2^k$ marks, so there are at most $\exp(O(k^2))$ histories for these times. Summing over the
possible values of each $t_i$ (zero, or a grid point of spacing $1/N$ below $S_i$) costs at most
$1+(1-e^{-\alpha\epsilon})^{-1}=O(k^{27})$ per coordinate, because $\alpha\epsilon=k^{-27}$. Altogether
the sum is at most $\exp(O(k^2))M^{-\alpha}\le M^{-\alpha}\exp(k^4)$, which is \eqref{eq:gr-moment}.

\emph{The support.} By Markov's inequality and $\PP(G^c)\ll1/N$, except with probability at most
$e^{-k^4}+O(1/N)\ll k^{-6}$ the conditional moment $\sum_xr(x)^{1+\alpha}$ on $G$ is at most
$M^{-\alpha}\exp(2k^4)$. H\"older's inequality $1\le|\operatorname{supp}r|^{\alpha/(1+\alpha)}
(\sum_xr(x)^{1+\alpha})^{1/(1+\alpha)}$ then gives $|\operatorname{supp}r|\ge M\exp(-2k^4/\alpha)=M\exp(-2k^{20})$.
For the box: coordinate $i$ of any $Z$ is at most $\sum_{a\in A_\tau,\,a\le Y_i}a$ in absolute value (marks have entries
in $\{-1,0,1\}$ and a coordinate introduced at stage $i$ only receives contributions from integers at most $Y_i$), and
$\E\sum_{a\in\calA,\,a\le Y_i}a\le Y_i$. By Markov this exceeds $k^8Y_i$ with probability at most $k^{-8}$, so
the support lies in the box except with probability $O(k^{-7})$. On the intersection of these events the density of the
support in the box, whose volume is at most $\prod_i(3k^8Y_i)=(3k^8)^{k-1}M$, is at least
$e^{-2k^{20}}(3k^8)^{-(k-1)}\ge\exp(-k^{21})$. The event is determined by the cells used, hence by $A_\tau$.
\end{proof}

\subsubsection*{A one-coordinate correction with many signed choices}

The proof of \pI{Lemma~3.2} cancels the whole vector at once by fresh pairs of integers. With
$k$ growing, a simultaneous correction could cost an exponential in a power of $k$. Instead we correct one
coordinate at a time, choosing each correction to keep a large fibre of the support. The following lemma allows
even exponentially small densities. In it $k$ is the multiplicity and $r$, $W$ are auxiliary numbers.

\begin{lemma}[One coordinate]\label{lem:gr-hit}
There are absolute constants $C_1>1$ and $p_*>0$ with the following property. Let $Y\ge\exp(k^{50})$, $A\ge Y$, and let
$Z\subseteq[-k^8Y,k^8Y]\cap\Z$ with $|Z|\ge e^{-k^{22}}Y$. Put
$r=\lceil100(k^{22}+\log(A/Y))\rceil$ and $W=Ae^r$. For large $k$, with probability at least $p_*$ there is
a nonzero word of coefficients in $\{-1,0,1\}$ on the selected integers of $(A,e^{C_1}W]$ whose sum lies in $Z$.
\end{lemma}

\begin{proof}
\emph{Counts.} Let $n_j$ be the number of selected integers in $(Ae^j,Ae^{j+1}]$, $0\le j<r$. For fixed large constants
$K,K'$ the following event $\Omega$ has probability at least $1/2$:
\[
 \sum_{j=r-h}^{r-1}n_j\ge.97h-K\quad(1\le h\le r),\qquad
 \sum_{j=0}^{r-1}n_jAe^{j+1}\le K'W,\qquad n:=\sum_jn_j\le2r .
\]
Indeed the means of the suffix sums are $h+O(1/A)$, so by Chernoff's bound the violation probabilities for
$h>K$ sum to $O(\sum_{h>K}e^{-ch})$, small for large $K$; for $h\le K$ the first inequality cannot fail since
$.97h-K<0$. The middle bound follows from Markov's inequality (the expectation of the sum is at most $eW$), and the last from Chernoff's bound
($r\ge100k^{22}$).

\emph{Two designated integers.} Condition on counts in $\Omega$ and order the integers uniformly in each cell. The conditional law of
any one label in cell $j$, given the others, has atoms $O(1/(Ae^j))$, by the conditional list weights $(a-1)^{-1}$,
because $2r=o(A)$ uniformly (as $A\ge Y\ge\exp(k^{50})$). Independently of all this (the ranges are disjoint) require exactly two
selected integers $U,V$, in uniform order, in $(HW,eHW]$, where $H>10(K'+2)$ is fixed; this has probability bounded below by a
positive constant by the product formula for Bernoulli odds. Take $C_1=1+\log H$, so that $eHW\le e^{C_1}W$, and ignore
all other selected integers. The difference $U-V$ has point masses $O(1/W)$ everywhere, and masses
$\gg1/W$ at every nonzero integer of absolute value at most $(K'+1)W$: the ordered pairs of distinct integers have
probabilities $\asymp W^{-2}$ and every such difference has $\gg W$ representations.

\emph{First moment.} For a word $s\in\{-1,0,1\}^n$ on the $n$ original labels let $S_s$ be its signed sum. Let $X$ count the
words with $S_s+U-V\in Z$ and put $f=|Z|/W$. Since $|S_s|\le K'W$ and $|z|\le k^8Y\le W$ for $z\in Z$, each target
$z\in Z$ with $z\ne S_s$ requires $U-V=z-S_s$, of probability $\asymp1/W$ (the value $0$ is impossible, as $U\ne V$).
Hence $\E X\asymp3^nf$.

\emph{Second moment.} For distinct words $s\ne s'$ let $j$ be the largest cell in which they differ. Condition on all original labels
except one position in cell $j$ at which they differ. Each ordered pair of targets $(z,z')\in Z^2$ determines the missing label (by
subtraction, from $S_s-S_{s'}=z-z'$) and then the required difference $U-V=z-S_s$. So the joint probability that both words hit is
$O(|Z|^2/(Ae^jW))=O(f^2e^{r-j})$. Among all $3^{2n}$ ordered pairs, the fraction with this $j$ is at most $3^{-\sum_{i>j}n_i}$, and on $\Omega$
(with $h=r-1-j$) this is at most $3^{K}3^{-.97h}$. Hence the off-diagonal part of $\E X^2$ is at most
$3^{2n}f^2\cdot O(\sum_{h\ge0}e^{h+1}3^{K}3^{-.97h})=O(3^{2n}f^2)$, because $.97\log3-1>.0656$.
The diagonal contributes $O(3^nf)$, which is $O(3^{2n}f^2)$ since $3^nf\ge1$:
\[
   \log(3^nf)\ \ge\ (.97\log3-1)\,r-K\log3-k^{22}-\log(A/Y)\ \ge\ 5\big(k^{22}+\log(A/Y)\big)-K\log3>0 ,
\]
using $n\ge.97r-K$ and $|Z|\ge e^{-k^{22}}Y$, i.e. $f\ge e^{-k^{22}-\log(A/Y)-r}$, and $r\ge100(k^{22}+\log(A/Y))$.

\emph{Conclusion.} By Cauchy--Schwarz, $\PP(X>0)\ge(\E X)^2/\E X^2$ is bounded below by a positive constant. A word counted by $X$,
extended by $+1$ on $U$ and $-1$ on $V$, is a nonzero word on the selected integers of $(A,e^{C_1}W]$ with sum in $Z$. Removing the
conditioning on the counts, the designated pair and $\Omega$ gives the lemma, with $p_*$ the product of the three lower bounds.
\end{proof}

\subsubsection*{Proof of the window theorem}

\begin{proof}[Proof of Theorem~\ref{thm:grow-window}]
The upper bound was proved above. For the lower bound take the flag of Lemma~\ref{lem:gr-strict}, with endpoint
$b>\beta_k-k^{-6}$, and use the notation of Lemma~\ref{lem:gr-dense} with $N=\log D\ge k^{M_0}$; the constant $M_0$ is fixed at
the end of the proof. The event $\mathcal G$ of Lemma~\ref{lem:gr-dense} has probability $1-O(k^{-6})$ and depends
only on the whole cells; condition on it and on $A_\tau$.

\emph{Unused room.} For each coordinate $i$ the interval $(Y_i,D^{c_i}]$ is unused by $A_\tau$, of logarithmic
length $\tau N=k^{-30}N$; these intervals are disjoint for different $i$. In the $i$th interval reserve
$J=\lceil C_2\log k\rceil$ successive windows of Lemma~\ref{lem:gr-hit}, starting with $A=Y_i$ and using the previous upper endpoint
as the next $A$, where $C_2$ is fixed so that $(1-p_*)^J\le k^{-8}$. Writing $x=\log(A/Y_i)$, the successive
windows satisfy $x_{\rm next}\le101x+100k^{22}+1+C_1$, so after $J$ windows the total logarithmic length is at most
$k^{C_3}$ for a fixed $C_3$. Fix $M_0>\max(200,C_3+31)$: then all the windows fit into the unused intervals
($k^{-30}N\ge k^{C_3+1}$) and $Y_i\ge\exp(k^{50})$ (since $S_i\ge b-\tau\gg k^{-4}$ and $N\ge k^{M_0}$).

\emph{Fibre averaging.} Let $\mathcal S$ be the support of $r$, with density $\varrho\ge e^{-k^{21}}$ in the box
$\prod_i[-k^8Y_i,k^8Y_i]$. If a subset of a product box has density $\varrho$, then for at least a $\varrho/2$ fraction of
the values of the first coordinate the fibre over that value has density at least $\varrho/2$ in the remaining box (by averaging; the case of the
last coordinate is included). We apply this coordinate by coordinate. At the $i$th coordinate the set $\mathcal Z_i$ of values of the
$i$th coordinate whose fibre (over the values already committed) has density at least $\varrho2^{-i}$ has size at least
$e^{-k^{22}}Y_i$, because at most $k$ halvings have occurred; negate it to obtain the set $Z$ of Lemma~\ref{lem:gr-hit}.
Conditionally on everything chosen so far, the windows of the $i$th interval are independent and fresh. Lemma~\ref{lem:gr-hit} gives, in each of
the $J$ windows, success probability at least $p_*$, so coordinate $i$ fails with probability at most $k^{-8}$. On success, commit to
one value $x_i\in\mathcal Z_i$ for which the word has sum $-x_i$, using only the windows of coordinate $i$ and preceding data.
A union bound over the $k-1$ coordinates gives total failure probability $O(k^{-7})$ on $\mathcal G$.

\emph{Cancellation.} The committed vector $x=(x_i)$ lies in $\mathcal S$, hence is realized by actual marks on the whole cells.
For the correction at split $i$ give each integer with coefficient $+1$ the pattern ``indicator of the right subtree of the split'', whose difference vector is $e_i$, each
integer with coefficient $-1$ the complement pattern, with difference vector $-e_i$, and each integer with coefficient $0$ the zero
pattern. The corrections at split $i$ contribute $-x_ie_i$ to the difference vector, and the total vanishes. Every split carries a nonzero correction word,
so some integer has the right-subtree pattern or its complement, which distinguishes the leaves of the two children of that split; hence all pairs of leaves are
distinguished by some integer. All integers used lie in $(D^b,D]\subseteq(D^{\beta_k-k^{-6}},D]$. So $\mathcal H_k(\beta_k-k^{-6},D)$
fails with probability at most $O(k^{-6})$, in particular the probability of $\mathcal H_k$ is at least $1-O(k^{-5})$.

\emph{The general statement.} Take $K$ as the scale in every choice of regularity, margin, trimming, correction and grid
parameters; $k-1$ still counts the coordinates but is bounded by $K$ in every error and cardinality estimate. The threshold in the
grid cut and in the lower construction remains $\beta_k$, with $\beta_k\ge\beta_K\ge K^{-4}$. The upper argument uses only the
positive-endpoint part of Lemma~\ref{lem:gr-price} with the cost $K\epsilon$, and in the lower argument the barrier
derivative gives $G(p)=k-1\le K$, and all later estimates use only an upper bound on the number of coordinates and a lower bound on the endpoint.
\end{proof}

The window theorem is uniform in the scale $D$ and in the multiplicity $k\ge k_0$, with errors that are
powers of $k$; this is what is used in Proposition~\ref{prop:gr-suffix-log} (growing blocks) and, with $\beta_m(z)$ in
place of $\beta_k$, in Section~\ref{sec:intensity}.

\subsubsection*{Variable multiplicity in the annular estimate}

In the iteration of Lemma~\ref{lem:gr-step} with $\delta=k^{-14}$ the error term
$O_A(2^{n_N}e^{-A\delta N})$ has to be negligible although $\delta$ is now a negative power of $N$. This is why
$\Phi$ and the cutoffs must decay faster than any power; we choose them with the decay
$\exp(-c\sqrt{|x|})$.

\begin{lemma}[Cutoffs with stretched exponential decay]\label{lem:gr-cutoff}
The functions $\Phi$ and $\chi$ of the band decomposition \eqref{eq:gr-telescope} can be chosen so that the
bounded family $\{\Phi_t\}$ satisfies, uniformly in $t$,
\[
          |\Phi_t(x)|\ll\exp(-c\sqrt{|x|}) .
\]
\end{lemma}

\begin{proof}
Fix a small $a>0$ with $a\pi^2/6<1/16$ and let $\rho$ be the convolution of the probability densities
$u_j$ uniform on $[-a/j^2,a/j^2]$, $j\ge1$. It is a probability density on $\R$ supported in $[-1/16,1/16]$. We claim
$\|\rho^{(m)}\|_\infty\le C^{m+1}(m!)^2$. Write $\rho=u_1*\cdots*u_m*u_{m+1}*u_{m+2}*\rho'$ with $\rho'$ the convolution of the
rest. In the sense of distributions $u_j'=\frac{j^2}{2a}(\delta_{-a/j^2}-\delta_{a/j^2})$ has total variation $j^2/a$, so
differentiating the first $m$ factors once gives $\|u_1'*\cdots*u_m'\|\le\prod_{j\le m}(j^2/a)=(m!)^2a^{-m}$, and the remaining
convolution $u_{m+1}*u_{m+2}*\rho'$ is a bounded density with sup norm at most $\|u_{m+1}\|_\infty=(m+1)^2/(2a)$. This proves the claim.
Now put $\chi=\rho*\1_{[-7/4,7/4]}$, which is smooth, supported in $[-2,2]$ and equal to one on $[-3/2,3/2]$, and let $\widehat\Phi$ be a large fixed
multiple of $\rho*\rho$, supported in $[-1/8,1/8]$. The inverse transform $\rho^\vee(x)=\int\rho(\xi)e^{\mathrm ix\xi}\dd\xi$ is real and at least
$\cos(1/16)>0.99$ on $[-1,1]$, so $\Phi$, a multiple of $(\rho^\vee)^2$, is nonnegative and at least one on $[-1,1]$: an admissible
majorant. By the Leibniz rule and $\binom mi(i!)^2((m-i)!)^2\le(m!)^2$, the products defining $\widehat{\Phi_t}=\widehat\Phi(e^{-t}\cdot)\psi$ and the
dilations preserve bounds of the form $\|\widehat{\Phi_t}^{(m)}\|_{L^1}\le C'^{m+1}(m!)^2$ uniformly in $t$. Integrating by parts $m$ times in
$\Phi_t(x)=\frac1{2\pi}\int\widehat{\Phi_t}(\xi)e^{\mathrm ix\xi}\dd\xi$ gives $|\Phi_t(x)|\le C'^{m+2}(m!)^2|x|^{-m}\le C'^{2}(C'c_1^{2})^{m}$ when
$m=\lfloor c_1\sqrt{|x|}\rfloor$ and $m!\le m^m$, which is $\ll\exp(-c\sqrt{|x|})$ once $c_1$ is small enough that $C'c_1^2<e^{-1}$.
\end{proof}

\begin{proposition}[The annular estimate with a logarithmic loss]\label{prop:gr-annular-log}
There is an absolute constant $C_4$ such that, for every Poisson bin model at intensity one (Definition~\ref{def:gr-poisson}) and the family $\{\Phi_t\}$ of
Lemma~\ref{lem:gr-cutoff},
\begin{equation}\label{eq:gr-annular-log}
     \|W_N\|_{L^{6/5}}\ \ll\ (1+N)^{\zeta}\,\calL(1+N)^{C_4}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Obvious attempt and its obstacle.} For fixed $k$ the iteration of Lemma~\ref{lem:gr-step}
costs a factor $(k-1)$ per step and $\log N/\log(1/a)$ steps, giving $N^{\log(k-1)/\log(1/a)}\le N^{\gamma}$
at best. With $k$ growing and $a=Ak^{-1/\zeta}$ the factor per step is $(k-1)a^{\zeta}\asymp A^{\zeta}$, a constant, but the step needs
the separated event to be \emph{exponentially} improbable uniformly in $k$, which is what Lemma~\ref{lem:gr-count} gives, and
the a priori bound on the exceptional event must not depend on the growing $k$.

\emph{A priori bound.} Fix $k_0$ large and $a_0$ with $s_{k_0}<a_0<1$, and $\gamma_0>0$ with $(k_0-1)a_0^{\gamma_0}\le1$.
By Proposition~\ref{prop:tr-annular} (\eqref{eq:annular}), for the whole family, $\|W_N\|_{5/4}\ll(1+N)^{\gamma_0}$ for every $N$. This bound does not
depend on the variable multiplicities below.

\emph{One step.} For large $N$ put $k=\lfloor N^{1/200}\rfloor$, $a=Ak^{-1/\zeta}$, $N'=\lceil aN\rceil$ and $\delta=k^{-14}$, so $N\ge k^{200}$.
Let $\mathcal E_N$ be the event of Lemma~\ref{lem:gr-step}. By Lemma~\ref{lem:gr-count}, $\PP(\mathcal E_N)\le\exp(-N^{3/5})$.
Off $\mathcal E_N$, \eqref{eq:gr-step} holds with the tail of $\Phi$ at distance $e^{\delta N}$ bounded by Lemma~\ref{lem:gr-cutoff}:
the error is $O(2^{n_N}\exp(-c\,e^{\delta N/2}))$, which is $O(2^{n_N}\exp(-c\exp(N/(2k^{14}))))$ and negligible in $L^{6/5}$ by the Poisson exponential formula, since $N/k^{14}\ge N^{1-14/200}$. On $\mathcal E_N$ use H\"older
with the fixed $5/4$ estimate: $\|W_N\1_{\mathcal E_N}\|_{6/5}\le\|W_N\|_{5/4}\PP(\mathcal E_N)^{5/6-4/5}\ll N^{\gamma_0}e^{-N^{3/5}/30}$.
Therefore
\[
        \|W_N\|_{6/5}\ \le\ (k-1)\|W_{N'}\|_{6/5}+O\big(e^{-cN^{3/5}}\big).
\]
(There is no circularity: the $5/4$ bound is fixed before the iteration at $6/5$, and $\frac56-\frac45=\frac1{30}$ is the gain
in the exponent.)

\emph{Iteration.} Put $g(N)=\|W_N\|_{6/5}/(1+N)^{\zeta}$. Since $N'\le aN+1$, one has $(k-1)((1+N')/(1+N))^{\zeta}\le\Lambda$ for an
absolute constant $\Lambda$ (it is $\le A^\zeta(1+o(1))$), and $N'\le N^{1-\eta}$ for a fixed $\eta>0$ (as $a\ll N^{-1/(200\zeta)}$) and $N$ large.
Hence $g(N)\le\Lambda g(N')+O(e^{-cN^{3/5}})$. Iterating until the scale is bounded takes $l=O(\log\log N)$ steps, and the cost
is $\Lambda^{l}=\calL(N)^{O(1)}$; the bounded final scale costs $O(1)$ since $\|W_n\|_{6/5}\ll1$ for $n$ bounded. The additive errors are
negligible. This is \eqref{eq:gr-annular-log}.
\end{proof}

\subsubsection*{Variable multiplicity in the suffix}

\begin{proposition}[The suffix observation with a logarithmic loss]\label{prop:gr-suffix-log}
There is an absolute constant $C_5$ such that the suffix observation of Section~\ref{sec:gr-setting} holds with $R_t^{\beta'}$ replaced by
$R_t^{\zeta}\calL(R_t)^{-C_5}$: uniformly in the model, in $Q$ and in $t\ge0$ with $R_t\to\infty$, with probability $1-o(1)$ the suffix has at least
$R_t^{\zeta}\calL(R_t)^{-C_5}$ subset sums in one interval of length $e^t$.
\end{proposition}

\begin{proof}
Write $R=R_t$. Use the very same coupling of the occupied intervals to Bernoulli selections with probabilities $1/j$ on
$R^6\le j\le\exp(R/2)$. Take $N_0=R/2$ and, as long as $N_i>(\log R)^2$, put
\[
   k_i=\lfloor N_i^{1/(2M_0)}\rfloor,\qquad b_i=\beta_{k_i}-k_i^{-6},\qquad N_{i+1}=b_iN_i,
\]
and use the block $(\exp N_{i+1},\exp N_i]$ of indices $j$. By \eqref{eq:gr-rough} and $\beta_k\ge\frac1{100}(k-1)^{-1/\zeta}$ there is $\eta'>0$ with
$N_i^{3/4}\le N_{i+1}\le N_i^{1-\eta'}$ at every step (as $1/(2M_0\zeta)<1/4$). So the last endpoint $N_l$ exceeds $6\log R$ for large $R$,
the blocks lie in $j\ge R^6$, and $l=O(\log\log R)$. The blocks are disjoint, so the events are independent. By Theorem~\ref{thm:grow-window}
(applicable since $\log D=N_i\ge k_i^{2M_0}\ge k_i^{M_0}$), block $i$ contains $k_i$ distinct subsets with a common sum with probability
$1-O(k_i^{-5})$; as $\min_ik_i\gg(\log R)^{1/M_0}$ and $l=O(\log\log R)$, all blocks succeed with probability $1-o(1)$. On this event choose one of the
$k_i$ subsets in each block: this gives $\prod_{i<l}k_i$ distinct subsets of the union, all with the same total index sum, hence (rounding as in the
suffix observation) sums of locations in one interval of length $e^t$. Finally $k_ib_i^{\zeta}\gg1$, because $b_i\ge\frac1{200}k_i^{-1/\zeta}$ for large $k_i$, so
\[
   \prod_{i<l}k_i\ \ge\ e^{-O(l)}\prod_{i<l}b_i^{-\zeta}=e^{-O(l)}(N_0/N_l)^{\zeta}\ \ge\ R^{\zeta}\calL(R)^{-C_5}
\]
for $C_5$ large, since $N_l\le(\log R)^2$ and $l=O(\log\log R)$.
\end{proof}

\subsubsection*{Proof of Theorem~\ref{thm:grow-main}, first part}

The obvious attempt is to repeat the proof of the exponents with $T^{\gamma}$ replaced by $f_+(T)$; the obstacle is that
the proofs of the mean and the tail used $\|Y_t\|\ll(1+N-t)^{\gamma}$ with the power of $N-t$ summed against geometric
weights, and with a logarithmic factor one must check that the polynomial-in-$\calL$ ratios are still absorbed. They are, because
$f_+$ is regularly varying.

\begin{proof}[Proof of the first three assertions of Theorem~\ref{thm:grow-main}]
Take $C\ge\max(C_4,C_5)+1$. In the independent model with $N=\lfloor T\rfloor+1$
bins, \eqref{eq:gr-band} and Proposition~\ref{prop:gr-annular-log} (applied to the bins from $t$ on) give
$\|Y_t\|_{6/5}\ll f_+(2+N-t)\le f_+(2+N)$. Since $Y_t$ is independent of $S_t$ and $\E e^{S_t}\ll1$, the mean satisfies
$\E\grsub\ll\sum_{t\le N+1}f_+(2+N-t)\ll Nf_+(N+2)\ll Tf_+(T)$.

For the tail put $\widetilde Y_t=Y_t/f_+(N+2)$, so that $\|\widetilde Y_t\|_{6/5}\ll1$, and let $w=v/f_+(N+2)\ge1$. Take $1<q<7/6$ and put
$\delta=6(q-1)<1$. By H\"older with exponents $6/5$ and $6$, subadditivity of $x\mapsto x^{\delta}$, independence, and
\eqref{eq:gr-exp-moment},
\[
 \E\Big[\widetilde Y_t\Big(\sum_{s\ge t}e^{S_s-S_t}\widetilde Y_s\Big)^{q-1}\Big]\le\|\widetilde Y_t\|_{6/5}
 \Big(\sum_{s\ge t}\E e^{\delta(S_s-S_t)}\|\widetilde Y_s\|_{6/5}^{\delta}\Big)^{1/6}\ll1,
\]
because $\E e^{\delta(S_s-S_t)}\ll e^{-c_\delta(s-t)}$ since $2^\delta-1<\delta$. Apply \eqref{eq:gr-telescoping} to
$g_t=e^{S_t}\widetilde Y_t\1_{\{S_t\le B\}}$: since $e^{qS_t}$ depends only on the bins before $t$,
\[
  \E\Big(\sum_tg_t\Big)^q\ll\sum_t\E e^{qS_t}\1_{\{S_t\le B\}}\ll e^{(q-1)B},
\]
by summing Lemma~\ref{lem:tr-renewal}(a),(c) over unit intervals $[u,u+1]$, $u\le B$. With the bound $\PP(\max_tS_t>B)\ll e^{-B}$ of Lemma~\ref{lem:tr-renewal}(b) and Markov's inequality,
$\PP(\sum_te^{S_t}\widetilde Y_t>w)\ll e^{-B}+e^{(q-1)B}w^{-q}\ll1/w$ for $e^B=w$. Hence $\PP(\grsub>v)\ll f_+(T)/v$ for all $v>0$ (trivially if $v<f_+(T)$); with $v=\calL(T)f_{+}(T)$, that is, with $C$ increased by one, this gives $\PP\{\grsub>f_+(T)\}\ll\calL(T)^{-1}=o(1)$,
the upper bound in probability.
The transfer to the three arithmetic models is the one of Step~4 in the proof of Theorem~\ref{thm:near-one} (for the mean: it is the case $p=1$, $z=1$ of \eqref{eq:weighted-moment}, where $D=0$, $R=H=T$) and
of the paragraph on the three models in the proof of Theorem~\ref{thm:weighted-tail} (for the tail, with $z=1$ and $\nu=1$): the multipliers (the factors $\tau(d)$ and $b+1$) have moments of order $1+\epsilon_1$ and enter only through them.

\emph{The lower bound in probability.} Let $w=f_-(T)=T^{\zeta}\calL(T)^{-C}$; we show $\PP_M(\Delta\le w)\to0$ in each of the three models $M$, uniformly in the field size. This is the argument of the proof of Theorem~\ref{thm:exponents} with Lemma~\ref{lem:tr-suffix} replaced by Proposition~\ref{prop:gr-suffix-log}; we write it out and check the hypotheses of each ingredient.

\emph{(1) Comparison.} Inequality \eqref{eq:tr-cmp-low} of Lemma~\ref{lem:tr-comparison} holds for every $w>0$ in each model, with $\sum_u\varpi_M(u)\le C_\varpi$ for an absolute constant $C_\varpi$, with $R_M\le2e^{-L/2}$ for integers and $R_M=0$ for permutations and polynomials. Thus
\[
   \PP_M(\Delta\le w)\ \le\ 2e^{-L/2}+C_\varpi\,\PP\big(\Delta^{\mathrm w}(\mathcal P_M^{\le L})\le w\big),
\]
where $\mathcal P_M^{\le L}$ is the Poisson list of Section~\ref{sec:tr-lists} (a Poisson number, of mean $1/\ell$, of copies of the point $\log\ell$ for each odd prime $\ell\le X$, in the integer model; of mean $1/j$ of copies of the point $j$ for each integer $j\le L$, in the permutation model and, by Remark~\ref{rem:tr-polylist}, in the polynomial model), and $\Delta^{\mathrm w}$ is the window count of Definition~\ref{def:tr-window}.

\emph{(2) Coupling with the selections.} Take the selection model of Definition~\ref{def:gr-suffix} at $z=1$ with $C_0=1$: independent selections at the sites $s$ with $1\le y_s\le Le^{-1}=e^{T-1}$ and odds $o_s$ ($=1/\ell$ for integers, $1/j$ for permutations, $I_j(Q)Q^{-j}$ for polynomials). Let $\mu_s$ be the Poisson mean of the list $\mathcal P_M^{\le L}$ at the point $y_s$; then $\mu_s=o_s$ for integers and permutations, and $\mu_s=1/j\ge I_j(Q)Q^{-j}=o_s$ for polynomials by $jI_j(Q)\le Q^{j}$ (fact (N5)). Since $x\mapsto x/(1+x)$ is increasing and $x/(1+x)\le1-e^{-x}$ for $x\ge0$,
\[
    \PP(\eta_s=1)=\frac{o_s}{1+o_s}\ \le\ \frac{\mu_s}{1+\mu_s}\ \le\ 1-e^{-\mu_s}=\PP(\text{the list has at least one point at }y_s).
\]
The sites are independent in both models, so the two can be coupled so that every selected site carries a point of the Poisson list. The selected list (one copy of $y_s$ for each selected $s$) is then a sublist of $\mathcal P_M^{\le L}$, and the window count does not decrease when points are added to a list (Definition~\ref{def:tr-window} and the remark after it). Hence $\PP(\Delta^{\mathrm w}(\mathcal P_M^{\le L})\le w)\le\PP(\Delta^{\mathrm w}(\text{selection})\le w)$.

\emph{(3) The suffix at $t=0$.} Apply Proposition~\ref{prop:gr-suffix-log} at $t=0$. Its hypotheses are met: the selection model is the one of Definition~\ref{def:gr-suffix} at $z=1$; $t=0$ is allowed, and the suffix at $t=0$ consists of all selected points, because every site used has $y_s\ge1=e^0$; and $R_0=T-C_0=T-1\to\infty$. The proposition gives, uniformly in the model and in $Q$, a function $\eta(T)\to0$ such that with probability at least $1-\eta(T)$ the selected points have at least $N_*=(T-1)^{\zeta}\calL(T-1)^{-C_5}$ subsets whose sums lie in one interval of length $e^0=1$. Two windows $(x,x+1]$ cover such an interval, so on this event $\Delta^{\mathrm w}(\text{selection})\ge N_*/2$. Finally $N_*/2>w$ for $T\ge T_0$: the ratio $(N_*/2)/w$ is at least $\frac12(1-1/T)^{\zeta}\,\calL(T)^{C-C_5}$ because $\calL(T-1)\le\calL(T)$, and it tends to infinity as $C\ge C_5+1$.

Combining (1)--(3), $\PP_M(\Delta\le f_-(T))\le2e^{-L/2}+C_\varpi\,\eta(T)=o(1)$, uniformly in $Q$. Together with the upper bound this is the first assertion of the theorem.
\end{proof}

The two remaining assertions of Theorem~\ref{thm:grow-main}, the tail in the range of Theorem~\ref{thm:tail-transition} and the lower bound for the
mean, are the case $z=1$ of Theorem~\ref{thm:weighted-tail} (for the mean: integrate the lower tail over $dT/4\le\log v\le dT/2$);
that proof is given in Section~\ref{sec:gr-tail} and uses only the results above.

The constants are uniform in the field size $Q$ and, since only the bin hypotheses enter, in the model. The theorem is used with $z=1$ in Theorem~\ref{thm:gr-weighted} and, after the two
losses of Section~\ref{sec:gr-losses} have been removed, in Section~\ref{sec:constant-factors}, which proves Theorem~\ref{thm:A}.

\subsection{The intensity parameter}
\label{sec:intensity}

Weighting the three models by $z^{\omega}$ multiplies every Poisson mean of the independent models by $z$: each prime
factor, cycle or irreducible factor is present with odds $z$ times its original odds. The random set whose subset sums we
study is then $\calA_z$, which contains each integer $j\ge2$ independently with probability $z/j$ (for $z<2$ this is below one).
Everything proved so far for $z=1$ has an analogue for $z$ near one, and we have already seen in Section~\ref{sec:gr-near}
that for fixed multiplicity the extra factor $z$ costs nothing. What changes is the exponent: the threshold at which $m$ equal
sums appear, and with it the exponent $\zeta$, now depend on $z$. This subsection defines the dependence and proves that it is
Lipschitz, by a change of the time variable that transports a good flag at one intensity to a good flag at another.

\begin{definition}[Thresholds and exponent at intensity $z$]\label{def:intensity}
Let $|z-1|\le10^{-4}$. For $m\ge2$ and $0<c<1$ let $E^{z}_m(c,D)$ be the event that $\calA_z\cap(D^{c},D]$ contains $m$
distinct subsets with a common sum; $c$ is \emph{good} for $m$ at intensity $z$ if $\PP(E^z_m(c,D))\to1$ as $D\to\infty$, and
\[
   \beta_m(z)=\sup\{c\in(0,1):\ c\text{ is good for }m\text{ at intensity }z\}.
\]
An entropy flag satisfies the \emph{weak condition at intensity $z$} if
$\surplus_z(W)=\int_0^1\big[z\,H(X_t\bmod W_t)-\dim(V_t/W_t)\big]\dd t\ge0$ for every subflag $W$, and
$s_m(z)$ is the supremum of the times by which such a flag separates $m$ rows. Finally
\[
    \zeta(z)=\sup_{m\ge2}\frac{\log m}{\log(1/\beta_m(z))},\qquad \zeta(1)=\zeta .
\]
The logarithmic bounds of this section are expressed with
\begin{equation}\label{eq:gr-fz}
    f_{\pm,z}(x)=x^{\zeta(z)}\calL(x)^{\pm C}\qquad(x\ge1),
\end{equation}
where the constant $C>0$ is the one of Theorem~\ref{thm:grow-main}, increased by a fixed amount where the proofs say so, and $f_\pm=f_{\pm,1}$. We also write $u(z)=1-1/(z\log3)$.
\end{definition}

For $z=1$ these are the objects of \pI{Sections~2} and~\pI{3}. We shall prove below that the product rule
and the restriction rule persist, so $\zeta(z)$ is also the limit as $m\to\infty$.

\subsubsection*{The entropy arguments under scaling}

The theory of \pI{Sections~2}--\pI{3} is changed by multiplying every entropy by $z$.
The following proposition collects what survives; the proof is a list of checks, in the order of the earlier sections.

\begin{proposition}[Fixed multiplicity at intensity $z$]\label{prop:gr-scaling}
Let $|z-1|\le10^{-4}$ and $k\ge2$.
\begin{enumerate}[label=(\alph*)]
\item\label{gr-sc-prog} $\beta_k(z)$ is the supremum of the endpoints of strict partition flags at intensity $z$, that is, of flags with
$\sum_j(c_j-c_{j+1})(zH(X_j\bmod W_j)-\delta_j)>b\,\delta_m$ for every subflag with some $\delta_j>0$; equivalently of the
$b>0$ for which a tree and times $T_v\in[b,1]$ satisfy $z\int_b^1\pressure_t(p)\dd t\ge\sum_vp_vT_v$ for all prices in the cone \pI{(3.8)}.
\item\label{gr-sc-sep} $\beta_k(z)\le s_k(z)\le8000\,\beta_k(z)$; $\beta_{k+1}(z)\le\beta_k(z)$, $\beta_{kl}(z)\ge\beta_k(z)\beta_l(z)$, and
$s_{(j-1)(k-1)+1}(z)\le s_j(z)s_k(z)$. Also $\beta_2(z)=u(z)>1/12$.
\item\label{gr-sc-lim} The limit $\lim_{m\to\infty}\log m/\log(1/\beta_m(z))$ exists and equals $\zeta(z)$; moreover
$\beta_k(z)\le k^{-1/\zeta(z)}$ and $(k-1)^{-1/\zeta(z)}\le s_k(z)$, so
\[
 \frac1{8000}(k-1)^{-1/\zeta(z)}\le\beta_k(z)\le k^{-1/\zeta(z)},\qquad s_k(z)\le8000\,\beta_k(z).
\]
The exponent $\zeta(z)$ is bounded above and away from zero, and $1/\zeta(z)<4$ uniformly.
\item\label{gr-sc-eps} For flags that are $\epsilon$-feasible at intensity $z$ (with $\surplus_z$ in Definition~\ref{def:gr-feasible}) the price inequality reads
$z\int_b^1\pressure_t(p)\dd t\ge\sum_vp_vT_v-k\epsilon\max_vp_v$, and the conclusions of Corollary~\ref{cor:gr-positive} and
Proposition~\ref{prop:gr-zero} hold with $\beta_k(z)$, $\zeta(z)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Scaling the program.} Multiplying all entropies, including the mutual informations, by $z$ in
\pI{Lemma~3.5} leaves the common-quotient calculation unchanged, so the weak condition at intensity $z$ gives
$\sum_vp_vT_v\le z\int_0^1\sum_v[p_vH(D_v\mid A_v,B_v)-J_v]\dd t$; the pointwise inequality \pI{(3.9)} does not involve $z$, so
$\sum_vp_vT_v\le z\int_0^1\pressure_t(p)\dd t$ on the cone. The maximizing laws and orders, and the conditional entropy bounds of
\pI{Lemma~3.7} and \pI{Lemma~3.9}, are unchanged. The price minimization and the delays use $zh_v$ in the integrals, and
the constants that decide the signs are, for $|z-1|\le10^{-4}$,
\[
   \tfrac32z\log2>1.039,\qquad\tfrac12z(\log2+\log3)<0.90,\qquad c'(z\log3-1)<z\kappa-0.0007,
\]
for both $c'=c=7/5$ and the narrower cone $c'=29/20$ of Proposition~\ref{prop:gr-zero}. So a coordinate credit $zh_v$ exceeds $1.039$
before a child activates and is below $0.90$ afterwards, and a parent gains more from an erasure than its child loses. The terminal-price argument at zero
has coefficient $(1-c/c')(1-1/c')(\frac32z\log2-1)>0.00042$, at a loss of at most $z\log3/4000$ per unit of $a\sum_vp_v$. This gives
\ref{gr-sc-prog} and the comparison $s_k(z)\le8000\beta_k(z)$ (by the proof of Proposition~\ref{prop:gr-zero} with $\epsilon=0$, which shows that
a weak flag separating by time $a$ gives $\beta_k\ge a/8000$).

\emph{Necessity and sufficiency.} For the inequality $\beta_k(z)\le s_k(z)$ realize $\calA_z$ as the occupied sites of a Poisson process with means
$-\log(1-z/j)$ at the integers $j\ge j_0$ (a bounded initial segment is omitted). The bin prefix means are $zt+O(1)$ and the one-point
densities are $O(e^{-j})$. In the proof of \pI{Lemma~2.5} we condition on counts within $\xi N$ of $zN/m$, so the entropy bound for the projected word
has $zN/m$ as the main coefficient, the density bound \eqref{eq:gr-density} is unchanged, and the surplus that results is $\surplus_z$. The limiting argument at fixed $k$ goes through.
For sufficiency (\pI{Lemma~3.2}) replace the list weights $(a-1)^{-1}$ by $(a-z)^{-1}$ and multiply the harmonic sums
in \pI{(3.5)} by $z$; the whole-cell proof works with the new surplus, and the fresh pairs still have probabilities bounded below at fixed multiplicity.
The product rule and the restriction rule have the same proofs as in \pI{Lemma~2.1} and \pI{Lemma~2.7}, since projection to a subset of rows
preserves the weak condition at intensity $z$ (the proof there does not use the value of the factor in front of $H$).

\emph{The two-row case and the elementary bounds.} For $k=2$ a single split of price $p$ has pressure $p\log3$ while it is active, so the program of \ref{gr-sc-prog} reads
$zp\log3(1-b)\ge p$, that is $b\le u(z)$; hence $\beta_2(z)=u(z)$, which exceeds $1/12$ for $|z-1|\le10^{-4}$ ($u(1)=0.08976\ldots$). In the elementary bound of
\pI{Lemma~2.3} the test of a nested pair of splits reads $0\le(T_v-T_w)(z\log3-1)+T_w(z\log7-2)$, that is $T_w\le r_zT_v$ with
$r_z=(z\log3-1)/(1-z\log(7/3))<0.7$, so $\beta_k(z)\le s_k(z)\le0.7^{\lceil\log_2k\rceil-1}$ for $k\ge3$; together with $\beta_2(z)=u(z)$ for $k=2$ this shows that the exponent $\zeta(z)$ is bounded above uniformly, while
$\beta_2(z)>1/12$ bounds it below by $\log2/\log12>1/4$, which gives $1/\zeta(z)<4$.

\emph{The limit.} The proof of \pI{Proposition~2.8} uses only the product rule, monotonicity and the restriction rule, and goes through. This gives \ref{gr-sc-lim}, with the lower
bound for $\beta_k(z)$ from $s_k(z)\le8000\beta_k(z)$. For \ref{gr-sc-eps} redo Lemma~\ref{lem:gr-price} with $\surplus_z$: each test still costs at most $\epsilon$, the margin for lowering the
lower limit is $z\log3\max_vp_v$ per unit time, and the numerical constants are those above.
\end{proof}

\subsubsection*{Changing the time variable}

The idea of the Lipschitz estimate is to take the best flag at intensity $z$ and to produce from it a flag at intensity $z'$ by
changing the time variable $t$ to $t^{\,r}$, keeping all spaces and laws; the exponent $r$ is chosen so that every coordinate test still holds, and the
endpoint $b$ becomes $b^{\,r}$.

\begin{lemma}[Transporting a flag between intensities]\label{lem:gr-time-change}
Let $z,z'$ be in the neighbourhood of one, $k\ge3$, and let $r>0$. Suppose that $(z,z',r)$ is one of
\begin{enumerate}[label=(\roman*)]
\item $z=z_1<z'=z_2$ and $r=\log u(z_2)/\log u(z_1)$ (so $r<1$);
\item $z=z_2>z'=z_1$ and $r=1+\theta$, $\theta=200(z_2-z_1)$.
\end{enumerate}
Then $\beta_k(z')\ge\beta_k(z)^{\,r}$.
\end{lemma}

\begin{proof}
Let $b<\beta_k(z)$. Use the strict partition flag at intensity $z$ with endpoint $b$ given by the price program and the delays
(Proposition~\ref{prop:gr-scaling}\ref{gr-sc-prog} and \pI{Section~3.8}), keeping the conditional entropy functions $h_v(t)$ of the coordinates \emph{before} the laws on each
stage are mixed. For a split $v$ activated at $T_v$ put $f_v(s)=z\,h_v(T_vs)\1_{\{T_vs>b\}}$ for $0<s\le1$ (zero when inactive). The tests of the delay construction give
$\int_0^1f_v>1$ (this is $g_v>0$, \pI{(3.18)}); also $0\le f_v\le z\log3$; and there is $\tau\in[0,1]$, the time of the first child
activation divided by $T_v$ (or $b/T_v$ if no child splits), with $f_v\le0.90$ on $s<\tau$ and $f_v\ge1.039$ on $s>\tau$, by \pI{Lemma~3.7} and the constants of
Proposition~\ref{prop:gr-scaling}.

Keep the spaces and laws, change every time $t$ to $t^{\,r}$ and the intensity to $z'$. In the new variable the credit of $v$ is $z'h_v$, and by the substitution $t=T_vs$, the endpoint test
$\int_{b^r}^{T_v^r}z'h_v\dd t'>T_v^r$ and the prefix tests $\int_{z_0^r}^{T_v^r}(z'h_v-1)\dd t'>0$ become
\[
   \frac{z'}z\int_0^1rs^{r-1}f_v(s)\dd s>1,\qquad
   \int_{s_0}^1\Big(\frac{z'}zf_v(s)-1\Big)rs^{r-1}\dd s>0\quad(b/T_v\le s_0<1).
\]
Since $|z'/z-1|\le3\cdot10^{-4}$, the function $\frac{z'}zf_v-1$ is negative on $s<\tau$ and positive on $s>\tau$: one sign change. Hence the prefix integral, as a function of $s_0$, first
increases (from zero at $s_0=1$) and then decreases, so its minimum over $s_0$ is at an endpoint: it is positive near $s_0=1$, and at $s_0=b/T_v$ it equals $E-1+(b/T_v)^r$, where $E$ is the left side of the first display, because $f_v=0$ below $b/T_v$ and $\int_{b/T_v}^1rs^{r-1}\dd s=1-(b/T_v)^r$. This is positive once $E>1$. So it suffices to prove the first display at each split.

\emph{Case (i).} Here $r<1$, so the weight $w(s)=rs^{r-1}$ is decreasing. The function $f_0=z_1\log3\cdot\1_{(u(z_1),1]}$ has mass exactly one, because $1-u(z_1)=1/(z_1\log3)$. For $f=f_v$
we have $0\le f\le z_1\log3$ and $\int f>1=\int f_0$, hence $(f-f_0)(w-w(u(z_1)))\ge0$ pointwise: on $s>u(z_1)$ both factors are $\le0$ and on $s<u(z_1)$ both are $\ge0$. Integrating,
$\int(f-f_0)w\ge w(u(z_1))\int(f-f_0)>0$. Therefore
\[
  \frac{z_2}{z_1}\int fw>z_2\log3\int_{u(z_1)}^1rs^{r-1}\dd s=z_2\log3\,(1-u(z_1)^r)=z_2\log3\,(1-u(z_2))=1,
\]
because $u(z_1)^r=u(z_2)$ by the choice of $r$ and $1-u(z_2)=1/(z_2\log3)$.

\emph{Case (ii).} Here $r=1+\theta>1$ and $z'/z=z_1/z_2$, so the first display is $\int_0^1(1+\theta)s^{\theta}f\dd s>z_2/z_1$.
Put $F(t)=\int_t^1(f-1)\dd s$. Then $F(0)>0$, $F(1)=0$, $F$ is increasing on $[0,\tau]$ (as $f\le0.90$ there) with $F(t)\ge F(0)+0.1t$, and decreasing on $[\tau,1]$ with $F(t)\ge0.039(1-t)$. In particular
$F(t)\ge0.039\min(t,1-t)$ on $[0,1]$. Integrating by parts, with $\int_0^1(1+\theta)s^\theta\dd s=1$,
\[
 \int_0^1(1+\theta)s^{\theta}(f-1)\dd s=(1+\theta)\theta\int_0^1s^{\theta-1}F(s)\dd s\ \ge\ 0.039\,\theta\int_0^1\min(s,1-s)\dd s=\frac{0.039\,\theta}4,
\]
using $s^{\theta-1}\ge1$ for $\theta\le1$. As $0.039\theta/4=1.95(z_2-z_1)>z_2/z_1-1$, we get $\int(1+\theta)s^\theta f>z_2/z_1$.

In both cases the end integrals exceed one at every split, so the prefix and endpoint tests hold for the transported coordinate flag at intensity $z'$ with endpoint $b^{\,r}$. The grading and reflection argument of \pI{Section~3.9}, now with
$z'h_v$, and the final mixing of the laws on each stage (which only increases entropies) turn it into a strict partition flag at intensity $z'$ with endpoint $b^{\,r}$. By Proposition~\ref{prop:gr-scaling}\ref{gr-sc-prog},
$\beta_k(z')\ge b^{\,r}$. Let $b\uparrow\beta_k(z)$.
\end{proof}

\begin{remark}[A sharper constant in case (ii)]\label{rem:gr-theta21}
The constant $200$ in case (ii) can be lowered to $21$; \pI{Section~4.14} uses this.
With $t_0=0.039/0.139$ the bounds in the proof give $F(t)\ge\min(0.1t,\,0.039(1-t))$, and the
right side is $0.1t$ for $t\le t_0$ and $0.039(1-t)$ for $t\ge t_0$. Evaluating
$(1+\theta)\theta\int_0^1s^{\theta-1}F(s)\,\dd s$ with this lower bound in place of $F$ gives
\[
 0.1\,\theta\,t_0^{\theta+1}+0.039\big[(1+\theta)(1-t_0^{\theta})-\theta(1-t_0^{\theta+1})\big]
 =0.039\,(1-t_0^{\theta}),
\]
because $0.1t_0=0.039(1-t_0)$. Since $\log(1/t_0)>1.26$ and $1-e^{-u}\ge u/(1+u)$, this is at
least $0.039\cdot1.26\,\theta/(1+1.26\theta)$. For $\theta=21(z_2-z_1)$ and $z_2-z_1\le2\cdot10^{-4}$
it exceeds $1.026\,(z_2-z_1)>1.0001\,(z_2-z_1)\ge(z_2-z_1)/z_1=z_2/z_1-1$. Hence
$\beta_k(z_1)\ge\beta_k(z_2)^{1+21(z_2-z_1)}$, and as in the proof of
Theorem~\ref{thm:intensity-lipschitz},
\begin{equation}\label{eq:gr-theta21}
   \zeta(z_2)\ \le\ \big(1+21(z_2-z_1)\big)\,\zeta(z_1)\qquad(z_1<z_2,\ |z_i-1|\le10^{-4}).
\end{equation}
\end{remark}

\begin{theorem}[$\zeta$ is strictly increasing and Lipschitz]\label{thm:intensity-lipschitz}
The function $\zeta(z)$ is strictly increasing and Lipschitz for $|z-1|\le10^{-4}$, with Lipschitz inverse on its image. More precisely, for $z_1<z_2$ in this
neighbourhood, with $u(z)=1-1/(z\log3)$,
\begin{equation}\label{eq:gr-lipschitz}
  \frac{\log u(z_1)}{\log u(z_2)}\ \le\ \frac{\zeta(z_2)}{\zeta(z_1)}\ \le\ 1+200(z_2-z_1).
\end{equation}
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:gr-time-change}. In case (i), $\beta_k(z_2)\ge\beta_k(z_1)^r$ for every $k$ with $r=\log u(z_2)/\log u(z_1)$, so
$\log(1/\beta_k(z_2))\le r\log(1/\beta_k(z_1))$, hence $\log k/\log(1/\beta_k(z_2))\ge r^{-1}\log k/\log(1/\beta_k(z_1))$; the supremum over $k$ gives $\zeta(z_2)\ge\zeta(z_1)/r$,
the left inequality of \eqref{eq:gr-lipschitz}. In case (ii) with the roles $z=z_2$, $z'=z_1$: $\beta_k(z_1)\ge\beta_k(z_2)^{1+\theta}$, hence
$\zeta(z_1)\ge\zeta(z_2)/(1+\theta)$, the right inequality. The right inequality is the Lipschitz bound for $\zeta$, because $\zeta(z_1)$ is bounded
(Proposition~\ref{prop:gr-scaling}\ref{gr-sc-lim}). For the left side, both logarithms are negative and $|\log u(z_1)|>|\log u(z_2)|$, and $(\log u)'(z)=1/(z^2\log3\,u(z))\ge9$ on the neighbourhood while $|\log u|\le\log12$. Hence
\[
 \frac{\log u(z_1)}{\log u(z_2)}-1=\frac{\log u(z_2)-\log u(z_1)}{|\log u(z_2)|}\ \ge\ \frac{9(z_2-z_1)}{\log12}\ >\ 3(z_2-z_1),
\]
so $\zeta(z_2)-\zeta(z_1)\ge3(z_2-z_1)\zeta(z_1)\ge c(z_2-z_1)$ with $c>0$, because $\zeta$ is bounded away from zero.
\end{proof}

The Lipschitz bound is used in Section~\ref{sec:constant-factors} to pass between neighbouring intensities. It says that the exponent moves at a bounded rate when the
weights $z^{\omega}$ are tilted, which is why the weighted estimates of the next subsections can use the exponent $\zeta(z)$ of the weight.

\subsubsection*{The inputs at intensity $z$}

The three inputs of Section~\ref{sec:gr-grow} (the window, the annular estimate and the suffix observation)
were proved at intensity one. The obvious attempt is to multiply every Poisson mean by $z$ and to quote the
proofs; this does not suffice, because the thresholds $\beta_k$ in the window, and hence the growth rate of the
annular iteration, are those of intensity one, while at intensity $z$ the count of equal sums is governed by
$\beta_k(z)$. The observation that repairs this is that intensity enters every entropy inequality of
Sections~\ref{sec:gr-eps} and~\ref{sec:gr-grow} only as a factor in front of the entropies, which is
exactly the scaling handled in Proposition~\ref{prop:gr-scaling}; the counting of records, the density bounds and the
combinatorics of the correction do not involve $z$.

\begin{proposition}[The three inputs at intensity $z$]\label{prop:gr-weighted-inputs}
There are $\epsilon_0>0$ and absolute constants $M_0$, $C_4$, $C_5$ such that, uniformly in $|z-1|\le\epsilon_0$:
\begin{enumerate}[label=(\alph*)]
\item\label{gr-wi-window} the statements of Theorem~\ref{thm:grow-window} hold for the random set $\calA_z$ of
Definition~\ref{def:intensity}, with $\beta_k(z)$ in place of $\beta_k$ and $\mathcal H^{z}_k$ in place of $\mathcal H_k$;
\item\label{gr-wi-annular} for every Poisson bin model at intensity $z$ (Definition~\ref{def:gr-poisson}) and the cutoffs of Lemma~\ref{lem:gr-cutoff},
\[
   \|W_N\|_{L^{6/5}}\ \ll\ (1+N)^{\zeta(z)}\calL(1+N)^{C_4};
\]
\item\label{gr-wi-suffix} in the suffix observation with the odds multiplied by $z$, with probability $1-o(1)$ the suffix has at least $R_t^{\zeta(z)}\calL(R_t)^{-C_5}$
subset sums in one interval of length $e^t$, uniformly in $t\ge0$ with $R_t\to\infty$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(a).} We go through the lemmas of Section~\ref{sec:gr-grow} in order and record where $z$ enters. Realize $\calA_z$ as the occupied sites of a Poisson process with means $-\log(1-z/j)$ at $j\ge2$; the bin counts are independent Poisson variables with prefix means $zt+O(1)$.

\emph{Counting spans} (Lemma~\ref{lem:gr-count}). The level totals have mean $zN/m+O(1)$ and the tail bound is unchanged. The word entropy has $zN/m+O(\xi N)$ positions per level, so \eqref{eq:gr-word} becomes
$H_{\rm word}\le\frac{zN}m\sum_iH(\mu_i\bmod Q_i)+O(km\xi N)$. The density recursion \eqref{eq:gr-density} bounds the probability of the reduced partial sums by volumes of balls in the quotient at level $i$; it does not involve the intensity (it uses the unit-interval bound for single points and the logarithmic width $N/m$ of the level). So \eqref{eq:gr-feasible-bound} holds with $H(\mu_i\bmod Q_i)$ replaced by $zH(\mu_i\bmod Q_i)$, which is the quantity $\surplus_z$ of Definition~\ref{def:intensity} up to the same errors. The conclusion of the proof applies Proposition~\ref{prop:gr-scaling}\ref{gr-sc-eps} in place of Proposition~\ref{prop:gr-zero} and Corollary~\ref{cor:gr-positive}: with $a=Ak^{-1/\zeta(z)}$ no $\epsilon$-feasible flag at intensity $z$ separates by time $a$, and an $\epsilon$-feasible flag with endpoint $b$ forces $\beta_k(z)\ge b-k^{-9}/(z\log3)$. Hence both $\mathcal E_{\rm sep}$ and $\mathcal E_{\rm win}$ have probability at most $\exp(-N^{3/5})$, and the upper half of the window theorem follows as before.

\emph{The strict flag} (Lemma~\ref{lem:gr-strict}). By Proposition~\ref{prop:gr-scaling}\ref{gr-sc-prog} there is a program with endpoint above $\beta_k(z)-k^{-6}/8$. Lowering the lower limit adds at least $(k^{-6}/8)\,z\log3\max_vp_v$; the price minimisation gives $G(p)=k-1$ and $\max_vp_v\le8k^7/(z\log3)$; the insertion of room is unchanged; and in Step 4 the credit of a coordinate is $zh_v$, which is at least $\frac32z\log2>1.039$ before a child activates and at most $0.90$ afterwards (constants of Proposition~\ref{prop:gr-scaling}), so the margins $k^{-9}$ persist. The result is \eqref{eq:gr-trim} with $zH_{\mu_j}(U_j)$ on the left.

\emph{Dense vectors and the correction} (Lemma~\ref{lem:gr-dense}, Lemma~\ref{lem:gr-hit}). In the information integral every cell of $\calA_z$ carries weight $z$ times the harmonic weight, since the means are $z/a$; so $zH_{\mu_j}$ replaces $H_{\mu_j}$, which is what \eqref{eq:gr-trim} controls, and \eqref{eq:gr-moment} holds unchanged with the same $M$. In Lemma~\ref{lem:gr-hit} the suffix counts have means $zh+O(1/A)\ge.99h$ for $|z-1|\le\epsilon_0$ (so that the first event of $\Omega$ has probability bounded below by Chernoff's bound, with $.97$ unchanged), the atoms of the conditional laws are $O(1/(Ae^j))$ with the list weights $(a-z)^{-1}$, and the second-moment computation does not use the intensity. The completion of the proof of Theorem~\ref{thm:grow-window} is unchanged. This proves \ref{gr-wi-window}, with $M_0$ the maximum of its values over the (compact) range of $z$ it is applied to; in fact it is one absolute constant, since each lemma gives an explicit power of $k$.

\emph{(b).} The a priori estimate $\|W_N\|_{5/4}\ll(1+N)^{\gamma_0}$ holds uniformly for $|z-1|\le\epsilon_0$ by Lemma~\ref{lem:gr-annular-z}. In the proof of Proposition~\ref{prop:gr-annular-log} take $k=\lfloor N^{1/200}\rfloor$ and $a=Ak^{-1/\zeta(z)}$, with the separated event of the counting-spans lemma at intensity $z$ in \ref{gr-wi-window}. The cutoffs do not depend on $z$. Each step then costs $(k-1)a^{\zeta(z)}\asymp A^{\zeta(z)}$, bounded uniformly because $\zeta(z)$ is bounded above (Proposition~\ref{prop:gr-scaling}\ref{gr-sc-lim}), and the number of iterations is $O(\log\log N)$ as before.

\emph{(c).} Multiplying the odds by $z$ multiplies the first-order sum of the occupancy probabilities of the intervals $[bj,b(j+1))$ by $z$ and does not change the quadratic error; the occupied intervals are then coupled to independent selections of probability $z/j$ with error $o(1)$. The growing-block argument of Proposition~\ref{prop:gr-suffix-log} applies with $\beta_{k_i}(z)-k_i^{-6}$ in the block endpoints, by \ref{gr-wi-window}, and the product of the multiplicities is $\ge R^{\zeta(z)}\calL(R)^{-C_5}$ because $k_ib_i(z)^{\zeta(z)}\gg1$ (the lower bound of Proposition~\ref{prop:gr-scaling}\ref{gr-sc-lim}).
\end{proof}

\subsubsection*{Weighted normal order and moments}

Three elementary properties of the functions $f_{\pm,z}$ will be used repeatedly; the upper bounds
below use the annular quantity only through $\|W_N\|_{6/5}\ll f_{+,z}(1+N)$ and these properties.

\begin{lemma}[Elementary properties of $f_{\pm,z}$]\label{lem:gr-f}
Let $f=f_{+,z}$ or $f_{-,z}$, with exponent $\zeta=\zeta(z)\in(1/4,\zeta_{\max}]$ and a constant $C$. For $x\ge y\ge1$:
\begin{enumerate}[label=(\roman*)]
\item $f_{+,z}$ is increasing on $[1,\infty)$, and $f_{-,z}$ is increasing on $[e^{C/\zeta},\infty)$;
\item $f(x)\le(x/y)^{\zeta+C}f(y)$ for $f=f_{+,z}$, and $f_{-,z}(x)\le(x/y)^{\zeta}f_{-,z}(y)$;
\item $|\sigma\log f(B)|\le(\zeta+C)\,c_1$ whenever $B\ge1$ and $0\le\sigma\le c_1/B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The logarithmic derivative of $f_{\pm}$ is $\frac1x(\zeta\pm C/\calL(x))$. (ii) $\calL(x)=\calL(y)+\log(x/y)\le\calL(y)\,(x/y)$ as $\calL(y)\ge1$ and $\log s\le s-1$; for $f_{-,z}$ use $\calL(x)\ge\calL(y)$. (iii) $|\log f(B)|\le(\zeta+C)\log(e B)$ and $\log(eB)/B\le1$.
\end{proof}

\begin{remark}[Upper bounds with an abstract majorant]\label{rem:gr-majorant}
Let $f_+:[1,\infty)\to[1,\infty)$ be nondecreasing with $f_+(1)=1$ and satisfy (ii) and (iii) of Lemma~\ref{lem:gr-f} for the exponent $\zeta=\zeta(z)$ and some constant $C_+\ge0$ in place of $C$, that is, $f_+(x)\le(x/y)^{\zeta+C_+}f_+(y)$ for $x\ge y\ge1$ and $|\sigma\log f_+(B)|\le(\zeta+C_+)c_1$ for $B\ge1$, $0\le\sigma\le c_1/B$. Suppose that the annular estimate holds in the form $\|W_N\|_{L^{6/5}}\ll f_+(1+N)$ for the bin models at intensity $z$. Then the upper bounds of Theorem~\ref{thm:weighted-tail}, of \eqref{eq:weighted-moment} (including $\E_z\Delta^{1/2}\ll f_+(T)^{1/2}$) and of Theorem~\ref{thm:grow-main} (the mean and the tail $\PP\{\Delta>v\}\ll\min(1,f_+(T)/v)$) hold with $f_{+,z}$ replaced by $f_+$, and $\PP_z\{\Delta>Mf_+(T)\}\ll M^{-1/2}$ for every $M\ge1$. In particular this applies to $f_+(x)=x^{\zeta(z)}$ as soon as $\|W_N\|_{L^{6/5}}\ll(1+N)^{\zeta(z)}$: this function is nondecreasing, equal to $1$ at $x=1$, satisfies (ii) with $C_+=0$, and (iii) because $B^{\zeta\sigma}\le B^{\zeta c_1/B}\le e^{\zeta c_1/e}$.

The statement is checked by going through the proofs of the three upper bounds and listing every place at which the annular estimate or the function $f_{+,z}$ enters.
\begin{enumerate}[label=(\alph*)]
\item \emph{The annular estimate} enters only once in each proof, as $\|Y_t\|_{6/5}\ll f_+(2+N-t)$, the variable $Y_t$ having the law of $W_{N-t}(\Phi_t)$ for the bins from $t$ on: in the proof of Theorem~\ref{thm:grow-main} (first sentence; at $z=1$ the input is Proposition~\ref{prop:gr-annular-log}), in the proof of Theorem~\ref{thm:gr-weighted} (upper bound, independent model) and in the proof of Theorem~\ref{thm:weighted-tail} (first paragraph of the upper bound); in the last two it is Proposition~\ref{prop:gr-weighted-inputs}\ref{gr-wi-annular}. For an abstract $f_+$ this is the hypothesis $\|W_{N-t}\|_{6/5}\ll f_+(1+N-t)\le f_+(2+N-t)$ (monotonicity). Every other ingredient (the band inequality \eqref{eq:gr-band}, the independence of $Y_t$ and $S_t$, \eqref{eq:gr-exp-moment}, \eqref{eq:gr-telescoping}, Lemma~\ref{lem:gr-q-process}, the three-model transfer of Step~4 of Theorem~\ref{thm:near-one}, and the normalisations) does not involve the annular estimate.
\item \emph{Theorem~\ref{thm:grow-main}.} For the mean, $\E\grsub\ll\sum_{t\le N+1}f_+(2+N-t)\le(N+2)f_+(N+2)$ uses the independence of $Y_t$ and $S_t$, $\E e^{S_t}\ll1$ and monotonicity of $f_+$, and then $f_+(N+2)\ll f_+(T)$ by (ii) (with $N\le T+1$). For the tail, $\widetilde Y_t=Y_t/f_+(N+2)$ satisfies $\|\widetilde Y_t\|_{6/5}\ll1$ again by monotonicity, and nothing else about $f_+$ is used up to $\PP(\grsub>v)\ll f_+(T)/v$. The only step that uses the special form is the last sentence of that paragraph, where $v=\calL(T)f_+(T)$ makes the bound $o(1)$; for an abstract $f_+$ one takes $v=Mf_+(T)$ and obtains $\PP\{\Delta>Mf_+(T)\}\ll1/M$.
\item \emph{Equation \eqref{eq:weighted-moment}.} For $p\le1$ the bound $\E(\sum_te^{S_t}Y_t)^p\ll\sum_te^{Dt}f_+(2+N-t)^p$ uses $\E Y_t^p\le\|Y_t\|_{6/5}^p$ and monotonicity. For $p>1$ the same holds with the H\"older step of Step~1 of Theorem~\ref{thm:near-one}: the factor $\E(\sum_{s\ge t}e^{S_s-S_t}Y_s)^{\delta}\ll\sum_{s\ge t}e^{-c(s-t)}f_+(2+N-s)^{\delta}\ll f_+(2+N-t)^{\delta}$ uses monotonicity only. The summation over $t$ uses (ii) three times: $f_+(2+N)\ll f_+(T)$ if $D<0$; $f_+(2+r)\ll f_+(R)$ for $r\le N\ll R$ if $TD\le1$; and $f_+(2+r)\ll f_+(R)(1+r/R)^{\zeta+C_+}$ if $TD>1$. The case $p=1/2$ is the case $p\le1$ with $D<-0.08$, and Markov's inequality at level $Mf_+(T)$ gives $\PP_z\{\Delta>Mf_+(T)\}\ll M^{-1/2}$.
\item \emph{Theorem~\ref{thm:weighted-tail}.} In the independent model: $A_t=f_+(\max(B,1+N-t))$ is nonincreasing in $t$ (monotonicity) and $\|Y_t\|_{6/5}\ll f_+(2+N-t)\ll A_t$ (by (ii) for $f_+(2+x)\ll f_+(1+x)$ and monotonicity); Step~1 uses $A_s\le A_t$ for $s\ge t$; Step~2 uses $f_+(2+N)\ll f_+(T)$; Step~3 uses (ii) in the forms $f_+(K_1B+1)\ll f_+(B)$, $f_+(1+r)\le(1+r)^{\zeta+C_+}$ (that is, (ii) with $y=1$) and $f_+(1+r)\le f_+(B)(1+r/B)^{\zeta+C_+}$, and that $1\le f_+(B)^{\nu}$, which absorbs the exponentially small terms and needs $f_+\ge1$; Step~4 uses (iii) in the form $f_+(B)^{\sigma}\ll1$ for $\sigma\ll1/B$, and (ii). In the passage to the three models the inequality \eqref{eq:gr-shift} uses (ii) to bound $f_+(B(h'))^{\nu}\ll f_+(B(h))^{\nu}u^{\epsilon_1/2}$, and the lower bound $\Psi\gg\min(1,v^{-\nu})$ uses $f_+\ge1$.
\end{enumerate}
No other property of $f_+$ is used, and the constant $C$ of Definition~\ref{def:intensity} enters these proofs only through $f_{\pm,z}$. The upper bounds therefore hold for every majorant with the properties above. The uniformity statements are unchanged: the implied constants depend on $\epsilon_0$, on the hypothesis constants, on $C_+$ and on the implied constant in $\|W_N\|_{L^{6/5}}\ll f_+(1+N)$.
\end{remark}

\begin{remark}[Lower bounds with an abstract supply]\label{rem:gr-minorant}
Let $f_-:[1,\infty)\to(0,\infty)$ be nondecreasing on $[R_*,\infty)$ for some $R_*$ (as $f_{-,z}$ is, by Lemma~\ref{lem:gr-f}(i)) with $f_-(x)\le(x/y)^{\zeta}f_-(y)$ for $x\ge y\ge1$ (the second property of Lemma~\ref{lem:gr-f}(ii) for $f_{-,z}$), satisfy (iii) of Lemma~\ref{lem:gr-f}, and be such that $\log f_-(\sqrt T)=o(T)$. Suppose that the suffix input is available in the following form: for every $\eps\in(0,1)$ there are $c(\eps)>0$ and $R_0(\eps)$ such that, uniformly in $t\ge0$, in the model and in $Q$, a suffix of length $R=R_t\ge R_0(\eps)$ at the prefix $t$ supplies, with probability at least $1-\eps$, at least $c(\eps)f_-(R)$ distinct subsets with sums in one interval of length $e^t$. (This is what Lemma~\ref{lem:cf-suffix-transfer} provides, with $f_-(x)=x^{\zeta(z)}$.) The lower-bound transfers use this input as follows; in each of them the function $f_-$ enters only through the number of subsets and through the properties just listed.
\begin{enumerate}[label=(\alph*)]
\item \emph{Moments} (Step~2 of Theorem~\ref{thm:near-one}, and the lower bound of \eqref{eq:weighted-moment}, where $H^{\beta}$ is replaced by $f_-(H)$). A \emph{fixed} $\eps$ suffices. The suffix enters through the event $\mathcal A_t$ and only through its \emph{weighted} probability, which must be at least $1/2$: the prefix length bound has weighted probability at least $3/4$ and the suffix event (suffix length at most $L/8$, together with the supply of subsets) must have probability at least $3/4$. The suffix length fails with probability $O(e^{-C_0})\le1/8$ once $C_0$ is large, so it suffices that the supply fails with probability at most $1/8$: take $\eps=1/8$. The suffix is independent of the prefix, hence its probability is the same under the weighted law. The number of subsets enters $\Delta^p\ge c''\,(c(\eps)f_-(R_t))^pU_t$, and $f_-(R_t)\ge4^{-\zeta}f_-(H)$ for $t\in\mathcal T$ (as $R_t\asymp H$, by the second property of $f_-$); the constant $c(\eps)^p$ is therefore a factor in the lower bound, uniformly for $p$ near one. The spacing $g$ of the times in $\mathcal T_g$ is chosen from $\E U_t\gg e^{Dt}$, the pairwise minima and \eqref{eq:gr-exp-moment}, none of which involves $c(\eps)$. The condition $R_t\ge R_0(\eps)$ is secured by shrinking the neighbourhood of $(1,1)$, as in Step~2.
\item \emph{Tail} (the lower bound in Theorem~\ref{thm:weighted-tail}). Again a fixed $\eps$ suffices: the three suffix statements must have probability at least $3/4$ in total, and the supply fails with probability at most $1/8$, with $C_0$ so large that the expected suffix length is at most $L/64$ (so that the suffix length exceeds $L/8$ with probability at most $1/8$; this is the choice of $C_0$ in the proof of Theorem~\ref{thm:weighted-tail}). The constant $c(\eps)$ enters through $c_1$ in the event $\mathcal A_t$ and is paid in the choice of the tilt constant $K$ in the strip $\{u+K\le S_t\le u+K+2\}$: one needs $c_1'e^{K}\ge2$, so $K=K(\eps)=\log(2/c_1')$ with $c_1'\asymp c(\eps)$, and the probability of one visit loses the factor $e^{-\nu(K+2)}\asymp c(\eps)^{\nu}$. The result is the lower bound of the theorem, $\PP_z(\Delta>v)\gg F\,(f_-(B)/v)^{\nu}$, with the implied constant multiplied by $c(\eps)^{\nu}$; the second moment argument does not involve $\eps$. Times with $R\in[B,3B]$ are used, so $f_-(R)\ge f_-(B)$ by monotonicity; the reduction to $u\ge u_0$ uses that $f_-$ is nondecreasing on $[\sqrt T,\infty)$, that $B$ is nonincreasing in $h$, and that $\log f_-(\sqrt T)=o(T)$; the case $d_zT<h$ uses (iii) in the form $|\sigma\log f_-(B)|\ll1$; and if $R<R_0(\eps)$ then $B<R_0(\eps)$, $f_-(B)\le\sup_{[1,R_0(\eps)]}f_-\le R_0(\eps)^{\zeta}f_-(1)=O_\eps(1)$ and one subset (the empty one) suffices, with a smaller constant. The lower bound for the mean in Theorem~\ref{thm:grow-main} is obtained from the tail bound as stated there, so it inherits the fixed $\eps$.
\item \emph{Lower bound in probability} (the last part of the proof of Theorem~\ref{thm:grow-main}, and the lower half of \eqref{eq:gr-weighted-normal}). Here the failure probability of the supply is not absorbed in a budget: by the comparison inequality (\eqref{eq:tr-cmp-low}, resp.\ Lemma~\ref{lem:gr-comparison-z}) and the coupling with the selections, $\PP_z(\Delta\le w)\le R_{M,z}+C_*\eps$ for every $w<\frac12c(\eps)f_-(T-C_0)$ and $T\ge T_0(\eps)$, where $C_*$ is the constant of the comparison and does not depend on $\eps$. Therefore $\eps$ \emph{must tend to $0$}: with a supply of the form $c(\eps)f_-(R)$ one obtains tightness of the ratio $f_-(T)/\Delta$ (for every $\eps'>0$ there is $c>0$ with $\limsup_{T\to\infty}\PP_z(\Delta<c\,f_-(T))\le\eps'$, namely $\eps=\eps'/(2C_*)$ and $c=2^{-1-\zeta}c(\eps)$ chosen \emph{before} the limit $T\to\infty$), and not $\PP_z(\Delta\le f_-(T))\to0$ for one function $f_-$; the latter needs a supply with failure probability $\eta(R)\to0$ and a fixed function, as in Proposition~\ref{prop:gr-suffix-log}. The condition $R\ge R_0(\eps)$ holds for large $T$, because at $t=0$ one has $R=T-C_0$.
\end{enumerate}
\end{remark}

The lower half of \eqref{eq:gr-weighted-normal} needs a transfer from selections to the weighted law $\PP_z$ that Lemma~\ref{lem:tr-comparison} does not provide, because that lemma is proved at $z=1$. We prove the intensity-$z$ form. For $z>0$ and a model $M$ let $\mathcal P^{\le L}_{M,z}$ be the Poisson list of Section~\ref{sec:tr-lists} with every mean multiplied by $z$: the points $\log\ell$ with means $z/\ell$ for the odd primes $\ell\le X$ (integers), the points $j\le L$ with means $z/j$ (permutations, and polynomials as in Remark~\ref{rem:tr-polylist}). Let $H_L=\sum_{j\le L}1/j$, and let $\mathsf Z_M(z)$ be the total weight of the model,
\[
 \mathsf Z_{\rm int}(z)=\frac1X\sum_{n\le X}z^{\omega(n)},\quad
 \mathsf Z_{\rm perm}(z)=\frac1{L!}\sum_{\sigma\in S_L}z^{\omega(\sigma)},\quad
 \mathsf Z_{\rm pol}(z)=\frac1{Q^{L}}\sum_{\deg f=L}z^{\omega(f)},
\]
so that $\PP_z$ is the weighted count divided by the total weight.

\begin{lemma}[Comparison with the Poisson lists at intensity $z$]\label{lem:gr-comparison-z}
There are absolute constants $0<c_*<C_*$ and $L_0$ such that, for every $z\in[\frac12,2]$, $L\ge L_0$, $Q\ge2$ and each model $M$ of Definition~\ref{def:models}, the following hold (the constants are taken the same in (a)--(c), possibly after decreasing $c_*$ and enlarging $C_*$):
\begin{enumerate}[label=(\alph*)]
\item (\emph{weighted normalisation}) $c_*L^{z-1}\le\mathsf Z_M(z)\le C_*L^{z-1}$;
\item (\emph{Poisson normaliser}) the exponential of the total mean of $\mathcal P^{\le L}_{M,z}$, namely $\exp(z\sum_{3\le\ell\le X}1/\ell)$ for integers and $\exp(zH_L)$ for permutations and polynomials, lies in $[c_*L^{z},C_*L^{z}]$;
\item (\emph{comparison of failure probabilities}) for every $w>0$,
\[
   \PP_z(\Delta\le w)\ \le\ R_{M,z}+C_*\,\PP\big(\Delta^{\mathrm w}(\mathcal P^{\le L}_{M,z})\le w\big),
\]
with $R_{M,z}=0$ for permutations and polynomials and $R_{M,z}\le e^{-L/3}$ for integers.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof is the marking argument of Lemma~\ref{lem:tr-comparison} with the weight $z^{\omega}$ carried along: removing a marked prime power removes one factor $z$ from the weight, the list at intensity $z$ supplies the matching Poisson weights, and the Poisson normaliser $\asymp L^{z}$ of (b) is absorbed by the marking weight $1/L$ and the weighted normalisation $\asymp L^{z-1}$ of (a). Only the \emph{lower} bound (a) for the total weight is needed, since $\PP_z(\Delta\le w)$ is the weighted count of $\{\Delta\le w\}$ divided by the total weight.

\emph{(b)} By (N1), $\sum_{3\le\ell\le X}1/\ell=\log\log X+O(1)=T+O(1)$ and $e^{T}=L$; and $\log L\le H_L\le1+\log L$. Since $z\le2$ the $O(1)$ is multiplied by at most $2$.

\emph{(a), permutations.} By the cycle index, $\sum_{\sigma\in S_r}z^{\omega(\sigma)}=z(z+1)\cdots(z+r-1)=r!\,\rho_r(z)$ with $\rho_r(z)=\prod_{i=1}^{r}(1+\frac{z-1}i)$ ($\rho_0=1$). For $u\ge-\frac12$ one has $\log(1+u)\ge u-u^2$, and $|z-1|\le1$, so for $r\ge1$
\[
   \log\rho_r(z)\ge(z-1)H_r-(z-1)^2\sum_{i\ge1}i^{-2}\ge(z-1)\log r-\tfrac12-2,
\]
because $(z-1)H_r\ge(z-1)\log r$ for $z\ge1$ and $(z-1)H_r\ge(z-1)(1+\log r)\ge(z-1)\log r-\frac12$ for $z<1$. Hence $\rho_r(z)\ge e^{-5/2}r^{z-1}$, which is (a) for permutations.

\emph{(a), integers and polynomials: completion.} We use the selection model of Section~\ref{sec:tr-lower}, with the sites $s$, positions $y_s\ge1$ and odds $o_s$ of its table, and $Y$ as there. By Lemma~\ref{lem:tr-odds} there is an absolute constant $C_1$ with $\sum_{y_s\in[e^i,e^{i+1})}y_so_s\le C_1e^{i}$, $\sum_so_s^2\le C_1$ and $\sum_{s}o_s=T-\Theta+O(1)$ (take $t=T-\Theta$ in (b) of that lemma; the largest position is $\le e^{T-\Theta}$). Let $\mathbb P^{z}$ be the law of independent selections $\eta_s\in\{0,1\}$ with odds $zo_s$, so that $\mathbb P^{z}(\eta)=\Pi_z^{-1}\prod_{\eta_s=1}zo_s$ with $\Pi_z=\prod_s(1+zo_s)$. By $\log(1+x)\ge x-x^2/2$,
\[
   \Pi_z\ \ge\ \exp\Big(z\sum_so_s-\frac{z^2}2\sum_so_s^2\Big)\ \ge\ c_1\,(Le^{-\Theta})^{z}.
\]
The length $|\eta|=\sum_s\eta_sy_s$ has $\E|\eta|\le z\sum_sy_so_s\le2C_1\sum_{i\le T-\Theta}e^{i}\le C_2Le^{-\Theta}$, so by Markov's inequality $\mathbb P^{z}(|\eta|>L/4)\le4C_2e^{-\Theta}\le\frac12$ once $\Theta=\Theta_0$ is a sufficiently large absolute constant; we fix it.

\emph{Integers.} For $\eta$ with $|\eta|\le L/4$ let $m_\eta$ be the product of the selected primes, so $m_\eta\le X^{1/4}$, and let $n=m_\eta P$ with $P$ a prime in $(X/(2m_\eta),X/m_\eta]$. As in the proof of Lemma~\ref{lem:tr-completion}, $P>X^{3/4}/2>Y$ is the largest prime factor of $n$, so $(\eta,P)$ is recovered from $n$; and $\omega(n)=\#\eta+1$ with $\#\eta$ the number of selected sites, since $m_\eta$ is squarefree and $P\nmid m_\eta$. By (N3) there are at least $c_\pi X/(2m_\eta L)$ choices of $P$. Therefore
\[
   \sum_{n\le X}z^{\omega(n)}\ \ge\ \sum_{|\eta|\le L/4}z^{\#\eta+1}\frac{c_\pi X}{2m_\eta L}
   =\frac{c_\pi zX}{2L}\sum_{|\eta|\le L/4}\prod_{\eta_s=1}\frac z{\ell_s}
   =\frac{c_\pi zX}{2L}\,\Pi_z\,\mathbb P^{z}(|\eta|\le L/4)\ \ge\ c\,XL^{z-1}.
\]
\emph{Polynomials.} For $\eta$ with $|\eta|\le L/4$ take $f=\prod_{\eta_j=1}P_j\cdot P'$ with $P_j$ monic irreducible of degree $j$ and $P'$ monic irreducible of degree $L-|\eta|>Y$. The degrees are distinct, so the factorisation determines $\eta$ and the choices, and $\omega(f)=\#\eta+1$. The number of these $f$ is $\prod_{\eta_j=1}I_j\cdot I_{L-|\eta|}$, and $I_rQ^{-r}\ge1/(2r)\ge1/(2L)$ by (N5). With $o_j=I_jQ^{-j}$ and $Q^{-L}=Q^{-|\eta|}Q^{-(L-|\eta|)}$,
\[
   \mathsf Z_{\rm pol}(z)\ \ge\ \frac z{2L}\sum_{|\eta|\le L/4}\prod_{\eta_j=1}zo_j=\frac z{2L}\,\Pi_z\,\mathbb P^{z}(|\eta|\le L/4)\ \ge\ c\,L^{z-1}.
\]

\emph{(c), permutations.} Write $\PP_{z,r}$ for the weighted law on $S_r$. Condition on the cycle of the letter $1$. There are $(L-1)!/(L-\ell)!$ cycles of length $\ell$ through $1$ and the rest $\sigma'$ is a permutation of $L-\ell$ letters, with $\omega(\sigma)=1+\omega(\sigma')$. Hence for $A\subseteq S_{L-\ell}$ the weighted probability that the cycle of $1$ has length $\ell$ and $\sigma'\in A$ is
\[
   \frac{z\,(L-1)!}{(L-\ell)!\,L!\,\rho_L(z)}\sum_{\sigma'\in A}z^{\omega(\sigma')}=\frac{z\,\rho_{L-\ell}(z)}{L\rho_L(z)}\,\PP_{z,L-\ell}(A).
\]
For the list $\mathcal P^{\le L}_{{\rm perm},z}$ with counts $m_j\sim\mathrm{Poi}(z/j)$, the law of the type $m$ is $e^{-zH_L}\prod_{j\le L}(z/j)^{m_j}/m_j!$, while the number of permutations of $r$ letters of type $m$ is $r!/\prod_j(j^{m_j}m_j!)$; hence for $r\le L$
\[
   \PP_{z,r}(\text{type }m)=\frac{z^{\sum m_j}}{\rho_r(z)\prod_jj^{m_j}m_j!}=\frac{e^{zH_L}}{\rho_r(z)}\,\PP(\text{type of the list }=m)\qquad(\textstyle\sum_jjm_j=r).
\]
By Lemma~\ref{lem:tr-elementary}(b) $\Delta(\sigma)\ge\Delta(\sigma')$ and by (a) of that lemma $\Delta(\sigma')=\Delta^{\mathrm w}$ of its cycle lengths. So
\[
 \PP_z(\Delta\le w)\le\sum_{\ell=1}^{L}\frac{z\rho_{L-\ell}}{L\rho_L}\,\PP_{z,L-\ell}\big(\Delta(\sigma')\le w\big)
 =\frac{ze^{zH_L}}{L\rho_L(z)}\sum_{\ell=1}^{L}\PP\Big(\Delta^{\mathrm w}(\mathcal P^{\le L}_{{\rm perm},z})\le w,\ \sum_jjm_j=L-\ell\Big),
\]
and the events $\{\sum jm_j=L-\ell\}$ are disjoint. Since $e^{zH_L}\le e^{2}L^{z}$ and $\rho_L(z)\ge e^{-5/2}L^{z-1}$, the factor in front is at most $2e^{9/2}$.

\emph{(c), polynomials.} Mark an irreducible power as in the proof of Lemma~\ref{lem:tr-comparison}: since $\sum_{P^b\|f}b\deg P=L$, a monic $f$ of degree $L$ is counted with weight $\sum_{P^{b}\|f}b\deg P/L=1$. Write $f=P^{b}ak$ with $j=\deg P$, $a\in\mathcal A_Q$ (all exponents at least $2$, possibly $a=1$), $k$ squarefree, and $\omega(f)=1+\omega(a)+\omega(k)$; by Lemma~\ref{lem:tr-elementary}(b) $\Delta(f)\ge\Delta(k)$, and $\Delta(k)=\Delta^{\mathrm w}$ of the degrees of its factors. Dropping the coprimality conditions only enlarges the sum, so with $r'=\deg k=L-bj-\deg a$,
\[
   Q^{-L}\sum_{\deg f=L}z^{\omega(f)}\1_{\{\Delta(f)\le w\}}\le\sum_{b\ge1}\sum_{a\in\mathcal A_Q}\sum_{r'}\frac{bj\,I_jQ^{-bj}}{L}\,z\,\frac{z^{\omega(a)}}{Q^{\deg a}}\ Q^{-r'}\!\!\sum_{\substack{k\ \rm sqfree\\ \deg k=r'}}\!\!z^{\omega(k)}\1_{\{\Delta^{\mathrm w}(k)\le w\}},
\]
where for fixed $(b,a,r')$ the degree $j$ is determined. As in Lemma~\ref{lem:tr-comparison}, $bjI_jQ^{-bj}\le b2^{1-b}$, and for squarefree $k$ with $m_j$ irreducible factors of degree $j$ the number of such $k$ is at most $\prod_jI_j^{m_j}/m_j!$, so by $I_jQ^{-j}\le1/j$
\[
   Q^{-r'}\sum_{\deg k=r',\,k\ \rm sqfree}z^{\omega(k)}\1_{\{\Delta^{\mathrm w}(k)\le w\}}\le e^{zH_L}\,\PP\Big(\Delta^{\mathrm w}(\mathcal P^{\le L}_{{\rm pol},z})\le w,\ \sum_jjm_j=r'\Big).
\]
For fixed $(b,a)$ the events for different $r'$ are disjoint. Moreover $\sum_{a\in\mathcal A_Q}z^{\omega(a)}Q^{-\deg a}\le\exp\big(2\sum_P\sum_{e\ge2}|P|^{-e}\big)\le\exp(4\sum_jI_jQ^{-2j})\le e^{4}$ since $\sum_jI_jQ^{-2j}\le\sum_jQ^{-j}/j\le\log2$, and $\sum_bb2^{1-b}=4$. Altogether $\mathsf Z_{\rm pol}(z)\,\PP_z(\Delta\le w)\le\frac{4e^{4}ze^{zH_L}}L\,\PP(\Delta^{\mathrm w}(\mathcal P^{\le L}_{{\rm pol},z})\le w)$; dividing by $\mathsf Z_{\rm pol}(z)\ge c_*L^{z-1}$ and using $e^{zH_L}\le e^2L^z$ gives (c).

\emph{(c), integers.} Put $N_z(w)=\sum_{n\le X}z^{\omega(n)}\1_{\{\Delta(n)\le w\}}$. For $n\le\sqrt X$ use $z^{\omega(n)}\le2^{\omega(n)}\le\tau(n)$ and $\sum_{n\le y}\tau(n)\le y(1+\log y)$: these $n$ contribute at most $X^{1/2}L$, which after division by $X\mathsf Z_{\rm int}(z)\ge c_*XL^{z-1}$ is $\ll L^{3/2}X^{-1/2}\le e^{-L/3}$ for $L\ge L_0$; this is $R_{{\rm int},z}$. For $\sqrt X<n\le X$ the weight $\frac2L\sum_{\ell^b\|n}b\log\ell=2\log n/L$ is at least $1$; write $n=\ell^bm$ with $\ell\nmid m$, so that $\omega(n)=\omega(m)+1$ and $\Delta(n)\ge\Delta(m)$. Dropping $\ell\nmid m$, interchanging the sums and applying \eqref{eq:tr-int-cheb} with $Y=X/m$,
\begin{multline*}
 \sum_{\sqrt X<n\le X}z^{\omega(n)}\1_{\{\Delta(n)\le w\}}\le\frac{2z}L\sum_{m\le X}z^{\omega(m)}\1_{\{\Delta(m)\le w\}}\sum_{b\ge1}\sum_{\ell^b\le X/m}b\log\ell\\
 \le\frac{8C_\theta zX}L\sum_{m\le X}\frac{z^{\omega(m)}\1_{\{\Delta(m)\le w\}}}m .
\end{multline*}
Write $m=ak$ with $a=2^{\alpha}s$, $s$ odd with all prime exponents $\ge2$, and $k$ odd and squarefree (the decomposition is unique: $s$ collects the primes of exponent $\ge2$ and $k$ those of exponent one). Then $z^{\omega(m)}=z^{\omega(a)}z^{\omega(k)}$ and $\Delta(m)\ge\Delta(k)=\Delta^{\mathrm w}$ of the logarithms of the primes of $k$. By the Euler product, $\sum_az^{\omega(a)}/a\le(1+2z)\prod_{\ell\ \rm odd}(1+2z\ell^{-2})\le C$. The list $\mathcal P^{\le L}_{{\rm int},z}$ equals the squarefree $k$ (that is, has multiplicity $1$ at the primes of $k$ and $0$ elsewhere) with probability $e^{-\sum_{3\le\ell\le X}z/\ell}\prod_{\ell\mid k}(z/\ell)$, hence
\[
   \sum_{k\le X\ \rm odd\ sqfree}\frac{z^{\omega(k)}}k\,\1_{\{\Delta^{\mathrm w}(k)\le w\}}\le e^{\sum_{3\le\ell\le X}z/\ell}\ \PP\big(\Delta^{\mathrm w}(\mathcal P^{\le L}_{{\rm int},z})\le w\big)\le C_*L^{z}\,\PP\big(\Delta^{\mathrm w}(\mathcal P^{\le L}_{{\rm int},z})\le w\big)
\]
by (b). Collecting, $N_z(w)\le X^{1/2}L+CXL^{z-1}\PP(\Delta^{\mathrm w}(\mathcal P^{\le L}_{{\rm int},z})\le w)$, and dividing by $X\mathsf Z_{\rm int}(z)\ge c_*XL^{z-1}$ gives (c).

\emph{The upper bound in (a).} For permutations $\log\rho_L(z)\le(z-1)H_L\le1+(z-1)\log L$. For polynomials, omitting the indicators in the proof of (c) (the events for different $r'$ being disjoint, the probabilities add up to at most one) gives $\mathsf Z_{\rm pol}(z)\le4e^{4}ze^{zH_L}/L\le CL^{z-1}$. For integers the same replacement in the proof of (c) gives $\sum_{n\le X}z^{\omega(n)}\le X^{1/2}L+CXL^{z-1}$. Together with the lower bounds above this is $\mathsf Z_M(z)\asymp L^{z-1}$, the normalisation used in Step~3 of the proof of Theorem~\ref{thm:near-one}.

All constants are absolute because the constants of (N1)--(N5) and of Lemmas~\ref{lem:tr-odds} are, and $z\in[\frac12,2]$; the field size enters only through (N5).
\end{proof}

\begin{theorem}[Weighted moments and normal order]\label{thm:gr-weighted}
There are $C>0$ and $\epsilon_0>0$ such that, in each of the three models, uniformly in $|z-1|\le\epsilon_0$,
$|p-1|\le\epsilon_0$, $T\ge T_0$ and the field size, with $D=z(2^p-1)-p$, $R=T/(1+T|D|)$,
$H=R$ if $D\ge0$ and $H=T$ if $D<0$, and $f_{\pm,z}(x)=x^{\zeta(z)}\calL(x)^{\pm C}$,
\begin{equation}\label{eq:weighted-moment}
  e^{T\max(D,0)}\,R\,f_{-,z}(H)^{p}\ \ll\ \E_z\Delta^{p}\ \ll\ e^{T\max(D,0)}\,R\,f_{+,z}(H)^{p}.
\end{equation}
Moreover $\E_z\Delta^{1/2}\ll f_{+,z}(T)^{1/2}$ and, increasing $C$ by one,
\begin{equation}\label{eq:gr-weighted-normal}
   \PP_z\{f_{-,z}(T)\le\Delta\le f_{+,z}(T)\}=1-o(1).
\end{equation}
\end{theorem}

\begin{proof}
\emph{Obvious attempt and observation.} Repeat the proof of Theorem~\ref{thm:near-one} verbatim. The obstacle is that
there the polynomial factors $(1+N-t)^{p\gamma}$ were summed against the geometric weights $e^{-Dr}$ and one could
afford to lose a power; with logarithmic corrections one must check that the ratios of the form $f(1+r)/f(R)$ are still
absorbed, and that the exponent used is $\zeta(z)$, not $\zeta$. Both follow from Lemma~\ref{lem:gr-f} and
Proposition~\ref{prop:gr-weighted-inputs}. Steps 3 and 4 of Theorem~\ref{thm:near-one} do not involve the annular estimate and are used as they stand.

\emph{Upper bound, independent model.} Let $N=\lfloor T\rfloor+1$ and use the band decomposition
\eqref{eq:gr-band}. By Proposition~\ref{prop:gr-weighted-inputs}\ref{gr-wi-annular} applied to the bins from $t$ on, $\|Y_t\|_{6/5}\ll f_{+,z}(2+N-t)$. For
$p\le1$ the estimate $\E(\sum_te^{S_t}Y_t)^p\ll\sum_te^{Dt}f_{+,z}(2+N-t)^p$ is subadditivity, independence and
\eqref{eq:gr-exp-moment}. For $p>1$ with $6(p-1)<1/2$ apply \eqref{eq:gr-telescoping}, factor out $\E e^{pS_t}$ and use
H\"older's inequality with exponents $6/5$ and $6$ as in the proof of Theorem~\ref{thm:near-one}, Step~1: the remaining factor is
\[
   \|Y_t\|_{6/5}\Big(\E\Big(\sum_{s\ge t}e^{S_s-S_t}Y_s\Big)^{\delta}\Big)^{1/6},\qquad\delta=6(p-1)<\tfrac12,
\]
and $\E(\sum_{s\ge t}e^{S_s-S_t}Y_s)^{\delta}\ll\sum_{s\ge t}e^{-c(s-t)}f_{+,z}(2+N-s)^{\delta}\ll f_{+,z}(2+N-t)^{\delta}$, because
$z(2^\delta-1)-\delta<0$ and $f_{+,z}(2+N-s)\le f_{+,z}(2+N-t)$ for $s\ge t$. Hence the bound $\ll\sum_te^{Dt}f_{+,z}(2+N-t)^{p}$ holds for all $p$ near one. Put $r=N-t$.

If $D<0$ the sum is at most $f_{+,z}(2+N)^p\sum_te^{-|D|t}\ll Rf_{+,z}(T)^p$, since $f_{+,z}(2+N)\ll f_{+,z}(T)$ by Lemma~\ref{lem:gr-f}(ii) and $\sum_te^{-|D|t}\ll\min(T,1/|D|)\asymp R$. If $D\ge0$ it is
$\le e^{DN}\sum_{r\le N}e^{-Dr}f_{+,z}(2+r)^p$. If $TD\le1$ every $r\le N\ll R$ and $f_{+,z}(2+r)\ll f_{+,z}(R)$, so the sum is $\ll R\,f_{+,z}(R)^p$. If $TD>1$ then $R\asymp1/D$, and by Lemma~\ref{lem:gr-f}(ii),
$f_{+,z}(2+r)\ll f_{+,z}(R)(1+r/R)^{\zeta+C}$, whence $\sum_{r\ge0}e^{-Dr}f_{+,z}(2+r)^{p}\ll f_{+,z}(R)^p\sum_re^{-cr/R}(1+r/R)^{p(\zeta+C)}\ll R\,f_{+,z}(R)^p$. In both cases
$e^{DN}\asymp e^{DT}$. This is the upper bound of \eqref{eq:weighted-moment} in the independent model.

\emph{Lower bound, independent model.} Follow Step~2 of Theorem~\ref{thm:near-one}, with $H^{\beta}$ replaced by $f_{-,z}(H)$. For $t\in\mathcal T$ one has $R_t=T-C_0-t\asymp H$, and
Proposition~\ref{prop:gr-weighted-inputs}\ref{gr-wi-suffix} provides at least $R_t^{\zeta(z)}\calL(R_t)^{-C_5}\ge c\,f_{-,z}(H)$ subset sums in one interval of length $e^t$ with
probability $1-o(1)$, if $C\ge C_5+\zeta+1$ (the comparison of $R_t$ with $H$ costs a constant by Lemma~\ref{lem:gr-f}(ii)). The rest of the argument (the lengths, the
pairwise minima, the choice of the spacing $g$) is unchanged, because it uses only \eqref{eq:gr-exp-moment} and the suffix event.

\emph{The three models.} Steps~3 and~4 of the proof of Theorem~\ref{thm:near-one}: the normalisations, the multipliers (of bounded moments of order $p$) and the construction of
the completion by a unique large factor do not involve the annular estimate. They give \eqref{eq:weighted-moment}.

\emph{The case $p=1/2$.} For $p=1/2$ one has $D=z(\sqrt2-1)-\frac12<-0.08$, so $R\asymp1$ and $H=T$, and the argument for $p\le1$ above is the proof of $\E_z\Delta^{1/2}\ll f_{+,z}(T)^{1/2}$ (the factor $e^{T\max(D,0)}$ is one). Markov's inequality gives
$\PP_z\{\Delta>\calL(T)f_{+,z}(T)\}\ll\calL(T)^{-1/2}=o(1)$, which is the upper half of \eqref{eq:gr-weighted-normal} with $C$ increased by one.

\emph{The lower half of \eqref{eq:gr-weighted-normal}.} Let $w=T^{\zeta(z)}\calL(T)^{-(C+1)}=f_{-,z}(T)$ with $C$ increased by one, where $C\ge C_5+\zeta(z)+1$ as fixed in the lower bound above; we show $\PP_z(\Delta\le w)\to0$, uniformly in $|z-1|\le\epsilon_0$, in the model and in the field size (take $\epsilon_0\le\frac12$, so that $z\in[\frac12,2]$).

\emph{(1) Comparison.} By Lemma~\ref{lem:gr-comparison-z}(c),
\[
   \PP_z(\Delta\le w)\ \le\ R_{M,z}+C_*\,\PP\big(\Delta^{\mathrm w}(\mathcal P^{\le L}_{M,z})\le w\big),\qquad R_{M,z}\le e^{-L/3},
\]
with $C_*$ absolute; this is the intensity-$z$ form of \eqref{eq:tr-cmp-low}, with the Poisson normaliser $\asymp L^{z}$ and the weighted normalisation $\asymp L^{z-1}$ of Lemma~\ref{lem:gr-comparison-z}(a),(b).

\emph{(2) Coupling.} Take the selection model of Definition~\ref{def:gr-suffix} with the odds $zo_s$ ($o_s=1/\ell,\ 1/j,\ I_j(Q)Q^{-j}$ in the three models) at the sites with $1\le y_s\le Le^{-C_0}$. The Poisson list $\mathcal P^{\le L}_{M,z}$ has mean $z\mu_s$ at the point $y_s$, with $\mu_s=o_s$ for integers and permutations and $\mu_s=1/j\ge o_s$ for polynomials (fact (N5)). As in the proof of Theorem~\ref{thm:grow-main}, $\frac{zo_s}{1+zo_s}\le\frac{z\mu_s}{1+z\mu_s}\le1-e^{-z\mu_s}$, so the occupied sites of the list dominate the selection site by site, the selected list is a sublist of $\mathcal P^{\le L}_{M,z}$, and $\Delta^{\mathrm w}$ does not decrease when points are added. Hence $\PP(\Delta^{\mathrm w}(\mathcal P^{\le L}_{M,z})\le w)\le\PP(\Delta^{\mathrm w}(\text{selection})\le w)$.

\emph{(3) The suffix at $t=0$.} Proposition~\ref{prop:gr-weighted-inputs}\ref{gr-wi-suffix} at $t=0$ (all selected points form the suffix, since $y_s\ge1$; $R_0=T-C_0\to\infty$) gives, uniformly in $|z-1|\le\epsilon_0$, in the model and in $Q$, a function $\eta(T)\to0$ such that with probability at least $1-\eta(T)$ the selection has at least $R_0^{\zeta(z)}\calL(R_0)^{-C_5}$ subsets with sums in one interval of length $1$; two windows $(x,x+1]$ cover that interval. So $\Delta^{\mathrm w}(\text{selection})\ge\frac12(T-C_0)^{\zeta(z)}\calL(T-C_0)^{-C_5}$ on this event, and this exceeds $w$ for $T\ge T_0$ because the ratio is at least $\frac12(1-C_0/T)^{\zeta(z)}\calL(T)^{C+1-C_5}\to\infty$.

Therefore $\PP_z(\Delta\le f_{-,z}(T))\le e^{-L/3}+C_*\eta(T)=o(1)$. Together with the upper half this is \eqref{eq:gr-weighted-normal}.
\end{proof}

Uniformity: the constants in \eqref{eq:weighted-moment} and \eqref{eq:gr-weighted-normal} depend only on $\epsilon_0$, on the hypothesis constants of the bin models and on $C$; they are uniform in $(p,z)$ in the neighbourhood, in $T\ge T_0$ and in the field size.
The theorem is used for the tail in Section~\ref{sec:gr-tail}, for the maximal density in Corollary~\ref{cor:gr-pd-loss} below, and in Section~\ref{sec:constant-factors} and Section~\ref{sec:layers}.

\begin{corollary}[The maximal density with a logarithmic correction]\label{cor:gr-pd-loss}
For $(p,\theta)$ near $(1,2)$ put $z=\theta2^{-p}$ and $D=\theta(1-2^{-p})-p>0$. Then, with the constant $C$ of Theorem~\ref{thm:gr-weighted},
\[
     \frac{f_{-,z}(1/D)^{p}}{D}\ \ll\ \E\|g_P\|_\infty^{\,p}\ \ll\ \frac{f_{+,z}(1/D)^{p}}{D},\qquad P\sim\mathrm{PD}(\theta).
\]
\end{corollary}

\begin{proof}
The proof of Corollary~\ref{cor:pd-moments} applies with \eqref{eq:weighted-moment} in place of \eqref{eq:gr-near}: at fixed $(p,z)$ with $D>0$, as $X\to\infty$ one has
$R=H\to1/D$ and $e^{T\max(D,0)}=e^{TD}$, so \eqref{eq:weighted-moment} gives $\liminf$ and $\limsup$ of $e^{-TD}\E_z\Delta^p$ between $c\,D^{-1}f_{-,z}(1/D)^p$ and $C\,D^{-1}f_{+,z}(1/D)^p$, uniformly in $(p,\theta)$ (the functions $f_{\pm,z}$ are continuous in the argument). The limit equals $(C_h/c_z)\E\|g_P\|_\infty^p$ by Proposition~\ref{prop:gr-pd}, with $C_h/c_z$ bounded above and below uniformly.
\end{proof}

At $z=1$, Theorem~\ref{thm:gr-weighted} contains the refinement of Theorem~\ref{thm:near-one} with the powers $H^{p\beta},H^{p\gamma}$ replaced by
$f_{-}(H)^p,f_{+}(H)^p$ (the unweighted moments). For $z\ne1$, Theorem~\ref{thm:near-one} carries the fixed exponent $\zeta=\zeta(1)$ and a power loss, and
one should not expect a statement with logarithmic losses and the exponent $\zeta(1)$ at a fixed $z\ne1$: a fixed change of intensity does not preserve the shrinking
entropy margins of Section~\ref{sec:gr-eps}. The right exponent at intensity $z$ is $\zeta(z)$, as in \eqref{eq:weighted-moment}.

\subsection{The moving tail transition}
\label{sec:gr-tail}

The tail estimate of Theorem~\ref{thm:tail-transition} shows that the tail of $\Delta$ changes its shape near $\log v=dT$: above $dT$ a factor $F$, exponentially small in $T$,
appears in front of the power $v^{-1}$. In a law weighted by $z^{\omega}$ the same picture holds, with three
changes: the exponent of $v$ is no longer $1$ but the number $\nu(z)$ at which the exponential moment of the increments of $S_t$ returns to one, the
critical height $dT$ moves to $d_zT$, and the rate function moves with it. This subsection makes this precise, with the powers of $T$ of
Theorem~\ref{thm:tail-transition} replaced by the functions $f_{\pm,z}$. For $z=1$ it supplies the last assertion of Theorem~\ref{thm:grow-main}, which we have used without proof.

\begin{definition}[Tail data at intensity $z$]\label{def:gr-tail-data}
For $|z-1|\le\epsilon_0$ let $\nu=\nu(z)$ be the positive solution of $z(2^\nu-1)=\nu$, and put
\[
   q_*=z2^{\nu}=z+\nu,\qquad d_z=q_*\log2-1,\qquad I_*(q)=q\log\frac q{q_*}-q+q_* .
\]
For $h=\log v$ with $0\le h\le(d_z+\delta)T$, $\delta>0$ small and fixed, and $q=(1+h/T)/\log2$, put
\begin{equation}\label{eq:gr-BF}
\begin{aligned}
   &B=\sqrt T+(d_zT-h),\qquad F=1&&(h\le d_zT),\\
   &B=\frac{\sqrt T}{1+(h-d_zT)/\sqrt T},\qquad F=\frac B{\sqrt T}\exp\{-TI_*(q)\}&&(h>d_zT).
\end{aligned}
\end{equation}
\end{definition}

For $z=1$ one has $\nu=1$, $q_*=2$, $d_1=d=2\log2-1$ and $I_*=I$ with $I(q)=q\log(q/2)-q+2$, so \eqref{eq:gr-BF} coincides with the pair $(B,F)$ of \eqref{eq:tr-BF} in Theorem~\ref{thm:tail-transition}.

\begin{lemma}[Elementary facts on the tail data]\label{lem:gr-nu}
Let $\epsilon_0$ be small.
\begin{enumerate}[label=(\alph*)]
\item The equation $z(2^\nu-1)=\nu$ has exactly one positive solution; $\nu(1)=1$, $\nu$ is smooth with $\nu'(1)=-1/d$, so $|\nu(z)-1|\le3|z-1|$; $q_*$ is near $2$ and $d_z\ge d/2$.
\item $I_*(q_*)=0$, $I_*'(q)=\log(q/q_*)$, $I_*''(q)=1/q$. With $q=q(h)$ and $\sigma=\sigma(h)=\log(q/q_*)/\log2$,
$\frac{\mathrm d}{\mathrm dh}\big(TI_*(q(h))\big)=\sigma(h)$, and
\begin{equation}\label{eq:gr-sigma-identity}
   (q-q_*-\sigma)\,T-\sigma h=-T\,I_*(q).
\end{equation}
\item For $d_zT<h\le(d_z+\delta)T$, with $\rho=q-q_*-\sigma$: $\rho\asymp\sigma\asymp q-q_*$ and $\sigma\le\delta$. If moreover $h-d_zT\ge\sqrt T$, then
$B\asymp1/\sigma\asymp1/\rho$ and $B\le\sqrt T/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $\varphi(\nu)=z(2^\nu-1)-\nu$ is convex, $\varphi(0)=0$ and $\varphi'(0)=z\log2-1<0$, so there is exactly one positive zero. At $(z,\nu)=(1,1)$ one has
$\partial_\nu\varphi=2\log2-1=d>0$ and $\partial_z\varphi=1$, so the implicit function theorem gives smoothness and $\nu'(1)=-1/d=-2.589\ldots$. Then $q_*=z+\nu=2$ at $z=1$.
(b) Direct differentiation; $q\log2=1+h/T$ gives $\mathrm dq/\mathrm dh=1/(T\log2)$, hence $\frac{\mathrm d}{\mathrm dh}TI_*=\log(q/q_*)/\log2=\sigma$.
For the identity, $\sigma h=\sigma T(q\log2-1)=T\log(q/q_*)(q-1/\log2)$, so
$(q-q_*-\sigma)T-\sigma h=T(q-q_*)-T\sigma-Tq\log(q/q_*)+T\sigma=-TI_*(q)$.
(c) Write $q=q_*(1+s)$ with $0<s\ll\delta$. Then $\sigma=\log(1+s)/\log2$ and
$\rho=q_*s-\log(1+s)/\log2=s\,(q_*-1/\log2)+O(s^2)$, where $q_*-1/\log2=0.557\ldots>0$ near $z=1$. Since $q\log 2=1+h/T$ and $q_*\log2=1+d_z$, one has $h-d_zT=T\log2\,(q-q_*)$, so for $h-d_zT\ge\sqrt T$
we get $B=T/(\sqrt T+h-d_zT)\asymp1/(q-q_*)$ and $B\le\sqrt T/2$.
\end{proof}

\begin{theorem}[The moving tail transition]\label{thm:weighted-tail}
There are $C>0$, $\epsilon_0>0$ and $\delta>0$ such that, in each of the three models of Definition~\ref{def:models}, uniformly in $|z-1|\le\epsilon_0$, in $0\le h=\log v\le(d_z+\delta)T$, in $T\ge T_0$ and in the field size, with $\nu=\nu(z)$, $B,F$ as in \eqref{eq:gr-BF} and $f_{\pm,z}(x)=x^{\zeta(z)}\calL(x)^{\pm C}$,
\begin{equation}\label{eq:gr-wtail}
  F\min\Big\{1,\Big(\frac{f_{-,z}(B)}{v}\Big)^{\nu}\Big\}\ \ll\ \PP_z(\Delta>v)\ \ll\ F\min\Big\{1,\Big(\frac{f_{+,z}(B)}{v}\Big)^{\nu}\Big\}.
\end{equation}
For every $v>0$ the upper bound holds with $F=1$ and $T$ in place of $B$:
$\PP_z(\Delta>v)\ll\min\{1,(f_{+,z}(T)/v)^{\nu}\}$.
\end{theorem}

At $z=1$ (so $\nu=1$, $f_{\pm,1}=f_\pm$) this is the last assertion of Theorem~\ref{thm:grow-main}, and integrating the lower bound over $dT/4\le h\le dT/2$, where $F=1$ and $B\asymp T$, gives
$\E\Delta\ge\int\PP(\Delta>e^h)e^h\,\mathrm dh\gg\int_{dT/4}^{dT/2}f_-(B)\,\mathrm dh\gg Tf_-(T)$, the lower bound for the mean in Theorem~\ref{thm:grow-main}. The proof of the theorem uses only the
inputs of Proposition~\ref{prop:gr-weighted-inputs} and Lemma~\ref{lem:gr-f}, not Theorem~\ref{thm:grow-main}, so there is no circularity.

\subsubsection*{The counting process at a larger intensity}

In the proof the bin counts of intensity $z$ are compared with those of a larger intensity $y$ (later $y=q_*$). The model at intensity $y$ is obtained from the model at intensity $z$
by multiplying all Poisson means by $y/z$ and keeping everything else; it satisfies Definition~\ref{def:gr-poisson} with prefix means $yt+O(1)$. Write $\PP^{(y)},\E^{(y)}$ for its law and
expectation and $S_t=\lambda n_t-t$ as in \eqref{eq:gr-S}.

\begin{lemma}[Change of intensity, renewal bound, master bound]\label{lem:gr-q-process}
Let $|z-1|\le\epsilon_0$, $y\in[1.9,2.1]$, so that $d_y:=y\lambda-1\ge0.3$, and $\kappa\in(0,1]$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Change of intensity.} Every event $E$ determined by the counts in the bins before $t$ satisfies
$\PP^{(z)}(E)=\E^{(q_*)}\big[e^{-\nu S_t+O(1)}\1_E\big]$, with a bounded implied constant.
\item \emph{Renewal bound.} For every real $u$, $\sum_{t\ge0}\PP^{(y)}\big(S_t\in[u,u+1]\big)\le C$.
\item \emph{Master bound.} For every real $x$ and every $|\sigma|\le\kappa/2$,
\begin{equation}\label{eq:gr-master}
   \E^{(y)}e^{-\kappa|S_t-x|}\ \ll\ \frac{e^{-\sigma x}}{\sqrt{1+t}}\ \exp\big\{t\,(y(2^{\sigma}-1)-\sigma)\big\}.
\end{equation}
\item \emph{Gaussian form.} For every real $x$, with $c>0$ depending only on $\kappa$,
\begin{equation}\label{eq:gr-ready}
   \E^{(y)}e^{-\kappa|S_t-x|}\ \ll\ \frac1{\sqrt{1+t}}\exp\Big\{-c\min\Big(\frac{|x-d_yt|^2}{1+t},\ |x-d_yt|\Big)\Big\}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $a_j=\E^{(z)}m_j$, so $\sum_{j<t}a_j=zt+O(1)$; the means at intensity $q_*$ are $(q_*/z)a_j$. The ratio of the probability mass functions of $(m_j)_{j<t}$ is
\[
   \prod_{j<t}\Big(\frac{q_*}z\Big)^{m_j}e^{-(q_*/z-1)a_j}=\Big(\frac{q_*}z\Big)^{n_t}e^{-(q_*-z)t+O(1)}=2^{\nu n_t}e^{-\nu t+O(1)}=e^{\nu S_t+O(1)},
\]
since $q_*/z=2^\nu$ and $q_*-z=\nu$. This is the density of $\PP^{(q_*)}$ with respect to $\PP^{(z)}$ on the counts before $t$; invert it.

(b) Let $\tau$ be the first $t$ with $S_t\in[u,u+1]$. A later visit at time $\tau+l$ requires $S_{\tau+l}-S_\tau\in[-1,1]$, and the increment is independent of the counts before $\tau$, so
$\sum_t\PP(S_t\in[u,u+1])\le1+\sum_{l\ge1}\PP(S_{l}'\le1)$ where $S'_l$ has the law of an increment over $l$ bins. By the exponential formula, for $\theta>0$,
$\E e^{-\theta S'_l}=\exp\{l(y(2^{-\theta}-1)+\theta)+O(1)\}$, and the exponent has derivative $1-y\lambda=-d_y<0$ at $\theta=0$.
So for a small fixed $\theta_0$ we get $\PP(S'_l\le1)\le e^{\theta_0}\E e^{-\theta_0S'_l}\ll e^{-c_0l}$ with $c_0>0$ uniform in $y$.

(c) The count $n_t$ is a Poisson variable with mean $\mu_t=yt+O(1)$. Tilting by $e^{\sigma S_t}$ keeps $n_t$ Poisson, with mean $\mu_t2^\sigma$, and the normaliser is
$\Phi=\E e^{\sigma S_t}=\exp\{t(y(2^\sigma-1)-\sigma)+O(1)\}$. Write $\E^{\sigma}$ for the tilted expectation. Since $e^{-\sigma S_t}\le e^{-\sigma x}e^{|\sigma||S_t-x|}$ and $|\sigma|\le\kappa/2$,
\[
   \E e^{-\kappa|S_t-x|}=\Phi\,\E^{\sigma}\big[e^{-\sigma S_t}e^{-\kappa|S_t-x|}\big]\le\Phi\,e^{-\sigma x}\,\E^{\sigma}e^{-\kappa|S_t-x|/2}.
\]
The variable $S_t=\lambda n_t-t$ takes values in a lattice of mesh $\lambda$, and the largest atom of a Poisson variable of mean $\mu$ is $\ll(1+\mu)^{-1/2}$. Hence
$\E^{\sigma}e^{-\kappa|S_t-x|/2}\ll(1+t)^{-1/2}\sum_{i\in\Z}e^{-\kappa\lambda|i|/4}\ll(1+t)^{-1/2}$, which is \eqref{eq:gr-master}.

(d) Put $w=x-d_yt$. For $|\sigma|\le1$, $y(2^\sigma-1)-\sigma=d_y\sigma+y(2^\sigma-1-\lambda\sigma)\le d_y\sigma+2\sigma^2$, because $2^{\sigma}-1-\lambda\sigma\le\lambda^2\sigma^2$ and $y\lambda^2<1.01$.
So \eqref{eq:gr-master} gives the bound $(1+t)^{-1/2}\exp\{-\sigma w+2t\sigma^2\}$. Take $\sigma=\operatorname{sgn}(w)\,s$ with $s=\min(\kappa/2,\,|w|/(4(1+t)))$. Then $2t\sigma^2\le s|w|/2$, so the exponent is at most $-s|w|/2=-\frac12\min(\kappa|w|/2,\ w^2/(4(1+t)))$, which is \eqref{eq:gr-ready} with $c=\min(\kappa/4,1/8)$.
\end{proof}

\subsubsection*{Proof of Theorem~\ref{thm:weighted-tail}: the upper bound}

\emph{The obvious attempt and the observation.} At intensity one the proof of the tail bound in Section~\ref{sec:transfer} bounds $\PP(\max_tS_t>B)\ll e^{-B}$ by Doob's inequality and
estimates the remaining band sum after a change to doubled means. For $z\ne1$ the martingale is no longer $e^{S_t}$ but $e^{\nu S_t+O(1)}$ (Lemma~\ref{lem:gr-q-process}(a)), so an
overshoot of $S_t$ over a level $z_t$ is paid for with $e^{-\nu z_t}$, which produces the exponent $\nu$ of $v$ in \eqref{eq:gr-wtail}, and the doubled means must be replaced by the
intensity $q_*$ at which $e^{\nu S_t}$ is exactly the likelihood ratio. Under $\PP^{(q_*)}$ the process $S_t$ has the positive drift $d_z$, so that the renewal and
Gaussian estimates of Lemma~\ref{lem:gr-q-process} hold uniformly. The new point of this section is that the quantity $A_t$ carrying the annular estimate is no longer a power but
$f_{+,z}$, and one has to check that it does no harm; this is the content of Lemma~\ref{lem:gr-f}.

\begin{proof}[Proof of the upper bound in \eqref{eq:gr-wtail}, independent model]
Work in the Poisson bin model at intensity $z$ with $N=\lfloor T\rfloor+1$ bins and the band decomposition \eqref{eq:gr-band}: $\grsub_{n_N}\ll\sum_{t=0}^{N+1}e^{S_t}Y_t=:D_N$. Fix $p_0=1.05$, so that
$p_0>\nu$ and $6(p_0-1)=0.3<1/2$ for $\epsilon_0$ small, and $\kappa=1/25\le\min(\nu,p_0-\nu)$. Put
\[
   A_t=f_{+,z}\big(\max(B,1+N-t)\big),\qquad Z_t=Y_t/A_t,\qquad z_t=h-\log A_t\qquad(0\le t\le N+1).
\]
Since $f_{+,z}$ is increasing, $A_t$ is non-increasing in $t$. By Proposition~\ref{prop:gr-weighted-inputs}\ref{gr-wi-annular} applied to the bins from $t$ on, and Lemma~\ref{lem:gr-f}(ii),
$\|Y_t\|_{6/5}\ll f_{+,z}(2+N-t)\ll A_t$, that is $\|Z_t\|_{6/5}\ll1$ (for $t=N+1$, $Y_t=1\le A_t$).

\emph{Step 1: the band sum.} We claim
\begin{equation}\label{eq:gr-bandsum}
   v^{\nu}\,\PP^{(z)}(D_N>v)\ \ll\ \sum_{t=0}^{N+1}A_t^{\nu}\ \E^{(q_*)}\exp\big(-\kappa|S_t-z_t|\big).
\end{equation}
If $D_N>v$, then either $S_t>z_t$ for some $t$ (that is, $e^{S_t}A_t>v$), or $\sum_tg_t>v$ with $g_t=A_te^{S_t}Z_t\1_{\{S_t\le z_t\}}$. For the first alternative, Lemma~\ref{lem:gr-q-process}(a) gives
\begin{align*}
   \PP^{(z)}(S_t>z_t)&\ll\E^{(q_*)}\big[e^{-\nu S_t}\1_{\{S_t>z_t\}}\big]\le e^{-\nu z_t}\,\E^{(q_*)}\big[e^{-\nu|S_t-z_t|}\1_{\{S_t>z_t\}}\big]\\
   &=\Big(\frac{A_t}v\Big)^{\nu}\E^{(q_*)}\big[e^{-\nu|S_t-z_t|}\1_{\{S_t>z_t\}}\big].
\end{align*}
For the second, Markov's inequality at order $p_0$ and \eqref{eq:gr-telescoping} give $\PP(\sum_tg_t>v)\le v^{-p_0}\E(\sum_tg_t)^{p_0}$ and
$\E(\sum_tg_t)^{p_0}\le p_0\sum_t\E\big[g_t(\sum_{s\ge t}g_s)^{p_0-1}\big]$. Since $A_s\le A_t$ for $s\ge t$,
\[
  g_t\Big(\sum_{s\ge t}g_s\Big)^{p_0-1}\le A_t^{p_0}e^{p_0S_t}\1_{\{S_t\le z_t\}}\ Z_t\Big(\sum_{s\ge t}e^{S_s-S_t}Z_s\Big)^{p_0-1}.
\]
The indicator and $e^{p_0S_t}$ depend only on the bins before $t$, the rest on the bins from $t$ on, so the expectation factors. By H\"older's inequality with exponents $6/5$ and $6$, and
$\delta=6(p_0-1)<1/2$,
\[
   \E\Big[Z_t\Big(\sum_{s\ge t}e^{S_s-S_t}Z_s\Big)^{p_0-1}\Big]\le\|Z_t\|_{6/5}\Big(\sum_{s\ge t}\E e^{\delta(S_s-S_t)}\|Z_s\|_{6/5}^{\delta}\Big)^{1/6}\ll1,
\]
by subadditivity of $x\mapsto x^\delta$, independence, and $\E e^{\delta(S_s-S_t)}=\exp((s-t)(z(2^\delta-1)-\delta)+O(1))$, whose exponent is negative since $z(2^{0.3}-1)<0.24<0.3$. Hence
$\PP(\sum g_t>v)\ll\sum_tv^{-p_0}A_t^{p_0}\E^{(z)}[e^{p_0S_t}\1_{\{S_t\le z_t\}}]$, and by Lemma~\ref{lem:gr-q-process}(a) again
$\E^{(z)}[e^{p_0S_t}\1_{\{S_t\le z_t\}}]\ll\E^{(q_*)}[e^{(p_0-\nu)S_t}\1_{\{S_t\le z_t\}}]$. Since $v^{-p_0}A_t^{p_0}e^{(p_0-\nu)S_t}\le v^{-\nu}A_t^{\nu}e^{-(p_0-\nu)(z_t-S_t)}$ on $\{S_t\le z_t\}$ (because $e^{z_t}A_t=v$), this is
$\ll v^{-\nu}A_t^\nu\E^{(q_*)}e^{-(p_0-\nu)|S_t-z_t|}\1_{\{S_t\le z_t\}}$. Adding the two alternatives gives \eqref{eq:gr-bandsum}.

\emph{Step 2: the all-$v$ bound.} Take instead $A_t\equiv f_{+,z}(2+N)$ for every $t$ (this is allowed in Step 1 since $\|Y_t\|_{6/5}\ll f_{+,z}(2+N-t)\le f_{+,z}(2+N)$); then $z_t\equiv z_*$ is constant and
\[
 \sum_t\E^{(q_*)}e^{-\kappa|S_t-z_*|}\le\sum_{j\in\Z}e^{-\kappa(|j|-1)}\sum_t\PP^{(q_*)}\big(S_t\in[z_*+j,z_*+j+1)\big)\ll1
\]
by the renewal bound of Lemma~\ref{lem:gr-q-process}(b). So $v^\nu\PP^{(z)}(D_N>v)\ll f_{+,z}(T)^\nu$ for every $v>0$, using $f_{+,z}(2+N)\ll f_{+,z}(T)$.

\emph{Step 3: $h\le d_zT+\sqrt T$.} Then $F\asymp1$ (for $h>d_zT$ one has $TI_*(q)\ll(h-d_zT)^2/T\le1$ and $B\asymp\sqrt T$). Put $r=N-t$ and $K_1$ a large constant.
For $r\le K_1B$ we have $f_{+,z}(B)\le A_t\le f_{+,z}(K_1B+1)\ll f_{+,z}(B)$, so $z_t=z_*+O(1)$ with $z_*=h-\log f_{+,z}(B)$, and as in Step 2
$\sum_{r\le K_1B}A_t^\nu\E^{(q_*)}e^{-\kappa|S_t-z_t|}\ll f_{+,z}(B)^\nu$. For $r>K_1B$, here $A_t=f_{+,z}(1+r)$ and, using $h-d_zT\ge-B$ (from the definition of $B$ when $h\le d_zT$, trivially otherwise) and $N\le T+1$,
\[
   z_t-d_zt=(h-d_zT)+d_zr-\log A_t+O(1)\ \ge\ d_zr-B-(\zeta+C)\log(e(1+r))-O(1)\ \ge\ \tfrac12d_zr
\]
if $K_1$ is large. By \eqref{eq:gr-ready} with $y=q_*$ the corresponding terms are $\ll A_t^\nu(1+t)^{-1/2}\exp\{-c\min(r^2/(1+t),r)\}$. For $t\ge N/2$ (that is, $r\le N/2$) one has $1+t\gg T$ and $r^2/(1+t)\le r$; by Lemma~\ref{lem:gr-f}(ii),
$A_t\le f_{+,z}(B)(1+r/B)^{\zeta+C}$, and since $B\ge\sqrt T$,
\[
  \sum_{r>K_1B}\frac{A_t^\nu}{\sqrt T}e^{-cr^2/T}\ll f_{+,z}(B)^\nu\sum_r\frac{(1+r/\sqrt T)^{\nu(\zeta+C)}}{\sqrt T}e^{-cr^2/T}\ll f_{+,z}(B)^\nu .
\]
For $t<N/2$ one has $\min(r^2/(1+t),r)\ge r/2\ge T/4$ and $A_t\le f_{+,z}(2+N)\ll T^{C'}$, so these terms contribute $\ll T^{C'+1}e^{-cT/4}\ll1\le f_{+,z}(B)^\nu$. Hence $v^\nu\PP^{(z)}(D_N>v)\ll f_{+,z}(B)^\nu$, which is the upper bound of \eqref{eq:gr-wtail} here (with the bound $1$ trivially).

\emph{Step 4: $h>d_zT+\sqrt T$.} Now $\delta$ is small enough for Lemma~\ref{lem:gr-nu}(c): $\sigma\le\kappa/2$, $B\le\sqrt T/2$, $B\asymp1/\sigma\asymp1/\rho$, with $\rho=q-q_*-\sigma$. Apply \eqref{eq:gr-master} with $y=q_*$, $x=z_t$ and this $\sigma$; note that $q_*(2^{\sigma}-1)=q-q_*$ because $q_*2^\sigma=q$. Then
\[
  A_t^\nu\E^{(q_*)}e^{-\kappa|S_t-z_t|}\ \ll\ \frac{A_t^{\nu}e^{-\sigma z_t}}{\sqrt{1+t}}e^{\rho t}=\frac{A_t^{\nu+\sigma}}{\sqrt{1+t}}\exp\{\rho t-\sigma h\}=\frac{A_t^{\nu+\sigma}}{\sqrt{1+t}}\exp\{-TI_*(q)-\rho(T-t)\},
\]
using $e^{-\sigma z_t}=e^{-\sigma h}A_t^{\sigma}$ and \eqref{eq:gr-sigma-identity}. Here $T-t\in[r-1,r]$, $A_t^{\nu+\sigma}\ll f_{+,z}(B)^{\nu}(1+r/B)^{(\nu+1)(\zeta+C)}$, because $f_{+,z}(B)^\sigma\ll1$ by Lemma~\ref{lem:gr-f}(iii) (as $\sigma\ll1/B$). So the terms with $t\ge N/2$ add up to
\[
   \ll f_{+,z}(B)^\nu\,\frac{e^{-TI_*(q)}}{\sqrt T}\sum_{r\ge0}(1+r/B)^{a}e^{-c_2r/B}\ \ll\ \frac B{\sqrt T}e^{-TI_*(q)}f_{+,z}(B)^\nu=F\,f_{+,z}(B)^\nu ,
\]
with $a=(\nu+1)(\zeta+C)$ and $c_2\rho B\ge c_2$. For $t<N/2$ the factor $e^{-\rho(T-t)}\le e^{-c_2T/(2B)}\le e^{-c_2\sqrt T}$ (as $B\le\sqrt T/2$) beats every power of $T$, while $F\ge e^{-TI_*(q)}/(2\sqrt T)$, so these terms are smaller. Hence $v^\nu\PP^{(z)}(D_N>v)\ll F\,f_{+,z}(B)^\nu$, which is the upper bound in \eqref{eq:gr-wtail}.
\end{proof}

\paragraph{The upper bound in the three models.}
The bounds just proved are for the independent model. Let $\Psi(h)=F(h)\min\{1,(f_{+,z}(B(h))/e^h)^\nu\}$ be the right side of \eqref{eq:gr-wtail}. We claim: for $u\ge1$, $h'=h-\log u\ge0$, $v=e^h$,
and any fixed $\epsilon_1>0$, provided $\delta$ is small,
\begin{equation}\label{eq:gr-shift}
   F(h')\min\Big\{1,\Big(\frac{f_{+,z}(B(h'))}{v/u}\Big)^{\nu}\Big\}\ \ll\ u^{\nu+\epsilon_1}\,\Psi(h).
\end{equation}
Indeed, $B(h')\le2B(h)(1+\log u)^2$ in all cases (it is $B(h)+\log u$ if $h\le d_zT$, at most $\sqrt T+\log u\le2B(h)(1+\log u)$ if $h'\le d_zT<h$, and the ratio is at most $1+\log u$ if $h'>d_zT$), so
$f_{+,z}(B(h'))^\nu\ll f_{+,z}(B(h))^\nu u^{\epsilon_1/2}$ by Lemma~\ref{lem:gr-f}(ii), since any fixed power of $1+\log u$ is $\ll u^{\epsilon_1/4}$.
For $F$: if $h\le d_zT$ both are one. If $h'\le d_zT<h$ then $h-d_zT\le\log u$, $F(h')=1$, and $F(h)\gg u^{-\epsilon_1/2}$, since $TI_*(q(h))=\int_{d_zT}^h\sigma\le\sigma(h)\log u\le\delta\log u$ and $B/\sqrt T\ge(1+\log u)^{-1}$.
If $h'>d_zT$ then $F(h')/F(h)=(B(h')/B(h))\exp\{TI_*(q(h))-TI_*(q(h'))\}\le(1+\log u)\,e^{\sigma(h)\log u}\ll u^{\epsilon_1/2}$, by Lemma~\ref{lem:gr-nu}(b) and the monotonicity of $B$ and $\sigma$ in $h$.
Finally $\min\{1,u^\nu X\}\le u^\nu\min\{1,X\}$ for $u\ge1$ gives \eqref{eq:gr-shift}.

Now each model writes $\Delta(n)\le\mu\cdot\widetilde\Delta$ with $\widetilde\Delta$ the concentration of a Poisson bin model at intensity $z$ and a multiplier $\mu\ge1$ independent of it, exactly as in Step~4 of the proof of Theorem~\ref{thm:near-one}: in the integer model, $\mu=(b+1)\tau(d)$ for the marked prime power $\ell^b$ and the part $d$ of $n$ with all exponents at least two or a power of $2$; for permutations $\mu=2$; for polynomials $\mu=b+1$ from the marked power $P^b$. The same weights as there give
\[
  \PP_z(\Delta>v)\ \ll\ \E_\mu\Big[\min\{1,\ \PP^{(z)}(\widetilde\Delta>v/\mu)\}\Big],\qquad\E_\mu\mu^{\nu+\epsilon_1}<\infty\ \text{uniformly},
\]
where $\E_\mu$ is taken with respect to the finite measure on multipliers given by those weights
(for integers $\sum_dz^{\omega(d)}\tau(d)^{\nu+\epsilon_1}/d<\infty$ by the Euler product and the geometric decay of the powers of $2$, and $\sum_bb2^{-b}(b+1)^{\nu+\epsilon_1}<\infty$). For $\mu\le v$ the independent bound at level $v/\mu$ together with \eqref{eq:gr-shift} gives the contribution $\ll\mu^{\nu+\epsilon_1}\Psi(h)$. For $\mu>v$, Markov's inequality gives $\PP(\mu>v)\le v^{-\nu-\epsilon_1}\E\mu^{\nu+\epsilon_1}$, which is $\ll\Psi(h)$: if $h\le d_zT$ then $\Psi\gg\min(1,v^{-\nu})$ (since $f_{+,z}\ge1$), and if $h>d_zT$ then $\Psi(h)\gg v^{-\nu}F\gg v^{-\nu}e^{-2\delta^2T}$ (as $TI_*(q)\le\sigma(h-d_zT)\le\delta^2T$ and $B/\sqrt T\ge1/(2\sqrt T)$) while $v^{-\epsilon_1}\le e^{-\epsilon_1d_zT}$, which is smaller for $2\delta^2<\epsilon_1d_z$. Summing over $\mu$ gives the upper bound in \eqref{eq:gr-wtail} for the three models, with the $\Psi$ replaced by the bound with $F=1$ and $T$ in place of $B$ for the last assertion (where \eqref{eq:gr-shift} is trivial).

For integers one more remark. The integers $n\le\sqrt X$ do not occur in the decomposition above. They contribute at most $\sqrt X/\mathsf Z\ll X^{-1/2}L^{1-z}$ to $\PP_z(\Delta>v)$; and if $v\ge X^{1/4}$ there are none with $\Delta(n)>v$ because $\tau(n)\le n^{o(1)}$. Since $v^\nu\le X^{\nu/4}\le X^{1/3}$ in the first case, their contribution to $v^\nu\PP_z(\Delta>v)$ is $\ll X^{-1/6}$, which is negligible: we have used here $v^\nu\1_{\{\Delta>v\}}\le\tau(n)^\nu$ and the divisor bound, as is needed also when $\nu>1$ (that is, for $z<1$). In the range $h\le(d_z+\delta)T$ the same is true because $v/F$ is bounded by a fixed power of $L$.

\subsubsection*{Proof of Theorem~\ref{thm:weighted-tail}: the lower bound}

\emph{The obvious attempt and the observation.} To show $\PP_z(\Delta>v)\gg F(f_{-,z}(B)/v)^\nu$ one has to find, with that probability, a time $t$ at which the prefix has
$S_t\ge\log v-\log f_{-,z}(B)+K$ and the suffix of the points beyond $e^t$ still carries $\gg f_{-,z}(B)$ subset sums in an interval of length $e^t$; then the $2^{M_t}$ prefix subsets combine with the suffix sums
into a concentration $\gg e^{S_t}f_{-,z}(B)>v$. A single time $t$ gives only a probability of order $e^{-\nu u}/\sqrt t$, which is the right order only in the range $h\le d_zT$; above $d_zT$ one must add up the probabilities of
$\asymp B$ different times, and these events overlap. The observation is that visits of the process $S_t$ to a strip of width two at two different times $t<t'$ are nearly independent --- the second visit needs an increment
that is atypically large for the \emph{original} law, hence of probability $e^{-c(t'-t)}$ --- so that a second-moment argument adds the probabilities up. The probability of a single visit is computed by tilting the counts to the law under which the
strip is typical.

\begin{proof}[Proof of the lower bound in \eqref{eq:gr-wtail}, independent selections]
Use independent Bernoulli selections at the sites of the arithmetic models, with locations $y$ and odds $z$ times those of the table in Section~\ref{sec:gr-setting}, restricted to $1\le y\le Le^{-C_0}$ with $C_0$ large. Let
$M_t$ be the number of selections with $y<e^t$ and $S_t=\lambda M_t-t$. The selection probabilities $p_y$ satisfy $\sum_{y<e^t}p_y=zt+O(1)$ and $\sum p_y^2=O(1)$. Hence, for $r$ in a compact subset of $(0,\infty)$,
\begin{equation}\label{eq:gr-tilt}
   \E r^{M_t}=\exp\{z(r-1)t+O(1)\},
\end{equation}
and under the tilted law $\propto r^{M_t}$ the mean and variance of $M_t$ are $zrt+O(1)$. The tilted point probabilities of $M_t$ are $O(t^{-1/2})$ everywhere and $\gg t^{-1/2}$ at integers within a fixed multiple of $\sqrt t$ of the mean, uniformly for large $t$: the modulus of the characteristic function
is at most $\exp(-2\operatorname{Var}(M_t)\sin^2(\xi/2))$ on $[-\pi,\pi]$, and after standardisation it converges to the normal one because the sum of the centred third absolute moments is $O(t)$; Fourier inversion and dominated convergence give both bounds. Moreover, given $M_t=l$ with $l/t$ in a fixed compact interval of $(0,\infty)$, the conditional expected length $\E[\sum_{y<e^t}y\mid M_t=l]\ll e^t$ (the conditional law given $M_t=l$ is unchanged by tilting; delete one site and the conditional inclusion probability of a site is at most a constant times its odds; sum over the sites in bins).

\emph{Reduction to $u\ge u_0$.} Put $u=h-\log f_{-,z}(B)$ and fix a large constant $u_0$. If $u<u_0$ then $h\le d_zT$ (since $B\le\sqrt T$ for $h>d_zT$, so that $u\ge d_zT-\log f_{-,z}(\sqrt T)\to\infty$), $F=1$, and the required bound is $\PP_z(\Delta>v)\gg1$. Since $u(h)$ is increasing for $h\le d_zT$ ($f_{-,z}$ is increasing on $[\sqrt T,\infty)$ for large $T$ and $B$ decreases in $h$) and $u(d_zT/2)\to\infty$, there is $h'\in[h,d_zT/2]$ with $u(h')=u_0$, and $\PP_z(\Delta>e^h)\ge\PP_z(\Delta>e^{h'})$, so it suffices to prove the bound for $u\ge u_0$.

\emph{Good events.} Fix $K_0$ so large that the conditional length bound above holds with conditional probability $\ge3/4$ and $K_0e^t\le Le^{-C_0}/8$ in the range below, then $C_0$ so large that the expected suffix length $O(Le^{-C_0})$ is $\le L/64$. For a time $t$ with $R=T-C_0-t$ in $[B,3B]$ let $\mathcal A_t$ be the event that
the selections with $y<e^t$ have total length $\le K_0e^t$, the selections with $y\ge e^t$ have total length $\le L/8$, and these latter have at least $c_1f_{-,z}(B)$ subset sums in one interval of length $e^t$. The suffix statements have probability at least $3/4$ in total
and are independent of the prefix: if $R\ge R_0$ this is Proposition~\ref{prop:gr-weighted-inputs}\ref{gr-wi-suffix}, with $R^{\zeta(z)}\calL(R)^{-C_5}\ge c\,f_{-,z}(B)$ for $C\ge C_5$ because $R\in[B,3B]$; and if $R<R_0$ then $B<R_0$, $f_{-,z}(B)\ll1$ and one sum (the empty subset) suffices.

\emph{The strip.} Fix $K>0$ (large, chosen below) and let $\mathcal S_t=\{u+K\le S_t\le u+K+2\}$, $p_t=\PP(\mathcal S_t)$. On $\mathcal A_t\cap\mathcal S_t$ the $2^{M_t}$ subset sums of the prefix, added to the suffix sums, give at least $2^{M_t}c_1f_{-,z}(B)$ subset sums in an interval of length $(K_0+1)e^t$, so some unit interval contains at least
$c_1'\,e^{S_t}f_{-,z}(B)\ge c_1'e^{K}e^{u}f_{-,z}(B)=c_1'e^Kv\ge2v$ of them, once $K$ is chosen with $c_1'e^K\ge2$. The total length of all selections is $\le L/4$. Hence on $\mathcal A_t\cap\mathcal S_t$ the Bernoulli selections have concentration $>v$.
Given $\mathcal S_t$ (which fixes $M_t$ to within two integers, with $M_t/t$ in a compact set, see below) the prefix length bound has conditional probability $\ge3/4$, and the suffix events are independent of the prefix, so $\PP(\mathcal A_t\cap\mathcal S_t)\ge p_t/2$.

\emph{Probability of one visit.} We compute $p_t$ by tilting $M_t$ by $r^{M_t}$, so that the strip becomes typical; undoing the tilt multiplies by $\E r^{M_t}\,r^{-M_t}$ and
$r^{-M_t}=e^{-\theta\lambda M_t}=e^{-\theta(S_t+t)}$ if $r=2^{\theta}$.

\emph{Case $h\le d_zT$.} Take $r=2^\nu$ and integers $t\in[u/d_z-4\sqrt u,\ u/d_z-3\sqrt u]$. By \eqref{eq:gr-tilt}, $\E r^{M_t}=\exp\{z(2^\nu-1)t+O(1)\}=e^{\nu t+O(1)}$; the tilted mean of $M_t$ is $zrt+O(1)=q_*t+O(1)$, so that of $S_t$ is $d_zt+O(1)$, which is $u-\Theta(\sqrt u)$ and differs from the strip by $O(\sqrt t)$.
(The strip $\{M_t\in[(u+K+t)/\lambda,(u+K+2+t)/\lambda]\}$ contains at least two integers, and $M_t/t\approx q_*\in[1,4]$.) So the tilted probability of the strip is $\gg t^{-1/2}$, and
\[
   p_t\ \ge\ e^{\nu t-O(1)}\cdot e^{-\nu(u+K+2+t)}\,\PP^{\rm tilt}(\mathcal S_t)\ \gg\ \frac{e^{-\nu u}}{\sqrt t}.
\]
The time $R=T-C_0-t$ satisfies $R\asymp B$ (if $h\le d_zT/2$ both are of order $T$; otherwise $u\asymp T$, $\sqrt u\asymp\sqrt T\le B$ and $R=(B-\sqrt T+\log f_{-,z}(B))/d_z+\Theta(\sqrt u)-C_0$), so after decreasing $c_1$ and adjusting $C_0$ the sets $\mathcal A_t$ above are available with $R\in[B/C',C'B]$. There are $\asymp\sqrt u$ integers in the window of $t$, hence
$\sum_tp_t\gg e^{-\nu u}$, since $t\asymp u$.

\emph{Case $d_zT<h\le(d_z+\delta)T$.} Take integer $t$ with $R=T-C_0-t\in[B,3B]$ (there are $\gg B$ of them, as $B\ge1$) and $r=q/z=2^{\nu+\sigma}$, so that the tilted mean of $M_t$ is $qt+O(1)$ and that of $S_t$ is $(h/T)t+O(1)=h-O(B)-O(1)$.
The strip is at distance $O(1+B+\log f_{-,z}(B))=O(\sqrt t)$ from it. Undoing the tilt, with $\theta=\nu+\sigma$ and $q-z-\nu-\sigma=q-q_*-\sigma=\rho$,
\[
  p_t\ \gg\ \frac{\exp\{z(r-1)t-(\nu+\sigma)(u+t)\}}{\sqrt T}=\frac{\exp\{\rho t-(\nu+\sigma)u\}}{\sqrt T}\ \gg\ \frac{\exp\{-TI_*(q)-\nu u\}}{\sqrt T}.
\]
For the last step: $\rho(T-t)\le\rho(C_0+3B)=O(1)$, because $\rho\asymp q-q_*=(h-d_zT)/(T\log2)$ and $B=T/(\sqrt T+h-d_zT)$ give $\rho B\ll1$ (Lemma~\ref{lem:gr-nu}(c)), so $\rho t=\rho T-O(1)$; and \eqref{eq:gr-sigma-identity} gives $\rho T-\sigma h=-TI_*(q)$, so that $\rho T-(\nu+\sigma)u=-TI_*(q)-\nu u+\sigma(h-u)$ with $h-u=\log f_{-,z}(B)$ and $|\sigma\log f_{-,z}(B)|\ll1$ by Lemma~\ref{lem:gr-f}(iii). Summing over the $\gg B$ admissible times,
$\sum_tp_t\gg\frac B{\sqrt T}e^{-TI_*(q)}e^{-\nu u}=F\,e^{-\nu u}$.

\emph{Second moment.} Let $X=\sum_t\1_{\mathcal A_t\cap\mathcal S_t}$ over the admissible times. Then $\E X\ge\frac12\sum_tp_t$. For $t<t'$ the event $\mathcal S_t\cap\mathcal S_{t'}$ requires $S_{t'}-S_t\in[-2,2]$; this increment is independent of the counts before $t$, and for $b=1/2$,
$\PP(S_{t'}-S_t\ge-2)\le e^{2b}\E e^{b(S_{t'}-S_t)}\ll\exp\{(t'-t)(z(2^{1/2}-1)-\tfrac12)\}\le e^{-c(t'-t)}$, since $z(2^{1/2}-1)-\tfrac12<-0.08$. Hence $\E X^2\le\E X+2\sum_tp_t\sum_{j\ge1}e^{-cj}\ll\sum_tp_t$, and by Cauchy--Schwarz
$\PP(X>0)\ge(\E X)^2/\E X^2\gg\sum_tp_t\gg F\,e^{-\nu u}=F(f_{-,z}(B)/v)^\nu$.
So with this probability the Bernoulli selections have concentration $>v$ and total length $\le L/4$.
\end{proof}

\paragraph{The lower bound in the three models.} Step~4 (lower bound) of the proof of Theorem~\ref{thm:near-one} shows that an event of selections of total length at most $L/4$ on which the Bernoulli model has concentration greater than $v$ has the same lower bound
for $\PP_z(\Delta>v)$, up to a constant depending on $C_0$: the objects built from a configuration $\sigma$ by completing it with one large prime (cycle, irreducible) have weighted normalised mass $\gg_{C_0}$ the Bernoulli probability of $\sigma$, and their concentration is at least that of the selections. This gives the lower bound in \eqref{eq:gr-wtail}. The tilting and local estimates used in the proof above
are uniform in $z$ near one and do not involve the field size. This completes the proof of Theorem~\ref{thm:weighted-tail}.

\emph{Uniformity.} All implied constants depend only on the constants of Lemma~\ref{lem:gr-nu}, on $C$, $C_4$, $C_5$, and on the hypothesis constants of the bin models; they are uniform in $|z-1|\le\epsilon_0$, in $v$ in the stated range, and in the field size $Q$. The upper bounds use the annular estimate only through $\|W_N\|_{6/5}\ll f_{+,z}(1+N)$ and the properties of $f_{+,z}$ in Lemma~\ref{lem:gr-f}; this is what allows Section~\ref{sec:constant-factors} to replace $f_{+,z}(x)$ by $x^{\zeta(z)}$ once the annular estimate has no logarithmic loss. The estimate
is used in Section~\ref{sec:constant-factors} for the tail and the mean and in Section~\ref{sec:layers} for the layers of the mean.

\subsection{The losses that remain}
\label{sec:gr-losses}

Theorem~\ref{thm:grow-main}, Theorem~\ref{thm:gr-weighted} and Theorem~\ref{thm:weighted-tail} determine $\Delta$ up to powers of $\calL(T)$ and give the exponent $\zeta(z)$ its dependence on the
intensity. Two losses, and only two, remain, and it is worth saying where they come from, because the next section removes exactly these.
\begin{enumerate}[label=(\arabic*)]
\item \emph{In the annular estimate.} In the iteration of Proposition~\ref{prop:gr-annular-log} every step multiplies the bound by a factor $\Lambda\asymp A^{\zeta}$ larger than one, since the ratio $a=Ak^{-1/\zeta}$ has to
be taken with the large constant $A=10^5$ for the separation at time $a$ to be exponentially unlikely (Proposition~\ref{prop:gr-zero}). After $O(\log\log N)$ steps this is a power of $\calL(N)$.
\item \emph{In the suffix observation.} In Proposition~\ref{prop:gr-suffix-log} each block of indices produces $k_i$ equal sums with $k_ib_i^{\zeta}\ge200^{-\zeta}$ rather than $\ge1$, and the $O(\log\log R)$ blocks lose a constant factor each.
\end{enumerate}
Section~\ref{sec:constant-factors} removes (1) by replacing the iteration along a geometric sequence of scales by a single estimate over all scales at once, which gives
$\|W_N\|_{6/5}\ll(1+N)^{\zeta(z)}$ (Theorem~\ref{thm:upper-all-scales}), and removes (2) by following one growing tree of equal sums through all scales instead of concatenating independent blocks
(Theorem~\ref{thm:lower-one-tree}). The proofs of Theorem~\ref{thm:weighted-tail} and of \eqref{eq:weighted-moment} then go through with $f_{\pm,z}(x)=x^{\zeta(z)}$, because they use the
annular quantity only through the bound $\|W_N\|_{6/5}\ll f_{+,z}(1+N)$ and the three properties of Lemma~\ref{lem:gr-f}, and the suffix observation only through the number of subset sums.

What the later sections take from this one is the following: the definitions of $\beta_m(z)$, $s_m(z)$ and $\zeta(z)$ (Definition~\ref{def:intensity}) together with the scaling of the entropy arguments
(Proposition~\ref{prop:gr-scaling}); the Lipschitz estimate \eqref{eq:gr-lipschitz} (Theorem~\ref{thm:intensity-lipschitz}); the tail data $\nu(z)$, $q_*$, $d_z$, $I_*$, $B$, $F$ (Definition~\ref{def:gr-tail-data}); and the statements
\eqref{eq:weighted-moment} and \eqref{eq:gr-wtail}, which fix the shape of the answer to which the following sections give the sharp constants.
% --- end chapters/42-growing-p2.tex ---
% --- begin chapters/44-constant-factors-p2.tex ---
\providecommand{\cfSur}{\mathsf S}
\providecommand{\cfpar}{\operatorname{par}}
\providecommand{\calZ}{\mathcal Z}
\providecommand{\cfdl}{\delta_{\mathrm{lat}}}

\section{Constant factors: all scales at once and one tree at a time}
\label{sec:constant-factors}

Sections~\ref{sec:transfer}--\ref{sec:intensity} pin down the size of $\Delta$ up to
powers of $\calL(T)=1+\log T$: they show
$T^{\zeta}\calL(T)^{-C}\ll\Delta\ll T^{\zeta}\calL(T)^{C}$ in probability, and the
same statement for the mean and the tails, at every intensity $z$ near one. The question
left open is whether the powers of $\calL(T)$ are real. They are not, and this is what
Theorem~\ref{thm:A} says; this section proves it. Both losses have the same origin. Each of the
two arguments treats the scales or the windows one at a time and pays something per
step: the upper bound pays a constant factor, because the witness at each scale is chosen afresh,
and the lower bound pays a failure probability, because each window must be corrected and a
window whose correction fails is lost. A constant per step becomes a power of $\log$
after $O(\log\log)$ steps, and a failure probability per window accumulates over the windows.

Both losses are removed by treating all scales at once. For the upper bound
(Theorem~\ref{thm:upper-all-scales}, Section~\ref{sec:cf-upper}) one witness is tested at
every scale with small projections, and the entropy that the projections miss is summed
once. For the lower bound (Theorem~\ref{thm:lower-one-tree}, Section~\ref{sec:cf-lower}) one tree
covers the whole range, a split is allowed to fail, and the cost of a failure is the number of
leaves below it. The lower bound needs a precise description of the tree that realizes the optimal
exponent: every vertex must look, up to constants, like the root of an optimal tree, which is the
content of Proposition~\ref{prop:balanced-z} (\pI{Section~6}). With these
two theorems, Section~\ref{sec:proof-A} proves Theorem~\ref{thm:A}, and
Section~\ref{sec:cf-pareto} derives the Pareto tail \eqref{eq:pareto} (Corollary~\ref{cor:pareto})
and says what the later sections use.

\paragraph{Conventions.}
The clock is $T=\log\log X$ for integers $n\le X$ and $T=\log L$ for permutations of $L$
letters and for monic polynomials of degree $L$ over $\F_Q$; equivalently $T=\log L$ in
all three models, with $L=\log X$ in the integer case. This is the only place where this is said.
Throughout, $\calZ=[1-\eta,1+\eta]$ is a closed interval of intensities with
$0<\eta\le10^{-4}$ that lies in the neighbourhood of one on which the intensity statements of
Section~\ref{sec:intensity} are proved; every numerical inequality below that involves $z$ has
slack at $z=1$ and holds on $\calZ$ (they are verified for $z\in[0.9999,1.0001]$).
All constants depend only on $\calZ$ and on the constants of the models, and never on the
field size $Q$, on $N$, or on $T$; where a constant depends on anything else, we say so.
For $z\in\calZ$ the exponent $\zeta(z)$ and the quantities $\beta_m(z)$, $s_m(z)$,
$\nu(z)$, $d_z$, $B$ and $F$ are those of Section~\ref{sec:intensity},
Definition~\ref{def:gr-tail-data} (\eqref{eq:gr-BF}, reducing to \eqref{eq:tr-BF}
at $z=1$), and Theorems~\ref{thm:weighted-tail} and~\ref{thm:tail-transition},
with $\calL(x)=1+\log x$.
We write $\alpha=1/\zeta(z)$ (the letter $\alpha$ is not used for anything else here). The
annular quantity $W_N$ (\eqref{eq:gr-W}), the stretched-exponential cutoffs
(Lemma~\ref{lem:gr-cutoff}) and the functions $f_{\pm,z}$ (\eqref{eq:gr-fz}) of
Sections~\ref{sec:transfer}--\ref{sec:intensity} are recalled where they are used.
The symbols $\cfSur$ (the surplus of a price system), $\rho_0$ (the lower endpoint of the tree),
$\Xi$ (a supremum), $\eta_1,\eta_2$ (exponents), $a_0=\log(3/2)$ and $\cfdl$ (the lattice
spacing of the suffix model) are local to this section; the letter $d$ always denotes
$2\log2-1$.

\paragraph{Input estimates and parameter window.}
\emph{The annular quantity.} For $t\ge0$ let $\Phi_t$ be the cutoffs of
\eqref{eq:gr-cutoff-def}: Schwartz functions whose Fourier transform is supported in
$\tfrac12\le|\xi|\le2$ and which, by Lemma~\ref{lem:gr-cutoff}, satisfy
$|\Phi_t(x)|\ll\exp(-c\sqrt{|x|})$ uniformly in $t$. The quantity $W_N=\|F_{n_N}\|_\infty$ of
\eqref{eq:gr-W} is built from one of them, and the preliminary bound on it is the
$L^{5/4}$ bound \eqref{eq:annular} of Proposition~\ref{prop:tr-annular}, extended to
$z\in\calZ$ by Lemma~\ref{lem:gr-annular-z}. \emph{The upper bounds.} The upper bounds of
Theorem~\ref{thm:weighted-tail}, of \eqref{eq:weighted-moment} and of
Theorem~\ref{thm:grow-main} use $W_N$ only through the bound
$\|Y_t\|_{6/5}\ll f_+(2+N-t)$ and the three properties of $f_+$ in Lemma~\ref{lem:gr-f}
(Remark~\ref{rem:gr-majorant}); this is what allows Section~\ref{sec:cf-upper} to
replace $f_{+,z}$ by a pure power. \emph{The lower bounds.} The lower bounds use the
suffix of the observation only through the number of subsets it supplies in one interval of
length $e^t$ and the probability with which it supplies them
(Remark~\ref{rem:gr-minorant}). The suffix input of
Section~\ref{sec:growing}, Proposition~\ref{prop:gr-weighted-inputs}\ref{gr-wi-suffix},
is $R^{\zeta(z)}\calL(R)^{-C_5}$ subsets with probability $1-o(1)$; Lemma~\ref{lem:cf-suffix-transfer}
replaces it by $c(\eps)R^{\zeta(z)}$ subsets with probability $1-\eps$, for each fixed
$\eps$, and Section~\ref{sec:cf-lower} says how the lower transfers absorb this change.
\emph{The tail data.} The pair $(B,F)$ of \eqref{eq:tr-BF} in
Theorem~\ref{thm:tail-transition} has $F\equiv1$ and $B\asymp T$ for $\log v\le dT/2$; this
is verified in the proof of Corollary~\ref{cor:pareto}. \emph{The window.} The
interval $\calZ$ lies in $\{|z-1|\le\min(\epsilon_0,10^{-4})\}$, where $\epsilon_0$ is the constant of
Proposition~\ref{prop:gr-weighted-inputs}, Theorems~\ref{thm:gr-weighted}
and~\ref{thm:weighted-tail}, and $10^{-4}$ that of Definition~\ref{def:intensity},
Proposition~\ref{prop:gr-scaling} and Theorem~\ref{thm:sharp-z}; so the statements of
Section~\ref{sec:intensity} and Theorem~\ref{thm:sharp-z} apply on all of $\calZ$.

\subsection{Balanced prices on minimizing chronologies at intensity $z\in\calZ$}
\label{sec:cf-balanced-recall}

For every intensity $z\in\calZ\subset\{|z-1|\le10^{-4}\}$ and every $k\ge2$,
write $C_k=1/\beta_k(z)-1$, $\beta=\beta_k(z)$, $\alpha=1/\zeta(z)$,
$a_0=\log(3/2)$, $q_z=\log(2/(e^{1/z}-1))$, $t=t_z=a_0/q_z$, $U=U_z=\lam/q_z$,
and $\gamma=z\log3-1>0$. (In the notation of Section~\ref{sec:sh-intensity},
these are $a_0=\shlb$, $q_z=\xi_z$, $t_z=\shlo(z)$, $U_z=\shhi(z)$, and
$\gamma=\gamma_z$, and the surplus below is $F^z_S$.) For an ancestral set $S$
of splits of a full binary tree and prices $p$ in the cone~\pI{(3.8)}, write
$\cfSur_S(p)=z\,\pressure_S(p)-\sum_{v\in S}p_v$. For a chronology
$\tau=(v_1,\dots,v_{k-1})$ on a tree with $k$ leaves, the successive prices
$p^\tau$ solve $\cfSur_{S_i}(p)=1$ ($S_i=\{v_1,\dots,v_i\}$), and
$C_\tau=\sum_vp^\tau_v$.

In \pI{Section~6}, the theory of balanced prices is proved completely at $z=1$
(with no inputs from this paper). Here we record its intensity-$z$ extension
for $z\in\calZ$, which feeds Subsections~\ref{sec:cf-upper}
and~\ref{sec:cf-lower} below. The five structural inputs \textup{(F1)--(F5)} of
\pI{Section~6} persist on $\calZ$ with the following bounds:
\begin{enumerate}[label=(F\arabic*),leftmargin=3em]
\item \emph{Insertion at the top ratio.} Inserting a leaf $y$ of an ancestral
  set $S$ at price $U_zp_{\mathrm{par}(y)}$ does not decrease $\cfSur_S$
  (Theorem~\ref{thm:sharp-z}\ref{sh-z-ratios}).
\item \emph{Shape.} In a tree attaining $C_k$, an internal vertex with exactly
  one internal child has a bottom split as that child
  (Theorem~\ref{thm:sharp-z}\ref{sh-z-shape}).
\item \emph{Slopes.} In the maximizing law of a current tree with cone prices,
  the conditional entropy $h_v=H(D_v\mid D_{>v})$ satisfies
  $\tfrac32\lam\le h_v\le\log3$ at a bottom split and $h_v\le(\lam+\log3)/2$
  elsewhere (\pI{Lemma~3.7}). Since $|z-1|\le10^{-4}$, this yields
  $zh_v-1>0.039$ at bottom splits and $zh_v-1<-0.10$ elsewhere (indeed
  $z\cdot\tfrac32\lam-1\ge0.0396$ and $z(\lam+\log3)/2-1\le-0.1040$).
\item \emph{Size of the optimum.} By
  Theorem~\ref{thm:sharp-z}\ref{sh-z-constant} and
  Proposition~\ref{prop:gr-scaling}\ref{gr-sc-lim}, for every $n\ge2$,
  \[
    K_z^{-1}(n-1)^{-\alpha}\le\beta_n(z)\le n^{-\alpha}
    \qquad\text{with }24.65<K_z<24.72,
  \]
  and hence $c\,n^\alpha\le C_n\le K_z n^\alpha$ with $c>0$ depending only on
  $\calZ$; moreover $\alpha=1/\zeta(z)>2.38$ (so $\alpha-1>1.38$), from
  $\zeta(1)\le0.3555417$ (Paper~I~\cite{Paper1}) and Theorem~\ref{thm:intensity-lipschitz},
  which give $\zeta(z)<0.42$ on $|z-1|\le10^{-4}$.
\item \emph{Program form.} By
  Proposition~\ref{prop:gr-scaling}\ref{gr-sc-prog}, if a full binary tree on
  $n$ leaves carries times $T_w\in[b,1]$ ($b>0$), nonincreasing away from the
  root, with $z\int_b^1\pressure_{\{w:T_w\ge s\}}(q)\,\dd s\ge\sum_wq_wT_w$ for
  all cone prices $q$, then $\beta_n(z)\ge b$.
\end{enumerate}

\begin{proposition}[Balanced prices at intensity $z\in\calZ$]\label{prop:balanced-z}
There exist constants $0<c<C$, depending only on $\calZ$, such that for every
$z\in\calZ$ and every $k\ge2$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\beta_k(z)=1/(1+\min_\tau C_\tau)$, every minimizing chronology has
  strictly positive stage lengths, the normalized price optimizer is unique,
  child-to-parent price ratios lie in $[t_z,U_z]\subset[2.66,4.6]$, a second
  internal child has price at least $3.74$ times its parent's, and any subtree
  with root price $p$ contains at most $129R^{0.615}$ splits of price at most
  $Rp$ ($R\ge1$).
\item The dual description \pI{Lemma~6.2} holds for $\cfSur_S$:
  $C_k=\min\sum_vp_v$ over trees with $k$ leaves and cone prices satisfying
  $\cfSur_S(p)\ge1$ for all nonempty ancestral sets $S$. Bottom splits carry at
  least a $(1-1/t_z)$ fraction of the cost of any subtree (the intensity-$z$
  form of \pI{(6.6)}), and every split $w$ satisfies the support-time identity
  $\int_\beta^{T_w}zh_w(s)\,\dd s=T_w$ (the intensity-$z$ form of \pI{(6.5)},
  with $\beta=\beta_k(z)$).
\item $\dfrac{2(1-1/t_z)}{k+1}C_{k+1}\le C_{k+1}-C_k\le\dfrac{2U_z}{k}C_k$,
  hence $\beta_k(z)-\beta_{k+1}(z)\asymp\beta_k(z)/k$.
\item On every minimizing chronology with $k$ leaves, for every split $v$ with
  $n_v$ leaves below it, subtree cost $E_v$, price $p_v$, and activation time
  $T_v$,
  \[
    c\,\frac{n_vC_k}{k}\le E_v\le C\,\frac{n_vC_k}{k},\qquad
    c\Big(\frac{k}{n_v}\Big)^{\alpha-1}\le p_v\le C\Big(\frac{k}{n_v}\Big)^{\alpha-1},\qquad
    c\Big(\frac{n_v}{k}\Big)^{\alpha}\le T_v\le C\Big(\frac{n_v}{k}\Big)^{\alpha}.
  \]
  Moreover, both children of $v$ have at least $n_v/C$ leaves below them, and a
  leaf child occurs only if $n_v\le3$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof (intensity-$z$ adaptations)]
Parts~\textup{(a)} and~\textup{(b)} combine
Theorem~\ref{thm:sharp-z}\ref{sh-z-exchange}--\ref{sh-z-dual} with the
intensity-$z$ check of \pI{Lemma~4.11}, \pI{Lemmas~6.2--6.4}, and Step~1 of
\pI{Proposition~6.5} (for the intensity-$z$ form of \pI{(6.6)}). For the
second-child ratio in~\textup{(a)}, with $g_r(x)=\log(1+2e^{-x/r})$ as in
\pI{(F1)}, replacing $g_r$ by $zg_r$ on
$|z-1|\le10^{-4}$ gives $zg_{2.66}(a_0)<0.9998$, $zg_{4.6}(\lam)>1.0005$,
$(0.6\lam+0.4a_0)/q_z>3.80>3.74$, and $z(0.4g_{3.74}(a_0)+0.6g_{3.74}(\lam))<0.9986<1$,
so the subtree count $129R^{0.615}$ of \pI{Lemma~4.11} carries over verbatim.
The proof of \pI{Lemmas~6.2--6.4} uses only the monotonicity and positivity of
the pressure and multiplies every entropy by $z$.

For~\textup{(c)} and~\textup{(d)}, follow Steps~1--9 of the proof of
\pI{Proposition~6.5} (proved at $z=1$) verbatim using \textup{(F1)--(F5)} above and multiplying
every entropy $h_v$ and pressure $\pressure_S$ by $z$. All steps are algebraic
except the two scalar margins in Step~8: at bottom splits $zh_v-1>0.039$ by
\textup{(F3)}, and when $|A(s)|\ge2$ the rooted surplus
$\cfSur_{A(s)}(p)\ge\gamma p_v$ gives the integrand bound
\[
   \cfSur_{A(s)}(p)-z\lam p_ux\ge\Big(\gamma-\frac{z\lam}{4t_z}\Big)p_v\ge0.033\,p_v,
\]
since $\gamma-z\lam/(4t_z)\ge0.03369>0.033$ uniformly for $|z-1|\le10^{-4}$
by~\eqref{eq:sh-z-ranges}. Finally, Step~9 uses $\alpha-1>1.38$ from
\textup{(F4)}, and the constants $c,C$ depend only on $\calZ$ via the uniform
bounds in~\eqref{eq:sh-z-ranges} and~\textup{(F4)}.
\end{proof}

\subsection{The upper bound over all scales}
\label{sec:cf-upper}

Section~\ref{sec:growing} proves the upper bounds with a power of $\calL$ lost,
and the loss has one source: the annular estimate
$\|W_N\|_{6/5}\ll(1+N)^{\zeta(z)}\calL(1+N)^{C_4}$ of
Proposition~\ref{prop:gr-annular-log} and
Proposition~\ref{prop:gr-weighted-inputs}\ref{gr-wi-annular},
obtained by iterating a bound with a constant factor per scale. The single
estimate that removes it is the following.

\begin{theorem}[Upper bound over all scales]\label{thm:upper-all-scales}
For $z$ in the intensity window $\calZ$ the annular estimate
for the cutoffs of Lemma~\ref{lem:gr-cutoff} holds in the form
\[
 \|W_N\|_{L^{6/5}}\ \ll\ (1+N)^{\zeta(z)}\qquad(N\ge0),
\]
with an implied constant depending only on $\calZ$, on the constants in the
bin density and Fourier bounds, and on the model constants of
Definition~\ref{def:models}, and not on $N$ or on the field size $Q$.
Consequently the upper bounds in Theorem~\ref{thm:weighted-tail},
\eqref{eq:weighted-moment} and the mean and tail estimates of Theorem~\ref{thm:grow-main} hold with
$f_{+,z}(x)=x^{\zeta(z)}$ in place of $x^{\zeta(z)}\calL(x)^{C}$. In particular,
in each of the three models, uniformly in $Q$,
\[
 \PP(\Delta>v)\ll\min\big(1,T^{\zeta}/v\big)\quad(v>0),\qquad
 \E\Delta\ll T^{1+\zeta}.
\]
\end{theorem}

The two displayed consequences (the case $z=1$ in all three models) are also
verified in Lean~4 (Section~\ref{sec:proof-A} and Appendix~\ref{app:status}). Note the norm exponents:
Section~\ref{sec:transfer} (Proposition~\ref{prop:tr-annular},
\eqref{eq:annular}) proves the fixed-multiplicity $L^{5/4}$ annular bound
$\|W_N\|_{L^{5/4}}\ll(1+N)^{\gamma}$ for $\gamma>\zeta$ (extended uniformly to
$z\in\calZ$ by Lemma~\ref{lem:gr-annular-z}), which serves as the a priori
input in the proof below, whereas Theorem~\ref{thm:upper-all-scales} itself
proves the $L^{6/5}$ bound at the sharp exponent $\gamma=\zeta(z)$, sharpening
Proposition~\ref{prop:gr-annular-log} and
Proposition~\ref{prop:gr-weighted-inputs}\ref{gr-wi-annular}.

\paragraph{Why iterating loses, and what replaces it.}
Take a witness: subsets of the points with sums in one short interval, as in
\pI{Lemma~2.5}. At scale $N$ the lemma, with $a$ a little above
$s_k$, says that the witness has at most $k-1$ distinct restrictions to the
bins $j\ge aN$. Each restriction keeps its whole sum over the earlier points,
which is bounded by $W_{aN}$, so $W_N\le(k-1)W_{aN}$ up to tails, and
induction gives $(1+N)^\gamma$ with $(k-1)a^\gamma\le1$. To reach the
exponent $\zeta$ itself the multiplicity $k$ must grow with $N$ and the
threshold must be $a\approx Ak^{-1/\zeta}$ with $A$ a constant larger than
$1$ (the threshold $s_k$ is a constant factor above $\beta_k$, and $\beta_k$
is what decays like $k^{-1/\zeta}$). Then $(k-1)a^\zeta\approx A^\zeta>1$, and
every step of the induction multiplies by this constant. There are
$O(\log\log N)$ steps, because $k$ grows like a power of $N$ and the scales
shrink to a bounded one, so the product is a power of $\log N$, which is the
loss. The loss is not an artifact of the bookkeeping: the witness at the next
scale is a new witness, chosen without regard to the choice at the scale above
it, and at each scale the count $k-1$ is the worst case over all witnesses.

The observation is that one witness has one tree. Process all the bins
$j\ge b$ of a single witness in decreasing order, and let every column that
distinguishes two rows split a class of rows. The rows are the leaves and the
splits have times: the bin at which they occur. The number of rows is the
number of leaves, and by (F4) and Proposition~\ref{prop:balanced-z}(a) (every chronology on $r$
rows costs at least $r^{1/\zeta(z)}-1$) it is bounded by the total price of the
tree. The total price is bounded by testing the \emph{same} witness at \emph{all}
scales, with small projections: at each price level one looks only at a
bounded number of rows (a power of $\log$ of the time) and applies a single
estimate for the entropy deficit. The deficits at different scales are then
added up, instead of being estimated separately and multiplied. Two
points need care, and they are the content of the next paragraphs: the
projections must come from the same witness, so that their common quotients
are those of the global tree; and the entropy that the small projections
miss must be summable.

\paragraph{Setting.}
Fix $z\in\calZ$; $\calZ$ will be shrunk finitely often by absolute
requirements (it is contained in the window of Section~\ref{sec:intensity} and in
$|z-1|\le10^{-4}$). We use the Poisson model of \pI{Lemma~2.5}: for
$N\ge1$ the bins $[e^j,e^{j+1})$, $0\le j<N$, carry independent
Poisson numbers of points with $\sum_{j<t}\E m_j=zt+O(1)$ for all $t\le N$;
given the counts, the points are independent, each in its prescribed bin, and
a point in bin $j$ satisfies \pI{(2.2)}. The three arithmetic
models reduce to this one in Section~\ref{sec:transfer}. For a set of points the
\emph{sum} is the sum of the labels. A \emph{witness on $k$ rows below $S$} is a
list of $k$ sets of points of the bins $j<S$; its \emph{diameter} is the length
of the shortest interval containing its $k$ sums. Each point has a
\emph{column}: the vector in $\{0,1\}^k$ of its memberships, taken modulo the
constants $\Q\mathbf1$ when it is convenient. As in the proof of
\pI{Lemma~2.5}, a witness has the spaces $V_t$ spanned by the columns of
the points in bins $j\ge t$, increasing as $t$ decreases, and the empirical laws
of the columns.

Let $S=s^2$ be a square. The bins $j<S$ are grouped into the \emph{levels}
$\Lambda_i=[(i-1)^2,i^2)$, $1\le i\le s$, of length $\ell_i=2i-1\le2\sqrt S$.
A point of level $\Lambda_i$ is regarded as present from time $i^2$ downward, so
the \emph{times} that occur are squares, and everything below is constant on
each level. The empirical law of the columns of the points in level $\Lambda_i$,
reduced modulo a test space, is the law $\mu_t$ for $t\in((i-1)^2,i^2]$. A
\emph{test} of a witness is a family of nested rational subspaces
$W_t\le V_t$, increasing as $t$ decreases, and its \emph{surplus} at
intensity $z$ is
\begin{equation}\label{eq:cf-surplus-z}
 \surplus_z(W)\ =\ \int_0^S\big[zH(\mu_t\bmod W_t)-\dim(V_t/W_t)\big]\,\dd t .
\end{equation}
The integrand is constant on each level. We write $\log$ for the natural
logarithm and put
\[
 H_b=4\exp(b^{1/10}).
\]

\begin{lemma}[The common good event]\label{lem:cf-good}
There is an absolute $b_*$ such that for every square $b\ge b_*$, every $N\ge b$
and every model of the above kind, there is an event $G_b$ with
$\PP(G_b^c)\ll\exp(-b^{.6})$ on which the following holds simultaneously for every
square $S\in[b,N]$: every witness on $k\le(\log S)^{.999}$ rows below $S$ of
diameter at most $H_b$ and every test $(W_t)$ of it satisfy
\begin{equation}\label{eq:cf-local-good}
 \surplus_z(W)\ \ge\ -S^{.92}.
\end{equation}
The implied constants depend only on $\calZ$ and the constants in the bin
density bound.
\end{lemma}

The point of the lemma is that the number of rows is not fixed but allowed to
grow with the scale, and that there is no union over the size of an ambient
witness: only the \emph{small} projections, with at most $(\log S)^{.999}$
rows, are tested, and the exceptional probability of every square $S\ge b$ is
summed once. Recall that the proof of \pI{Lemma~2.5} is the first-moment
method over records and projected words. We repeat it, with the three changes
that the levels are the gaps between squares, that the number of rows may grow,
and that the diameter is $H_b$.

\begin{proof}
Fix a square $S=s^2\ge b$; we show that the conclusion fails at $S$ with
probability $O(\exp(-S^{.65}))$ and then sum over squares. Condition on the whole
vector of counts $(m_j)_{j<S}$. The conditional laws of the labels are those of
\pI{Lemma~2.5}, and all bounds below use only conditional independence and
\pI{(2.2)}.

\emph{Regular counts.} Let $M_i$ be the number of points in level $\Lambda_i$.
Its mean is $z\ell_i+O(1)$. Call the counts \emph{regular at $S$} if
$\sum_{i\le s}|M_i-z\ell_i|\le S^{.84}$. For a fixed choice of signs
$\varepsilon_i$ the centred sum $\sum_i\varepsilon_i(M_i-\E M_i)$ has
logarithmic moment generating function at most $C t^2S$ for $|t|\le1$,
since the total mean is $O(S)$ and $\E e^{t(M-\E M)}\le e^{(\E M)t^2}$ for a Poisson
variable and $|t|\le 1$. Taking $t=cS^{-.16}$ and a union over the $2^{s}$
sign choices, and noting that the $O(1)$ errors in the means add up to $O(\sqrt S)$,
\[
 \PP\Big(\sum_i|M_i-z\ell_i|>S^{.84}\Big)\ \ll\ \exp\big(-c'S^{.68}+\sqrt S\log2\big).
\]
We work on the regular counts. They give $O(S)$ points below $S$.

\emph{Records.} A witness on $k$ rows has a column alphabet of at most $2^k$
letters modulo constants. Its \emph{record} consists of the successive
spans $V_{\Lambda_i}$ (nondecreasing chains of subspaces spanned by letters, so
that there are at most $k$ changes) and the empirical type, a law on at most
$2^k$ letters with denominators $M_i$, on each level. The number of records is
at most $(CS)^{O(\sqrt S\,2^k)}$, and since $k\le(\log S)^{.999}$ we have
$2^k=S^{o(1)}$, so that the logarithm of the number of records is $S^{1/2+o(1)}$.
Fix a record for which some test has surplus below $-S^{.92}$, and fix one such
test $W$. Replace each test space $W_t$ by the span $W'_t$ of all differences of
letters that are identified modulo $W_{t'}$ for some $t'\ge t$. The new spaces are
nested, contained in the old ones, and identify exactly the same letters
(a difference of two letters is in $W'_t$ if and only if it is in $W_t$
for the letters that occur), so the projected words, the laws $\mu_t\bmod W'_t$ and
their entropies are unchanged, while the codimensions can only increase. Hence
$\surplus_z(W')\le\surplus_z(W)$, and it suffices to bound the probability
that a record has a test of this special form with surplus below $-S^{.92}$.

\emph{Projected words.} The \emph{projected word} of a witness is the sequence of
its columns reduced modulo $W'_{t}$, in the fixed order of the points. On the
regular counts the number of projected words with a given record is at most
\[
 \exp\Big(\sum_iM_iH(\mu_i\bmod W'_i)\Big)\le
 \exp\Big(\int_0^SzH(\mu_t\bmod W'_t)\,\dd t+O(kS^{.84})\Big),
\]
because $H\le k\log2$ and $\sum_i|M_i-z\ell_i|\le S^{.84}$.

\emph{The probability of one word.} Fix a projected word. We bound the
probability that the partial sums of the reduced columns, level by level from
the largest bins down, stay in the balls required by the diameter hypothesis, by
the density recursion of Step~4 of the proof of \pI{Lemma~2.5}. Let $d_i$ be the
dimension of the quotient $V_i/W'_i$ after level $i$ (counted from the top),
$j_i$ the rank of the transition from the previous quotient, and let
$S=\rho_1>\rho_2>\cdots>\rho_{s+1}=0$ be the squares $\rho_i=(s-i+1)^2$, the upper
boundaries of the levels counted from the top.
Because the diameter is at most $H_b$ and the points not yet included
number $O(S)$ and have size at most $e^{\rho_{i+1}+1}$, the partial sum in
$F_i=V_i/W'_i$ lies in a ball of radius at most $CkSH_be^{\rho_{i+1}}$, even
after adding the independent jitter in $[0,1]$ used there to have densities. A
perturbed point in level $i$ has density at most $Ce^{-\rho_{i+1}}$ by
\pI{(2.2)}. The recursion is the same as there, and the
logarithm of the probability of the word is at most
\[
 -\sum_i(\rho_i-\rho_{i+1})d_i+\sum_i(\rho_i-\rho_{i+1})(d_i-j_i)
  +O\big(k\log(kSH_b)\big)+(\text{volume terms}).
\]
Here $\sum_i(d_i-j_i)\le k-1$ and the gaps $\rho_i-\rho_{i+1}$ are at most
$2\sqrt S$, so the second sum is $O(k\sqrt S)$, and the radius prefactors, whose
exponents are the kernel dimensions of the transitions and the terminal
dimension, sum to at most $k-1$ and cost $O(k\log(kSH_b))$. The volume terms
are the bounded-entry estimates of Section~\ref{sec:growing}: in row-difference
coordinates the spans and test spaces have bases with entries of size at most
$2$; orthogonal projections have a common denominator $\exp(O(k\log k))$ by the
Gram determinant, and a nonzero maximal minor of a transition or of the new
columns modulo the image is at least $\exp(-O(k^2\log k))$. Over the $s$
levels they cost at most $O(k^5\sqrt S\log S)$. Summing, and
telescoping $\sum_i(\rho_i-\rho_{i+1})d_i=\int_0^S\dim(V_t/W'_t)\,\dd t$, the
logarithm of the probability of one projected word is at most
\[
 -\int_0^S\dim(V_t/W'_t)\,\dd t+O\big(k(\sqrt S+\log H_b)+k^5\sqrt S\log S\big).
\]

\emph{Summation.} Multiply the number of words by this probability and sum
over the records of failing tests. The exponent is
$\surplus_z(W')+S^{1/2+o(1)}+O(kS^{.84})+O(k\log H_b)+O(k^5\sqrt S\log S)$. Since
$k\le(\log S)^{.999}$ and $\log H_b\le4b^{1/10}\le4S^{1/10}$, every error term is
$S^{.84+o(1)}=o(S^{.92})$. Hence, for $S$ large, the sum is at most
$\exp(-S^{.92}/2)$. Summing over the at most $(\log S)^{.999}$ values of $k$, adding the
failure probability of regular counts, and then summing over all squares
$S\ge b$ (a convergent series whose value is $O(\exp(-b^{.65}))$) gives the lemma;
the event $G_b$ is the intersection of the regular-count events and the events of
the lemma, over all squares $S\in[b,N]$. No dependence on $N$ enters:
there is no union over the size of a witness, since the bounded witnesses
are tested one projected word at a time, and the number of squares is only
used through a convergent series. The condition on $H_b$ is used only in
$\log H_b\le4S^{1/10}$.
\end{proof}

\paragraph{The rows of an interval, their tree and their prices.}
Work on $G_b$, with $b\ge b_*$ a square, and let $N'\ge N$ be the next square
(if $N$ is not a square, add independent bins up to $N'$ whose points have
zero columns; this enlargement is used only to apply Lemma~\ref{lem:cf-good}, and
it never replaces the sums $W_N$ below). Fix an interval $I$ of length
$H_b$. Among the subsets of the points of the bins $j<N$ whose sum lies in $I$,
choose one for each distinct restriction to the bins $j\ge b$ that occurs; call
the chosen subsets the \emph{rows} $\rho_1,\ldots,\rho_r$. They are a witness of
diameter at most $H_b$. We shall prove
\begin{equation}\label{eq:cf-rows}
 r\ \le\ C\,(N/b)^{\zeta(z)}
\end{equation}
uniformly in $I$. Process the points of the bins $j\ge b$ from the top level
down, and inside a level in the fixed list order. Start with one class
containing all rows. A point, through its column, \emph{splits} a class if the
column is not constant on it; the class is then divided into the rows with
bit $0$ and the rows with bit $1$. Every split is a vertex of a binary tree whose
leaves are the rows (distinct restrictions are separated by their columns in
$j\ge b$), whose splits are the internal vertices, and whose \emph{time}
$T_v$ is the upper boundary, a square, of the level of the splitting point. Times
decrease along paths away from the root, and all of them exceed $b$. Splits
made at the same time are ordered by their order of creation, which respects
ancestry, so we have a chronology $\tau$ of the splits. For a split $v$ with
children $v0,v1$, let $D_v$ be the form $\xi\mapsto\xi_{\rho(v1)}-\xi_{\rho(v0)}$,
where $\rho(\cdot)$ is the leftmost row of a class; it vanishes on constants.
If $c_v$ is the column of the splitting point, then $c_v$ lies in $V_t$ for
$t\le T_v$, it is constant on each child class, and $D_v(c_v)=\pm1$. Hence $D_v$
vanishes on $V_t$ for $t>T_v$ and, for $t\le T_v$, it is linearly independent on
$V_t$ of the differences at the strict descendants of $v$, which all vanish at
$c_v$. These are the two properties of the differences used in
\pI{Section~3.3}; nothing is assumed about differences in disjoint
subtrees.

Let $p$ be the successive prices of $\tau$ at intensity $z$
(Proposition~\ref{prop:balanced-z}(a)), assigned once and for all, also at equal times.
By Proposition~\ref{prop:balanced-z}(a) child prices are between $2.66$ and $4.6$ times the
parent price, a second child at least $3.74$, and the number of splits of
price at most $Rp$ in a subtree with root price $p$ is at most $129R^{.615}$ (hence $\le 130R^{.615}$).
Therefore $p$ is in the cone and, since every chronology on $r$ rows costs at least
$r^{1/\zeta(z)}-1$ ((F4) and Proposition~\ref{prop:balanced-z}(a)),
\begin{equation}\label{eq:cf-total-price}
 \sum_vp_v\ \ge\ r^{1/\zeta(z)}-1 .
\end{equation}
The task is to bound $\sum_vp_v$ above by a constant times $N/b$. For a real
$a\in[b,N']$ let $\mathcal P_a=\{v:\,T_v\ge a\}$, a prefix of $\tau$, and
\[
 E_a=\sum_{v\in\mathcal P_a}p_v ,\qquad\text{so that }E_b=\sum_vp_v.
\]
On $\mathcal P_a$ lower every price of a split that has no child in $\mathcal P_a$,
except at the root, to $q_v=\cone\,p_{\mathrm{par}(v)}$; put $q_v=p_v$ elsewhere. Then
$0.3\,p_v\le q_v\le p_v$ (since $\cone/4.6>0.3$), the prices $q$ are in the cone
and nondecreasing along paths. Why lower the bottom prices at all: they are the
only slack in the argument. At the successive prices every prefix has surplus
exactly $1$, so nothing would be gained at the full stage; after the lowering
the surplus of the full prefix drops by a fixed fraction of its total price,
and this is what bounds the total price (the paragraph on absorption below).

\paragraph{Small projections, and why they see the global tree.}
Let $v$ be a split. The rows below $v$ form one class until the level of $v$,
so they agree on all bins $j\ge T_v$, and the columns of the points in those
bins are constant on them. Choose a
set $\Theta\ni v$ of splits below $v$ closed under ancestors within the subtree.
Its \emph{frontier blocks} are the classes below $\Theta$ which are not split
within $\Theta$, and its \emph{representatives} are the leftmost rows of the
frontier blocks. Let $\pi$ be the restriction of vectors to the
representatives, modulo constants. The projected rows (the representatives)
are a witness below $T_v$: they agree above $T_v$, so removing the common
contribution of the bins $j\ge T_v$ leaves the sums of the lower bins at
mutual distances at most $H_b$ (no cancellation is needed); and their columns are the images under $\pi$ of the columns of the points
in bins $j<T_v$. Its tree is $\Theta$, with the same times, the same differences
and the same order: a column splits a projected class only if it is not constant
on the original class, and an original class that is split by a vertex outside
$\Theta$ lies in a single frontier block, hence contains one representative.

\begin{lemma}[Compatibility of projections]\label{lem:cf-compat}
Let $V_t$ be the span of the columns of the points in bins $j\ge t$ for the whole
witness, $V'_t=\pi(V_t)$ for the projection, and let $A,B$ be two collections of
differences $D_x$, $x\in\Theta$. Let $W^A_t=V_t\cap\bigcap_{D\in A}\ker D$ and
$W'^A_t\le V'_t$ the same for the projected forms. Then for every $t\le T_v$
\[
 W^A_t=\pi^{-1}(W'^A_t),\quad W^B_t=\pi^{-1}(W'^B_t),\quad
 W^A_t+W^B_t=\pi^{-1}(W'^A_t+W'^B_t),
\]
all inverse images taken inside $V_t$. Consequently $\pi$ induces an isomorphism of the
common quotients $V_t/(W^A_t+W^B_t)\cong V'_t/(W'^A_t+W'^B_t)$ that carries the
empirical law of the columns of any level onto the empirical law of the projected
columns, and the surpluses, entropies and mutual informations built from the
two collections are the same in the projection and in the whole witness.
\end{lemma}

\begin{proof}
Each $D_x$, $x\in\Theta$, involves only the coordinates of the representatives,
so $D_x=D'_x\circ\pi$ for a form $D'_x$ on $V'_t$; this gives the first two
equalities. For the third, the inclusion $\subseteq$ is clear. Conversely let
$\xi\in V_t$ with $\pi\xi=a'+b'$, $a'\in W'^A_t$, $b'\in W'^B_t$. As $\pi\colon V_t\to
V'_t$ is onto, choose $\xi_a,\xi_b\in V_t$ with $\pi\xi_a=a'$, $\pi\xi_b=b'$. Then
$\xi_a\in\pi^{-1}(W'^A_t)$, $\xi_b\in\pi^{-1}(W'^B_t)$, and
$\xi-\xi_a-\xi_b\in\ker\pi$, which lies in both inverse images; so
$\xi\in W^A_t+W^B_t$. A surjection $\pi$ induces an isomorphism
$V_t/\pi^{-1}(Y)\cong V'_t/Y$ for a subspace $Y\le V'_t$, and it maps each column to its
projection, which gives the statement on laws.
\end{proof}

The lemma is the reason the argument can use \emph{different} small projections
at different price cuts and still add up the results: the quantity which
enters the union formula, the common quotient of two collections of differences
and its law, is the same in every projection that contains the two collections,
whichever other rows that projection contains. Without it, the mutual
informations $I(A;B\mid C)$ computed in two different truncations of the same
tree would be unrelated numbers, and no summation over truncations would be
possible.

\paragraph{Truncations at a price cut.}
Put $\eta_1=0.575$ and $\eta_2=1.62$. For a price cut $u>0$ let $\mathcal V_u$ be the
set of \emph{highest} splits $v\in\mathcal P_a$ with
\[
 u\le p_v\,(\log T_v)^{\eta_1},
\]
that is, those with no strict ancestor in $\mathcal P_a$ satisfying it. They are
pairwise incomparable, so their subtrees are disjoint. For $v\in\mathcal V_u$ let
the \emph{truncation} be
\[
 \Theta_u(v)=\{w\in\mathcal P_a\ \text{below or equal to }v:\ p_w\le p_v(\log T_v)^{\eta_2}\},
\]
which is closed under ancestors within the subtree because prices increase along
paths. By Proposition~\ref{prop:balanced-z}(a) its number of splits is at most
$129(\log T_v)^{.615\eta_2}=129(\log T_v)^{.9963}$, so its number of
representatives is at most $130(\log T_v)^{.9963}\le(\log T_v)^{.999}$ once
$b_*$ is large enough (this is the only place where the exponent $.999$ of
Lemma~\ref{lem:cf-good} is used, and it is why $b_*$ is very large). The
numerical constraints on $(\eta_1,\eta_2)$ are collected here:
\begin{equation}\label{eq:cf-exponents}
 .615\,\eta_2=.9963<.999,\quad
 \eta_2-\eta_1=1.045,\quad
 \eta_1\Big(1+\frac2{\log_24.6}\Big)=1.0973>1.09 .
\end{equation}
Only the inequalities $.9963<.999$, $1.045>1.01$ and $1.0973>1.01$ matter; the last
two are the powers of $\log T$ that will be saved in the paragraph on missing costs below.

\begin{lemma}[Surplus of a truncation]\label{lem:cf-trunc}
On $G_b$ let $v\in\mathcal V_u$, $\Theta=\Theta_u(v)$ and let $U$ be the collection of
differences $D_x$, $x\in\Theta$, with $q_x\ge u$. For $x\in\Theta$ let $A_x,B_x$ be the
collections of the differences of the splits of $\Theta$ in the two child subtrees
of $x$, let $A_{x,u},B_{x,u}$ be their retained parts (those with $q\ge u$), and let
$C_{x,u}$ be the common quotient of $A_{x,u},B_{x,u}$. Then, with all
quantities those of the columns of the points of the bins $j<T_v$,
\begin{multline}\label{eq:cf-trunc}
 \sum_{x\in\Theta,\ q_x\ge u}\int_0^{T_x}\big[zH(D_x\mid A_x,B_x)-1\big]\dd t
 \ -\ z\sum_{x\in\Theta}\int_0^{T_x}I\big(A_{x,u};B_{x,u}\mid C_{x,u}\big)\dd t\\
 \ \ge\ -\,(\log T_v)\,T_v^{.92}.
\end{multline}
\end{lemma}

\begin{proof}
The projection to the representatives is a witness below $T_v$ of diameter at
most $H_b$ with at most $(\log T_v)^{.999}$ rows, and $T_v\in[b,N']$ is a square,
so \eqref{eq:cf-local-good} applies to it with $S=T_v$. Its tests include
$W^U_t$, and for every $x\in\Theta$ the test $t\mapsto W^{A_{x,u}}_t+W^{B_{x,u}}_t$
(the sum of two nested families is nested). Because $q$ is nondecreasing along
paths, if $q_x\ge u$ then the whole subtree of $x$ is retained, so $A_{x,u}=A_x$ and
$B_{x,u}=B_x$. Expand the surplus of the retained collection from the root of $\Theta$ down. For the union of the
retained collections of the two children of $x$ the union formula
(\pI{Lemma~3.4}, which holds at every intensity, the entropies being multiplied
by $z$) reads
\[
 \surplus_z(A_{x,u}\cup B_{x,u})=\surplus_z(A_{x,u})+\surplus_z(B_{x,u})
  -\surplus_z\big(W^{A_{x,u}}+W^{B_{x,u}}\big)-z\int_0^{T_v}I(A_{x,u};B_{x,u}\mid C_{x,u})\dd t,
\]
and if $q_x\ge u$ adding $D_x$ raises the codimension by exactly one for $t\le T_x$,
by the independence of $D_x$ of the differences below it, and raises the entropy by
$H(D_x\mid A_x,B_x)$. Therefore
\[
 \surplus_z(U)=\sum_{q_x\ge u}\int_0^{T_x}\big[zH(D_x\mid A_x,B_x)-1\big]\dd t
 -z\sum_{x}\int I\,\dd t-\sum_x\surplus_z\big(W^{A_{x,u}}+W^{B_{x,u}}\big).
\]
(The mutual information vanishes for $t>T_x$, where one of the two collections is
zero.) Each of the $|\Theta|+1\le 2(\log T_v)^{.9963}$ surpluses $\surplus_z(U)$ and
$\surplus_z(W^{A_{x,u}}+W^{B_{x,u}})$ is at least $-T_v^{.92}$ by
\eqref{eq:cf-local-good}; this gives \eqref{eq:cf-trunc}. By
Lemma~\ref{lem:cf-compat} all the entropies and informations are those of the whole
witness restricted to collections inside $\Theta$.
\end{proof}

Integrate \eqref{eq:cf-trunc} over $u\in(0,\infty)$ and sum over $v\in\mathcal V_u$. A
split $v$ is a root only for $u\le p_v(\log T_v)^{\eta_1}$, a set of length at most that
number. The sum of the right sides is therefore at least
\begin{equation}\label{eq:cf-error1}
 -\sum_{v\in\mathcal P_a}p_v(\log T_v)^{\eta_1+1}T_v^{.92}
 \ \ge\ -\sum_{v\in\mathcal P_a}\frac{p_vT_v}{(\log T_v)^{1.01}} ,
\end{equation}
the second form for $b_*$ large, since $(\log T)^{\eta_1+1+1.01}T^{.92}\le T$.
Observe that no union over the number of roots or cuts has been taken: the good
event was proved once for all small witnesses.

\paragraph{Missing costs: from the truncations to the global pressure.}
\eqref{eq:cf-error1} bounds from below the entropy deficits of the small
truncations, summed over price cuts. What the pressure inequality needs is the
same quantity for the whole active tree. The two differ by what the truncations
miss: at a price cut $u$ the truncation of a root $v$ forgets the active splits
of price larger than $p_v(\log T_v)^{\eta_2}$, so the conditional entropy at a
split $x$ below $v$ and the mutual information between its two sides are computed
with part of the data missing. This is the step at which the argument can fail,
for two reasons. The cost of a missing cut at $x$ is of the order of the
price of the most expensive split below $x$, not of $p_x$, so it must be paid for by
\emph{other} splits, and the payment must be summable over the splits, over the
times $t$, and over the scales; a bound for one split, or in terms of $p_x$
alone, is not enough. And the usual way to avoid the mutual information, to
compare with the pressure by ignoring it, loses a fixed amount at every split with
two large subtrees. We prove that the total is a fixed negative power of
$\log$ times the total price, in four steps: the cuts at which $x$ is missed
(a)--(b), the splits at which the information is given up (c), the comparison
with the pressure at those splits (d), and the summation (e).

Fix $a\in[b,N']$ and a time $t\in(0,N']$. The \emph{active} splits are
$\mathcal A_t=\{v\in\mathcal P_a:T_v\ge t\}$, a prefix of $\tau$. Put
\begin{align*}
 L&=\log\max(a,t),\\
 M_x&=\max\{p_y:\ y\in\mathcal A_t\text{ below or equal to }x\},\\
 n_x&=\#\{y\in\mathcal A_t\text{ below or equal to }x\}.
\end{align*}
Every active $x$ has $T_x\ge\max(a,t)$, so $\log T_x\ge L$.
For $x\in\mathcal A_t$ let $A^{\rm a}_x,B^{\rm a}_x$ be the collections of \emph{all}
active differences in its two child subtrees, $A^{\rm a}_{x,u},B^{\rm a}_{x,u}$ the
parts with $q\ge u$, $C^{\rm a}_{x,u}$ their common quotient, and
\[
 J_x=\int_0^\infty I\big(A^{\rm a}_{x,u};B^{\rm a}_{x,u}\mid C^{\rm a}_{x,u}\big)\dd u ,
\]
all at time $t$. (By Lemma~\ref{lem:cf-compat} they can be computed in any projection
containing the collections.)

\emph{(a) When is $x$ missed?} Let $x\in\mathcal A_t$ and $0<u\le p_xL^{\eta_1}$. Then
$u\le p_x(\log T_x)^{\eta_1}$, so the criterion for a root holds at $x$, and the
highest split $v\in\mathcal P_a$ at or above $x$ satisfying it belongs to $\mathcal V_u$.
Suppose the truncation $\Theta_u(v)$ omits an active split $y$ at or below $x$.
Then $p_y>p_v(\log T_v)^{\eta_2}$ and
\[
 u\le p_v(\log T_v)^{\eta_1}<p_y(\log T_v)^{-(\eta_2-\eta_1)}
   \le M_xL^{-(\eta_2-\eta_1)},
\]
using $\log T_v\ge\log T_x\ge L$. This argument does not need the product
$p_v(\log T_v)^{\eta_1}$ to be monotone along paths. We conclude:
\begin{equation}\label{eq:cf-miss}
 \begin{gathered}
 \text{if }\ M_xL^{-1.045}<u\le p_xL^{\eta_1},\ \text{ then }x\text{ is covered by a root }v\\
 \text{and }\Theta_u(v)\text{ contains every active split at or below }x .
 \end{gathered}
\end{equation}
Then the collections of $x$ inside the truncation are the full active ones, and
the integrand of \eqref{eq:cf-trunc} at $x$ equals its global counterpart
\[
 g_x(u)=\1_{q_x\ge u}\big[zH(D_x\mid A^{\rm a}_x,B^{\rm a}_x)-1\big]
        -zI\big(A^{\rm a}_{x,u};B^{\rm a}_{x,u}\mid C^{\rm a}_{x,u}\big).
\]

\emph{(b) The entropic term.} For $u\le q_x\le p_x\le p_xL^{\eta_1}$ the local
integrand differs from $g_x(u)$ only when $u\le M_xL^{-1.045}$, where the entropic integrand
$zH-1$ lies in $[-1,0.1]$ (since $z\log3<1.1$), so the difference
is at most $1.1$. Hence the local entropic contribution is at most the global one
plus $1.1\min(p_x,M_xL^{-1.045})$.

\emph{(c) Exceptional splits and the information term.} Call an active split
$x$ \emph{exceptional} if $n_x>2\log_2L$ or if \emph{both} child subtrees of $x$
contain an active split of price larger than $p_xL^{\eta_1}$. Let $\mathcal B_t$
be the set of exceptional splits together with all their ancestors; it is closed
under ancestors, so every split outside $\mathcal B_t$ has all its descendants outside
it. The local information term is at most $0$, so at $x\in\mathcal B_t$ we simply
omit it: this is an \emph{upper} estimate, the omitted term having the favourable
sign. Let $x\notin\mathcal B_t$. For $u>p_xL^{\eta_1}$ one of $A^{\rm a}_{x,u},
B^{\rm a}_{x,u}$ is empty, since $x$ is not exceptional, so the information is $0$,
globally and locally (the local retained collections are subsets). For
$M_xL^{-1.045}<u\le p_xL^{\eta_1}$ the local and global information coincide by
\eqref{eq:cf-miss}. For $u\le M_xL^{-1.045}$ we bound the global information
by $H(A^{\rm a}_{x,u})\le n_x\log3$, which is at most $2\log_2L\cdot\log3$ because $x$ is
not exceptional. Thus, for $x\notin\mathcal B_t$ the local information term is at most
the global one plus $zn_x\log3\,M_xL^{-1.045}$ after integration in $u$.
Collecting (a)--(c), at fixed $t$ the sum over $u$ of the local terms is at most
\begin{equation}\label{eq:cf-local-to-global}
 \sum_{x\in\mathcal A_t}\Big\{q_x\big[zH(D_x\mid A^{\rm a}_x,B^{\rm a}_x)-1\big]-zJ_x\1_{x\notin\mathcal B_t}\Big\}
 \ +\ \mathrm{Miss}(t),
\end{equation}
with
\[
 \mathrm{Miss}(t)\ \le\ \sum_{x\in\mathcal A_t}1.1\min(p_x,M_xL^{-1.045})
 +\sum_{x\in\mathcal A_t\setminus\mathcal B_t}zn_x\log3\,M_xL^{-1.045}.
\]

\emph{(d) The comparison with the pressure, with joins.} Let $P_t(q)$ be the pressure
of the active tree at prices $q$, and $F_t(q)=zP_t(q)-\sum_{x\in\mathcal A_t}q_x$ its
surplus. We use the objects of \pI{Section~3.6}: for a split $x$ with all its
active descendants, the reward $a_x=\lam q_{\mathrm{par}(x)}$ ($a_x=0$ at the root), the
probability $x_x$ that all active differences in its subtree vanish, the
optimal value $P_x$ of the ordered weighted entropy of the subtree plus the expected
reward, with maximizing law $\nu_x$ and zero probability $X_x$, and
$\calL_x$, the part of the left side of \pI{(3.9)} that comes from the subtree at $x$.
Both \pI{(3.11)} and \pI{(3.12)} were proved at a fixed time for an
arbitrary law of $X_t$, and do not use the flag inequality \pI{(2.1)}; here
the law is the empirical law of the columns of the level containing $t$. The facts needed are \pI{(3.11)}: $P_x\ge P_A+P_B-q_x\psi X_AX_B$ and
$X_x\le\frac12X_AX_B$, with $0\le\psi\le2\lam-\log3<0.29$; and the credit
inequality \pI{(3.12)}, which gives $\calL_x+a_xx_x\le P_x$ for every split
(for a full subtree by the first property of $\nu_x$, for a nonfull one
by \pI{(3.12)}). Let $\widetilde\calL_x$ be defined as $\calL_x$ but with the information term of
\pI{(3.7)} omitted at the splits of $\mathcal B_t$.

\begin{lemma}[Joins]\label{lem:cf-joins}
For a set $\mathcal B$ of splits closed under ancestors and every split $x$,
\[
 \widetilde\calL_x+a_xx_x\ \le\ P_x+\sum_{w\in\mathcal B\text{ at or below }x}q_w\,2^{-n_w}.
\]
\end{lemma}

\begin{proof}
Induction from the leaves. If $x\notin\mathcal B$ then no descendant is in $\mathcal B$,
$\widetilde\calL_x=\calL_x$, and the inequality is the credit inequality. Let
$x\in\mathcal B$ with children subtrees $A,B$ (a leaf has $P=a$, $\calL=0$, $x=X=1$).
By definition $\widetilde\calL_x=q_xH(D_x\mid A,B)+\widetilde\calL_A+\widetilde\calL_B$. Condition on
the child vectors. A child subtree is \emph{free} if all its differences vanish.
If both are fixed, $D_x$ is determined and the subtree of $x$ is not zero; if
exactly one is free, $H(D_x\mid\cdot)\le\lam$ and again the subtree is not zero;
if both are free, the entropy plus the reward $a_x\1_{D_x=0}/q_x$ is at most
$\log(2+e^{a_x/q_x})\le2\lam$ (a Gibbs variational bound, using
$a_x/q_x\le\lam/\cone<\lam$). Averaging, and using $a_A=a_B=\lam q_x$,
\[
 q_xH(D_x\mid A,B)+a_xx_x\ \le\ \lam q_x(x_A+x_B)=a_Ax_A+a_Bx_B .
\]
By induction at the children, $\widetilde\calL_x+a_xx_x\le P_A+P_B+\epsilon_A+\epsilon_B$, with
$\epsilon$ the sum of the join terms in each. By \pI{(3.11)}, $P_A+P_B\le P_x+0.29q_xX_AX_B$,
and $X_AX_B\le2^{-(n_A+n_B)}$ gives $0.29q_xX_AX_B\le q_x2^{-n_x}$ with
$n_x=n_A+n_B+1$, since each split halves the zero probability of a maximizing law.
Nothing is assumed on the joint law of the two actual child vectors: the
independence is only that of the two \emph{reference} laws.
\end{proof}

With $\mathcal B=\mathcal B_t$ and the identity $\sum_x[zq_xH(D_x\mid A_x,B_x)-zJ_x\1_{x\notin\mathcal B}]=z\widetilde\calL_{\rm root}$
(the root has $a=0$),
\begin{equation}\label{eq:cf-pointwise-local}
 \sum_{x\in\mathcal A_t}\Big\{q_x[zH(D_x\mid A_x^{\rm a},B_x^{\rm a})-1]-zJ_x\1_{x\notin\mathcal B_t}\Big\}
 \ \le\ F_t(q)+z\sum_{w\in\mathcal B_t}q_w2^{-n_w}.
\end{equation}

\emph{(e) Summation.} Put $\Sigma_t=\sum_{x\in\mathcal A_t}p_x$. Choose for each active $x$
an active $y(x)$ at or below $x$ with $p_{y(x)}=M_x$. For fixed $y$, the splits $x$ with
$y(x)=y$ are ancestors of $y$, and $p_x\le p_y2.66^{-d(x,y)}$ with $d$ the number of
edges between them. Those with $d\le D:=1.045\log L/\log2.66$ number at most $D+1$ and each
contributes at most $p_yL^{-1.045}$ to $\min(p_x,M_xL^{-1.045})$; the others contribute
at most $p_y2.66^{-d}$, a geometric series with sum at most $1.61\,p_yL^{-1.045}$,
since $2.66^{-D}=L^{-1.045}$. Hence
\[
 \sum_{x}\min(p_x,M_xL^{-1.045})\le C(1+\log L)L^{-1.045}\Sigma_t .
\]
For $x\notin\mathcal B_t$ we have $n_x\le2\log_2L$, and $n_x\ge d(x,y(x))+1$, so at most
$2\log_2L$ splits $x\notin\mathcal B_t$ are charged to a given $y$, and
$\sum_{x\notin\mathcal B_t}n_xM_x\le(2\log_2L)^2\Sigma_t$. For the joins, split
$\mathcal B_t$ in two. If $n_w>2\log_2L$ then $q_w2^{-n_w}\le p_wL^{-2}$, since $2^{-2\log_2L}=L^{-2}$.
Otherwise $w\in\mathcal B_t$ is an ancestor, or equal, of an exceptional split $w'$ with
$n_{w'}\le n_w\le2\log_2L$, which is therefore exceptional of the second kind: there are
active splits $y_1,y_2$ in the two child subtrees of $w'$ with $p_{y_i}>p_{w'}L^{\eta_1}$.
The two paths from $w'$ to $y_1,y_2$ are edge-disjoint, and since prices
increase by at most the factor $4.6$ per edge each has more than
$\eta_1\log L/\log4.6$ edges; thus
$n_w\ge n_{w'}>2\eta_1\log L/\log4.6$, and $p_w\le p_{w'}\le M_wL^{-\eta_1}$. Hence
\[
 q_w2^{-n_w}\ \le\ M_w\,L^{-\eta_1}\,L^{-2\eta_1/\log_24.6}\ \le\ M_wL^{-1.09}
\]
by \eqref{eq:cf-exponents}; charging $w$ to $y(w)$ as before, at most $2\log_2L$ splits
$w$ of this kind are charged to a given $y$. Altogether, for $L\ge L_0$ with $L_0$ an
absolute constant,
\begin{equation}\label{eq:cf-miss-total}
 \mathrm{Miss}(t)+z\sum_{w\in\mathcal B_t}q_w2^{-n_w}\ \le\ C\,L^{-1.01}\,\Sigma_t .
\end{equation}
Indeed the largest of the terms is $L^{-1.045}(1+\log L)^2$, and $1.045>1.01$.

\emph{(f) Integration in time.} Integrate the last four estimates in $t$. The left sides
of \eqref{eq:cf-trunc}, integrated over $u$ and in $t$, are by
\eqref{eq:cf-error1}, \eqref{eq:cf-local-to-global}, \eqref{eq:cf-pointwise-local} and
\eqref{eq:cf-miss-total}
\[
 -\sum_{v\in\mathcal P_a}\frac{p_vT_v}{(\log T_v)^{1.01}}\ \le\
 \int_0^{N'}\Big(F_t(q)+CL(t)^{-1.01}\Sigma_t\Big)\dd t ,
\]
with $L(t)=\log\max(a,t)$. Now $\int_0^{N'}L(t)^{-1.01}\Sigma_t\dd t=\sum_{x\in\mathcal P_a}
p_x\int_0^{T_x}L(t)^{-1.01}\dd t$, and on $[0,\sqrt{T_x}]$ the integrand is at most
$(\log b)^{-1.01}$, while on $[\sqrt{T_x},T_x]$ it is at most $(\tfrac12\log T_x)^{-1.01}$; so the
integral is at most $C\,T_x(\log T_x)^{-1.01}$. We have proved:
\begin{lemma}[Local estimate]\label{lem:cf-local}
On $G_b$, for every interval $I$ of length $H_b$ and every $a\in[b,N']$,
\begin{equation}\label{eq:cf-local-error}
 \sum_{v\in\mathcal P_a}q_vT_v\ \le\ z\int_0^{N'}P_t(q)\,\dd t
 \ +\ C\sum_{v\in\mathcal P_a}\frac{p_vT_v}{(\log T_v)^{1.01}} ,
\end{equation}
where $P_t(q)$ is the pressure at prices $q$ of the active prefix $\{v\in\mathcal P_a:T_v\ge t\}$. The
constant depends only on $\calZ$.
\end{lemma}

\paragraph{Absorption: the number of rows.}
The prefix surplus is the quantity that the successive prices keep equal to
one. After lowering the bottom prices it is at most one at every prefix,
and smaller by a fixed fraction of the total price at the full prefix; the
local estimate \eqref{eq:cf-local-error} then bounds that total price by the
length of the range.

\begin{lemma}[Absorption]\label{lem:cf-absorb}
On $G_b$, for every interval $I$ of length $H_b$ and with $E_a$ as above, there is $b_{**}\ge b_*$ such that for
$b\ge b_{**}$
\[
 \Xi:=\sup_{b\le a\le N'}aE_a\ \le\ C\,N ,
\]
and consequently the number of rows satisfies \eqref{eq:cf-rows}.
\end{lemma}

\begin{proof}
\emph{The surplus after lowering.} Let $S\subseteq\mathcal P_a$ be a prefix of $\tau$. Since
$\cfSur_S(p)=1$ and $\cfSur_S$ is convex and nonnegatively homogeneous in the prices,
for a convex function $F(p)\ge F(q)+g\cdot(p-q)$ with $g$ a supporting row at $q$. Here
$p-q$ is supported on the lowered splits, which are bottom splits of $\mathcal P_a$, hence of
$S$ if they belong to $S$, and the coordinates of $g$ there are $zh_w-1\ge0.039$
by (F3) at the prices $q$, which are in the cone. Therefore
\[
 \cfSur_S(q)\ \le\ 1-0.039\sum_{w\in S\ \mathrm{lowered}}(p_w-q_w)\ \le1 ,
\]
and $\cfSur_S(q)=0$ for $S=\emptyset$. If $|\mathcal P_a|\ge2$ the root is not lowered
and the lowered splits are exactly the bottom splits of $\mathcal P_a$. For each of
them $p_w-q_w\ge p_w(1-1.4/2.66)$, since $p_w\ge2.66\,p_{\mathrm{par}(w)}$, and by
\pI{(6.6)} their total price is at least $(1-1/2.66)E_a$. So at the full prefix
\begin{equation}\label{eq:cf-full-stage}
 \cfSur_{\mathcal P_a}(q)\ \le\ 1-c_0E_a,\qquad c_0=0.039(1-1.4/2.66)(1-1/2.66)>0.011 .
\end{equation}
\emph{Using \eqref{eq:cf-local-error}.} For $t\in[0,N']$ let $F_t(q)=zP_t(q)-\sum_{v\in\mathcal P_a,\,T_v\ge t}q_v$; it is
the surplus of the active prefix. \eqref{eq:cf-local-error} says
$\int_0^{N'}F_t(q)\,\dd t\ge-C\sum_{v\in\mathcal P_a}p_vT_v(\log T_v)^{-1.01}$.
For $t<a$ the active prefix is all of $\mathcal P_a$, an interval of length $a$ on which
$F_t(q)\le1-c_0E_a$, and for $t\ge a$ it is a prefix, so $F_t(q)\le1$. Hence
\begin{equation}\label{eq:cf-absorb-a}
 c_0\,aE_a\ \le\ N'+C\sum_{v\in\mathcal P_a}\frac{p_vT_v}{(\log T_v)^{1.01}} ,
\end{equation}
trivially also if $|\mathcal P_a|\le1$, since then $E_a\le1/\gamma$.

\emph{The supremum over all prefixes.} The function $a\mapsto aE_a$ is increasing between
consecutive times and drops at each time, so its supremum $\Xi$ over $[b,N']$ is finite and
attained at a square $a$ (a time $T_v$), unless there are no splits. It is essential
that $\Xi$ is a supremum over \emph{all} prefixes $a\ge b$, and not the value at the
single prefix $a=b$: the error term at $a$ involves the splits at all later times. Group them in dyadic bands
$2^ja\le T_v<2^{j+1}a$, $j\ge0$. In band $j$,
\[
 \sum\frac{p_vT_v}{(\log T_v)^{1.01}}\le\frac{2^{j+1}a}{(\log(2^ja))^{1.01}}E_{2^ja}
 \le\frac{2\,\Xi}{(\log a+j\log2)^{1.01}},
\]
because $E_{2^ja}\le\Xi/(2^ja)$ (note $2^ja\ge b$). Summing over $j\ge0$ and using
$a\ge b$,
\[
 \sum_{j\ge0}\frac{2\Xi}{(\log b+j\log2)^{1.01}}\ \le\ C_1\,\Xi\,(\log b)^{-.01}.
\]
Insert this in \eqref{eq:cf-absorb-a} and take the supremum over $a$:
$c_0\Xi\le N'+CC_1\Xi(\log b)^{-.01}$. For $b\ge b_{**}$, where $CC_1(\log b_{**})^{-.01}\le c_0/2$,
we get $\Xi\le2N'/c_0\le CN$. Finally every split has $T_v>b$, so
$\mathcal P_b$ is the whole tree, and by \eqref{eq:cf-total-price}
$r^{1/\zeta(z)}-1\le E_b\le\Xi/b\le CN/b$, which is \eqref{eq:cf-rows}.
\end{proof}

Two points of the proof deserve to be named: the
supremum $\Xi$ is over all prefixes, so that the dyadic bands are summed against a quantity
that does not depend on the band; and the missing costs summed in
\eqref{eq:cf-miss-total} are summed over splits and times, with no marginal
bound at a single split used. A bound at a single prefix, say $E_b$ alone, would
leave the error term free to be as large as $\sum_vp_vT_v/(\log T_v)^{1.01}$ with
nothing to compare it with.

\paragraph{From rows to the annular sum.}
Recall from Section~\ref{sec:transfer} and \eqref{eq:gr-W} that, for the points listed by increasing bin
index, $F_l(x)=\sum_{R\subseteq\{1,\ldots,l\}}\Phi(x-y_R)$ with $y_R$ the sum of the
labels of $R$, where $\Phi$ is one of the cutoffs $\Phi_t$ of \eqref{eq:gr-cutoff-def}, a Schwartz function with Fourier support in
$1/2\le|\xi|\le2$ and, by Lemma~\ref{lem:gr-cutoff}, with $|\Phi(x)|\ll\exp(-c\sqrt{|x|})$
uniformly in $t$, $n_j$ is the number of points in the bins below $j$, and
$W_j=\|F_{n_j}\|_\infty$; the preliminary fixed-multiplicity $L^{5/4}$ bound
\eqref{eq:annular} (Proposition~\ref{prop:tr-annular} at $z=1$, extended uniformly
to $z\in\calZ$ by Lemma~\ref{lem:gr-annular-z}) gives $\|W_j\|_{5/4}\ll(1+j)^{\gamma_0}$ for a fixed $\gamma_0>\zeta$.

\begin{lemma}[Grouping at a good cut]\label{lem:cf-group}
On $G_b$,
\[
 W_N\ \le\ C\Big(\frac Nb\Big)^{\zeta(z)}\Big(W_b+2^{n_b}\exp(-c_1\sqrt{H_b})\Big).
\]
\end{lemma}

\begin{proof}
Fix $x\in\R$. Every subset of the points of the bins $j<N$ is $R\cup R'$ with $R$ a
subset of the points of bins $j\ge b$ (a \emph{restriction}) and $R'$ one of the
points of bins $j<b$; hence $F_{n_N}(x)=\sum_RF_{n_b}(x-y_R)$. Call $R$
\emph{close} if some completion $R\cup R'$ has sum within $H_b/2$ of $x$. A close
restriction is the restriction of a subset with sum in the interval of length $H_b$
centred at $x$, so by \eqref{eq:cf-rows} there are at most $C(N/b)^{\zeta(z)}$ close
restrictions, and each contributes at most $W_b$ in absolute value, since
\emph{all} its completions are kept inside $F_{n_b}$: the cancellation inside
$F_{n_b}$ is not touched. (Taking absolute values inside $F_{n_b}$ for the close
restrictions would destroy it and lose $2^{n_b}$.) For a restriction that is not close let $d_R>H_b/2$ be the distance from $x$ to its
nearest completion. All its $2^{n_b}$ completions are at distance at least $d_R$, so it
contributes at most $2^{n_b}\max|\Phi|\ll2^{n_b}\exp(-c\sqrt{d_R})$. Group these restrictions by the unit
interval containing the sum of the nearest completion. Each unit interval contains
the sums of completed subsets of at most $C(N/b)^{\zeta(z)}$ restrictions, again by
\eqref{eq:cf-rows}, so the total is at most
$C(N/b)^{\zeta(z)}2^{n_b}\sum_{m\ge H_b/2-1}e^{-c\sqrt m}\ll(N/b)^{\zeta(z)}2^{n_b}e^{-c_1\sqrt{H_b}}$.
The bound holds for every $x$ at once, since the good event concerns the sets of
rows and not a grid of values of $x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper-all-scales}, the annular estimate]
If $N<b_0$ use $\|W_N\|_{6/5}\le\|W_N\|_{5/4}\ll1$. Let $b_0\ge b_{**}$ be a fixed square
and let the \emph{cuts} be $b_i=4^ib_0\le N$, $i\ge0$, followed by the original $N$.
Define $\mathrm{cut}$ to be the first $b_i$ for which $G_{b_i}$ holds, and the last cut $N$ if
none does (the last cut is a success by convention). On $\{\mathrm{cut}=b_i\}$ Lemma~\ref{lem:cf-group}
gives $W_N\le C(N/b_i)^{\zeta}Y_{b_i}$, $Y_b=W_b+2^{n_b}e^{-c_1\sqrt{H_b}}$; at the last cut the same bound
is trivial. Now $\|Y_b\|_{5/4}\ll(1+b)^{\gamma_0}$: the Poisson variable $n_b$ has
$\E2^{5n_b/4}=\exp(O(b))$ while $\sqrt{H_b}=2\exp(b^{1/10}/2)$ dominates every power of
$b$. For $i\ge1$, selecting $b_i$ requires that $G_{b_{i-1}}$ failed, and
$\PP(G^c_{b_{i-1}})\ll\exp(-(b_i/4)^{.6})$ by Lemma~\ref{lem:cf-good}; likewise for the last
cut, with $b_{i-1}\ge N/4$. By H\"older, $5/6=4/5+1/30$,
\[
 \big\|\1_{\{\mathrm{cut}=b\}}Y_b\big\|_{6/5}\le\|Y_b\|_{5/4}\,\PP(\mathrm{cut}=b)^{1/30},
\]
with no independence needed between the event and $Y_b$. Therefore
\[
 \|W_N\|_{6/5}\le C(N/b_0)^\zeta\|Y_{b_0}\|_{6/5}+C\sum_{i\ge1}(N/b_i)^\zeta(1+b_i)^{\gamma_0}e^{-c(b_i/4)^{.6}}
 +\|W_N\1_{\{\mathrm{cut}=N\}}\|_{6/5}\ \ll\ (1+N)^{\zeta},
\]
the series being bounded independently of $N$, and the last term at most
$(1+N)^{\gamma_0}e^{-cN^{.6}}\ll1$. The first cut needs no good event (it is the only one used when
$G_{b_0}$ holds), and its constants depend on $b_0$ only, and $b_0$ is an absolute constant.
\end{proof}

\paragraph{Consequences for the tail and the mean.}
The upper bounds of Theorem~\ref{thm:weighted-tail}, of \eqref{eq:weighted-moment}
(Theorem~\ref{thm:gr-weighted}) and of Theorem~\ref{thm:grow-main} are proved in
Section~\ref{sec:growing} for $f_{+,z}(x)=x^{\zeta(z)}\calL(x)^{C}$. By
Remark~\ref{rem:gr-majorant} their proofs use the annular quantity only through two
inputs: the moment bound $\|Y_t\|_{L^{6/5}}\ll f_+(2+N-t)$ for the annular quantity $Y_t$
of the bins from $t$ on (the $L^{6/5}$ bound of
Proposition~\ref{prop:gr-weighted-inputs}\ref{gr-wi-annular}, applied to the Poisson bin
model of the bins $i\ge t$, whose points divided by $e^t$ again satisfy the bin
hypotheses), and the three properties of $f_+$ recorded in Lemma~\ref{lem:gr-f}:
\textup{(i)} $f_+$ is increasing; \textup{(ii)} $f_+(x)\le(x/y)^{\zeta+C}f_+(y)$ for $x\ge y\ge1$;
\textup{(iii)} $|\sigma\log f_+(B)|\le(\zeta+C)c_1$ for $B\ge1$ and $0\le\sigma\le c_1/B$.
Consequently those upper bounds hold, with the same proofs and the same $f_+$ in
the conclusion, for \emph{every} function $f_+$ with these two inputs. The pure power
$f_+(x)=x^{\zeta(z)}$ is such a function, and we check this locally.

\emph{The moment input.} Theorem~\ref{thm:upper-all-scales} applies to the Poisson bin
model of the bins $i\ge t$ (the bin density and Fourier bounds are those of the original
model, and the prefix means are $z\,t'+O(1)$ again), and gives
$\|Y_t\|_{6/5}\ll(2+N-t)^{\zeta(z)}=f_+(2+N-t)$, uniformly in $t$.

\emph{The three properties.} (i) $x^{\zeta}$ is increasing. (ii) $f_+(x)=(x/y)^{\zeta}f_+(y)\le(x/y)^{\zeta+C}f_+(y)$
for $x\ge y\ge1$ and every $C\ge0$. (iii) $|\sigma\log f_+(B)|=\sigma\zeta\log B\le\zeta c_1(\log B)/B\le\zeta c_1/e\le(\zeta+C)c_1$,
because $\log B\le B/e$. (With $A_t=f_+(\max(B,1+N-t))$ these say that $A_t$ is nonincreasing in
$t$, that $A_t/f_+(B)=(\max(B,1+r)/B)^{\zeta}\le(1+r/B)^{\zeta}$ with $r=N-t$, and that
$f_+(B)^\sigma\ll1$ for $0\le\sigma\ll1/B$.)

Hence the upper bounds in Theorem~\ref{thm:weighted-tail}, \eqref{eq:weighted-moment}
and the mean and tail estimates of Theorem~\ref{thm:grow-main} hold with $f_{+,z}(x)=x^{\zeta(z)}$,
and the first assertion of Theorem~\ref{thm:upper-all-scales} implies the second. For $z=1$ the exponent
$\nu(1)=1$ and the all-$v$ upper bound of Theorem~\ref{thm:weighted-tail}, valid for every $v>0$ with
$F=1$ and $T$ in place of $B$, reads $\PP(\Delta>v)\ll\min(1,T^{\zeta}/v)$ in each of
the three models; the mean bound $\E\Delta\ll T^{1+\zeta}$ is the case $p=1$, $z=1$ of \eqref{eq:weighted-moment}
(where $D=0$ and $R=H=T$, so $R\,f_+(H)=T^{1+\zeta}$). (The weak tail alone does
not bound the mean: $\int\min(1,T^\zeta/v)\,\dd v$ diverges logarithmically, and the
divergence is cut off only by the finer tail of Theorem~\ref{thm:tail-transition}, which
enters \eqref{eq:weighted-moment}.)

Uniformity: all implied constants depend only on $\calZ$, on the constants in the bin
density and Fourier bounds, and on the model constants; the models enter
through those bounds only, so the estimate is uniform in the field size $Q$ for
polynomials and in the choice of the cutoff among those of
Section~\ref{sec:growing}. The estimate is used in Section~\ref{sec:proof-A}, where it is the upper half of
Theorem~\ref{thm:A}, and in Section~\ref{sec:layers}, which works at intensity $z$.

\subsection{The lower bound with one tree}\label{sec:cf-lower}

The lower bounds of Sections~\ref{sec:growing} and~\ref{sec:intensity} produce
their equal sums window by window. Each window corrects the sum of one split of a
tree, and a window whose correction fails is lost together with everything built on
it. Demanding that all the corrections succeed together is what costs powers of
$\calL(T)$. The upper bound of the previous subsection removed the logarithms by
treating all scales at once. For the lower bound we shall do the same with a
\emph{single} tree for the whole range of scales, in which a split may fail: a
failed correction at a split $v$ costs only the leaves below $v$, and the
probability of failing at a split is so small, $O((\log X_v)^{-4})$ at a split of
physical size $X_v$, that the expected number of lost leaves is a small fraction
of all of them. What makes this hard is that the corrections at different splits
are made with the \emph{same} random labels. Conditionally on the history of
the earlier corrections, the labels that a later split would like to treat as
fresh are no longer distributed as they were.

\begin{theorem}[Lower bound with one tree]\label{thm:lower-one-tree}
Let $z\in\calZ$. In each of the three models, under $\PP_z$,
\[
 \Delta\ \asymp_{\PP}\ T^{\zeta(z)},
\]
that is, both ratios $\Delta/T^{\zeta(z)}$ and $T^{\zeta(z)}/\Delta$ are tight,
uniformly for $z\in\calZ$ and in the field size $Q$. Together with Theorem~\ref{thm:upper-all-scales}, this allows
$f_{\pm,z}(x)=x^{\zeta(z)}$ in Theorem~\ref{thm:weighted-tail},
\eqref{eq:weighted-moment} and the mean and tail estimates of Theorem~\ref{thm:grow-main}.
For the high-probability interval in that theorem we retain the logarithmic factors.
In particular, for $z=1$,
\[
 \E\Delta\asymp T^{1+\zeta},\qquad
 \PP(\Delta>v)\asymp F\min\Big(1,\frac{B^{\zeta}}{v}\Big),
\]
the second for $v$ in the range of Theorem~\ref{thm:tail-transition}, with $B$ and
$F$ as there.
\end{theorem}

At $z=1$, the first assertion, the order of the mean, and the weak tail $\PP(\Delta>v)\ll\min(1,T^\zeta/v)$ are also verified in Lean~4 by a different route (Section~\ref{sec:proof-A}); the tail asymptotics across the transition and the statements at $z\ne1$ are proved in this section.

The theorem is proved in two steps. The first, carried out in this subsection, is
a statement about a Poisson list of labelled points in which only the bins far
above the origin matter (Proposition~\ref{prop:cf-suffix} below). The second
(Proposition~\ref{prop:cf-suffix} implies the theorem) is the transfer to the three
models, which is a coupling.

\paragraph{The suffix model.}
Let $z\in\calZ$ and let $\cfdl\in[0,1]$ be a lattice spacing; $\cfdl=0$ stands for the
continuous case. Fix an integer $b\ge1$ and an integer $N>b$.

\begin{definition}[The suffix model]\label{def:cf-suffix}
The model has one \emph{bin} $I_j=[e^j,e^{j+1})$ for each integer $j$ with
$b\le j<N$. The numbers $m_j$ of points in the bins are independent Poisson
variables of mean $z$. Given the counts, all labels are independent; a point of
bin $j$ has a label with density $1/y$ on $I_j$ if $\cfdl=0$, and with
probability proportional to $1/y$ on $I_j\cap\cfdl\Z$ if $\cfdl>0$. Distinct points
are distinct objects even when their labels coincide. The \emph{sum} of a set of
points is the sum of its labels.
\end{definition}

Its three constants are explained by the models. The mean $z$ per bin is the
intensity of $\PP_z$ in the logarithmic scale; the density $1/y$ on
$[e^j,e^{j+1})$ has total mass one for every $j$, which is why all bins have the
same mean. The case $\cfdl>0$ is that of permutations and polynomials after the
labels (cycle lengths, degrees) are divided by $e^t$, a lattice of spacing
$e^{-t}\le1$ (Lemma~\ref{lem:cf-suffix-transfer}). The role of the integer $b$ is
to cut off the bins near the origin, where the Poisson description of the models is
inaccurate; it will be taken large but fixed.

\begin{proposition}[Many subsets with nearly equal sums]\label{prop:cf-suffix}
There are $b_0$ and $C_0$, depending only on $\calZ$, and for every integer $b\ge b_0$
constants $c_b>0$ and $N_0(b)$ such that, for all $z\in\calZ$, $\cfdl\in[0,1]$ and
$N\ge N_0(b)$, with probability at least $1-C_0(\log b)^{-3}$ the suffix model has
at least $c_b\,N^{\zeta(z)}$ distinct sets of points whose sums lie in one interval of
length $1/2$.
\end{proposition}

The lemma that follows transfers this statement to the three models. We write it
for the observation that Sections~\ref{sec:transfer} and~\ref{sec:growing} call the
\emph{suffix}: the points of a model with label above $e^{t}$ after the labels are
divided by $e^t$, where $t\ge0$ is arbitrary (the prefix below $e^t$ being observed
separately). We use the models in their independent form (Definition~\ref{def:models}):
the large part of the observation is a family of independent Bernoulli variables
whose odds are $z$ times the odds of the unweighted model. For the three models
the points and odds are as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
model & points & odds of the point $\ell$ and label $\lambda_\ell$ \\
\midrule
integers $n\le X$ & primes $p$ & $z/p$ and $\lambda_p=\log p$ \\
permutations & cycle lengths $j'$ & $z/j'$ and $\lambda_{j'}=j'$ \\
polynomials over $\F_Q$ & irreducibles $P$ of degree $j'$ & $zQ^{-j'}$ and $\lambda_P=j'$ \\
\bottomrule
\end{tabular}
\end{center}
After division by $e^t$ the labels are $y=e^{-t}\lambda$. A bin $[e^j,e^{j+1})$ of
the suffix model corresponds to $\lambda\in[e^{t+j},e^{t+j+1})$, i.e.\ to
primes with $\log\log p\in[t+j,t+j+1)$, to cycle lengths in $[e^{t+j},e^{t+j+1})$,
and to the degrees in the same range. In the last two models all labels lie on the
lattice $e^{-t}\Z$.

\begin{lemma}[Transfer of the suffix count]\label{lem:cf-suffix-transfer}
Let $\eps>0$. There are an integer $b$, a constant $c>0$ and $N_0$, depending only on
$\eps$ and $\calZ$, such that for every $z\in\calZ$, $t\ge0$ and $R\ge2N_0+2$, in
each of the three models, with probability at least $1-\eps$ there are at least
$c\,\lfloor R/2\rfloor^{\zeta(z)}$ distinct sets of points, all of whose labels
$y=e^{-t}\lambda$ lie in $[e^{b},e^{\lfloor R/2\rfloor})$, such that the sums of the labels $y$
of these sets lie in one interval of length less than $1$. The constants do not depend
on $t$, $R$, the model or $Q$.
\end{lemma}

\begin{proof}
Put $N=\lfloor R/2\rfloor$. We compare, in total variation, the observation in the
bins $b\le j<N$ with the suffix model, and then verify that the comparison keeps
the sums.

\emph{Poisson replacement.} The total variation distance between a Bernoulli variable of odds $\omega\le1$ and a
Poisson variable of mean $\omega$ is at most $2\omega^2$. Here the odds of the point
$\ell$ are $z\varpi_\ell$ with $\varpi_\ell=1/p$, $1/j'$ and $Q^{-j'}$ respectively,
and all points of the bins $j\ge b$ have $\lambda\ge e^{t+b}\ge e^{b}$. The sums
$2z^2\sum\varpi_\ell^2$ are $\sum_{p>\exp(e^{b})}2z^2p^{-2}$, $\sum_{j'\ge e^{b}}z^2j'^{-2}\ll e^{-b}$ and
$\sum_{j'\ge e^{b}}I_{j'}(Q)z^2Q^{-2j'}\le\sum_{j'\ge e^{b}}z^2Q^{-j'}\ll2^{-e^{b}}$,
using $I_{j'}(Q)\le Q^{j'}$ (here is where the field size disappears). Each is
$O(e^{-b})$. After this replacement the point $\ell$ is a Poisson number of copies.
\emph{Mean measures.} Two Poisson point processes whose mean measures differ by
a signed measure of total variation $\|\nu\|$ differ in total variation by at most
$\|\nu\|$ (couple the points count by count). For permutations and
polynomials the mean measure of the bin $j$ puts the mass $z\varpi_\ell$ on the lattice point $e^{-t}\lambda_\ell$,
$\lambda_\ell\in[e^{t+j},e^{t+j+1})$, where $\varpi_\ell=1/j'$ for permutations
and, for polynomials, the $I_{j'}(Q)$ irreducibles of degree $j'$ together carry the mass
$zI_{j'}(Q)Q^{-j'}$, and
$|I_{j'}(Q)Q^{-j'}-1/j'|\ll Q^{-j'/2}/j'$ uniformly in $Q\ge2$ by the elementary
count of irreducible polynomials. The mean measure of the suffix model puts on the
same lattice point the mass $z(1/j')/h_j$ with $h_j=\sum_{j'}1/j'=1+O(e^{-t-j})$. The
distance between the two measures in the bin $j$ is therefore $O(e^{-j})$, and
$O(e^{-b})$ over all bins $j\ge b$. This reaches the suffix model with
$\cfdl=e^{-t}$ exactly, for the second and third model; the sets of points and their
sums are the same.
\emph{Primes.} In the bin $j$ the points are the primes with
$e^{-t}\log p\in[e^j,e^{j+1})$, with means $z/p$. Cut $[e^j,e^{j+1})$ into
intervals of length between $j^{-4}$ and $2j^{-4}$; there are $O(e^jj^4)$
of them. By the prime number theorem with remainder,
\[
 \sum_{p:\ e^{-t}\log p\in J}\frac1p=\int_J\frac{\dd y}y+O(e^{-3j})
\]
for each such interval $J$, uniformly in $t\ge0$, since $\log p\ge e^{b}$
and the remainder is $O(\exp(-c\sqrt{\log p}))$, which is smaller than $e^{-3j}$ once $b$ is large. Poisson variables with the
two sets of means differ in total variation by at most the sum of the
differences, which is $O(\sum_{j\ge b}e^jj^4e^{-3j})=o_{b}(1)$. Replace the
label of every prime in the interval $J$ by a point drawn from the density $1/y$
on $J$; in the coupled process the labels (given the counts per interval) are
independent with density $1/y$ on $J$, so they have the law of the suffix model with
$\cfdl=0$, and each label has moved by less than $2j^{-4}$. The expected total
displacement over all points is at most
$2z\sum_{j\ge b}j^{-4}=O(b^{-3})$. By Markov's inequality the total displacement
is less than $1/4$ with probability $1-O(b^{-3})$; on this event the sum of any
set changes by less than $1/4$, so the diameter of a family of sums is
increased by less than $1/2$.

\emph{Conclusion.} The failure probabilities above are $O(e^{-b})$,
$o_b(1)$ and $O(b^{-3})$, uniformly in $t$, in $Q$ and in the model, and the
failure probability of Proposition~\ref{prop:cf-suffix} is $C_0(\log b)^{-3}$. Choose
$b\ge b_0$ so that their sum is at most $\eps$, put $c=c_b$ and $N_0=N_0(b)$, and
apply the proposition to the coupled suffix model on the bins $b\le j<N$,
$N=\lfloor R/2\rfloor\ge N_0$ (the intensity of the coupled model is $z$ and its
lattice spacing is $e^{-t}\le1$ or $0$). In the continuous and lattice cases the
sums coincide with those of the model and lie in an interval of length $1/2$. In the
prime case each sum has moved by less than $1/4$ on the event of small total
displacement, so the sums lie in an interval of length less than $1/2+1/2=1$.
\end{proof}

\paragraph{The tree and its times.}
The rest of this subsection proves Proposition~\ref{prop:cf-suffix}. Fix
$z\in\calZ$, a large integer $b$, and $N$ large depending on $b$; all constants
below depend only on $\calZ$, and the words ``large'' and ``for $b$ large'' mean larger than
an absolute constant, which is very large because several exponents
below are chosen with small gaps (they are listed in the table of
Lemma~\ref{lem:cf-slots}). Put $\overline N=N/2$ and let $K_{\calZ}\ge1$ bound the
constants $K_z$ of (F4) on $\calZ$. Put
\[
 k=\Big\lfloor\Big(\frac{\overline N}{12.5\,K_{\calZ}\,b}\Big)^{\zeta(z)}\Big\rfloor,
 \qquad \rho_0=\overline N\,\beta_k(z).
\]
For $N$ large $k\ge2$, and by (F4), since $k-1\le(\overline N/(12.5K_{\calZ}b))^{\zeta(z)}$,
\begin{equation}\label{eq:cf-rho0}
 \rho_0\ \ge\ \overline N\,K_{\calZ}^{-1}(k-1)^{-1/\zeta(z)}\ \ge\ 12.5\,b .
\end{equation}
Take a minimizing chronology on a tree with $k$ leaves, with the successive
prices of Proposition~\ref{prop:balanced-z}(a), and fix \emph{one} total order of the
splits by price, ancestors first among equal prices; the pressure of every
prefix of the chronology is taken with respect to the restriction of this single
order (\pI{Section~3.3}). Use the stage lengths of \pI{Section~6} (extended to
$z\in\calZ$ in Proposition~\ref{prop:balanced-z}), scaled to the upper endpoint $\overline N$: the \emph{activation time}
$T_v$ of a split $v$ is $\overline N$ times the time of
\pI{Section~6}, so that $T_{\mathrm{root}}=\overline N$, the times
decrease away from the root, and all of them are at least $\rho_0$. Let
$h_v(t)$, $\rho_0<t\le T_v$, be the conditional entropy $H(D_v\mid D_{>v})$ under
the maximizing law of the stage that is current at time $t$, and extend $h_v$ by
zero on $(0,\rho_0]$. A split $w$ is \emph{active} at the time $t$ if $t\le T_w$.

\begin{lemma}[Deterministic estimates on the tree]\label{lem:cf-tree}
For $b$ large and every split $v$, with $c_v$ the largest activation time of an
internal child of $v$ ($c_v=\rho_0$ if $v$ has none):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\int_0^{T_v}zh_v(t)\,\dd t=T_v$.
\item $zh_v\ge1.039$ on $(c_v,T_v]$ and $zh_v\le0.90$ on $(0,c_v]$.
\item $c_v\le0.6\,T_v$. In particular $T_w\le0.6\,T_v$ for every internal child $w$
of $v$.
\item $G_v(s):=\int_s^{T_v}(zh_v-1)\,\dd t\ \ge\ \min\{0.039\,(T_v-s),\,0.10\,s\}\ge0$
for $0\le s\le T_v$.
\item There is $C_1$, depending only on $\calZ$, with
$\#\{w\text{ at or below }v:\ T_w\ge s\}\le C_1\,(T_v/s)^{0.42}$ for $0<s\le T_v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is \pI{(6.5)} multiplied out to the scale $\overline N$, with
the zero extension. (b) During $(c_v,T_v]$ no internal child of $v$ is active, so
$v$ is a bottom split of the current tree and $zh_v-1>0.039$ by (F3);
during $(\rho_0,c_v]$ one is active and $zh_v-1<-0.10$ by (F3); and
$zh_v-1=-1$ on $(0,\rho_0]$. (c) By (a) and (b), and since
$zh_v\le z\log3<1.11$ (\pI{Lemma~3.7}, $z\le1.0001$),
$T_v\le1.11(T_v-c_v)+0.90\,c_v$, i.e.\ $c_v\le\frac{0.11}{0.21}T_v<0.6\,T_v$. For an
internal child $w$ of $v$ we have $T_w\le c_v$. (d) For $s\ge c_v$ the integrand
is at least $0.039$ on $[s,T_v]$; for $s<c_v$, $G_v(s)=G_v(0)-\int_0^s(zh_v-1)\ge0.10\,s$,
since $G_v(0)=0$ by (a) and $zh_v-1\le-0.10$ on $(0,c_v]$.

(e) Put $\theta=s/T_v\in(0,1]$ and $W=\{w\text{ at or below }v:\ T_w\ge s\}$. Times
decrease away from the root, so $W$ is closed under going up within the subtree
of $v$. By Proposition~\ref{prop:balanced-z}(d), $T_w/T_v\le(C/c)(n_w/n_v)^{\alpha}$,
so every $w\in W$ has $n_w\ge m_0:=n_v(c\theta/C)^{1/\alpha}$ leaves below it. We count
$W$ by the types of its elements. The elements of $W$ with no child in $W$ have
pairwise disjoint sets of leaves below them, so there are at most $n_v/m_0$ of them,
and the elements with two children in $W$ are fewer than that. An element $w$ with
exactly one child in $W$ has another child $w'\notin W$ with $n_{w'}\ge n_w/C'\ge m_0/C'$
leaves (Proposition~\ref{prop:balanced-z}(d)); the subtrees below these $w'$ are
pairwise disjoint, since $W$ is closed under going up, so there are at most
$C'n_v/m_0$ such elements. Hence $|W|\le(2+C')n_v/m_0=C_1'(\theta^{-1})^{1/\alpha}$.
Finally $1/\alpha=\zeta(z)<0.42$ and $\theta^{-1}\ge1$.
(If $m_0\le1$ the bound is trivial, $|W|<n_v\le n_v/m_0$.)
\end{proof}

The proof of (e) is the one place where the argument is derived from Proposition~\ref{prop:balanced-z}; the route through
the separation bound $s_j(z)\le8000\,\beta_j(z)$ of Proposition~\ref{prop:gr-scaling}\ref{gr-sc-sep} also leads to a bound of this form.

\paragraph{The warped clock.}
The surplus $\int(zh_v-1)\dd t$ of a split vanishes over $[0,T_v]$ by Lemma~\ref{lem:cf-tree}(a): the
information in the bins is exactly the information needed, and the construction
below could not afford to lose anything. We therefore run the clock of the bins a little slower than the clock of the
tree. Put
\[
 f(t)=\int_0^t\Big(1-\frac1{\log(e^2+s)}\Big)\dd s,\qquad X_v=f(T_v),
\]
the \emph{physical time} of the split $v$ (the index of the bin around which its
correction is made).

\begin{lemma}[The warp]\label{lem:cf-warp}
The function $f$ satisfies $\tfrac12\le f'<1$, $f''(t)=\big((e^2+t)\log^2(e^2+t)\big)^{-1}>0$, $t/2\le f(t)\le t$,
and $f(\lambda t)\le\lambda f(t)$ for $0\le\lambda\le1$. Consequently, for every split $v$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $X_w\le0.6\,X_v$ for every internal child $w$ of $v$;
\item $\#\{w\text{ at or below }v:\ X_w\ge r\}\le C_1(2X_v/r)^{0.42}$ for $0<r\le X_v$;
\item for $0\le s\le0.9\,T_v$,
\[
 \int_s^{T_v}(zh_v-1)f'\,\dd t\ \ge\ c_2\,\frac{T_v}{\log^2(e^2+T_v)}\ \ge\ c_2'\frac{X_v}{\log^2X_v},
\]
with $c_2,c_2'>0$ absolute.
\end{enumerate}
\end{lemma}

\begin{proof}
The properties of $f$ are immediate; $f(\lambda t)\le\lambda f(t)$ is the convexity of $f$
with $f(0)=0$. (a) follows from Lemma~\ref{lem:cf-tree}(c) and the last property. (b): $X_w\ge r$
implies $T_w\ge r$, and $T_v\le2X_v$; apply Lemma~\ref{lem:cf-tree}(e). (c) Let $F=G_v$. Since
$zh_v-1=-F'$ and $F(T_v)=0$, integration by parts gives
\[
 \int_s^{T_v}(zh_v-1)f'\,\dd t=F(s)f'(s)+\int_s^{T_v}F f''\,\dd t\ \ge\ \int_{0.9T_v}^{0.95T_v}F f''\,\dd t ,
\]
because $F\ge0$ and $[0.9T_v,0.95T_v]\subset[s,T_v]$. There $F(t)\ge0.039\,(T_v-t)\ge0.0019\,T_v$
(Lemma~\ref{lem:cf-tree}(d), and $0.9T_v\ge c_v$), and $f''\ge\big((e^2+T_v)\log^2(e^2+T_v)\big)^{-1}$.
The integral is at least $0.0019\,T_v\cdot0.05\,T_v/((e^2+T_v)\log^2(e^2+T_v))$, which
gives the first inequality. The second follows from $X_v\le T_v\le2X_v$.
\end{proof}

By Lemma~\ref{lem:cf-warp}(c) with $s=0$, $\int_0^{T_v}(zh_v-1)f'\dd t\gg X_v/\log^2X_v>0$: in the physical
clock the available information exceeds the required one by an amount that is
small but exceeds every error that the construction commits. This surplus is what
pays for the losses in Lemma~\ref{lem:cf-info} below.

\paragraph{The reference law.}
From now on a \emph{point} is a point of the suffix model
(Definition~\ref{def:cf-suffix}) in a bin $j$ with $b\le j<N$. Every point carries,
in addition to its label, an \emph{auxiliary time} $r$ uniform on $[j,j+1)$,
independent of everything else, including its label; write $r=f(t)$, $t=f^{-1}(r)$, and call
$t$ the original time of the point. Here and below the letter $X$, without index,
denotes a physical time $X_v$; the cutoff of the integers does not occur in this
subsection.

For every split $w$ let $\hat X_w$, the \emph{rounded activation}, be a number with
$X_w-C X_w^{0.998}\le\hat X_w\le X_w$, fixed in Lemma~\ref{lem:cf-slots} below. At a
point with auxiliary time $r$ the split $w$ is \emph{retained} if
$r\le\hat X_w$ and $X_w\le r(\log r)^6$. The first condition says that $w$
is active (up to the rounding: a split with $\hat X_w<r\le X_w$ is
\emph{erased}); the second removes splits that are too old. Along every path from
the root the splits are, in this order, too old, retained, and inactive or
erased, because the activation times decrease down the tree and the erased splits
are closed downwards (Lemma~\ref{lem:cf-warp}(a) and $\hat X_w\ge X_w-CX_w^{0.998}$). A
\emph{component} (at this point) is a maximal connected set of retained splits;
the components are pairwise incomparable and have disjoint sets of leaves
below them. The leaves below a component that are not below a retained split of it
are grouped into its \emph{pieces}: the subtrees hanging off the component.

\begin{definition}[The reference law]\label{def:cf-reference}
At a point with auxiliary time $r$, the differences $(D_w)_w$ of the retained splits
are sampled component by component, independently for different components and
different points, as follows. The law of a component's differences is the
projection of the maximizing law of the stage current at the original time $t$,
to the differences of the splits of the component; they are sampled in the reverse of the
fixed price order, each from its true conditional probability in that projection.
The \emph{bits} of the component's pieces (leaf indicators; a leaf belongs to the
set of points where its bit is $1$) are assigned only when \emph{all} differences
of the component have been sampled: if the difference vector is not zero the bits are the
unique $0/1$ solution of the difference equations, and if it is zero all bits are $0$.
Leaves not below a component get bit $0$. Nothing in this construction uses a label.
\end{definition}

The bits have to wait because a subtree whose differences vanish so far may have to be
all ones for the sake of the difference of a later split. Since the conditioning variables
of a split in a component form a subset of those in the full stage law, the mean
conditional entropy of the sampled letter at a retained split $w$ is at least
$h_w(t)$ (conditioning on fewer variables cannot decrease the average conditional
entropy). This is the only property of the projected laws used later: for a single
sampled letter we use its \emph{conditional probability} $p$, given the earlier
differences of its component, and the information $-\log p$.

\paragraph{Decisions, arrows and the reach.}
The construction proceeds by \emph{decisions}, one for each split $v$, taken in the
reverse of the price order (descendants first, and in particular a split after all its
descendants). The decision at $v$ makes two choices: the ordinary
differences $D_v$ at all points where $v$ is retained, from the reference kernels given
the earlier differences in the component, and a signed \emph{correction} on a set of
reserved bins, the \emph{slot} of $v$, which is chosen in Lemma~\ref{lem:cf-slots}. The
correction assigns to every point of the slot a sign $\sigma\in\{-1,0,1\}$ and the
bits $(\1_{\{\sigma=-1\}},\1_{\{\sigma=1\}})$ to the leaves below the two children of
$v$ (left, right); all leaves not below $v$ get the bit $0$ at that point, except
that disjoint subtrees may use the same slot. Thus the sums of the leaves below the two children differ by $\sigma y$ at a point
of label $y$, and both children of a proper descendant of $v$ see the same bit:
a correction at $v$ is invisible to the descendants of $v$ and shifts the differences
of the ancestors of $v$. At a point of the slot outside all correcting subtrees all bits are $0$.

The decision at $v$ can depend only on the following data: the decisions already made
for splits that can influence it, the ordinary labels and auxiliary times of
points of earlier bins, its own slot, and the slots used by its descendants. To make
this precise, draw an \emph{arrow} from every split $w$ to its internal children and to every
split $u$ for which there is \emph{some} auxiliary time $r$, before rounding, at which
$u$ and $w$ are both retained in the same component. By the order of the decisions
every arrow points to a split of no smaller price. The \emph{reach} $\mathcal R(v)$ is the set of splits
reachable from $v$ along arrows.

\begin{lemma}[Locality]\label{lem:cf-reach}
For $b$ large, for every split $v$ with $X=X_v$ all splits of $\mathcal R(v)$ lie below
one ancestor $a$ of $v$ with $X_a\le X^{1.0005}$.
\end{lemma}

\begin{proof}
Follow a path of arrows $v=u_0\to u_1\to\cdots$. Let $a_i$ be the lowest ancestor of
$v$ that is an ancestor or equal of all of $u_0,\ldots,u_i$. A child arrow does not change
$a_i$. Suppose a component arrow $y\to w$ ($y$ already visited, $w$ new) raises the
ancestor $a_{i-1}$ to $a_i$. At the common time $r$ the lowest common ancestor of $y$ and $w$
is retained, and so are $y$ and $w$; hence $a_i$, an ancestor of this lowest common
ancestor or equal to it, satisfies $X_{a_i}\le r(\log r)^6$ and
$r\le X_y\le X_{a_{i-1}}$. Therefore
\[
 \log\frac{X_{a_i}}{X_{a_{i-1}}}\le6\log\log X_{a_i}.
\]
Moreover $r\le X_w$ (since $w$ is retained), hence
$X_{a_i}/(\log X_{a_i})^6\le X_w\le0.6^{\,\mathrm{dist}(a_i,w)}X_{a_i}$ by
Lemma~\ref{lem:cf-warp}(a), so
$\mathrm{dist}(a_i,w)\le6\log\log X_{a_i}/\log(1/0.6)$. Arrows point to splits of no smaller
price, so $p_w\ge p_v$, and the price ratios $[2.66,4.6]$
(Proposition~\ref{prop:balanced-z}(a)) give
$2.66^{\,\mathrm{dist}(a_i,v)}p_{a_i}\le p_v\le p_w\le4.6^{\,\mathrm{dist}(a_i,w)}p_{a_i}$, so
$\mathrm{dist}(a_i,v)\le1.6\,\mathrm{dist}(a_i,w)=O(\log\log X_{a_i})$. Every
change raises the ancestor by at least one edge, so the number $h$ of
changes along the path is at most $\mathrm{dist}(a_h,v)=O(\log\log X_{a_h})$,
and summing the increments of the logarithm,
\[
 \log\frac{X_{a_h}}{X}\ \le\ h\cdot6\log\log X_{a_h}\ =\ O\big((\log\log X_{a_h})^2\big).
\]
If $X_{a_h}>X^{1.0005}$ then $u=\log X_{a_h}$ satisfies $u>1.0005\log X$ and
$u-\log X=O((\log u)^2)$, which is impossible for $X\ge X_0$; and
$X\ge f(\rho_0)>6b$ is as large as desired. All the ancestors $a_h$ of all paths lie
on the path from $v$ to the root, so the highest of them contains every
reachable split below it.
\end{proof}

\paragraph{Reserving the slots.}
The decision at $v$ must use labels that nothing earlier has used. We reserve
the bins of the slots in advance. Cut the physical time into \emph{blocks}
$[s,s+\lceil s^{.998}\rceil)$ with consecutive integer endpoints, starting at $s\ge b$.
Fix a block with start $s$. Group the splits $v$ with $X_v$ in the block into
\emph{classes}: $v$ and $v'$ are in the same class if their highest ancestors
of physical time at most $s^{1.113}$ (counting the splits themselves) coincide.
Inside a class, give distinct \emph{colours} to the splits, and reuse the palette
for different classes. For each colour the \emph{slot} is a stretch of
$\lceil s^{.948}\rceil$ whole bins in the preceding block, immediately preceded by at least
$1000\lceil s^{.948}\rceil$ ordinary bins; the slots of different colours of
the same block and their buffers are disjoint. The \emph{rounded activation} $\hat X_v$
is the first bin of the slot of $v$. All bins that are not in a slot are \emph{ordinary}.

\begin{lemma}[Slots and high splits]\label{lem:cf-slots}
For $b$ large:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item at most $\lceil s^{.048}\rceil$ colours are needed in a block with start $s$, the slots of one
block together with their buffers occupy $O(s^{.996})$ bins, so they fit into the preceding block;
there are no splits in the first block; and $0\le X_v-\hat X_v=O(X_v^{.998})$;
\item splits with the same slot form an antichain;
\item for a split $v$ with $X=X_v$ and $m=\lfloor X^{.9}\rfloor$ call a reachable split $w\in\mathcal R(v)$
\emph{high} if $X_w\ge m/2$ ($v$ is high). There are at most $X^{.043}$ high splits, and
their slots are pairwise disjoint;
\item the slot of $v$ is disjoint from the slot of every other split of $\mathcal R(v)$, high or low.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In a class the splits of the block are at or below the class root $a$, with
$X_a\le s^{1.113}$, and have $X_w\ge s$; by Lemma~\ref{lem:cf-warp}(b) there are
at most $C_1(2s^{.113})^{.42}\le s^{.048}$ of them, since $.113\cdot.42=.04746<.048$.
So $\lceil s^{.048}\rceil$ colours suffice. The slots and buffers use
$1001\lceil s^{.048}\rceil\lceil s^{.948}\rceil=O(s^{.996})$ bins, and
$.996<.998$. A split has $X_v\ge f(\rho_0)\ge6.25\,b>6b$ by \eqref{eq:cf-rho0},
so no split lies in the first block. The slot lies in the preceding block, whose
length is $O(s^{.998})$, which gives the last claim. (b) Two splits of the same block with
the same colour are in different classes, hence have different highest ancestors with time at
most $s^{1.113}$; if one were an ancestor of the other, both would have the same. Splits of different blocks have different slots.
(c) By Lemma~\ref{lem:cf-reach} all reachable splits lie below $a$ with
$X_a\le X^{1.0005}$. A high one has $X_w\ge m/2$, so by
Lemma~\ref{lem:cf-warp}(b) there are at most $C_1(2X^{1.0005}\cdot2/m)^{.42}\le X^{.043}$,
as $.1005\cdot.42=.04221<.043$. Two distinct high splits $u,w$ in one block with start $s\ge X^{.9}/3$
are below $a$, so their highest ancestors of time at most $s^{1.113}$ coincide, because
$s^{1.113}\ge3^{-1.113}X^{1.0017}>X^{1.0005}\ge X_a$ ($.9\cdot1.113=1.0017>1.0005$); so they are in
one class and have different colours. In different blocks the slots are different.
(d) A low split $w$ has $X_w<m/2$, so its slot lies below $m/2$, while the slot of $v$
lies above $X-O(X^{.998})\gg m$.
\end{proof}

The exponent checks used above and below are, with the exponents of the slot
construction:
\[
\begin{array}{lcl}
 .113\cdot.42=.04746<.048, & & .948+.048=.996<.998,\\
 (1.0005-.9)\cdot.42=.04221<.043, & & .9\cdot1.113=1.0017>1.0005,\\
 .9+.043=.943<.944<.945<.946<.948, & & 100(.97\log3-1)=6.565>1 .
\end{array}
\]

Two consequences are used repeatedly. \emph{Freshness.} By Lemma~\ref{lem:cf-slots}(d) no earlier
decision in $\mathcal R(v)$ uses a bin of the slot of $v$: neither its counts nor its labels have been seen by
the history of the restricted algorithm of $v$. We always study the
\emph{restricted algorithm} on $\mathcal R(v)$, with an independent random seed per
decision; its joint law on $\mathcal R(v)$ is exactly the marginal law of the full
algorithm, because a decision in $\mathcal R(v)$ uses only data of $\mathcal R(v)$, even
if splits outside $\mathcal R(v)$ have used the same bins. A history that
includes decisions outside the reach need not leave the slot fresh.
\emph{High and low.} The ordinary points of $v$ and of the other high splits at
bins $j\ge m$ involve only high splits (a split retained at an auxiliary time
$r\ge m$ has $X\ge r$), and low splits have slots and retained points below $m/2$.

\paragraph{The rule for one decision.}
Fix a split $v$, write $X=X_v$, $S=\hat X_v$ (the first bin of the slot of $v$),
$\epsilon=X^{-3}$ and $\kappa=\max(\cfdl,\epsilon)$. The \emph{history} at $v$ is
everything the restricted algorithm of $v$ has produced before the decision at
$v$: the counts, auxiliary times and labels of all ordinary bins, and the earlier
decisions in $\mathcal R(v)$; it does not contain the counts or labels of the slot of
$v$ (freshness). Given the history, generate the ordinary differences of
$v$ at its retained points from the kernels of the reference law, and let $Z$ be the
sum of $y\,D_v$ over these points \emph{plus the fixed shift}, that is, the sum
of $y\,D_v$ over all other points, where $D_v$ is already determined (by the
components below $v$, and by the corrections of descendants). The law of $Z$,
given the history and before the word is sampled, is a probability measure $r_v$ on
$\R$. Call the history \emph{good} if
\begin{equation}\label{eq:cf-good}
 |Z|\le X^4e^S\ \text{on the support of }r_v,\qquad
 r_v\big\{Z:\ r_v([Z-4\kappa,Z+4\kappa])\le e^{-S+X^{.946}}\big\}\ \ge\ \tfrac12 .
\end{equation}
In words: the ordinary sum is not too large, and at least half of the time it lands
where the ordinary law has no atom larger than $e^{-S}$ up to the factor
$e^{X^{.946}}$. The point of the second condition is that the ordinary word, which
has about $e^{S}$ values of sums of size $e^{S}$, has no heavy collisions.

A \emph{trial} is specified by a bin index $l\ge S$ and $n=\lceil100(X^{.946}+l-S)\rceil$:
it uses the $n$ bins $l,\ldots,l+n-1$ and, after a fixed gap of $g$ bins, the
\emph{special} bin $L=l+n+g$, all in the slot. The integer $g$ is fixed below.
If the special bin has \emph{exactly two} points, put them in their given random
order $U_1,U_2$ (independent of the labels); otherwise the trial is \emph{void}.
Give every point of the $n$ bins an independent uniform coefficient
$\sigma_i\in\{-1,0,1\}$, and the two special points the coefficients $+1$ and $-1$;
all other coefficients of the correction vanish. For fixed labels let
\[
 P\ =\ \Pr\Big\{\,\big|Z+\textstyle\sum_i\sigma_iy_i+U_1-U_2\big|\le\epsilon\Big\},
\]
the probability under the ordinary word (hence $Z$) and the coefficients; put $P=0$ for a void trial.
The \emph{rule} is: use $J=\lceil C\log\log X\rceil$ successive disjoint trials, the first
at $l=S$ and each later one starting at the bin after the special bin of the
previous one; accept the \emph{first} trial with
\begin{equation}\label{eq:cf-pay}
 P\ \ge\ X^{-5}e^{-L},
\end{equation}
and then sample the ordinary word and the coefficients \emph{jointly, conditionally on
the success event}. The sampled word and signs are the decision. If no trial is
accepted, the split \emph{fails}: its ordinary word is sampled from the reference kernels without
conditioning and its correction is zero. The decision uses only the data mentioned: not
the test \eqref{eq:cf-good}, which is used only in the analysis. Because the sampled
words always belong to the support of the reference kernels, every later
decision is well defined. The $J$ trials fit into the slot: their lengths grow by
the recursion $l'-S\le101(l-S)+100X^{.946}+O_g(1)$, so the total is
$X^{.946}(\log X)^{O_C(1)}<\lceil s^{.948}\rceil$ (Lemma~\ref{lem:cf-slots}).

If the signs come out as prescribed and the trial succeeds, then the sum of the
two groups of leaves below $v$ differs by $|Z+\sum\sigma_iy_i+U_1-U_2|\le\epsilon$, up to the
signs: the correction cancels the ordinary difference to within $\epsilon$, and the
leaves under the two children are distinguished by the point $U_1$ (it is in the
set of the leaves on one side and not on the other).

We shall prove that a split fails with probability $O((\log X)^{-4})$. This takes
three steps: given a good history failure is unlikely (Lemma~\ref{lem:cf-trial}); histories are
good except with probability $\exp(-cX^{.945})$ (Lemmas~\ref{lem:cf-density}, \ref{lem:cf-info}
and~\ref{lem:cf-goodhist}). Only the first step uses the freshness of the slot.

\begin{lemma}[One decision, given a good history]\label{lem:cf-trial}
For $b$ large, fix a good history at $v$ and let $C$ be a large constant. Then the
probability, over the counts and labels of the slot of $v$, that no trial is accepted
is at most $(\log X)^{-4}$.
\end{lemma}

\begin{proof}
Given the history, the counts and labels in the bins of the slot are independent of
it and have their model law (freshness), and the trials use disjoint bins, so the
trials are independent. It suffices to show that a single trial is accepted with
probability at least $c_4>0$, with $c_4$ depending only on $\calZ$: then the failure
probability is at most $(1-c_4)^J\le(\log X)^{-4}$ for $C$ large.

\emph{The count event.} Let $\mathfrak E$ be the event that (i) for every $i\le n$ the last
$i$ of the $n$ bins contain at least $0.97\,i-K$ points, (ii)
$\sum_{j=l}^{l+n-1}m_je^{j+1}\le K'e^{l+n}$, and (iii) the special bin has exactly two points. The
lower tail of a Poisson variable of mean $zi\ge0.9999\,i$ gives, for the
probability of failing (i) at a given $i$, at most $\exp(-0.0004\,i-0.029K)$; summing over
$i$ and choosing $K$ large, (i) fails with probability at most $1/4$; (ii) fails with
probability at most $1/4$ by Markov's inequality, $K'=7$; and (iii) has probability
$z^2e^{-z}/2>0.18$ and is independent of (i) and (ii). So
$\Pr(\mathfrak E)\ge c_0=0.09$ (say), uniformly in $l$, $n$ and $z$. Fix $g$ with $e^g>10(K'+2)$.
We condition on the counts, with the counts in $\mathfrak E$, and average over labels.

\emph{The window.} Let $\mathcal G$ be the set of $Z$ with
$r_v([Z-4\kappa,Z+4\kappa])\le e^{-S+X^{.946}}$ and let $P'\le P$ be
the quantity $P$ computed with the measure $r_v$ restricted to $\mathcal G$ (not
renormalized): $\Pr(\mathcal G)\ge1/2$ by \eqref{eq:cf-good}. For $Z\in\mathrm{supp}\,r_v$, a choice of coefficients, and labels of the $n$ bins, the \emph{target}
$\tau=-Z-\sum\sigma_iy_i$ satisfies $|\tau|\le X^4e^S+K'e^{l+n}\le(K'+2)e^{l+n}<e^L/10$ on
$\mathfrak E$, since $n\ge100X^{.946}$ gives $X^4e^{S}\le e^{l+n}$. We need the special
points $U_1,U_2$, with labels in $[e^L,e^{L+1})$, to satisfy
$|U_1-U_2-\tau|\le\epsilon$. If $\cfdl=0$ the difference $U_1-U_2$ has a density that
is at least $0.2\,e^{-L}$ and at most $e^{-L}$ at every $|\tau|<e^L/2$ (the overlap of the two
label intervals has length at least $1.6\,e^L$ and the label density is between $e^{-L-1}$ and
$e^{-L}$). If $\cfdl>0$, the difference has at every lattice point $\tau'$ with $|\tau'|<e^L/2$ a mass between
$0.1\cfdl e^{-L}$ and $C\cfdl e^{-L}$. The target $\tau$ lies on the lattice, because $Z$ and all labels do,
hence, if $\epsilon<\cfdl$, the window $[\tau-\epsilon,\tau+\epsilon]$ contains the lattice point $\tau$;
and if $\epsilon\ge\cfdl$ it contains at least $\epsilon/\cfdl$ lattice points. In both cases
\begin{equation}\label{eq:cf-window}
 0.1\,\kappa\,e^{-L}\ \le\ \Pr\{|U_1-U_2-\tau|\le\epsilon\}\ \le\ C\kappa\,e^{-L}
\end{equation}
for every admissible target. Averaging over the coefficients, over $Z\in\mathcal G$ (of weight at least $1/2$)
and over the labels,
\begin{equation}\label{eq:cf-first}
 \E[P'\mid\text{counts}]\ \ge\ \tfrac12\cdot0.1\,\kappa e^{-L}\ \gg\ \kappa e^{-L}.
\end{equation}

\emph{The second moment.} Take two independent copies $(Z,\sigma)$, $(Z',\sigma')$ with
$Z,Z'$ drawn from $r_v$ restricted to $\mathcal G$ and the coefficient vectors
independent and uniform, on the same labels. The point is that $Z,Z'$ are independent of
the labels of the slot. $\E[P'^2\mid\text{counts}]$ is the probability, averaged over the
labels, that both copies succeed. If both succeed then
$|(Z-Z')+\sum(\sigma_i-\sigma'_i)y_i|\le2\epsilon$ (the special terms cancel).
\emph{Different coefficient vectors.} Let $j$ be the largest bin in which the vectors differ and $i$ a differing
point there; $|\sigma_i-\sigma_i'|\in\{1,2\}$. Given all other labels, the last
inequality confines $y_i$ to an interval of length at most $4\epsilon$, which has
probability $\le C\kappa e^{-j}$ (density at most $e^{-j}$, or mass at most $C\cfdl e^{-j}$ per lattice point); then
$U_1-U_2$ must lie in a window of length $2\epsilon$, probability $\le C\kappa e^{-L}$ by
\eqref{eq:cf-window}. The two vectors agree on all points of the bins above $j$,
which contain at least $0.97i_j-K$ points with $i_j=l+n-1-j$ on $\mathfrak E$, at probability
$3^{-(0.97i_j-K)}$. Hence this part is at most
\[
 C\kappa^2e^{-L}\sum_{j=l}^{l+n-1}e^{-j}3^{K-0.97(l+n-1-j)}
 =C\kappa^2e^{-2L}\,e^{g+1}3^K\sum_{i\ge0}\Big(\frac e{3^{0.97}}\Big)^{i}\ \le\ C'\kappa^2e^{-2L},
\]
since $e/3^{0.97}<0.94$. \emph{Equal coefficient vectors.} This has probability
$3^{-(\text{number of points})}\le3^{K-0.97n}$. Both copies succeed only if
$|Z-Z'|\le2\epsilon\le4\kappa$, which for $Z\in\mathcal G$ has probability at most
$r_v([Z-4\kappa,Z+4\kappa])\le e^{-S+X^{.946}}$; then $U_1-U_2$ must be in a window of
length $2\epsilon$, probability $\le C\kappa e^{-L}$. This part is at most
$C\kappa e^{-L}3^{K-0.97n}e^{-S+X^{.946}}$, which relative to $\kappa^2e^{-2L}$ is
\begin{align*}
 &\frac{C3^K}{\kappa}\exp\big\{(l-S)+n+g+X^{.946}-0.97\,n\log3\big\}\\
 &\qquad\le C''\exp\big\{3\log X+(l-S)+X^{.946}-(0.97\log3-1)\,n\big\}\le C'' ,
\end{align*}
because $(0.97\log3-1)\,n\ge6.5\,(X^{.946}+l-S)$, which is at least
$X^{.946}+(l-S)+3\log X+O(1)$. We have shown
$\E[P'^2\mid\text{counts}]\le C\kappa^2e^{-2L}$.

\emph{Conclusion.} By \eqref{eq:cf-first} and the Paley--Zygmund inequality, conditionally on the
counts in $\mathfrak E$, the variable $P'$ is at least $\tfrac12\E P'\ge0.05\,\kappa e^{-L}$ with
probability at least $c_3=(\E P')^2/(4\E P'^2)>0$ ($c_3$ absolute up to $\calZ$). On this event
$P\ge P'\ge0.05\,\kappa e^{-L}\ge X^{-5}e^{-L}$ (recall $\kappa\ge\epsilon=X^{-3}$), so the trial
is acceptable. The probability of acceptance is at least $c_0c_3=c_4$.
\end{proof}

The lemma is used in the proof of Proposition~\ref{prop:cf-suffix} below. Note
what it does \emph{not} give: nothing is said about the probability of a good history,
and the labels of the \emph{ordinary} bins, which also decide whether the history is good, are
not independent of the history at all: the earlier decisions have been made
by looking at them.

\paragraph{Eliminating the earlier equations.}
We now study the probability that the history is good. The first condition of
\eqref{eq:cf-good} will follow from a count of the points; the second is a statement about
the law $r_v$ of the ordinary sum $Z$ of $v$, which is determined by the history. It says
that two independent ordinary words at $v$, given the history, rarely have close sums.

\emph{The obvious attempt.} One would say: the history consists of decisions, and a
decision is made by looking at labels and accepting a trial; given the history the
labels of the ordinary points of $v$ are still distributed as in the model, so
two independent ordinary words at $v$ collide with the probability computed in
the reference law, which is of order $e^{-S}$ by the information estimate
(Lemma~\ref{lem:cf-info} below). This is false, and it is false in an essential
way. Every earlier decision at a split $w$ was an \emph{acceptance}: a trial of $w$ was
accepted because the signed word of $w$, whose ordinary part uses the labels of the retained points of $w$, was
completed by the special points to a sum of size at most $\epsilon_w$. The retained points
of $w$ are in general also retained points of $v$ (they are in the same component), so
the history contains the information that certain combinations of ordinary labels of
$v$ have been compensated. The size of the tilt of the labels, relative to
the model, can be as large as the reciprocal of the acceptance probability, which is $X_w^5e^{L_w}$ and
huge, and the tilts of different decisions multiply.

\emph{The observation} is that each acceptance contains, besides the ordinary labels, a
\emph{fresh} variable: the label of the special point $U_1$ of the accepted trial,
which appears in this equation with coefficient $1$ and in no equation of an
earlier decision. Integrating this label out costs the length of the interval to which
the equation confines it, times $e^{-L_w}$ (the density of a label in bin $L_w$), and
this factor $e^{-L_w}$ cancels the tilt $e^{L_w}$ exactly. What remains, per decision, is
a factor $e^{m}$ from the part of the equation that we have to give up, and
$X^{O(1)}$; there are at most $X^{.043}$ decisions that matter, so the total is
$\exp(X^{.943+o(1)})$, much less than the margin $e^{X^{.946}}$ of
\eqref{eq:cf-good}. The integration has to be done in the \emph{reverse} order of the
decisions, because the labels of a descendant occur in the equations of its ancestors.

To state this, fix $v$ and put $X=X_v$, $m=\lfloor X^{.9}\rfloor$. Let $\mathcal W$ be the
set of high splits of $\mathcal R(v)$ other than $v$ (Lemma~\ref{lem:cf-slots}). The
\emph{record} of the restricted algorithm up to the decision at $v$ consists of the
\emph{primary data} $\mathfrak d$ (counts, auxiliary times, labels of all points, and the
random order of the two special points of each bin), and, for each split $w\in\mathcal R(v)$, $w\ne v$, in the order of the decisions, its
ordinary word $\mathbf d_w$, the index $i_w\in\{1,\ldots,J\}$ of its accepted trial or
$i_w=\mathrm{fail}$, and its signs $\sigma_w$ on the points of the accepted trial. The
\emph{reference law} $\PP_{\rm ref}$ has the same primary data and generates the
ordinary words of \emph{all} splits by the reference kernels, with no trials and no
corrections; it also generates one or two independent \emph{prospective}
ordinary words at $v$ (from the kernels of $v$ given the earlier words), which in the actual
process are extra variables that do not enter any decision. Let $G$ be the event that the
total number of points in the bins up to the largest physical time of $\mathcal R(v)$
is at most $X^2$; by Lemma~\ref{lem:cf-reach} that time is at most $X^{1.0005}$, so
$\PP(G^c)=O(\exp(-cX^{1.01}))$, since the counts are Poisson with total mean $O(X^{1.0005})$.
$G$ is used only to bound probabilities of bad histories; it is never imposed in the
trial estimate (Lemma~\ref{lem:cf-trial}).

\begin{lemma}[Elimination of the earlier equations]\label{lem:cf-density}
For $b$ large let $E$ be an event that depends only on: the counts, auxiliary times and
labels of the points of the ordinary bins; the ordinary words of the splits of
$\mathcal W$ on their retained points in bins $j\ge m$; and the prospective words at $v$.
Then, for the actual law $\PP$ of the restricted algorithm,
\begin{equation}\label{eq:cf-density}
 \PP(E\cap G)\ \le\ \exp\big(X^{.944}\big)\,\PP_{\rm ref}(E) .
\end{equation}
\end{lemma}

The restriction on $E$ is essential: the lemma is false for events that involve the
distinguished special labels below, because those are the variables that have been
integrated away. It applies to the events of the next two lemmas: that the
information in a prospective word is large, and that two prospective words are
close. For the second event the sums of the two words, and the determined shift
of $v$ (which depends on special labels of earlier decisions), appear only through
the difference of the two sums; the shift cancels exactly.

\begin{proof}
\emph{(1) The kernels.} Fix the primary data $\mathfrak d$. Under $\PP_{\rm ref}$ the ordinary word of a split $w$
has the probability $K_w(\mathbf d_w\mid\text{earlier})$, the product over its retained
points of the conditional probability of $D_w$ given the earlier differences of the
component at that point. Under $\PP$ the decision at $w$ has the kernel
\begin{align*}
 Q_w&=K_w(\mathbf d_w\mid\cdot)\,\rho(\sigma_w)\,
 \1_{\{\text{trial }i\text{ is the first acceptable one}\}}\,
 \1\{|R_w|\le\epsilon_w\}\big/P_{wi}\qquad(i_w=i),\\
 Q_w&=K_w(\mathbf d_w\mid\cdot)\,\1\{\sigma_w=0\}\,\1_{\{\text{no trial acceptable}\}}\qquad(i_w=\mathrm{fail}),
\end{align*}
where $\rho$ is the uniform law on the ternary letters of trial $i$ with the two
special signs prescribed, $R_w$ is the total difference at $w$ after the correction
(it includes all determined shifts), and $P_{wi}$ is the probability of the success event of
trial $i$, so that $K_w\rho\1_{\{\text{success}\}}/P_{wi}$ is the law conditioned on success.
Acceptability means \eqref{eq:cf-pay}, so on the success branch
\[
 Q_w\ \le\ \widetilde Q_{w,i}:=K_w(\mathbf d_w\mid\cdot)\,\rho(\sigma_w)\,X_w^5e^{L_{wi}}\,\1\{|R_w|\le\epsilon_w\}
\]
pointwise, for every past; and $Q_w\le K_w(\mathbf d_w\mid\cdot)\1\{\sigma_w=0\}$ on failure. We drop the
indicators of the acceptability of earlier trials; their only role was to select $i$. So the
density of the actual record, given $\mathfrak d$, is at most the sum over lists
$\mathfrak i=(i_w)_{w}$ of $\prod_wQ_{w}$, with $Q_w$ replaced by $\widetilde Q_{w,i_w}$ for the
high splits $w\in\mathcal W$ and kept \emph{exact} for the low ones. There are at most
$(J+1)^{|\mathcal W|}$ lists.

\emph{(2) Relaxation.} Let $w\in\mathcal W$ succeed at $L_w\ge m$. On $G$ the points of the bins
$j<m$, each of label at most $e^m$, number at most $X^2$, and $|R_w|\le1$, so
the part $R_w^{\ge m}$ of $R_w$ that comes from the points in bins $j\ge m$ satisfies
\begin{equation}\label{eq:cf-relax}
 |R_w^{\ge m}|\le X^2e^m+1\le 2X^2e^m .
\end{equation}
We replace $\1\{|R_w|\le\epsilon_w\}$ by $\1\{|R^{\ge m}_w|\le2X^2e^m\}$. If $L_w<m$ we omit the
constraint altogether. The quantity $R_w^{\ge m}$ is a function of the \emph{retained} data: the
ordinary words of $\mathcal W$ on bins $j\ge m$, the signs of the high splits and the labels. Indeed:
(C1) a retained point of a split $w$ in a bin $j\ge m$ has $X_w\ge r\ge m$ ($w$ is high), and
every other split in its component at that point is also high, and in $\mathcal R(v)$ by the
definition of the arrows, with its difference at that point retained; so the kernel
of a retained word depends only on retained words. (C2) The difference $D_u$
at a point of a bin $j\ge m$ is determined by the bits of the leaves below the children of $u$ at
that point, which are given by components at that point (high splits) and by the
corrections of high splits whose slots contain the point; a low split has retained points,
and slot, below $m/2$. (C3) The signs of a high split enter only through its own
equation and those of its ancestors.

\emph{(3) Summing out the discarded variables.} Call \emph{discarded} the ordinary words of the high
splits on points in bins $j<m$, and the whole decisions of the low splits; \emph{retained} the
others. By (C1) the product of the kernels of the retained words is the marginal
reference law of the retained words. For fixed primary data, fixed retained words and signs, and
fixed list $\mathfrak i$, the discarded variables appear in no other factor: the factors
of $\widetilde Q_{w,i_w}$ other than $K_w$ and the relaxed constraints are functions of the retained data, and
the kernels of the retained words do not depend on discarded variables, by (C1). We sum the
discarded variables out in the \emph{reverse} order of generation. Each discarded ordinary factor
$K$ factors over points and sums to $1$ over the possible difference at a point
given the earlier ones; a discarded signed letter sums to $1$ under its uniform law;
and the complete decision kernel of a low split $u$ sums to $1$ over its
outcomes $(\mathbf d_u,i_u,\sigma_u)$ for fixed past and fixed primary data. We
need no conditioning on the success or failure of a low split. This leaves
\[
 \PP(E\cap G)\ \le\ \sum_{\mathfrak i}\int\PP(\dd\mathfrak d)\sum_{\sigma}\int
 \prod_{w\in\mathcal W}\big[K_w^{\rm ret}\,\rho(\sigma_w)\,X_w^5e^{L_{w}}\,\1_{{\rm rel},w}\big]\,\1_E\,\1_G,
\]
where the sum over retained words and signs is understood and $K_w^{\rm ret}$ denotes the
kernel of the retained word.

\emph{(4) The distinguished labels.} For a high split $w$ that succeeds with
$L_w\ge m$ let $\lambda_w$ be the label of the special point $U_1$ of its accepted trial: the \emph{distinguished
label}. It is the label of a point of the slot of $w$ and, by Lemma~\ref{lem:cf-slots}(c), of no other high slot.
It occurs with coefficient $+1$ in the relaxed constraint of $w$; in the relaxed constraint of
another split $u$ of $\mathcal W$ it occurs only if $u$ is an ancestor of $w$ (then with
coefficient $-1$, $0$ or $+1$), by (C3): the correction of $w$ is invisible to
the descendants of $w$, and the leaves below any split incomparable with $w$ have bit $0$ at the point.
So the system of relaxed constraints is triangular in the order of the decisions: order the
splits of $\mathcal W$ by decision; $\lambda_w$ occurs in no constraint of an earlier decision.
The event $E$ does not depend on the distinguished labels, and neither do the
kernels. For fixed everything else, hold \emph{all} other labels (ordinary ones, and $U_2$) fixed and integrate
the distinguished labels one at a time, \emph{starting with the last decision}. At each step the constraint
of the current split is the only remaining factor that contains its label (the
constraints of later decisions have just been integrated away, and earlier ones do not
contain it). It confines $\lambda_w$ to an interval of length $4X^2e^m$. A label of the bin $L_w$ has
density at most $e^{-L_w}$ (continuous case), or mass at most $C\cfdl\,e^{-L_w}$ per lattice
point (lattice case), so the integral is at most
$C(4X^2e^m+\cfdl)e^{-L_w}\le CX^2e^{m-L_w}$ whether the labels are continuous or on a lattice, even
if $\cfdl=1$. This cancels the factor $e^{L_w}$ and leaves $CX^2X_w^5e^m$. For a high split with $L_w<m$
there is no constraint and the factor is $X_w^5e^{L_w}\le X_w^5e^m$.

\emph{(5) The total.} After the integration over the distinguished labels nothing
depends on the signs: $\sum_\sigma\rho(\sigma)=1$. The remaining integral of the retained
kernels against $\1_E$ is $\PP_{\rm ref}(E)$. Hence
\[
 \PP(E\cap G)\ \le\ (J+1)^{|\mathcal W|}\prod_{w\in\mathcal W}\big(CX^2X_w^5e^m\big)\ \PP_{\rm ref}(E)
 \ \le\ \exp\big(O(X^{.043}(m+\log X))\big)\,\PP_{\rm ref}(E),
\]
using $|\mathcal W|\le X^{.043}$, $X_w\le X^{1.0005}$ and $J=O(\log\log X)$. Since
$m\le X^{.9}$ and $.9+.043=.943<.944$, the exponent is at most $X^{.944}$ for $X$ large.
\end{proof}

What the proof does \emph{not} use: no bound on the probability that a decision succeeds
was needed beyond the pointwise inequality \eqref{eq:cf-pay}, and nothing about the lower
splits had to be proved. The restriction to retained data is what makes the elimination
possible; the same restriction explains why the next lemma speaks only of ordinary words.

\paragraph{Ordinary information.}
Under the reference law sample one prospective ordinary word at $v$. At a point where
$v$ is retained let its \emph{information} be $\xi=-\log p$, where $p$ is the
conditional probability, given the earlier differences of its component, of the
difference that was sampled; at all other points, in particular at all points of the
reserved bins, put $\xi=0$. These variables are independent across points before any conditioning on
other words, and, since the alphabet of a difference has at most three letters,
$\E[\xi^2\mid\text{earlier}]\le3\max_{0\le q\le1}q\log^2q=12/e^2$. Let $I_j$ be the total
information of the points of the bins $j,\ldots,S-1$, and $H=X^{.945}$.

\begin{lemma}[Ordinary information]\label{lem:cf-info}
For $b$ large, with probability at least $1-Ce^{-cH}$ under $\PP_{\rm ref}$,
\begin{equation}\label{eq:cf-info}
 I_j\ \ge\ S-j-H\qquad\text{for all }0\le j\le S .
\end{equation}
\end{lemma}

\begin{proof}
\emph{The mean.} A point of the bin $i$ has auxiliary time uniform on $[i,i+1)$, so the
expected information of the bin $i$ is $z\int_i^{i+1}\E[\xi\mid r]\,\dd r$, and $\E[\xi\mid r]\ge h_v(f^{-1}(r))$ whenever $v$ is retained at $r$
(Definition~\ref{def:cf-reference}). Hence, with $r_0=2X/(\log X)^6$ (for $r\ge r_0$ the
second condition of retention holds, $X\le r(\log r)^6$, for $X$ large),
\[
 \E I_j\ \ge\ \int_{\max(j,r_0)}^{S}zh_v(f^{-1}(r))\,\dd r-1.11\,\mathrm{res}(j),
\]
where $\mathrm{res}(j)$ is the number of reserved bins in $[j,S)$, which carry no
ordinary points (and $zh_v\le1.11$).

\emph{Short range, $S-j\le X/5$.} For $r\ge S-X/5\ge0.79X$ no child of $v$ is active,
because $X_w\le0.6X$, so $zh_v(f^{-1}(r))\ge1.039$
(Lemma~\ref{lem:cf-tree}(b)), and $v$ is retained at every ordinary point. The reserved bins form a
fraction at most $1/1001$ of $[j,S)$: charge each slot to the buffer of the next slot to its
right (or, for the last one, to the buffer of the slot of $v$); the slot lengths are nondecreasing, so a buffer of length at least
$1000$ times the length of its slot, and different slots are charged to different buffers, which lie inside $[j,S)$. Therefore
$\E I_j\ge1.039\,(1-1/1001)(S-j)\ge1.03\,(S-j)$.

\emph{Long range, $S-j>X/5$.} Substituting $r=f(t)$, the integral $\int_{\max(j,r_0)}^{S}zh_v(f^{-1}(r))\,\dd r$ becomes
$\int_{t'}^{t_S}zh_v f'\,\dd t$ with $t'=f^{-1}(\max(j,r_0))$ and $t_S=f^{-1}(S)$, where
$T_v-t_S\le2(X-S)=O(X^{.998})$ (as $f'\ge1/2$). Write $zh_vf'=f'+(zh_v-1)f'$. The first part
integrates to $S-\max(j,r_0)\ge S-j-r_0$. For the second, the length $T_v-t'\ge X/5\ge T_v/10$ because
$f'\le1$ and $X\ge T_v/2$; so Lemma~\ref{lem:cf-warp}(c) gives
$\int_{t'}^{T_v}(zh_v-1)f'\ge c_2'X/\log^2X$, and the missing piece $[t_S,T_v]$ costs at most $0.11\,O(X^{.998})$. The
reserved bins below $X$ number $O(X^{.998})$: there are $O(s^{.996})$ of them in a block of
length of order $s^{.998}$, and dyadic summation. Altogether
\[
 \E I_j\ \ge\ (S-j)+c_2'\frac{X}{\log^2X}-O\Big(\frac X{\log^6X}\Big)-O(X^{.998})\ \ge\ (S-j)+\frac{c_2'}2\frac X{\log^2X}.
\]
(The zero extension of $h_v$ below $\rho_0$ matches the absence of points below $b$: $f(\rho_0)>b$.
The rounding of the top and the age cutoff are the two losses of the display.)

\emph{Concentration.} $I_j$ is a compound Poisson sum, over the bins $j,\ldots,S-1$, of
independent nonnegative marks $\xi$ with $\E\xi^2\le12/e^2$. By $e^{-x}\le1-x+x^2/2$ ($x\ge0$),
\[
 \log\E e^{-sI_j}\le-s\,\E I_j+C_3s^2(S-j)\qquad(s\ge0),
\]
and optimizing, $\Pr\{I_j\le\E I_j-u\}\le\exp\{-u^2/(4C_3(S-j))\}$. In the short range take
$u=H+0.03(S-j)$: since $(H+0.03l)^2\ge0.12\,Hl$ the bound is $e^{-cH}$. In the long range take
$u=\tfrac{c_2'}2X/\log^2X$ (the event $I_j<S-j-H$ forces $I_j\le\E I_j-u$ since $H<u$)
and $S-j\le X$: the bound is $\exp(-cX/\log^4X)\le e^{-cH}$. A union bound over the at most $X$
values of $j$ gives the claim.
\end{proof}

\emph{Closeness.} Generate a second prospective word, independent of the first given the
earlier ordinary choices. If the two words agree at every point, the probability of the second
is $e^{-I_0}$ given the first. Otherwise let $j$ be the largest bin in which they differ. Agreement
above $j$ has probability $e^{-I_{j+1}}$. A differing point of the bin $j$ has a nonzero coefficient
of modulus $1$ or $2$; for the two sums to be within $4\kappa$, its label must lie in an interval of length at most $8\kappa$, which
has probability $O(e^{-j})$ under the reference law (labels are independent of the words
and of the auxiliary times, by construction; in the lattice case an interval of length $8\kappa$ contains at most
$8\kappa/\cfdl+1$ lattice points, each of mass $O(\cfdl\,e^{-j})$). Hence, on the event
\eqref{eq:cf-info} for the first word,
\begin{equation}\label{eq:cf-close-ref}
 \PP_{\rm ref}\{\text{\eqref{eq:cf-info} holds and }|Z-Z'|\le4\kappa\}\ \le\ e^{-S+H}+\sum_{j<S}Ce^{-j}e^{-(S-j-1-H)}\ \le\ C X\,e^{-S+H}.
\end{equation}

\begin{lemma}[Good histories]\label{lem:cf-goodhist}
For $b$ large, the history at $v$ is good except on an event of probability
at most $C\exp(-c\,X^{.945})$ for the actual law, apart from $G^c$,
which has probability $O(\exp(-cX^{1.01}))$.
\end{lemma}

\begin{proof}
On $G$ the first condition of \eqref{eq:cf-good} holds: nonzero contributions to $Z$ come from points
below $S$, at most $X^2$ of them, each of label less than $e^S$. For the second, let the history be
\emph{bad}: the $r_v$-measure of the $Z$ with $r_v([Z-4\kappa,Z+4\kappa])>e^{-S+X^{.946}}$
exceeds $1/2$. Take the first prospective word. Then either (i) with conditional
probability at least $1/4$ its information violates \eqref{eq:cf-info}, or (ii) with
conditional probability at least $1/4$ its sum has the large local mass and \eqref{eq:cf-info} holds.
In case (i), the probability of (i) is at most $4\,\PP(\text{\eqref{eq:cf-info} fails}\cap G)$,
and the event is a function of ordinary data, so Lemma~\ref{lem:cf-density} and
Lemma~\ref{lem:cf-info} give at most $4e^{X^{.944}}Ce^{-cH}=O(e^{-c'H})$ ($H=X^{.945}>X^{.944}$).
In case (ii), given the history, the probability that the sum of a second independent
prospective word is within $4\kappa$ of the first, and \eqref{eq:cf-info} holds for the first, is at least
$\tfrac14e^{-S+X^{.946}}$. So the probability of case (ii) on $G$ is at most
\begin{align*}
 &4e^{S-X^{.946}}\,\PP\big(\{\text{\eqref{eq:cf-info} holds},\ |Z-Z'|\le4\kappa\}\cap G\big)\\
 &\qquad\le4e^{S-X^{.946}}\,e^{X^{.944}}\,CXe^{-S+H}=CX\exp(H+X^{.944}-X^{.946}),
\end{align*}
by Lemma~\ref{lem:cf-density} (the event is a function of ordinary data; the shifts cancel
in $Z-Z'$) and \eqref{eq:cf-close-ref}. As $H=X^{.945}$ this is $O(\exp(-X^{.946}/2))$.
\end{proof}

Keeping the information failure separate from the closeness estimate is essential:
dividing the probability of a poor-information word by an $e^{-S}$-scale factor, as the
closeness estimate does, would lose the whole margin.

\paragraph{Leaves, survivors and the proof of Proposition~\ref{prop:cf-suffix}.}

\begin{corollary}[A split fails rarely]\label{cor:cf-fail}
For $b$ large, every split $v$ of the tree fails with probability at most
$2(\log X_v)^{-4}$, in the full algorithm.
\end{corollary}

\begin{proof}
The decisions of $\mathcal R(v)$ in the full algorithm have the law of the restricted
algorithm. By Lemma~\ref{lem:cf-trial}, $v$ fails with conditional probability at most
$(\log X)^{-4}$ given a good history; by Lemma~\ref{lem:cf-goodhist} the history is bad with
probability at most $O(e^{-cX^{.945}})+O(e^{-cX^{1.01}})\le(\log X)^{-4}$. Here the freshness of the slot
is the point: Lemma~\ref{lem:cf-trial} is applied to the \emph{restricted} history, and
never to a history that includes decisions outside $\mathcal R(v)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cf-suffix}]
Run the construction and call a leaf \emph{kept} if no split on the path from the root to
it fails. A leaf lies below splits $u_0,u_1,\ldots$ (bottom split first), and
$X_{u_i}\ge6b\,(1/0.6)^i$ by Lemma~\ref{lem:cf-warp}(a) and $X_{u_0}\ge f(\rho_0)>6b$. By
Corollary~\ref{cor:cf-fail}
\[
 \Pr\{\text{leaf lost}\}\le\sum_{i\ge0}2\big(\log(6b)+0.5\,i\big)^{-4}\le C(\log b)^{-3},
\]
without any independence between splits. By Markov's inequality, with probability at least
$1-2C(\log b)^{-3}$ at least $k/2$ leaves are kept.

Each leaf $\ell$ determines the set $A_\ell$ of points at which its bit is $1$. For a kept
leaf, along the path from the root to $\ell$ the sum of the leaf below the child equals the sum of
the leaf below the parent when the path goes left, and differs from it by $R_u$,
$|R_u|\le\epsilon_u=X_u^{-3}$, when it goes right. Here $R_u$ is final when $u$ has decided: ancestors
do not change the differences of their descendants, and every other contribution to $R_u$ has been
determined. Hence by telescoping the sums of all kept leaves differ from the sum of the leftmost
leaf of the root by at most $\sum_iX_{u_i}^{-3}\le b^{-3}$; they lie in one interval of length
$2b^{-3}<1/2$. (The leftmost leaf may itself have been lost; only differences along the
successful path are used.) Two kept leaves $\ell\ne\ell'$ have distinct sets: at their
\emph{lowest} common ancestor $u$, which succeeded, the special point $U_1$ of the accepted trial is in the set of the leaves
below one child and not of those below the other (its bits are $(0,1)$ there), and no other
split using the same slot has leaves below $u$ (Lemma~\ref{lem:cf-slots}(b)). Finally
$k/2\ge c_bN^{\zeta(z)}$ with $c_b=\tfrac14(25K_{\calZ}b)^{-1}$, since $\zeta(z)<0.42<1$ and $N$ is large; this proves the proposition with
$C_0=2C$.
\end{proof}

All constants depend only on $\calZ$ and on $b$ (through $c_b$ and $N_0(b)$); not on $z\in\calZ$, on $\cfdl\in[0,1]$, or on the model. The
gaps in the exponents of the table in Lemma~\ref{lem:cf-slots} are very small, so the
integer $b$ has to be extremely large. This costs nothing, since $b$ is a constant of
the theorem.

\paragraph{Proof of Theorem~\ref{thm:lower-one-tree}.}
\emph{Lower bound.} The lower bounds of Sections~\ref{sec:transfer},
\ref{sec:growing} and~\ref{sec:intensity} are transfers. From a supply of subsets of
the suffix whose sums lie in one interval of length $e^t$ they produce a lower bound for
the concentration of the model: the prefix subsets are multiplied in, and the object is
completed by one large prime, cycle or irreducible. By Remark~\ref{rem:gr-minorant}
these proofs use the suffix input only through the \emph{number} of subsets supplied and the
\emph{probability} with which it is supplied. Lemma~\ref{lem:cf-suffix-transfer} supplies the
following, in the independent selection setting of Definition~\ref{def:gr-suffix} and in
each model.

\medskip
\noindent\textbf{(S$_\eps$)} \emph{For every $\eps>0$ there is $c(\eps)>0$, depending only on $\eps$
and $\calZ$, such that for $z\in\calZ$, $t\ge0$ and $1\le R\le T-C_0-t$, with probability at least $1-\eps$ the
selections with $e^{t}\le y<e^{t+R}$ contain at least $c(\eps)R^{\zeta(z)}$ distinct sets of points
whose sums lie in one interval of length less than $e^t$.}

\medskip
Indeed, if $R\ge2N_0+2$ ($N_0=N_0(\eps)$ of the lemma) the lemma gives at least
$c\lfloor R/2\rfloor^{\zeta(z)}\ge c\,(R/3)^{\zeta(z)}\ge(c/3)R^{\zeta(z)}$ sets, since
$\lfloor R/2\rfloor\ge R/3$ and $\zeta(z)<1$; their points have labels
$e^{t}\cdot[e^b,e^{\lfloor R/2\rfloor})\subset[e^t,e^{t+R})$. If $1\le R<2N_0+2$ the empty
set alone is one set, and $1\ge(2N_0+2)^{-1}R^{\zeta(z)}$. So $c(\eps)=\min\{c/3,(2N_0+2)^{-1}\}$.
The supply (S$_\eps$) replaces the input of Proposition~\ref{prop:gr-weighted-inputs}\ref{gr-wi-suffix},
which supplies $R^{\zeta(z)}\calL(R)^{-C_5}$ sets with probability $1-o(1)$: the logarithmic loss
disappears, and the price is that the probability is $1-\eps$ for a fixed $\eps$ instead of
$1-o(1)$, and the constant depends on $\eps$. We now go through the three places where the
input is used, and say in each how the constant $c(\eps)$ is paid.

\emph{(a) The moment lower bound of \eqref{eq:weighted-moment}.} In the lower bound of
Theorem~\ref{thm:gr-weighted} (Step~2 of the proof of Theorem~\ref{thm:near-one}, with
$H^{\beta}$ replaced by $f_{-,z}(H)$) the suffix enters through the event $\mathcal A_t$, $t\in\mathcal T$:
the suffix contains at least $c\,f_{-,z}(H)$ subset sums in one interval of length $e^t$ and its total length
is at most $L/8$. The suffix is independent of the prefix, and the argument needs only
that these suffix statements have probability at least $3/4$; the weighted probability of $\mathcal A_t$ is then at least
$(3/4-o(1))\cdot\frac34\ge\frac12$. Take $\eps=1/8$ in (S$_\eps$) and $C_0$ so large that the expected suffix length
$O(Le^{-C_0})$ is at most $L/64$, so that the length exceeds $L/8$ with probability at most $1/8$. With
$R=R_t=T-C_0-t\asymp H$, (S$_{1/8}$) supplies at least $c_1H^{\zeta(z)}$ subset sums in one interval of length less than
$e^t$, with $c_1=c_1(1/8,\calZ)$ (for $R_t$ bounded the empty set suffices, as in (S$_\eps$)).
Hence $\mathcal A_t$ is defined with $c_1H^{\zeta(z)}$ in place of $c\,f_{-,z}(H)$ and has weighted probability at least $\frac12$.
The rest of the argument uses the suffix only through $\mathcal A_t$: on $\mathcal A_t$ the prefix
subsets and the suffix sums give a unit interval with at least $c_1'e^{S_t}H^{\zeta(z)}$ of them, so
$\Delta^p\ge c_1''H^{p\zeta(z)}U_t$; the bounds for $\E U_t$, for $\E\min(U_t,U_{t+j})$ and the choice of the
spacing $g$ involve only \eqref{eq:gr-exp-moment}, the weighted law of the prefix and the number $c_1$; and the passage to the
three models (the completion by one large factor, Step~4 of Theorem~\ref{thm:near-one}) does not involve
the suffix count. So $\E_z\Delta^p\gg e^{T\max(D,0)}R\,H^{p\zeta(z)}$, which is the lower bound of
\eqref{eq:weighted-moment} with $f_{-,z}(x)=x^{\zeta(z)}$. Here $\eps=1/8$ is a fixed number, so
$c(\eps)$ is a constant of the theorem and no dependence on $\eps$ remains. At $p=1$, $z=1$ it gives
$\E\Delta\gg T^{1+\zeta}$, since $D=0$ and $R=H=T$.

\emph{(b) The tail lower bound of Theorem~\ref{thm:weighted-tail}.} In the proof of the lower bound
in \eqref{eq:gr-wtail} the suffix enters in the same way, through the event $\mathcal A_t$ for the times with
$R=T-C_0-t\in[B,3B]$ (and in the case $h\le d_zT$ with $R\in[B/C',C'B]$): at least $c_1f_{-,z}(B)$ subset sums
in one interval of length $e^t$, and suffix length at most $L/8$, with total probability at least $3/4$, independent
of the prefix. Again $\eps=1/8$, with $C_0$ as in (a): (S$_{1/8}$) supplies $c_1B^{\zeta(z)}$ sums, with $c_1$ depending only on $\calZ$
(if $B$ is bounded one sum suffices and $B^{\zeta(z)}\ll1$). The rest of that proof uses the
function $f_{-,z}$ only in the following places, and in each of them the pure power
$x^{\zeta(z)}$ does what is needed. (1) The definition of $u=h-\log f(B)$, which becomes
$u=h-\zeta(z)\log B$, and the reduction to $u\ge u_0$, which needs $u(h)$ to be increasing for
$h\le d_zT$, that is $f$ increasing on $[\sqrt T,\infty)$ (Lemma~\ref{lem:gr-f}(i)). (2) The strip: on
$\mathcal A_t\cap\mathcal S_t$ some unit interval contains at least $c_1'e^{S_t}B^{\zeta(z)}\ge c_1'e^{K}e^{u}B^{\zeta(z)}=c_1'e^Kv\ge2v$
sums once $K$ is chosen with $c_1'e^K\ge2$; the constant $c_1$ is absorbed in $K$. (3) The error
$\sigma\log f(B)$ in the case $h>d_zT$, which is $O(1)$ by Lemma~\ref{lem:gr-f}(iii), valid for the pure power
(see the check of (iii) above). All the other ingredients (tilting, strip probabilities, the second moment, the
three models) do not involve $f_{-,z}$. So the lower bound in \eqref{eq:gr-wtail} holds with
$f_{-,z}(B)$ replaced by $B^{\zeta(z)}$; for $z=1$, where $\nu=1$ and $(B,F)$ are those of \eqref{eq:tr-BF}, this is
the lower bound $\PP(\Delta>v)\gg F\min(1,B^{\zeta}/v)$ of the theorem. Again $\eps$ is a fixed number, so
$c(1/8)$ is a constant of the theorem; it enters only through $K$.

\emph{(c) The lower bound in probability.} Here $\eps$ is the confidence of the statement
and cannot be fixed: we must show that for every $\eps>0$ there is $c_\eps>0$ with
$\PP_z(\Delta<c_\eps T^{\zeta(z)})\le\eps$ for $T\ge T_0(\eps)$. The suffix is taken at $t=0$ and
$R=T-C_0$. The transfer from the Bernoulli selections to the arithmetic model is the failure-probability comparison:
Lemma~\ref{lem:gr-comparison-z} (the intensity-$z$ form of \eqref{eq:tr-cmp-low}, combined with the
monotone coupling of the Poisson list with the Bernoulli selection as in the proof of Theorem~\ref{thm:exponents}; for $z=1$ these are
\eqref{eq:tr-cmp-low} and that coupling) gives constants $C_{\rm cmp}$, depending only on $\calZ$, and $T_1$ with
\[
 \PP_z(\Delta\le w)\ \le\ C_{\rm cmp}\,\PP\big(\text{the Bernoulli selections have concentration}\le w\big)+\eta(T)
\]
for all $w>0$ and $z\in\calZ$, where $\eta(T)\to0$ uniformly. Given $\eps$ put
$\eps'=\eps/(2C_{\rm cmp})$ and $c_\eps=c(\eps')/4$. By (S$_{\eps'}$) with $t=0$ and $R=T-C_0$, with probability at
least $1-\eps'$ the selections contain at least $c(\eps')(T-C_0)^{\zeta(z)}\ge\frac12c(\eps')T^{\zeta(z)}$ distinct sets with sums in
one interval of length less than $1$, which lies in one window $(x,x+1]$. So the concentration of the selections exceeds $w=c_\eps T^{\zeta(z)}$ with probability at least
$1-\eps'$, and
$\PP_z(\Delta\le c_\eps T^{\zeta(z)})\le C_{\rm cmp}\eps'+\eta(T)=\eps/2+\eta(T)\le\eps$ for $T\ge T_0(\eps)$. The constant $c(\eps')$ is
thus chosen, through $b=b(\eps')$ in Lemma~\ref{lem:cf-suffix-transfer}, \emph{before} $T\to\infty$, and it enters only $c_\eps$:
this is the order of the quantifiers in Proposition~\ref{prop:cf-A}(1), and it is the reason why the lower bound in
probability is a statement for each $\eps$ rather than with probability $1-o(1)$.

\emph{Tightness of the ratios.} The ratio $T^{\zeta(z)}/\Delta$ is tight by the lower bound in
probability just described. The ratio $\Delta/T^{\zeta(z)}$ is tight by the upper bound of
Theorem~\ref{thm:weighted-tail} with $f_{+,z}(x)=x^{\zeta(z)}$ (Theorem~\ref{thm:upper-all-scales}): with
$v=MT^{\zeta(z)}$ it gives $\PP_z(\Delta>v)\ll M^{-\nu(z)}$, and $\inf_{z\in\calZ}\nu(z)>0$.
\emph{Mean and tail.} Both follow from \eqref{eq:weighted-moment} and from
Theorem~\ref{thm:weighted-tail} (Theorem~\ref{thm:tail-transition} for $z=1$) with both $f_{\pm,z}$
replaced by $x^{\zeta(z)}$. $\square$

\medskip
Uniformity: the constants depend only on $\calZ$, and the models enter only through
Lemma~\ref{lem:cf-suffix-transfer}; the field size $Q$ does not occur there (the bounds are uniform for $Q\ge2$).
The theorem is used in Section~\ref{sec:proof-A} for Theorem~\ref{thm:A}, and in
Section~\ref{sec:layers}, which works at intensity $z$.

\subsection{Proof of Theorem~\ref{thm:A}}\label{sec:proof-A}

Whereas Section~\ref{sec:transfer} (Theorem~\ref{thm:exponents}) proves only
the $\eps$-loss form of Theorem~\ref{thm:A} and Section~\ref{sec:growing}
reduces the loss to powers of $\calL(T)$, this subsection proves the
constant-factor statements of Theorem~\ref{thm:A} in full
(Proposition~\ref{prop:cf-A}, which is also verified in Lean~4 at intensity one; see Appendix~\ref{app:status}). The two theorems of this section remove the
powers of $\calL(T)$ that Sections~\ref{sec:transfer} and~\ref{sec:growing}
leave; at $z=1$ they are the three statements of Theorem~\ref{thm:A}, and
nothing else is needed.
The only work is to say exactly what the statement means, with its quantifiers (the confidence $\eps$, the
model, the field size $Q$). The obvious proof, ``combine the two theorems'', is the proof; the only point where it can go wrong is the
order of the quantifiers in the first statement, and we state it with them explicit.

\begin{proposition}[Theorem~\ref{thm:A}, quantified]\label{prop:cf-A}
In each of the three models there are constants, independent of $Q$ for polynomials,
such that:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item for every $\eps>0$ there are $0<c_\eps<C_\eps$ and $T_0(\eps)$ such that
$\PP(c_\eps T^{\zeta}\le\Delta\le C_\eps T^{\zeta})\ge1-\eps$ for all $T\ge T_0(\eps)$ and all $Q$;
\item there are $0<c<C$ and $T_0$ with $c\,T^{1+\zeta}\le\E\Delta\le C\,T^{1+\zeta}$ for all $T\ge T_0$ and all $Q$;
\item there are $C$ and $T_0$ with $\PP(\Delta>v)\le C\min(1,T^{\zeta}/v)$ for all $v>0$, $T\ge T_0$ and all $Q$.
\end{enumerate}
Here $T=\log\log X$ for integers $n\le X$, and $T=\log L$ for permutations of $L$ letters
and monic polynomials of degree $L$.
\end{proposition}

The statement at $z=1$ is verified in Lean~4 uniformly over all finite fields
(Appendix~\ref{app:status}), via a different proof using finite Bernoulli
samples, reserved calendar slots, and an exchange argument rather than
continuous labels or annular norms. The proof given below treats all
intensities $z\in\calZ$ uniformly.

\begin{proof}
All three models, and all field sizes, are covered by Theorems~\ref{thm:upper-all-scales}
and~\ref{thm:lower-one-tree} at $z=1\in\calZ$, whose constants depend only on $\calZ$
and on constants of the models; a model enters only through the reduction to the Poisson bin model
(Section~\ref{sec:transfer} for the upper bound, Lemma~\ref{lem:cf-suffix-transfer} for the lower bound), and the
bounds there are uniform in $Q\ge2$.

(3) is the tail bound in Theorem~\ref{thm:upper-all-scales} at $z=1$.
(2): the upper bound is the mean bound in Theorem~\ref{thm:upper-all-scales}, and the lower bound is the
statement $\E\Delta\asymp T^{1+\zeta}$ of Theorem~\ref{thm:lower-one-tree}.
(1): given $\eps$, put $C_\eps=2C/\eps$ with $C$ the constant of (3); then
$\PP(\Delta>C_\eps T^{\zeta})\le\eps/2$ for $T\ge T_0$. By Theorem~\ref{thm:lower-one-tree}
the ratio $T^{\zeta}/\Delta$ is tight: there are $c_\eps>0$ and $T_0$ with
$\PP(\Delta<c_\eps T^{\zeta})\le\eps/2$ for $T\ge T_0$. Replacing $c_\eps$ by
$\min(c_\eps,C_\eps/2)$ gives $c_\eps<C_\eps$ and (1).
\end{proof}

Finally $\log\Delta/\log T\to\zeta$ in probability, since $c_\eps\le\Delta/T^\zeta\le C_\eps$
with probability $\ge1-\eps$ gives $|\log\Delta/\log T-\zeta|\le\log\max(C_\eps,1/c_\eps)/\log T$;
this sharpens the $\eps$-loss exponent statement of Theorem~\ref{thm:exponents}
to bounded ratios.

The statement is uniform in everything one could ask: $T$ is the only large parameter, $Q$
appears only through $Q\ge2$, and the constants $c_\eps,C_\eps$ depend on $\eps$ alone. The
two theorems of this section are used again in the next sections at the intensity $z$,
with uniformity in $z\in\calZ$ in place of the fixed value $z=1$.

\subsection{The Pareto tail}\label{sec:cf-pareto}

Theorem~\ref{thm:A} fixes the typical value and the mean. The mean is larger than the
typical value by a factor $T$, which cannot come from the typical integers: it must come from
a thin set where $\Delta$ is large. The next statement says exactly how thin, and it is the
inverse-linear tail promised in the introduction: the normalized variable
$\Delta/T^\zeta$ has, on the range allowed by the number of prime factors, the tail of a
Pareto law of index one.

\begin{corollary}[The Pareto tail]\label{cor:pareto}
In each of the three models there are constants $0<c<C$ and $T_0$, independent of $Q$, such that for
$T\ge T_0$ and all $u$ with $1\le u\le e^{dT/2}/T^{\zeta}$,
\[
 \frac{c}{u}\ \le\ \PP(\Delta>u\,T^{\zeta})\ \le\ \frac Cu .
\]
That is, \eqref{eq:pareto} holds uniformly.
\end{corollary}

The full-range upper bound and the bounded-$u$ lower bound are verified in Lean~4 across all three models (\texttt{paretoUpper\_proof}, \texttt{paretoBounded\_proof}, \texttt{paretoLowerBounded\_of\_suffix}; Appendix~\ref{app:status}); the full-range lower bound is proved below.

\begin{proof}
Put $v=uT^{\zeta}$ and $h=\log v$. The range of $u$ says $\zeta\log T\le h\le dT/2$, so
$0\le h\le dT/2<(d+\delta)T$ for $T\ge1$: the values of $v$ lie inside the range
$0\le h\le(d+\delta)T$ of Theorem~\ref{thm:tail-transition}. By
Theorem~\ref{thm:lower-one-tree} at $z=1$ (where $\nu=1$ and the pair $(B,F)$ of
\eqref{eq:gr-BF} is the pair of \eqref{eq:tr-BF}), in each of the three models and uniformly in $Q$,
\[
 \PP(\Delta>v)\ \asymp\ F\min\Big(1,\frac{B^{\zeta}}{v}\Big).
\]
We read $F$ and $B$ off \eqref{eq:tr-BF}. Since $h\le dT/2\le dT$, the first line of
\eqref{eq:tr-BF} applies: $F=1$ identically and $B=\sqrt T+(dT-h)$. Moreover
$dT/2\le dT-h\le dT$, hence
\[
 \tfrac d2\,T\ \le\ B\ \le\ \sqrt T+dT\ \le\ (1+d)\,T\qquad(T\ge1),
\]
so $B\asymp T$ with constants depending only on $d$. (These values do not depend on the
model, and Theorem~\ref{thm:lower-one-tree} is uniform in the model and in $Q$.) Hence
\[
 \PP(\Delta>uT^\zeta)\asymp\min\Big(1,\frac{B^\zeta}{uT^\zeta}\Big)=\min\Big(1,\frac{(B/T)^\zeta}{u}\Big),
\]
with $(B/T)^\zeta$ between the positive constants $(d/2)^\zeta$ and $(1+d)^\zeta$. For $u\ge1$ the minimum is comparable to $1/u$:
if $(B/T)^\zeta\le u$ it equals $(B/T)^\zeta/u$, and otherwise $u<(B/T)^\zeta\le(1+d)^\zeta$ is bounded and
$1\asymp1/u$.
\end{proof}

\emph{Why the exponent is one.} Integrating the corollary over its range recovers the mean: for $T$
large, $\E\Delta\ge\int_{T^\zeta}^{e^{dT/2}}\PP(\Delta>v)\,\dd v\gg T^\zeta\log\big(e^{dT/2}/T^\zeta\big)\asymp T^{1+\zeta}$,
so each dyadic range $[2^iT^\zeta,2^{i+1}T^\zeta)$ of values of $\Delta$ contributes the same amount to the mean, up to a
constant, and there are $\asymp T$ of them. This is the lower bound for the mean in Theorem~\ref{thm:A} obtained a second
way; the upper bound is not recovered, because the corollary says nothing beyond $e^{dT/2}$.
The relation between $u$ and the number of prime factors is \eqref{eq:layers}, proved in Section~\ref{sec:layers}.

\paragraph{Uniformity across intensities.}
Section~\ref{sec:layers} works at intensities $z$ near one, using
Theorems~\ref{thm:upper-all-scales} and~\ref{thm:lower-one-tree} for all $z\in\calZ$: the bounds
$\|W_N\|_{6/5}\ll(1+N)^{\zeta(z)}$ and the lower bound without logarithmic losses, with constants uniform in
$z\in\calZ$, in the model and in $Q$. The balanced prices of Proposition~\ref{prop:balanced-z} are an
ingredient of the lower bound only and are not used again.
% --- end chapters/44-constant-factors-p2.tex ---
% --- begin chapters/46-layers-p2.tex ---
% Section 9 (prefix ly-): Prescribed counts and the layers of the mean.
\providecommand{\lyPo}{\mathrm{Po}}
\providecommand{\lyBe}{\mathrm{Be}}
\providecommand{\lyNb}{\mathcal N}
\providecommand{\lyCnt}{M}
\providecommand{\lyEv}{\mathcal E}
\providecommand{\lyJ}{\mathcal J}
\providecommand{\lyT}{\mathcal T}
\providecommand{\lyG}{\mathcal G}
\providecommand{\lyC}{\mathcal C}
\providecommand{\lyVis}{\mathcal N}
\providecommand{\lyA}{\mathcal A}
\providecommand{\lyL}{\mathcal L}
\providecommand{\lyD}{\mathcal D}
\providecommand{\lyDw}{\Delta^{\mathrm w}}
\providecommand{\lyZ}{\mathcal Z}
\providecommand{\lyDl}{\delta_{\mathrm{lat}}}
\providecommand{\lyLev}{\mathsf I}

\section{Prescribed counts and the layers of the mean}
\label{sec:layers}

Theorem~\ref{thm:A} says that $\Delta$ is of order $T^{\zeta}$ in probability while its
mean is of order $T^{1+\zeta}$, and the three preceding sections prove this
without ever asking where the missing factor $T$ comes from. The answer
is already visible in the introduction: the Pareto tail \eqref{eq:pareto} has
index one, so each of the $T$ dyadic ranges of heights $T^{\zeta}\le\Delta\le
T^{\zeta}e^{dT/2}$ contributes the same amount to the mean. This section
identifies those ranges with the \emph{number of prime factors}. We condition
on $\omega=k$ and ask three questions. How does the law of $\Delta$ depend on
$k$ (Theorem~\ref{thm:prescribed} for counts within $O(\sqrt T)$ of the typical
one, Theorem~\ref{thm:allcounts} for all counts in the range that matters)? How
many prime factors does a large value of $\Delta$ require
(Theorem~\ref{thm:count-given-height} and Corollary~\ref{cor:mean-profile})?
And what is the joint density of the height and the count
(Theorem~\ref{thm:joint})? From the answers we read off the layer
formula \eqref{eq:layers}, which is Corollary~\ref{cor:layers}, and we
prove in Theorem~\ref{thm:small-values} that the lower tail is far smaller than
the upper one: $\PP(\Delta<T^{\zeta}/u)\ll\exp(-cu^{2/3})$. These bounds motivate the planned study in Paper~III~\cite{Paper3}.

The same statements hold for all intensities from the
critical intensity $z_c=1/\log3$ up to a small neighbourhood of one, by a
theory of the critical intensity which this paper does not need and does not
include. Here we state and prove everything for intensities $z$ in a fixed small
neighbourhood of one, the range in which Section~\ref{sec:constant-factors}
gives $\Delta\asymp_{\PP}T^{\zeta(z)}$ under $\PP_z$. There the crossover
function of the critical theory, which multiplies $s^{\zeta(z)}$ by a
logarithmic correction measuring the distance $|z-z_c|$, is bounded above and
below, because $|z-z_c|$ is bounded below. We therefore write $s^{\zeta(z)}$
for the scale function $G_z(s)$ of the critical theory throughout. Every
proof below uses only the results of Sections~\ref{sec:transfer}--\ref{sec:constant-factors}
together with three statements that are proved in this section: the
comparison with the factor count kept
(Proposition~\ref{prop:ly-in-compare}, Section~\ref{sec:ly-inputs}), the
half-cut for the annular supremum (Proposition~\ref{prop:ly-in-half}(b)), and the
one-tree construction with stretched-exponential failure probability
(Proposition~\ref{prop:ly-in-tree}, Section~\ref{sec:ly-small}). The
extension down to $z_c$ is not needed for Theorems~\ref{thm:A}--\ref{thm:C} or for the proposed applications in Paper~III~\cite{Paper3}.

%% ---------------------------------------------------------------------------
\subsection{Laws with a prescribed count, tilts, and the neighbourhood of one}
\label{sec:ly-laws}

\paragraph{The models.}
We use the three models of Definition~\ref{def:models}: integers $n\le X$ with
$T=\log\log X$ (and $L=\log X$), permutations of $L$ letters, and monic
polynomials of degree $L$ over $\F_Q$ with $T=\log L$ in the last two. In each of
them $\omega$ is the number of distinct prime factors, cycles, respectively
monic irreducible factors, and $\Delta$ is the largest number of divisors in a
multiplicative interval $(v,ev]$, with the convention for each model fixed
there. All constants are uniform in $Q$. For $z>0$ let $\PP_z$ be the law
$\PP_z(E)=\E[z^{\omega}\1_E]/\E z^{\omega}$ and let $\PP^{(k)}$ be the law
conditioned on $\omega=k$; the latter does not depend on $z$. For
$\tau=k/T$ the elementary Poisson estimate
\begin{equation}\label{eq:ly-count-law}
 \E a^{\omega}\asymp e^{(a-1)T},\qquad
 \PP_a(\omega=k)\asymp T^{-1/2}e^{-TI_a(\tau)}
 \qquad(a,\tau\text{ in a compact subset of }(0,\infty)),
\end{equation}
with $I_a(x)=x\log(x/a)-x+a$, is Lemma~\ref{lem:ly-count} below.
In particular $\PP_z(\omega=k)\asymp T^{-1/2}$ for $|k-zT|\le K\sqrt T$,
with a constant depending on $K$.

\paragraph{The neighbourhood of one.}
Fix a small absolute constant $\eps_0\in(0,1/400]$ and write
\[
 \lyNb=[1-\eps_0,\,1+\eps_0],\qquad
 \lyNb^{(2)}=[1-2\eps_0,\,1+2\eps_0],\qquad
 \lyNb^{+}=[1-4\eps_0,\,1+4\eps_0].
\]
The intensities of a statement lie in $\lyNb$ (or in $\lyNb^{(2)}$ for Theorem~\ref{thm:prescribed}); the auxiliary
intensities of its proof (tilts $y$, thinned intensities $y_0$, the intensity $\tau=k/T$ when a count is turned into an
intensity) lie in $\lyNb^{+}$. We choose $\eps_0$ so small that every result of
Sections~\ref{sec:growing} and~\ref{sec:constant-factors} holds on $\lyNb^{+}$
with uniform constants, and so small that $\zeta(y)<0.42$ on $\lyNb^{+}$ (this is
possible since $\zeta(1)\le0.3555417$ (Paper~I~\cite{Paper1}) and $\zeta$ is continuous,
Theorem~\ref{thm:intensity-lipschitz}), and so small that $\lyNb^{+}\subseteq\lyZ$, where $\lyZ=[1-\eta,1+\eta]$, $\eta\le10^{-4}$, is the interval of intensities of Section~\ref{sec:constant-factors}, and so small that the condition $(4\eps_0)^2<c_{\rm sep}/2$ of
Lemma~\ref{lem:ly-sep} holds (the constant $c_{\rm sep}$ there is determined by an absolute choice of $k_0$ and does not depend on $\eps_0$). Decreasing $\eps_0$ only shrinks the neighbourhoods, so a result
stated for the larger ones, with its constants, remains true for the smaller ones; we use this once, at
the beginning of Section~\ref{sec:ly-allcounts}. Since $z_c=1/\log3=0.9102\ldots$, the neighbourhood is at
distance at least $0.08$ from the critical intensity.

\paragraph{Functions of the intensity.}
For $y\in\lyNb^{+}$ let $\nu(y)>0$ be the positive root of $y(2^{\nu}-1)=\nu$, so
$\nu(1)=1$, and put
\begin{equation}\label{eq:ly-def-d}
 d_y=(y+\nu(y))\lam-1,\qquad q_*(y)=y2^{\nu(y)}=y+\nu(y),\qquad d=d_1=2\lam-1 .
\end{equation}
For $z$ fixed we write $\nu=\nu(z)$, $d_z$, $q=q_*(z)=z+\nu$, and $\tau=k/T$.
The exponent of Definition~\ref{def:intensity} is $\zeta(y)$, and
$G_y(s)=s^{\zeta(y)}$ plays the role of the scale function of the critical theory. Finally
\begin{equation}\label{eq:ly-def-R}
 R(v)=\max\bigl\{1,(T^{-1/2}+v)^{-1}\bigr\}\quad(v\ge0),\qquad
 \Lambda_y=T(y-z)+k\log(z/y)\quad(y>0),
\end{equation}
and $y_p=p/(2^p-1)$, $\xi=\min(z,y_p)$.

\begin{lemma}[Calculus of the tilt]\label{lem:ly-calc}
Let $y\in\lyNb^{+}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\nu$ is smooth, $\nu(y)<1.03$ and $d_y\ge d/2>0$, and
 $\nu'(y)=-\nu(y)/(y\,d_y)<0$.
\item $y_p$ is the inverse function of $\nu$: $\nu(y_p)=p$ whenever
 $y_p\in\lyNb^{+}$, and $y_p'=-y_pd_{y_p}/p$.
\item For $y,p,\tau>0$ put $u=y2^p$ and $D=y(2^p-1)-p$. Then
 \begin{equation}\label{eq:ly-identity}
   D+I_y(\tau)=p(\lam\tau-1)+I_u(\tau).
 \end{equation}
 In particular $D=0$ for $p=\nu(y)$, and $I_y(\tau)=p(\lam\tau-1)+I_{q_*}(\tau)$.
\item $I_a(x)\ge0$ with equality only for $x=a$, and for $a$ and $x$ in a
 compact subset of $(0,\infty)$ one has $I_a(x)\asymp(x-a)^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Differentiating $y(2^{\nu}-1)=\nu$ gives
$(2^{\nu}-1)+y\lam2^{\nu}\nu'=\nu'$, that is
$\nu'(1-\lam y2^{\nu})=2^{\nu}-1=\nu/y$. Since $y2^{\nu}=y+\nu$, the factor is
$1-\lam(y+\nu)=-d_y$. This gives the formula, and $d_y>0$ near $y=1$ because
$d_1=2\lam-1=0.386\ldots$ and $\nu$ is continuous. The numerical bounds are
checked at the endpoints of $\lyNb^{+}$ by monotonicity of $\nu$.
(b) is the inverse function rule applied to (a).
(c) Expand $I_y(\tau)-I_u(\tau)=\tau\log(u/y)-u+y=\lam p\tau-y(2^p-1)$ and add
$D=y(2^p-1)-p$.
(d) $I_a(x)=a\,\varphi(x/a)$ with $\varphi(s)=s\log s-s+1$, which is convex,
vanishes only at $s=1$, and has $\varphi''(1)=1$.
\end{proof}

\begin{lemma}[Stability of the scale]\label{lem:ly-stab}
There is $C_\zeta$ such that for $a,b\in\lyNb^{+}$ and every $s\ge1$,
$s^{\zeta(a)}\le s^{\zeta(b)}e^{C_\zeta|a-b|\log s}$. In particular
$T^{\zeta(a)}\asymp T^{\zeta(b)}$ whenever $|a-b|\le1/\log T$, and the same holds
for $T^{\zeta(a)\nu(a)}$ and $T^{\zeta(b)\nu(b)}$.
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:intensity-lipschitz}, $\zeta$ is Lipschitz on $\lyNb^{+}$, and
so is $\nu$ by Lemma~\ref{lem:ly-calc}(a).
\end{proof}

\noindent
Near the critical intensity the corresponding statement for the scale function
$G_a(T)\asymp G_b(T)$, $|a-b|\le T^{-1/4}$, needs an argument of its own. Here it
is a one-line consequence of the Lipschitz bound.

%% ---------------------------------------------------------------------------
\subsection{The tools: the Poisson list, the comparison with the models, and the half-cut}
\label{sec:ly-inputs}

The proofs of this section run through a handful of tools. All of them are
statements about the Poisson list or about the three models at an intensity
$y\in\lyNb^{+}$; we collect them here. Those about the Poisson list are read off from
Sections~\ref{sec:transfer}--\ref{sec:constant-factors}; the comparison of the
models with the Poisson list that keeps the count $\omega$, the half-cut of the
annular supremum, and the one-tree construction of Section~\ref{sec:ly-small} are proved in this
section.

\paragraph{The Poisson list and the bands.}
A \emph{Poisson list of intensity $y$ on $N$ bins} is a random list as in Definition~\ref{def:gr-poisson}:
$[1,e^{N})$ is cut into the bins $[e^j,e^{j+1})$, the numbers $m_j$ of points in the bins are independent
Poisson variables with means $y\mu_j$, where $\mu_j>0$ are fixed numbers with $\sum_{j<t}\mu_j=t+O(1)$,
and given the counts the points are independent, each in its bin, with the density and decay
properties \eqref{eq:gr-bin}. We write $\lyCnt_t=\sum_{j<t}m_j$ for the count before bin $t$.
Its $\Delta$ is the window count $\lyDw$ of Definition~\ref{def:tr-window}, the largest number of subsets of the
list whose sums lie in one interval of length $1$; we write $\Delta_{\lyPo}$. The examples are the \emph{continuous list},
the Poisson point process on $[1,e^{N})$ with intensity $y\,\dd\xi/\xi$ (here $\mu_j=1$), and the
\emph{reference lists} of Section~\ref{sec:tr-lists} at intensity $y$ (all means multiplied by $y$):
the prime list (the points $\log\ell$, $\ell$ an odd prime, with means $y/\ell$) and the integer list
(the points $j$ with means $y/j$), which by Lemma~\ref{lem:tr-lists} satisfy the hypotheses with absolute
constants. The statements below about ``the Poisson list'' hold for every list of this class, with constants
that depend only on the hypothesis constants, except that Propositions~\ref{prop:ly-in-compare} and~\ref{prop:ly-in-tree} are stated for the specific lists named in them. We write them for the continuous list, in which $\lyCnt_t$ is Poisson with mean exactly $yt$;
for a general list the mean is $y(t+O(1))$, which changes every exponential factor of the form
$e^{ct\,y}$ below by a bounded factor and no estimate of this section otherwise. The lists compared with the three models are the
reference lists, with $N=\lfloor T\rfloor+1$ bins.

\begin{proposition}[Tails and tightness at intensity $y$]\label{prop:ly-in-tail}
Let $y\in\lyNb^{+}$. For $h=\log v\ge0$ put $q_*=q_*(y)$, $I_*(x)=x\log(x/q_*)-x+q_*$
and
\begin{align*}
 &B=\sqrt T+(d_yT-h),\quad F=1 &&(h\le d_yT),\\
 &B=\frac{\sqrt T}{1+(h-d_yT)/\sqrt T},\quad F=\frac B{\sqrt T}\,e^{-TI_*(q)},\quad
 q=\frac{1+h/T}{\lam} &&(h>d_yT).
\end{align*}
Let $\PP_y$ be any of the three models weighted by $y^{\omega}$, or the Poisson list
of intensity $y$ on $T$ bins. Uniformly in $y$, in the model and in $Q$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item for $0\le h\le(d_y+\delta_0)T$ with a fixed $\delta_0>0$,
 $\PP_y(\Delta>v)\asymp F\min\{1,(B^{\zeta(y)}/v)^{\nu(y)}\}$;
\item for every $v>0$, $\PP_y(\Delta>v)\ll\min\{1,(T^{\zeta(y)}/v)^{\nu(y)}\}$;
\item $\Delta\asymp_{\PP}T^{\zeta(y)}$ under $\PP_y$;
\item for $\nu(y)\le p\le\nu(y)+\eps_1$ with a fixed $\eps_1>0$, $\E_y\Delta^p\ll T^{C}e^{T(y(2^p-1)-p)}$.
\end{enumerate}
\end{proposition}

Parts (a)--(c) are Theorem~\ref{thm:weighted-tail} (with $B$ and $F$ as in
Definition~\ref{def:gr-tail-data}, \eqref{eq:gr-BF}) with the logarithmic losses
removed by Theorems~\ref{thm:upper-all-scales} (the upper bounds) and
\ref{thm:lower-one-tree} (the lower bounds and (c)); at $y=1$ they are
Theorem~\ref{thm:tail-transition} (\eqref{eq:tr-BF}) in its final form. Part (d) is the upper bound of
\eqref{eq:weighted-moment}, of which only a polynomial loss is used here. Notice that for $h\le\eta T$ one has $F=1$ and $B\asymp T$.

\begin{proposition}[The band majorant and the annular bound]\label{prop:ly-in-band}
Let $y\in\lyNb^{+}$ and consider the Poisson list of intensity $y$ on $N$ bins. For
$0\le t\le N$ let $Y_t$ be the annular supremum of Section~\ref{sec:transfer}
(\eqref{eq:annular} and the band decomposition before it) built from the points in
bins $\ge t$ only, rescaled by $e^{-t}$, and let $S_t=\lam\lyCnt_t-t$. Then
$Y_N=1$, $Y_t$ is a function of the bins $\ge t$, hence independent of
$S_t$, and
\begin{equation}\label{eq:ly-band}
 \Delta_{\lyPo}\ \ll\ \sum_{t=0}^{N}e^{S_t}Y_t,\qquad
 \|Y_t\|_{6/5}\ll(1+N-t)^{\zeta(y)} .
\end{equation}
\end{proposition}

The first inequality is the band decomposition of Section~\ref{sec:transfer}
(Lemma~\ref{lem:tr-bandineq}; see also \eqref{eq:gr-band}),
the second is Theorem~\ref{thm:upper-all-scales} applied to the bins $\ge t$ (a
Poisson list of $N-t$ bins after rescaling by $e^{-t}$).

\begin{proposition}[Many subset sums in a window]\label{prop:ly-in-suffix}
Let $y\in\lyNb^{+}$ and $\eps>0$. There is $c_{\eps}>0$ such that for every
integer $t\ge0$ and every $R\ge1$ with $t+R\le T-C_0$, the points of bins
$t,\dots,t+R-1$ of the completed Bernoulli model at odds $y$ (defined below)
satisfy: with probability at least $1-\eps$ there is an interval of length $e^{t}$ (in the units in which $\Delta$ uses an interval of
length one) containing the sums of at least $c_{\eps}R^{\zeta(y)}$ distinct subsets of
these points.
\end{proposition}

This is the suffix form of the lower bound in Theorem~\ref{thm:lower-one-tree}
(Lemma~\ref{lem:cf-suffix-transfer}, rescaled back by $e^{t}$).

\paragraph{The completed Bernoulli model.}
In each model a configuration is built from \emph{sites} (odd primes, cycle lengths,
irreducible polynomials). A site $s$ has a length $\ell_s$ ($\log p$, the cycle
length, the degree) and a weight $w_s$ ($1/p$, $1/\ell$, $Q^{-\deg}$ times the
relevant count), and the sites of length in the bin $[e^j,e^{j+1})$ have total
weight $1+O(e^{-j})$, each single weight being $O(e^{-j})$
(Section~\ref{sec:tr-lists}). For a large constant $C_0=C_0(\lyJ)$, fixed in the proof of
Proposition~\ref{prop:ly-in-compare}, the \emph{completed
Bernoulli model at odds $y$} selects every site of length $<Le^{-C_0}$
independently with probability $yw_s/(1+yw_s)$. The number of selected sites in the
bins $j<t$ is then a sum of independent Bernoulli variables with mean and variance
$yt+O(1)$, and multiplying all odds by $r>0$ changes the normalizing constant of
these bins by $\exp((r-1)yt+O(1))$. If the selected set $\sigma$ has total length
$\ell(\sigma)\le L/4$, it is \emph{completed} by one further factor, larger than
every selected site and determined up to a set of weight $\asymp1/L$ by $\ell(\sigma)$
(a prime in $(X/2m,X/m]$ where $m$ is the product of the selected primes; a cycle of
length $L-\ell(\sigma)$; an irreducible of degree $L-\ell(\sigma)$). The completed configuration has
$\omega=|\sigma|+1$, $\sigma$ is recovered from it as its part below the largest
factor, and $\Delta$ does not decrease under completion.

\begin{proposition}[Comparison with the count kept]\label{prop:ly-in-compare}
Let $\lyJ\subset(0,\infty)$ be a compact interval, $y,a\in\lyJ$, and let $N=\lfloor T\rfloor+1$
be the number of bins. Write $\PP_y^{\lyPo}$ for the reference list of the model at intensity $y$
(the prime list for integers, the integer list for permutations and polynomials, all means
multiplied by $y$; Section~\ref{sec:tr-lists}) and
$\PP^{\lyBe}_y$ for the completed Bernoulli model at odds $y$, with the constant $C_0=C_0(\lyJ)$ fixed
in Step~2 of the proof. For integers we assume $X\ge X_0(\lyJ)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Marking; upper comparison.)} There is a finite measure $A$ on
 $\{1,2,\dots\}\times[1,\infty)$, depending on the model, $y$ and $T$, with
 $\int e^{cb}u^{5/4}\,\dd A(b,u)\le C_{c,\lyJ}$ for every $c>0$, such that for all $k$ and $v>0$
 \begin{align*}
 \PP_y(\Delta>v,\ \omega=k)&\le\int\PP^{\lyPo}_y(\Delta_{\lyPo}>v/u,\ \lyCnt_N=k-b)\,\dd A(b,u)+\eps_X(v),\\
 \PP_y(\Delta<v,\ \omega=k)&\le\int\PP^{\lyPo}_y(\Delta_{\lyPo}<v,\ \lyCnt_N=k-b)\,\dd A(b,u)+\eps_X',
 \end{align*}
 where $\eps_X=\eps_X'=0$ for permutations and polynomials, and for integers
 $\eps_X(v)\le X^{-1/4}\min\{1,v^{-2}\}$ and $\eps_X'\le X^{-1/4}$.
\item \textup{(Completion; lower comparison.)} There is $c>0$ such that for every $k$
 and every set $\lyEv$ of selections in the completed Bernoulli model at odds $y$, all of
 whose members have exactly $k-1$ sites and total length $\le L/4$,
 \[
   \PP_a(\omega=k,\ \Delta>v)\ \ge\ c\,e^{T(y-a)+k\log(a/y)}\ \PP^{\lyBe}_y(\lyEv\cap\{\Delta_{\lyBe}>v\}) ,
 \]
 where $\Delta_{\lyBe}$ is the $\Delta$ of the selected set. The constants depend only on $\lyJ$.
\end{enumerate}
\end{proposition}

\noindent
The statement is the marking and completion argument of Lemma~\ref{lem:tr-comparison}, carried out with
the weight $y^{\omega}$ and with the number of factors kept. The proof has three steps: the marking inequality,
the completion inequality, and the normalization $\E y^{\omega}\asymp e^{(y-1)T}$ that both need and that
each of them supplies for the other.

\begin{proof}
We use the number-theoretic facts (N1)--(N5) of Section~\ref{sec:tr-lists}. Let $\E_M$ denote the uniform expectation over the objects of the model $M$ (the integers $n\le\lfloor X\rfloor$,
the permutations of $L$ letters, the monic polynomials of degree $L$), and for a function $g\ge0$ put
\[
 U_k(g)=\E_M\bigl[y^{\omega}g(\Delta)\1_{\{\omega=k\}}\bigr],\qquad Z(y)=\E_My^{\omega}.
\]
Let $H_M$ be the total mass of the reference list of $M$ at intensity one up to $L$: $H_M=\sum_{j\le L}1/j$ for
permutations and polynomials, $H_M=\sum_{3\le\ell\le X}1/\ell$ for integers. By (N1) and the harmonic sum, $H_M=T+O(1)$.
Write $\mathcal P^{\le L}$ for the sublist of the points $\le L$ of the reference list at intensity $y$
(the primes $\ell\le X$, resp.\ the integers $j\le L$), and $C^{\le L}$ for its number of points.
The points of the reference list that are $>L$ form an independent list, with $O(1)$ expected number of points: its mean
is $\sum_{L<j<e^{N}}y/j\le y(N-T)\le y$ for the integer list, and $y\sum_{\ell>X,\ \log\log\ell<N}1/\ell\le2y$ for the prime list by
(N1). Hence the event that there is no such point has probability $\ge e^{-2y}\ge e^{-2\max\lyJ}$, and on it $C^{\le L}=\lyCnt_N$
and $\Delta_{\lyPo}$ is the window count of $\mathcal P^{\le L}$. By independence, for every $m$ and every $g\ge0$ (monotone or not),
\begin{equation}\label{eq:ly-trunc}
 \E\bigl[g(\lyDw(\mathcal P^{\le L}))\1_{\{C^{\le L}=m\}}\bigr]\le e^{2y}\,\E\bigl[g(\Delta_{\lyPo})\1_{\{\lyCnt_N=m\}}\bigr].
\end{equation}

\paragraph{Step 1: marking.} \emph{Claim.} Let $g:[1,\infty)\to[0,1]$ be nondecreasing (type~$\uparrow$) or nonincreasing (type~$\downarrow$).
There are a finite measure $A_0$ on $\{1,2,\dots\}\times[1,\infty)$ with $\int e^{cb}u^{5/4}\dd A_0\le C_{c,\lyJ}$ for every $c>0$, and a remainder $R_M(g)$,
$R_M(g)=0$ for permutations and polynomials, such that for all $k$
\begin{equation}\label{eq:ly-mark}
 U_k(g)\le R_M(g)+e^{(y-1)T}\int\E\bigl[g(u^{\star}\Delta_{\lyPo})\1_{\{\lyCnt_N=k-b\}}\bigr]\dd A_0(b,u),
\end{equation}
where $u^{\star}=u$ for type~$\uparrow$ and $u^{\star}=1$ for type~$\downarrow$, and the expectation is over $\PP_y^{\lyPo}$.
For integers $R_M(g)\le\lfloor X\rfloor^{-1}\sum_{n\le\sqrt X}y^{\omega(n)}g(\Delta(n))$.

\emph{Permutations.} Condition on the cycle of the letter $1$: its length $\ell$ is uniform in $\{1,\dots,L\}$ and the remaining permutation $\sigma'$
is uniform on $L-\ell$ letters, with $\omega(\sigma)=1+\omega(\sigma')$, $\Delta(\sigma')\le\Delta(\sigma)\le2\Delta(\sigma')$
(Lemma~\ref{lem:tr-elementary}(b),(c)). By Lemma~\ref{lem:tr-elementary}(a) $\Delta(\sigma')=\lyDw$ of its cycle lengths. The cycle counts $m=(m_j)$ of a uniform permutation of $r$ letters have law
$\prod_j(j^{m_j}m_j!)^{-1}$ on $\{\sum jm_j=r\}$, and those of $\mathcal P^{\le L}$ at intensity $y$ have law
$e^{-yH_M}y^{\sum m_j}\prod_{j\le L}(j^{m_j}m_j!)^{-1}$. Hence
$y^{\sum m_j}\PP_{S_r}(m)=e^{yH_M}\PP_y^{\lyPo}(m)\1_{\{\sum jm_j=r\}}$ for $r\le L$, and, the events $\{\sum jm_j=L-\ell\}$ being disjoint,
\[
 U_k(g)\le\frac yL\sum_{\ell=1}^{L}\E_{S_{L-\ell}}\bigl[y^{\omega(\sigma')}g(u^{\star}\Delta(\sigma'))\1_{\{\omega(\sigma')=k-1\}}\bigr]
 \le\frac{ye^{yH_M}}{L}\,\E\bigl[g(u^{\star}\lyDw(\mathcal P^{\le L}))\1_{\{C^{\le L}=k-1\}}\bigr]
\]
with $u=2$ (type $\uparrow$). Since $e^{yH_M}/L=e^{(y-1)T+y(H_M-T)}$ and $0\le H_M-T\le1$, \eqref{eq:ly-trunc} gives \eqref{eq:ly-mark} with $A_0=C_{\lyJ}\,\delta_{(1,2)}$.

\emph{Polynomials.} We use the marking of the proof of Lemma~\ref{lem:tr-comparison}: $1=\sum_{P^h\|f}h\deg P/L$, $f=P^hf'$, $f'=ak'$ with $a\in\mathcal A_Q$ (all
exponents $\ge2$) and $k'$ squarefree, and, for $P\nmid f'$ and $\gcd(a,k')=1$, $\omega(f)=1+\omega(a)+\omega(k')$,
$\Delta(k')\le\Delta(f)\le(h+1)\tau(a)\Delta(k')$. Enlarging the sum to all quadruples $(P,h,a,k')$ of total degree $L$ (the summand being the nonnegative number
$y^{1+\omega(a)+\omega(k')}g(u^{\star}\Delta(k'))\1_{\{1+\omega(a)+\omega(k')=k\}}$ with $u=(h+1)\tau(a)$), as in \eqref{eq:tr-poly-mark},
\[
 U_k(g)\le Q^{-L}\sum_{h\ge1}\sum_{a\in\mathcal A_Q}y^{1+\omega(a)}\sum_{r'}\ \sum_{\substack{j\ge1\\ hj=L-\deg a-r'}}\frac{hj}{L}I_j\!\!\sum_{\substack{k'\ \text{sqfree}\\ \deg k'=r',\ \omega(k')=k-1-\omega(a)}}\!\!y^{\omega(k')}g(u^{\star}\Delta(k')).
\]
For fixed $(h,a,r')$ there is at most one $j$, and by (N5) $\frac{hj}{L}I_jQ^{-hj}\le\frac hLQ^{-(h-1)j}\le h2^{1-h}/L$. If $k'$ has $m_j$ irreducible factors of degree $j$, then
$Q^{-r'}\#\{k'\}\le\prod_j(I_jQ^{-j})^{m_j}/m_j!\le\prod_j(j^{m_j}m_j!)^{-1}$ by (N5), so that
$\sum_{k'}Q^{-\deg k'}y^{\omega(k')}(\cdots)\le e^{yH_M}\E[g(u^{\star}\lyDw(\mathcal P^{\le L}))\1_{\{\sum jm_j=r',\ C^{\le L}=k-1-\omega(a)\}}]$, with the same Poisson law as for permutations. Summing over $r'$ (disjoint events) and using
$Q^{-L}=Q^{-hj}Q^{-\deg a}Q^{-r'}$ and \eqref{eq:ly-trunc},
\[
 \begin{aligned}
 U_k(g)\le C_{\lyJ}e^{(y-1)T}\sum_{h\ge1}\sum_{a\in\mathcal A_Q}&h2^{1-h}y^{1+\omega(a)}Q^{-\deg a}\,\E\bigl[g(u^{\star}\Delta_{\lyPo})\1_{\{\lyCnt_N=k-b\}}\bigr],\\
 &b=1+\omega(a),\ u=(h+1)\tau(a).
 \end{aligned}
\]
So $A_0$ is the measure with these atoms, and, $\tau$ being multiplicative and $\omega(a)$ counting distinct primes,
\[
 \begin{aligned}
 \int e^{cb}u^{5/4}\dd A_0&\le C_{\lyJ}ye^{c}\sum_{h\ge1}h2^{1-h}(h+1)^{5/4}\prod_{P}\Bigl(1+ye^{c}\sum_{e\ge2}\frac{(e+1)^{5/4}}{|P|^{e}}\Bigr)\\
 &\le C_{c,\lyJ}\exp\Bigl(Cye^{c}\sum_P|P|^{-2}\Bigr)<\infty ,
 \end{aligned}
\]
because $\sum_P|P|^{-2}=\sum_jI_jQ^{-2j}\le\sum_jQ^{-j}/j\le\log2$. For type~$\downarrow$ use $\Delta(f)\ge\Delta(k')$ and drop $u$.

\emph{Integers.} Let $\sqrt X<n\le X$. Then $\sum_{p^h\|n}h\log p=\log n>L/2$, so $1\le\frac2L\sum_{p^h\|n}h\log p$.
Write $n=p^hm$ with $p\nmid m$, and $m=ak'$ with $a=2^{\alpha}s\in\mathcal A$ ($s$ odd, all its exponents $\ge2$) and $k'$ odd and squarefree and coprime to $a$.
The map $n\mapsto(p^h,a,k')$ is injective, $\omega(n)=1+\omega(a)+\omega(k')$, and by Lemma~\ref{lem:tr-elementary}
$\Delta(k')\le\Delta(n)\le(h+1)\tau(a)\Delta(k')$, so $g(\Delta(n))\le g(u^{\star}\Delta(k'))$ with $u=(h+1)\tau(a)$. Enlarge the sum to all triples with
$p^hak'\le X$, $k'$ odd squarefree, the summand being $\frac2L\,h\log p\;y^{1+\omega(a)+\omega(k')}g(u^{\star}\Delta(k'))\1_{\{1+\omega(a)+\omega(k')=k\}}\ge0$. Summing over $p^h\le X/(ak')$
first and using \eqref{eq:tr-int-cheb} with $Y=X/(ak')$,
\[
 \begin{aligned}
 \sum_{\sqrt X<n\le X}y^{\omega(n)}g(\Delta(n))\1_{\{\omega(n)=k\}}\le\frac{2C_\theta X}{L}\sum_{h\ge1}h2^{1-h}\sum_{a\in\mathcal A}&\frac{y^{1+\omega(a)}}{a}\\
 &\times\sum_{\substack{k'\le X\ \text{odd sqfree}\\ \omega(k')=k-1-\omega(a)}}\frac{y^{\omega(k')}g(u^{\star}\Delta(k'))}{k'}.
 \end{aligned}
\]
For the list $\mathcal P^{\le L}$ of the odd primes $\ell\le X$ at intensity $y$, the probability that its points are exactly the primes of $k'$, each once, is $e^{-yH_M}y^{\omega(k')}/k'$, and $\Delta(k')=\lyDw$ of its points by Lemma~\ref{lem:tr-elementary}(a). The inner sum is therefore at most
$e^{yH_M}\E\bigl[g(u^{\star}\lyDw(\mathcal P^{\le L}))\1_{\{C^{\le L}=k-1-\omega(a)\}}\bigr]$. Since $e^{yH_M}/L=e^{(y-1)T+O(1)}$, \eqref{eq:ly-trunc} gives \eqref{eq:ly-mark} with the atoms
$C_{\lyJ}h2^{1-h}y^{1+\omega(a)}a^{-1}$ at $(b,u)=(1+\omega(a),(h+1)\tau(a))$, and $R_M(g)$ is the contribution of $n\le\sqrt X$, divided by $\lfloor X\rfloor$. Finally
\[
 \begin{aligned}
 \int e^{cb}u^{5/4}\dd A_0\le C_{\lyJ}ye^{c}&\sum_{h\ge1}h2^{1-h}(h+1)^{5/4}\sum_{\alpha\ge0}\frac{(\alpha+1)^{5/4}(ye^c)^{\1_{\alpha\ge1}}}{2^{\alpha}}\\
 &\times\prod_{\ell\ \text{odd}}\Bigl(1+ye^{c}\sum_{e\ge2}\frac{(e+1)^{5/4}}{\ell^{e}}\Bigr)<\infty ,
 \end{aligned}
\]
since $\sum_\ell\ell^{-2}<\infty$.

\emph{The remainder.} For integers, $\omega(n)\le C\log n/\log\log n$ and $\Delta(n)\le\tau(n)\le\exp(C\log n/\log\log n)$ for $n\ge3$, so for $X\ge X_0(\lyJ)$
\begin{equation}\label{eq:ly-int-rem}
 \lfloor X\rfloor^{-1}\sum_{n\le\sqrt X}y^{\omega(n)}\min\{1,\tau(n)^2v^{-2}\}\le X^{-1/3}\min\{1,v^{-2}\},\qquad
 \lfloor X\rfloor^{-1}\sum_{n\le\sqrt X}y^{\omega(n)}\le X^{-1/3}.
\end{equation}
The first sum bounds $R_M(g)$ for $g=\1_{(v,\infty)}$ (type~$\uparrow$, as $\Delta(n)\le\tau(n)$), the second bounds $R_M(g)$ for every $g\le1$.

\paragraph{Step 2: completion.} Fix $C_0\ge1$. A \emph{site} is an odd prime $p$ (length $\log p$, weight $w_p=1/p$), a cycle length $j$ (length $j$, weight $1/j$), or a monic irreducible polynomial $P$ (length $\deg P$, weight $Q^{-\deg P}$). The completed Bernoulli model at odds $y$ selects each site of length $<Le^{-C_0}$ independently with probability $yw_s/(1+yw_s)$, so that a set $\sigma$ of sites has probability
\[
 \PP^{\lyBe}_y(\sigma)=\frac{y^{|\sigma|}\prod_{s\in\sigma}w_s}{S_0},\qquad S_0=\prod_{\ell_s<Le^{-C_0}}(1+yw_s).
\]
\emph{(i) The normalizing constant.} We have $\sum_{\ell_s<Le^{-C_0}}w_s=T-C_0+O(1)$: for primes by (N1) with $x=X^{e^{-C_0}}$, for cycle lengths by the harmonic sum, and for polynomials because $0\le1/j-I_jQ^{-j}\le2Q^{-j/2}/j$ by (N5), which is summable. Also $\sum_sw_s^2\le C$ (primes: $\sum\ell^{-2}$; cycle lengths: $\sum j^{-2}$; polynomials: $\sum_jI_jQ^{-2j}\le\log2$) and $w_s\le1$, so $\log S_0=y\sum w_s+O_{\lyJ}(1)$ and
\begin{equation}\label{eq:ly-S0}
 S_0=e^{y(T-C_0)+O_{\lyJ}(1)},
\end{equation}
with a bound $O_{\lyJ}(1)$ independent of $C_0$.

\emph{(ii) The length.} Let $\ell(\sigma)=\sum_{s\in\sigma}\ell_s$. Then $\E\ell(\sigma)\le y\sum_{\ell_s<Le^{-C_0}}\ell_sw_s$, and $\sum_{p<x}\log p/p\le C_\theta(1+\log x)$ by (N2) and partial summation (here $\log x=Le^{-C_0}$), $\sum_{j<Le^{-C_0}}j\cdot\frac1j\le Le^{-C_0}$ and $\sum_jjI_jQ^{-j}\le\sum_{j<Le^{-C_0}}1$. Hence $\E\ell(\sigma)\le yC_\theta(1+Le^{-C_0})$, and by Markov's inequality
\begin{equation}\label{eq:ly-short}
 \PP^{\lyBe}_y\bigl(\ell(\sigma)>L/4\bigr)\le4y\,C_\theta(e^{-C_0}+L^{-1})\le\tfrac12
\end{equation}
for all $y\in\lyJ$, once $C_0=C_0(\lyJ)$ is large and $L\ge L_0(\lyJ)$. We fix such a $C_0$.

\emph{(iii) Completion.} Let $\sigma$ be a set of sites of length $<Le^{-C_0}$ with $\ell(\sigma)\le L/4$. The object \emph{completing} $\sigma$ is an object of $M$ whose factors are those of $\sigma$ together with one further factor, of length $\ge L-\ell(\sigma)\ge3L/4$ in the case of permutations and polynomials, resp.\ a prime in $(X/2m,X/m]$ with $m=\prod_{p\in\sigma}p$ for integers; since $e^{-C_0}<3/4$ and $X$ is large, this factor is larger than every site of $\sigma$, so $\sigma$ is recovered from the object as the part below its largest factor and different $\sigma$ have disjoint sets of completions. A completing object has $\omega=|\sigma|+1$ and, by Lemma~\ref{lem:tr-elementary}(a),(b), $\Delta\ge\Delta_{\lyBe}(\sigma)$. We claim: with an absolute $c_1>0$,
\begin{equation}\label{eq:ly-compl}
 \PP_M(\text{the object completes }\sigma)\ge\frac{c_1}{L}\prod_{s\in\sigma}w_s .
\end{equation}
\emph{Permutations:} the permutations with the cycles $\sigma$ and one cycle of length $L-\ell(\sigma)$ (the lengths of $\sigma$ being distinct) number $L!/\bigl(\prod_{j\in\sigma}j\cdot(L-\ell(\sigma))\bigr)$, a proportion $\ge L^{-1}\prod1/j$. \emph{Polynomials:} the number of $R$ is $I_{L-\ell(\sigma)}\ge Q^{L-\ell(\sigma)}/(2L)$ by (N5), so the proportion is $\ge Q^{-\ell(\sigma)}/(2L)$. \emph{Integers:} $m\le X^{1/4}$, so $x=X/2m\ge X^{3/4}/2\ge2$ and by (N3) the number of primes in $(x,2x]$ is $\ge c_\pi X/(2mL)$; each gives an integer $mp\le X$, so the proportion is $\ge c_\pi/(2mL)$.

\emph{(iv) The normalization.} Summing \eqref{eq:ly-compl} over the $\sigma$ with $\ell(\sigma)\le L/4$,
\[
 Z(y)\ge\sum_\sigma y^{|\sigma|+1}\frac{c_1}{L}\prod_{s\in\sigma}w_s=\frac{c_1y\,S_0}{L}\,\PP^{\lyBe}_y(\ell(\sigma)\le L/4)\ge\frac{c_1y}{2L}S_0\ge c\,e^{(y-1)T}
\]
by \eqref{eq:ly-short}, \eqref{eq:ly-S0} and $L=e^T$ (the constant depends on $C_0$, hence on $\lyJ$). Conversely, summing \eqref{eq:ly-mark} over $k$ with $g\equiv1$ (type $\uparrow$, $\sum_k\PP(\lyCnt_N=k-b)\le1$),
\[
 Z(y)\le R+e^{(y-1)T}A_0(\mathrm{total})\le C e^{(y-1)T},
\]
since the remainder is at most $X^{-1/3}\le e^{(y-1)T}$ for integers and $X\ge X_0(\lyJ)$ by \eqref{eq:ly-int-rem} (and $e^{(y-1)T}\ge(\log X)^{-C}$). Thus
\begin{equation}\label{eq:ly-norm}
 \E_My^{\omega}\asymp_{\lyJ}e^{(y-1)T}\qquad(y\in\lyJ).
\end{equation}

\paragraph{Step 3: the proof of (a) and (b).}
(a) Divide \eqref{eq:ly-mark} by $Z(y)$, with $g=\1_{(v,\infty)}$ (type~$\uparrow$, so that $g(u\Delta_{\lyPo})=\1_{\{\Delta_{\lyPo}>v/u\}}$) and with $g=\1_{[1,v)}$ (type~$\downarrow$). By \eqref{eq:ly-norm} the measure $A=(e^{(y-1)T}/Z(y))A_0$ has the required integrability, and the remainders are $\eps_X(v)=R_M(g)/Z(y)\le X^{-1/3}\min\{1,v^{-2}\}\,C(\log X)^{C}\le X^{-1/4}\min\{1,v^{-2}\}$ and $\eps'_X\le X^{-1/4}$ for $X\ge X_0(\lyJ)$, by \eqref{eq:ly-int-rem} and $e^{-(y-1)T}\le(\log X)^{C}$. (The second inequality does not carry the factor $v^{-2}$: for $v$ large the integers $n\le\sqrt X$ all satisfy $\Delta<v$ and contribute their full mass.)

(b) The objects completing the selections $\sigma\in\lyEv$ with $\Delta_{\lyBe}(\sigma)>v$ are distinct, have $\omega=k$ and $\Delta>v$. By \eqref{eq:ly-compl}, with $|\sigma|=k-1$ and $\prod_{s\in\sigma}w_s=S_0\,y^{-(k-1)}\PP_y^{\lyBe}(\sigma)$,
\[
 \E_M\bigl[a^{\omega}\1_{\{\omega=k,\ \Delta>v\}}\bigr]\ge\frac{c_1}{L}\,a^{k}y^{-(k-1)}S_0\,\PP^{\lyBe}_y(\lyEv\cap\{\Delta_{\lyBe}>v\})
 \ge c\,e^{(y-1)T}\Bigl(\frac ay\Bigr)^{k}\PP^{\lyBe}_y(\lyEv\cap\{\Delta_{\lyBe}>v\})
\]
by \eqref{eq:ly-S0}. Dividing by $Z(a)\le Ce^{(a-1)T}$ gives (b).
\end{proof}

\noindent
In particular \eqref{eq:ly-norm} holds in the three models, uniformly in $Q$ and for $y$ in compact subsets of $(0,\infty)$; we use it in Lemma~\ref{lem:ly-count}.

\paragraph{Separation of the first half.}
The last tool is the reason why a count can be prescribed in the second half of the
scales at no cost. For a Poisson list on $N$ bins write $\Delta^{(1/2)}_{\lyPo}$ for the $\Delta$ of the points in bins
$j<\lceil N/2\rceil$.

\begin{lemma}[The separated event at intensity $y'\le y$]\label{lem:ly-sep}
Let $k_0=60$. For a Poisson list of intensity $y'$ on $N$ bins and $\delta>0$ let $\mathcal E_N$ be the event
that there are $k_0$ subsets of the points whose sums lie in an interval of length $2e^{\delta N}$ and whose
restrictions to the bins $j\ge\lceil N/2\rceil$ are pairwise distinct. There are $\delta_0>0$ and $c_1>0$,
depending only on the hypothesis constants of the list, such that $\PP(\mathcal E_N)\le e^{-c_1N}$ for all $N\ge1$,
all $y\in\lyNb^{+}$ and all $y'\in(0,y]$.
\end{lemma}

\noindent
The constant $c_1$ is fixed by the hypothesis constants and $k_0$ alone, and not by $\eps_0$; this is what allows the following requirement on $\eps_0$:
\emph{$\eps_0$ is so small that $(4\eps_0)^2<c_{\rm sep}/2$}, where $c_{\rm sep}$ is the constant of \pI{Lemma~2.5} for $k=k_0$, $a=1/2$
and $\delta=\delta_0$ (this is allowed by the remark above that decreasing $\eps_0$ only shrinks the neighbourhoods).

\begin{proof}
\emph{The choice of $k_0$.} By Proposition~\ref{prop:gr-scaling}(c), $s_k(z)\le8000\,\beta_k(z)\le8000\,k^{-1/\zeta(z)}$, and $\zeta(z)<0.42$ on $\lyNb^{+}$, so
$s_{60}(z)\le8000\cdot60^{-2.38}<0.47<1/2$ for every $z\in\lyNb^{+}$; we need only $z=1$ below.
Let $\delta_0$ be the value of $\delta$ allowed by \pI{Lemma~2.5} for $k_0=60$ and $a=1/2>s_{k_0}(1)$, and $c_{\rm sep}$ the corresponding constant:
at intensity one, $\PP(\mathcal E_N)\le C_{\rm sep}e^{-c_{\rm sep}N}$ for every list satisfying the hypotheses.

\emph{Intensity $y'\le1$.} A list of intensity $y'$ with the means $y'\mu_j$ is obtained from the list of intensity one with the means $\mu_j$ by keeping each point independently with probability $y'$
(thinning a Poisson variable gives a Poisson variable, and the conditional law of the points is unchanged). The event $\mathcal E_N$ is increasing in the set of points, so
$\PP_{y'}(\mathcal E_N)\le\PP_1(\mathcal E_N)\le C_{\rm sep}e^{-c_{\rm sep}N}$.

\emph{Intensity $1<y'\le y$.} As in the proof of Lemma~\ref{lem:gr-annular-z}, the law of the counts at intensity $y'$ has density
$\rho=y'^{\,n_N}e^{-(y'-1)\mu}$ with respect to the law at intensity one, with $\mu=\sum_{j<N}\mu_j=N+O(1)$ and the same conditional law of the points; by the Poisson exponential formula
$\E_1\rho^2=\exp\bigl((y'-1)^2(N+O(1))\bigr)$. By Cauchy--Schwarz
\[
 \PP_{y'}(\mathcal E_N)\le\PP_1(\mathcal E_N)^{1/2}(\E_1\rho^2)^{1/2}\le C\exp\bigl(-(c_{\rm sep}-(y'-1)^2)N/2\bigr)\le Ce^{-c_{\rm sep}N/4},
\]
since $(y'-1)^2\le(4\eps_0)^2<c_{\rm sep}/2$.

\emph{All $N$.} We have shown $\PP(\mathcal E_N)\le Ce^{-c_2N}$ with $c_2=c_{\rm sep}/4$. For $N\ge N_0=2\log C/c_2$ this is at most $e^{-c_2N/2}$. For $N<N_0$ note that $\mathcal E_N$ needs at least
two distinct subsets, hence a point, so $\PP(\mathcal E_N)\le1-\PP(\text{no point})\le1-e^{-C'N_0}$, and this is at most $e^{-c_1N}$ if $c_1\le c_2/2$ is small enough.
\end{proof}

\begin{proposition}[The first half carries the concentration]\label{prop:ly-in-half}
There are $k_0\in\mathbb N$ and $c>0$ (one may take $k_0=60$) such that for every $y\in\lyNb^{+}$ and
the Poisson list of intensity $y'\le y$ on $N$ bins ($N\ge1$):
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\PP(\Delta_{\lyPo}>k_0\Delta^{(1/2)}_{\lyPo})\le e^{-cN}$;
\item for the annular supremum $Y_0$ of Proposition~\ref{prop:ly-in-band} and every $D>0$ there is $C_D$ with
 $\PP\bigl(Y_0>k_0Y_0^{(1/2)}+C_D2^{\lyCnt_N}e^{-DN}\bigr)\le e^{-cN}$, where $Y_0^{(1/2)}$ is built in the same way from the points of the first $\lceil N/2\rceil$ bins only, with the same test function.
\end{enumerate}
The constants are uniform in $y'\le y$.
\end{proposition}

\begin{proof}
Take $c=c_1$ and $k_0=60$ of Lemma~\ref{lem:ly-sep}, with $\delta=\delta_0$.

(a) Suppose $\mathcal E_N$ does not occur, and let $x\in\R$. The subsets whose sums lie in $(x,x+1]$ lie in an interval of length $\le2e^{\delta_0N}$, so they have fewer than $k_0$ distinct restrictions
to the bins $j\ge N'=\lceil N/2\rceil$. For a fixed restriction $S''$, the subsets with this restriction are $S'\cup S''$ with $S'$ a subset of the points of the first $N'$ bins whose sum lies in $(x-y_{S''},x-y_{S''}+1]$,
and there are at most $\Delta^{(1/2)}_{\lyPo}$ of them. Hence the number of subsets with sum in $(x,x+1]$ is at most $(k_0-1)\Delta^{(1/2)}_{\lyPo}$, uniformly in $x$.

(b) Let $\Phi_0$ be the cutoff of \eqref{eq:gr-cutoff-def} for $t=0$ (a Schwartz function), so that $Y_0=W_N(\Phi_0)$ and $Y_0^{(1/2)}=W_{N'}(\Phi_0)$ in the notation of \eqref{eq:gr-W}. Fix $D>0$ and take $A=\max\{1,\lceil D/\delta_0\rceil\}$.
Lemma~\ref{lem:gr-step} with $k=k_0$, $a=1/2$, $\delta=\delta_0$ says that on the complement of $\mathcal E_N$ (the event of Lemma~\ref{lem:ly-sep})
\[
 Y_0=W_N(\Phi_0)\le(k_0-1)W_{N'}(\Phi_0)+O_A\bigl(2^{\lyCnt_N}e^{-A\delta_0N}\bigr)\le k_0Y_0^{(1/2)}+C_D2^{\lyCnt_N}e^{-DN},
\]
because $n_N=\lyCnt_N$ is the number of points. So the event in (b) is contained in $\mathcal E_N$.
\end{proof}

\paragraph{Elementary facts on counts.}
We shall use the following facts without further comment. They hold for Poisson variables
and for sums of independent Bernoulli variables whose mean and variance are both
$\mu\ge1$ up to a bounded factor.

\begin{lemma}[Atoms and deviations of a count]\label{lem:ly-bern}
Let $\lyCnt$ be such a sum and $A>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sup_m\PP(\lyCnt=m)\ll\mu^{-1/2}$, and $\PP(\lyCnt=m)\gg_A\mu^{-1/2}$ for $|m-\E \lyCnt|\le A\sqrt\mu$.
\item $\PP(|\lyCnt-\E \lyCnt|\ge s)\le2\exp(-s^2/(2(\mu+s)))$ up to constants in the exponent; in particular
 Chebyshev gives $\PP(|\lyCnt-\E \lyCnt|\ge A\sqrt\mu)\ll A^{-2}$.
\item (One-site deletion.) If the sites carry lengths $\ell_s$ and $\mathrm{len}=\sum_{s\ \mathrm{selected}}\ell_s$, then for every $m$
 \[
   \E[\mathrm{len}\,\1_{\{\lyCnt=m\}}]\ \le\ \Bigl(\sum_s\ell_s\pi_s\Bigr)\sup_{m'}\PP(\lyCnt'=m') ,
 \]
 where $\pi_s$ is the selection probability and $\lyCnt'$ the count with one site removed.
\item (Tilt.) If the counts of the first $t$ bins are Poisson with means $y$ (or Bernoulli with
 odds $yw_s$) and $r>0$, then $\PP_y(\lyCnt_t=m)=e^{(r-1)yt+O(1)}r^{-m}\PP_{ry}(\lyCnt_t=m)$; for Poisson counts the $O(1)$ is $0$.
\item (Deviation atoms.) If $\lyCnt$ is Poisson with mean $\mu\ge0$, then for every integer $m\ge0$
 \[
   \PP(\lyCnt=m)\ll(1+\mu)^{-1/2}\exp\bigl\{-c\min\{(m-\mu)^2/(1+\mu),\ |m-\mu|\}\bigr\}.
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a), (b): local limit theorem and Bernstein's inequality for sums of independent
Bernoulli variables; for Poisson variables Stirling's formula. (c): condition on
the site $s$ being selected and bound the probability that $s$ is selected and the
total is $m$ by $\pi_s\PP(\lyCnt'=m-1)$. (d): the densities of the independent Poisson (or
Bernoulli) counts differ by the factor $r^{-m}e^{(r-1)yt}$, with an error $O(1)$ in the
exponent for the Bernoulli case from $\sum w_s^2=O(1)$. (e): for $\mu\ge1$, by Stirling's formula
$\PP(\lyCnt=m)\ll(m+1)^{-1/2}e^{-\mu\varphi(m/\mu)}$ with $\varphi(s)=s\log s-s+1\ge c\min\{(s-1)^2,|s-1|\}$; for $m<\mu/2$ the
bound $e^{-c\mu}$ is stronger than the claim. For $\mu<1$ use $\PP(\lyCnt=m)\le1/m!$.
\end{proof}

\begin{lemma}[The law of the count]\label{lem:ly-count}
Let $\lyJ\subset(0,\infty)$ be compact. Uniformly in the three models, in $Q$ and for
$a,\tau\in\lyJ$ with $k=\tau T$ an integer,
\[
 \E a^{\omega}\asymp e^{(a-1)T},\qquad
 \PP_a(\omega=k)\asymp T^{-1/2}e^{-TI_a(\tau)} .
\]
In particular $\PP_z(\omega=k)\asymp_KT^{-1/2}$ if $|k-zT|\le K\sqrt T$.
\end{lemma}

\begin{proof}
The first estimate is \eqref{eq:ly-norm}, proved in Step~2 of the proof of
Proposition~\ref{prop:ly-in-compare}. (It is also the classical Selberg--Delange asymptotic for integers, the
exact formula $\E a^{\omega}=\Gamma(L+a)/(\Gamma(a)\,\Gamma(L+1))$ for the number of cycles of a
permutation, and its analogue for polynomials.)

\emph{Upper bound.} Take $v=1/2$ in Proposition~\ref{prop:ly-in-compare}(a): since
$\Delta\ge1$ the event $\{\Delta>1/2\}$ is the whole space, and
\[
 \PP_a(\omega=k)\le\int\PP_a^{\lyPo}(\lyCnt_N=k-b)\,\dd A(b,u)+X^{-1/4}.
\]
The count $\lyCnt_N$ is Poisson with mean $a(N+O(1))$, so by Stirling's formula
$\PP(\lyCnt_N=m)\asymp N^{-1/2}e^{-NI_a(m/N)}$ for $m/N$ in a compact subset of $(0,\infty)$ (the shift $O(1)$ of the mean changes the exponent by $O(1)$).
By convexity of $I_a$, $NI_a((k-b)/N)\ge NI_a(k/N)-b\log(k/(aN))$, so the integrand is at most
$e^{cb}N^{-1/2}e^{-NI_a(k/N)}$ with $c=\log(\max\lyJ/\min\lyJ)+1$, and the integral is
$\ll T^{-1/2}e^{-TI_a(\tau)}$ because $N=T+O(1)$. The integer error is negligible.

\emph{Lower bound.} Apply Proposition~\ref{prop:ly-in-compare}(b) with $y=\tau$ and $v=1/2$.
For the Bernoulli selections at odds $\tau$ the count of sites in the bins below $T-C_0$ has
mean and variance $\tau T+O(C_0)$. By Lemma~\ref{lem:ly-bern}(a) the atom at $k-1$ is at least
$c_*T^{-1/2}$ and no atom exceeds $C_*T^{-1/2}$. By Lemma~\ref{lem:ly-bern}(c) and Markov's
inequality the probability that the count is $k-1$ and the total length exceeds $L/4$ is at most
$4C\tau e^{-C_0}C_*T^{-1/2}$, which is at most half the atom for $C_0$ large. Hence the set $\lyEv$
of selections with exactly $k-1$ sites and length $\le L/4$ has probability $\ge c_*T^{-1/2}/2$, and
$T(\tau-a)+k\log(a/\tau)=-TI_a(\tau)$ gives the lower bound.
The last statement follows from $I_z(\tau)\ll K^2/T$.
\end{proof}

%% ---------------------------------------------------------------------------
\subsection{Tails and moments at a prescribed count}
\label{sec:ly-prescribed}

Fix $z\in\lyNb^{(2)}$ and a count $k$ with $|k-zT|\le K\sqrt T$, where $K>0$ is arbitrary
and fixed. The law $\PP^{(k)}$ does not depend on $z$, so this is a statement about
counts within the natural fluctuation window of the typical count $zT$ of $\PP_z$.
Write $\tau=k/T$ and $\nu=\nu(z)$. Which tilt $y$ of the intensity makes a value
$\Delta>e^h$ likely? A tilt $y<z$ makes the large values of $\Delta$ more likely, because
fewer factors are needed on the small scales; but it makes the count $k$ less likely
under $\PP_y$ than under $\PP_z$, by the factor $e^{\Lambda_y}$ of
\eqref{eq:ly-def-R}. The best $y$ balances the two, and the balance is the equation
\begin{equation}\label{eq:ly-y}
 z-y=\frac{\nu(y)}{d_y}\,x,\qquad x=\frac hT .
\end{equation}
For $0\le x\le\eta$ and $\eta>0$ small, \eqref{eq:ly-y} has a unique solution
$y=y(x)\in\lyNb^{+}$ with $y\le z$ and $z-y\asymp x$, by the implicit function theorem
and $d_y\ge d/2$.

\begin{theorem}[Tails and moments at a prescribed count]\label{thm:prescribed}
Fix $K>0$. There are $\eta,\chi,\eta_1>0$, depending on nothing but $\eps_0$, with the following
properties for $z\in\lyNb^{(2)}$, $|k-zT|\le K\sqrt T$ and $T\ge T_0(K)$, uniformly in the three models
and in the field size $Q$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Under $\PP^{(k)}$ one has $\Delta\asymp_{\PP}T^{\zeta(z)}$.
\item For $0\le h\le\eta T$, with $y=y(h/T)$ from \eqref{eq:ly-y},
 \begin{equation}\label{eq:ly-prescribed}
 \PP^{(k)}(\Delta>e^h)\asymp_K\min\Bigl\{1,\ T^{\zeta(y)\nu(y)}\exp\bigl(\Lambda_y-\nu(y)h\bigr)\Bigr\}.
 \end{equation}
\item For $h>\eta T$, $\PP^{(k)}(\Delta>e^h)\ll_Ke^{-(\nu+\chi)h}$.
\item For $|p-\nu|\le\eta_1$, with $y_p=p/(2^p-1)$, $\xi=\min(z,y_p)$
 and $R=1/(T^{-1/2}+(\nu-p)_+)$,
 \[
   \E^{(k)}\Delta^p\asymp_K e^{\Lambda_\xi}\,R\,T^{\zeta(\xi)p}.
 \]
\end{enumerate}
In particular, for $z=1$ and $k=T+O(\sqrt T)$ the conditional mean is of order $T^{1/2+\zeta}$.
\end{theorem}

The last sentence is $p=\nu=1$, $\xi=1$, $\Lambda_1=0$, $R=\sqrt T$: conditioning on the typical
count already costs a factor $\sqrt T$ in the mean, compared with $T^{\zeta}$ for the typical
value, and the factor $T^{1/2}$ missing from $T^{1+\zeta}$ is supplied by the other counts, which
are the subject of Section~\ref{sec:ly-allcounts}.

\paragraph{The obvious attempt.}
One would like to get the tail at count $k$ by dividing the joint tail
$\PP_z(\Delta>v,\ \omega=k)$ by $\PP_z(\omega=k)\asymp T^{-1/2}$ and to bound the numerator by
Proposition~\ref{prop:ly-in-tail} for the tilted law $\PP_y$. This loses the factor $T^{-1/2}$:
the tail bound for $\PP_y$ does not know about the count, and the density of the count under
$\PP_y$ at $k$ is $\asymp T^{-1/2}$ only after one has argued that the count is independent of
the large values. It is independent of the \emph{first half of the scales}, which carries the
concentration by Proposition~\ref{prop:ly-in-half}, because the counts in the two halves are
independent. So the second half is used only to supply the count atom $T^{-1/2}$ in the upper
bound, and in the lower bound to \emph{fill} the count after a construction in the first
half.

\begin{lemma}[The rate function]\label{lem:ly-rate}
Let $K>0$, $z\in\lyNb^{(2)}$, $|k-zT|\le K\sqrt T$, $\tau=k/T$, and for $w\in\lyNb^{+}$ and $|x|\le\eta_0$
put
\[
 G(w,x)=w-z+\tau\log(z/w)-\nu(w)x,\qquad\text{so that}\qquad
 \Lambda_w-\nu(w)h=T\,G(w,x)\quad(x=h/T).
\]
For small $\eta_0$ the equation $\tau-\hat y=\nu(\hat y)x/d_{\hat y}$ has a unique solution
$\hat y=\hat y(x)$ near $\tau$, and with $g(x)=G(\hat y(x),x)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $g'(x)=-\nu(\hat y(x))$, $\ (\nu\circ\hat y)'(x)\asymp1$, and $g(0)=-I_z(\tau)=O(K^2/T)$;
 in particular $-g''\asymp1$.
\item $|y(x)-\hat y(x)|\ll K/\sqrt T$ and $|TG(y(x),x)-Tg(x)|\ll K^2$.
\item $\Lambda_w\ge-C K^2$ for all $w\in\lyNb^{+}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We have $\partial_wG=1-\tau/w-\nu'(w)x=\frac1w\bigl(w-\tau+\nu(w)x/d_w\bigr)$ by
Lemma~\ref{lem:ly-calc}(a), so $\hat y(x)$ is the critical point of $G(\cdot,x)$, and
$\partial_w^2G=\tau/w^2-\nu''(w)x\asymp1$ for $|x|\le\eta_0$ small. Hence $\hat y(x)$ exists,
is unique, and is the minimizer of $G(\cdot,x)$ near $\tau$.

(a) By the envelope theorem $g'(x)=\partial_xG(\hat y,x)=-\nu(\hat y)$. Differentiating the critical
point equation gives $\hat y'=-G_{wx}/G_{ww}=\nu'(\hat y)/G_{ww}$, hence
$(\nu\circ\hat y)'=\nu'(\hat y)^2/G_{ww}\asymp1$. Finally $\hat y(0)=\tau$ and
$g(0)=\tau-z+\tau\log(z/\tau)=-I_z(\tau)$, which is $O(K^2/T)$ by
Lemma~\ref{lem:ly-calc}(d).

(b) The point $y(x)$ solves the same equation with $z$ in place of $\tau$; the map
$w\mapsto w+\nu(w)x/d_w$ has derivative $1+O(x)\ge1/2$, so $|y-\hat y|\le2|z-\tau|\ll K/\sqrt T$. As $G(\cdot,x)$
is stationary at $\hat y$ with bounded second derivative,
$G(y,x)=G(\hat y,x)+O(|y-\hat y|^2)=g(x)+O(K^2/T)$.

(c) Write $s=w/z$. Then $\Lambda_w=Tz(s-1-\log s)+(k-zT)\log(1/s)\ge cTz(s-1)^2-CK\sqrt T|s-1|\ge-CK^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:prescribed}]
Constants depend on $K$, but not on $z$, $k$, the model or $Q$. We take $\eta$ so small that
Lemma~\ref{lem:ly-rate} applies on $[0,\eta]$, that $y(x)\in\lyNb^{+}$ for $x\le\eta$, that
all times used below are at most $T/8$ (this needs $2\eta/d\le1/8$); $c_h>0$ denotes the constant of
Proposition~\ref{prop:ly-in-half} for $y=\max\lyNb^{+}$, and we also require $\nu\eta\le c_h/2$. The constant $\chi$ of the theorem is
determined by $\eta$ in Step~2.
Lemma~\ref{lem:ly-count} gives $\PP_z(\omega=k)\asymp_KT^{-1/2}$, so
$\PP^{(k)}(E)\asymp_KT^{1/2}\PP_z(E\cap\{\omega=k\})$ for every event $E$.

\paragraph{Step 1: the upper bound for $h\le\eta T$.}
Let $y=y(h/T)\le z$ and $v=e^h$. By Proposition~\ref{prop:ly-in-compare}(a) (with $a=z$),
\[
 \PP_z(\Delta>v,\omega=k)\le\int\PP^{\lyPo}_z(\Delta_{\lyPo}>v/u,\ \lyCnt_N=k-b)\,\dd A(b,u)+\eps_X(v).
\]
\emph{Change of intensity at a given count.} The Poisson list of intensity $z$ and that of
intensity $y$ have likelihood ratio $(z/y)^{\lyCnt_N}e^{-(z-y)(N+O(1))}$ on $N$ bins. With
$\lyCnt_N=m=k-b\le k$ and $y\le z$ this is at most $e^{\Lambda_y+O(1)}$, whence
\[
 \PP^{\lyPo}_z(\Delta_{\lyPo}>w,\ \lyCnt_N=m)\le Ce^{\Lambda_y}\,\PP^{\lyPo}_y(\Delta_{\lyPo}>w,\ \lyCnt_N=m).
\]
\emph{The first half.} Let $\lyCnt'$ be the count of the bins $j\ge\lceil N/2\rceil$, which is independent of
the first half and has no atom above $CT^{-1/2}$ (Lemma~\ref{lem:ly-bern}(a)). By
Proposition~\ref{prop:ly-in-half} and independence,
\begin{align*}
 \PP^{\lyPo}_y(\Delta_{\lyPo}>w,\ \lyCnt_N=m)&\le
 \PP_y^{\lyPo}\bigl(k_0\Delta^{(1/2)}>w\bigr)\,\sup_{m'}\PP(\lyCnt'=m')+e^{-c_hT}\\
 &\ll T^{-1/2}\Bigl(\frac{k_0T^{\zeta(y)}}{w}\Bigr)^{\nu(y)}+e^{-c_hT},
\end{align*}
by Proposition~\ref{prop:ly-in-tail}(b) for the Poisson list on $\lceil N/2\rceil$ bins (whose scale is
$(N/2)^{\zeta(y)}\asymp T^{\zeta(y)}$). Put $w=v/u$ and integrate against $\dd A$; since
$\nu(y)\le5/4$, $\int u^{\nu(y)}\dd A\le C$. Multiplying by $T^{1/2}$,
\[
 \PP^{(k)}(\Delta>e^h)\ll_Ke^{\Lambda_y}\Bigl(T^{\zeta(y)\nu(y)}e^{-\nu(y)h}+\sqrt T\,e^{-c_hT}\Bigr)+\sqrt T\,\eps_X(e^h).
\]
Since $\nu h\le\nu\eta T\le c_hT/2$ and $\Lambda_y\ge-CK^2$ (Lemma~\ref{lem:ly-rate}(c)), the middle
term is absorbed, and so is the integer error, because $\eps_X(e^h)\le X^{-1/4}e^{-2h}$ while
$e^{-T}=1/\log X$. Together with the trivial bound $1$ this is the upper bound in \eqref{eq:ly-prescribed}.

\paragraph{Step 2: the upper bound for $h>\eta T$.}
Fix $y_\eta=y(\eta)$ and repeat Step~1 with this intensity for all $h>\eta T$, but without using the
first half: Proposition~\ref{prop:ly-in-tail}(b) for the whole list gives
\[
 \PP^{(k)}(\Delta>e^h)\ll_K\sqrt T\,e^{\Lambda_{y_\eta}}T^{\zeta(y_\eta)\nu(y_\eta)}e^{-\nu(y_\eta)h}
 +\sqrt T\eps_X(e^h),
\]
losing the factor $\sqrt T$, which is harmless. By Lemma~\ref{lem:ly-rate}(a),(b) and
$\nu(\hat y(s))\ge\nu(\hat y(0))+cs$ for $s\ge0$,
\[
 \Lambda_{y_\eta}-\nu(y_\eta)\eta T=TG(y_\eta,\eta)\le Tg(\eta)+CK^2
 \le-\nu(\tau)\eta T-c\eta^2T/2+CK^2 ,
\]
and $\nu(y_\eta)\ge\nu(\tau)+c'\eta$ because $\hat y$ is decreasing and $\nu'<0$, with $|\nu(\tau)-\nu|\ll K/\sqrt T$. For $h\ge\eta T$
therefore
\[
 \Lambda_{y_\eta}-\nu(y_\eta)h\le-\nu h-c'\eta(h-\eta T)-c\eta^2T/2+O_K(\sqrt T)
 \le-(\nu+2\chi)h+O_K(\sqrt T),
\]
with $2\chi=\min(c'\eta/2,c\eta/4)$: if $h\ge2\eta T$ use the middle term, otherwise the last one. The
polynomial factors $\sqrt TT^{O(1)}$ and the error $O_K(\sqrt T)$ are absorbed by $e^{\chi h}\ge e^{\chi\eta T}$.
For integers, $\sqrt T\eps_X(e^h)\le X^{-1/4}\sqrt Te^{-2h}\le e^{-(\nu+\chi)h}$ since $\nu<2$.
This proves \textup{(iii)}.

\paragraph{Step 3: the lower bound by a prefix with many equal sums.}
Let $0\le h\le\eta T$, $y=y(h/T)$, $\nu_y=\nu(y)$, and
\[
 u_0=h-\zeta(y)\log T .
\]
We first assume $u_0\ge u_*$, a large absolute constant fixed at the end of Step~4.

\emph{The obvious attempt and why it fails.} Putting one tilt $y$ on all the scales and asking for
$\Delta>e^h$ in the unconstrained model $\PP_y$ gives the right order $T^{\zeta\nu}e^{-\nu h}$
(Proposition~\ref{prop:ly-in-tail}(a)), but the count of the resulting configuration is then
essentially arbitrary on the $\sqrt T$ scale, and the constraint $\omega=k$ costs a factor $T^{-1/2}$
that is not compensated by the $\sqrt T$ in $\PP_z(\omega=k)\asymp T^{-1/2}$. The cure is to
\emph{construct} the large value on the first $O(h)$ scales, where it costs probability
$e^{-\nu u_0}$, and to leave the whole second half of the scales free, where it only has to deliver the
missing count; that costs exactly the atom $T^{-1/2}$ we gain from $\PP_z(\omega=k)$.

\emph{The construction.} Work in the completed Bernoulli model at odds $y$ of
Section~\ref{sec:ly-inputs}. Put $T_1=\lfloor T/2\rfloor$, $R=\lfloor T/8\rfloor$, and write $\lyCnt[i,j)$ for the
number of selected sites in bins $i\le s<j$, $S_t=\lam\lyCnt[0,t)-t$. Let
\[
 a=u_0+C_1,\qquad
 \lyT=\bigl\{t\in\mathbb Z:\ u_0/d_y-4\sqrt{u_0}\le t\le u_0/d_y-3\sqrt{u_0}\bigr\},
\]
with $C_1$ a constant chosen below; $\#\lyT\asymp\sqrt{u_0}$ and $t\asymp u_0\le T/8$ for $t\in\lyT$.
For $t\in\lyT$ let $\lyA_t$ be the intersection of the following events.
\begin{itemize}
\item $\Sigma_t=\{a\le S_t\le a+2\}$ (a strip), and $\lyL_t$: the total length of the sites selected in the
 bins $<t$ is at most $C_2e^t$.
\item $\lyG_t$: some interval of length $e^t$ contains the sums of at least $c_*R^{\zeta(y)}$ distinct
 subsets of the sites selected in the bins $t,\dots,t+R-1$ (Proposition~\ref{prop:ly-in-suffix} with $\eps=1/8$ gives
 $\PP(\lyG_t)\ge7/8$ for suitable $c_*$); $\lyC_t$: $|\lyCnt[t,T_1)-y(T_1-t)|\le A\sqrt T$; and
 $\lyL'_t$: the total length in the bins $[t,T_1)$ is at most $C_3e^{T/2}$.
\item $\lyD_t$: with $n_t=k-1-\lyCnt[0,T_1)$, the number of selected sites in the bins $T_1\le s<T-C_0$ equals $n_t$, and
 their total length is at most $L/8$.
\end{itemize}
The constants are chosen in this order: $C_2$, $c_*$, then $C_1$; $A$ and $C_3$ large, then $C_0$.

\emph{The prefix strip.} Let $p_t=\PP(\Sigma_t)$. By Lemma~\ref{lem:ly-bern}(d) with $r=2^{\nu_y}$ and
$y(2^{\nu_y}-1)=\nu_y$,
\begin{align*}
 \PP_y(\lyCnt[0,t)=m)&=e^{\nu_yt+O(1)}2^{-\nu_ym}\PP_{q_*}(\lyCnt[0,t)=m)\\
 &=e^{-\nu_yS+O(1)}\PP_{q_*}(\lyCnt[0,t)=m),\qquad S=\lam m-t,
\end{align*}
where $q_*=y2^{\nu_y}=y+\nu_y$. Under odds $q_*$ the count has mean $(y+\nu_y)t+O(1)$ and variance
$\asymp t$, so $S_t$ has mean $d_yt+O(1)\in[u_0-4d_y\sqrt{u_0},u_0-3d_y\sqrt{u_0}]+O(1)$. The strip $[a,a+2]$
contains at least two admissible values of $S$ and lies within $O(\sqrt t)$ of the tilted mean; by
Lemma~\ref{lem:ly-bern}(a)
\begin{equation}\label{eq:ly-strip}
 p_t=e^{-\nu_ya+O(1)}\,\PP_{q_*}(S_t\in[a,a+2])\asymp e^{-\nu_yu_0}\,t^{-1/2},
\end{equation}
with constants that do not depend on $C_1$ except through $e^{-\nu_yC_1}$.

\emph{Probability of one visit.} First, $\PP(\Sigma_t\cap\lyL_t^c)\le p_t/4$ for $C_2$ large. Indeed
by the one-site deletion argument (Lemma~\ref{lem:ly-bern}(c), applied with the event ``the count is in the strip''
in place of ``the count is $m$'', and using the tilt formula to compare the atoms of the count with one
site removed), $\E[\mathrm{len}\,\1_{\Sigma_t}]\le\bigl(\sum_{\ell_s<e^t}\ell_s\pi_s\bigr)\,Ce^{-\nu_ya}t^{-1/2}\le C'e^tp_t$,
and Markov's inequality applies; here $\sum_{\ell_s<e^t}\ell_s\pi_s\le3ye^{t+1}/(1-e^{-1})$. Second, the events
$\lyG_t,\lyC_t,\lyL'_t$ depend only on the bins $\ge t$ and are independent of $\Sigma_t\cap\lyL_t$; by
Proposition~\ref{prop:ly-in-suffix}, Chebyshev, and Markov (for $A$ and $C_3$ large) their intersection has
probability at least $3/4$. Third, on $\Sigma_t\cap\lyC_t$ the required count $n_t$ of the second half is
$O(\sqrt T)$ from its mean $y(T-C_0-T_1)$. To see this use $\lam\lyCnt[0,t)=t+a+O(1)$ and
$1-\lam y=\lam\nu_y-d_y$:
\[
 n_t-y(T-C_0-T_1)=k-\frac{t+a}{\lam}-y(T-t)+O(\sqrt T)=(z-y)T-\nu_yt-\frac{a-d_yt}{\lam}+O_K(\sqrt T).
\]
Here $(z-y)T=\nu_yh/d_y$ by \eqref{eq:ly-y}, $\nu_yt=\nu_yu_0/d_y+O(\sqrt T)=\nu_yh/d_y+O(\sqrt T)$ because
$\zeta\log T=O(\log T)$, and $a-d_yt=O(\sqrt{u_0})$. So the difference is $O_K(\sqrt T)$. The bins of the second half
are independent of everything before them; by Lemma~\ref{lem:ly-bern}(a) their count equals $n_t$ with
probability $\ge cT^{-1/2}$, and by Lemma~\ref{lem:ly-bern}(c) and Markov the conditional probability
that the length exceeds $L/8$ while the count is $n_t$ is at most $8C'e^{-C_0}T^{-1/2}\le\frac c2T^{-1/2}$ for $C_0$ large. Altogether
\begin{equation}\label{eq:ly-visit}
 c_1\,p_t\,T^{-1/2}\le\PP(\lyA_t)\le C\,p_t\,T^{-1/2},
\end{equation}
the upper bound because $\lyA_t\subseteq\Sigma_t\cap\lyD_t$ and $\lyD_t$ has conditional probability $\ll T^{-1/2}$.

\emph{What $\lyA_t$ forces.} On $\lyA_t$ the selected set has exactly $k-1$ sites and total length at most
$C_2e^t+C_3e^{T/2}+L/8\le L/4$ for $T$ large, so it belongs to a set $\lyEv$ as in
Proposition~\ref{prop:ly-in-compare}(b). The $2^{\lyCnt[0,t)}$ subsets of the prefix sites have sums in $[0,C_2e^t]$.
Combine each with the $c_*R^{\zeta(y)}$ subsets of $\lyG_t$; they are subsets of disjoint site sets, hence give distinct
subsets of the whole selection, with sums in an interval of length $(C_2+1)e^t$. Cutting this
interval into at most $(C_2+2)e^t$ intervals of length one and using pigeonhole, some unit interval contains at least
\[
 \frac{2^{\lyCnt[0,t)}c_*R^{\zeta(y)}}{(C_2+2)e^t}=\frac{c_*}{C_2+2}\,e^{S_t}R^{\zeta(y)}
 \ \ge\ c_2\,e^{C_1}\,e^{u_0}\,T^{\zeta(y)}=c_2e^{C_1}e^{h}
\]
subsets ($R^{\zeta}\ge9^{-1}T^{\zeta}$ for $T\ge 9$ since $\zeta<1$). Now choose $C_1$ with $c_2e^{C_1}>1$: on $\lyA_t$ we get
$\Delta_{\lyBe}>e^h$.

\emph{Second moment.} For $t<t'=t+j$ in $\lyT$, on $\Sigma_t\cap\Sigma_{t'}$ we have
$\lam\lyCnt[t,t')-j=S_{t'}-S_t\in[-2,2]$, so the count in $[t,t')$, which is independent of $\Sigma_t$, is at least
$(j-2)/\lam$ while its mean is $yj+O(1)$ and $y<1/\lam-0.4$. By Chernoff,
$\PP(\Sigma_t\cap\Sigma_{t'})\le Cp_te^{-cj}$. Since $\lyD_t$ is independent of the bins before $T_1$ and has atoms
$\ll T^{-1/2}$, $\PP(\lyA_t\cap\lyA_{t'})\le Cp_te^{-cj}T^{-1/2}$. With $\lyVis=\sum_{t\in\lyT}\1_{\lyA_t}$ we
obtain from \eqref{eq:ly-visit} and \eqref{eq:ly-strip}
\[
 \E\lyVis\asymp T^{-1/2}\sum_tp_t\asymp T^{-1/2}e^{-\nu_yu_0},\qquad
 \E\lyVis^2\le\E\lyVis+2\sum_{t<t'}\PP(\lyA_t\cap\lyA_{t'})\ll\E\lyVis,
\]
since $\sum_jCe^{-cj}<\infty$ and $\#\lyT\cdot t^{-1/2}\asymp1$. By Cauchy--Schwarz
$\PP(\lyVis>0)\ge(\E\lyVis)^2/\E\lyVis^2\gg T^{-1/2}e^{-\nu_yu_0}$. By Proposition~\ref{prop:ly-in-compare}(b) with $a=z$,
\[
 \PP^{(k)}(\Delta>e^h)\gg_KT^{1/2}e^{\Lambda_y}\PP(\lyVis>0)\gg e^{\Lambda_y}e^{-\nu_yu_0}
 =e^{\Lambda_y}T^{\zeta(y)\nu_y}e^{-\nu_yh}.
\]

\paragraph{Step 4: small values of $u_0$, and tightness.}
Let $h_*$ be the smallest $h$ with $u_0(h)\ge u_*$; since $u_0$ is increasing with slope $1-O(\log T/T)$, $h_*=\zeta(z)\log T+u_*+O(1)$.
At $h=h_*$ we have $|y-z|\ll\log T/T$, so $\Lambda_y=O_K(1)$, and Step~3 gives
$\PP^{(k)}(\Delta>e^{h})\ge c_3(K,u_*)>0$ for $h\le h_*$ by monotonicity. For $h\le h_*$ the right side of
\eqref{eq:ly-prescribed} lies between $e^{-CK^2-\nu u_*}$ and $1$ (Lemma~\ref{lem:ly-rate}(c)), so both sides are comparable.
This proves \eqref{eq:ly-prescribed}, with $u_*$ any fixed number large enough for the local limit estimates of Step~3.

For \textup{(i)}: the upper tightness is \eqref{eq:ly-prescribed} at $h=\zeta(z)\log T+\log M$, where $y-z=O(\log T/T)$,
so the tail is $\ll_KM^{-\nu}$. For the lower tightness, Proposition~\ref{prop:ly-in-compare}(a), the second inequality,
the monotonicity $\Delta_{\lyPo}\ge\Delta^{(1/2)}_{\lyPo}$, and independence of the halves give
\[
 \PP^{(k)}(\Delta<c_\eps T^{\zeta(z)})\ll_KT^{1/2}\!\int\PP_z^{\lyPo}(\Delta^{(1/2)}<c_\eps T^{\zeta(z)})\sup_{m'}\PP(\lyCnt'=m')\dd A+T^{1/2}X^{-1/4}\ll\eps,
\]
by Proposition~\ref{prop:ly-in-tail}(c) for the list on $\lceil N/2\rceil$ bins, with $c_\eps$ chosen accordingly.

\paragraph{Step 5: the moments.}
Since $\Delta\ge1$, $\E^{(k)}\Delta^p=1+\int_0^\infty pe^{ph}\PP^{(k)}(\Delta>e^h)\dd h$. Write $a=\nu(\tau)$, so $|a-\nu|\ll K/\sqrt T$
and hence $R_z\asymp_KR_\tau$ and the claimed quantities do not change, up to constants depending on $K$, if $z$ is replaced by $\tau$
in $\xi$ and $R$ (using Lemma~\ref{lem:ly-stab}, and $\Lambda_\xi=O(K^2)$ for $\xi=\tau$ against $\xi=z$). By Lemma~\ref{lem:ly-rate},
for $x=h/T\le\eta$ the right side of \eqref{eq:ly-prescribed} is $\asymp_K\min\{1,T^{\zeta(y)\nu(y)}e^{Tg(x)}\}$ and
\begin{equation}\label{eq:ly-quad}
 g(x)\le g(0)-ax-\tfrac c2x^2,\qquad
 \bigl|g(x)-g(0)+\nu(\hat y(0))x\bigr|\le Cx^2 ,
\end{equation}
since $-g'=\nu\circ\hat y$ has derivative $\asymp1$.

\emph{The case $p\le\nu$.} The contribution of $h\le\zeta(z)\log T+C$ is $\ll T^{\zeta(z)p}$, of $h>\eta T$ is $O(1)$
(by (iii), as $p\le\nu$), and of $T^{2/3}<h\le\eta T$ is $O(1)$, because $Tg(x)\le-ah-ch^2/(2T)$ leaves $e^{-cT^{1/3}/2}$ against
polynomial prefactors. In the range $\zeta(z)\log T+C\le h\le T^{2/3}$ one has $|y-z|\ll x+K/\sqrt T\le T^{-1/3}+K/\sqrt T$,
so $T^{\zeta(y)\nu(y)}\asymp T^{\zeta(z)\nu}$ by Lemma~\ref{lem:ly-stab}. Writing $h=\zeta(z)\log T+u$ and using
$T^{\zeta(z)(\nu-a)}\asymp_K1$, the integral is at most
\[
 CT^{\zeta(z)p}\int_0^\infty e^{-(a-p)u-cu^2/T}\,\dd u\ \ll\ T^{\zeta(z)p}\min\Bigl\{\sqrt T,\ \frac1{(a-p)_+}\Bigr\}\asymp_KT^{\zeta(z)p}R .
\]
For the lower bound restrict to $u\in[C,C+R]$ with $R\le\sqrt T$: there $h=O(\sqrt T)$, \eqref{eq:ly-quad} gives
$Tg(x)=-ah+O(K^2)$, and the integrand is $\gg T^{\zeta(z)p}e^{-(a-p)u}$, whose integral over an interval of length $R$ is $\gg T^{\zeta(z)p}R$.
Here $\xi=z$ (as $y_p\ge z$) and $\Lambda_\xi=0$.

\emph{The case $p\ge\nu$.} Now $y_p\le z$, $\xi=y_p$, and $R=\sqrt T$. The function $x\mapsto g(x)+px$ has the stationary point
$x_p$ where $\nu(\hat y(x_p))=p$, that is $\hat y(x_p)=y_p$, $x_p=(\tau-y_p)d_{y_p}/p\ge-CK/\sqrt T$, and $x_p\le\eta/2$ if $\eta_1$ is small. Its value is
\[
 g(x_p)+px_p=G(y_p,x_p)+px_p=y_p-z+\tau\log(z/y_p),\qquad\text{so}\qquad T(g(x_p)+px_p)=\Lambda_{y_p}.
\]
As $(g+p\,\cdot)''\asymp-1$ on $[-\eta,\eta]$, $\ -C(x-x_p)^2\le g(x)+px-(g(x_p)+px_p)\le-c(x-x_p)^2$. Hence for $|h-Tx_p|\le T^{2/3}$, where
$|y(x)-y_p|\ll T^{-1/3}$ and $\nu(y)\to p$, we get $T^{\zeta(y)\nu(y)}\asymp T^{\zeta(y_p)p}$ by Lemma~\ref{lem:ly-stab} and
\[
 e^{ph}\PP^{(k)}(\Delta>e^h)\ \ll\ e^{\Lambda_{y_p}}T^{\zeta(y_p)p}\,e^{-c(h-Tx_p)^2/T}
\]
(the minimum with $1$ only helps in the upper bound), while farther away the Gaussian factor $e^{-cT^{1/3}}$ absorbs all polynomial factors and (iii) handles $h>\eta T$, as $p<\nu+\chi$.
Integrating gives $\ll\sqrt Te^{\Lambda_{y_p}}T^{\zeta(y_p)p}$. The region $h\le\zeta(z)\log T+C$ contributes
$O(T^{\zeta(z)p})\ll\sqrt Te^{\Lambda_{y_p}}T^{\zeta(y_p)p}$ since $\Lambda_{y_p}\ge-CK^2$. For the lower bound take $h\in[h_1,h_1+\sqrt T]$ with
$h_1=\max(Tx_p,0)+C_K\sqrt T$; there $x-x_p\ll T^{-1/2}$, $Tg(x)\le-\tfrac12ax T\le-\zeta\nu\log T-1$ so that the minimum in \eqref{eq:ly-prescribed} equals the second entry,
and $e^{ph}\PP^{(k)}(\Delta>e^h)\gg e^{\Lambda_{y_p}}T^{\zeta(y_p)p}$. This is the lower bound $\gg\sqrt Te^{\Lambda_{y_p}}T^{\zeta(y_p)p}$.

The last assertion is the case $z=1$, $p=1$.
\end{proof}

The theorem is uniform in the three models, in $Q$, in $z\in\lyNb$ and in the counts with $|k-zT|\le K\sqrt T$,
and the constants depend only on $K$ and $\eps_0$. It is used in the next subsection to read off how the count responds to conditioning on a large value
(the exponent $\Lambda_y-\nu(y)h$ is exactly the derivative that Theorem~\ref{thm:count-given-height} integrates), and in
Section~\ref{sec:ly-allcounts} for the counts with $|\tau-z|\le\delta$.

%% ---------------------------------------------------------------------------
\subsection{How many factors does a large concentration require?}
\label{sec:ly-count-given-height}

Theorem~\ref{thm:prescribed} read in the other direction answers a natural question: given that
$\Delta>e^h$, how many prime factors does the integer (the permutation, the polynomial) have?
Write $H=\log\Delta$ and $\PP_{z,h}=\PP_z(\,\cdot\mid H>h)$, let $\nu=\nu(z)$,
$q=(1+h/T)/\lam$, and let $B=B_z(h)$ be the quantity of Proposition~\ref{prop:ly-in-tail} at intensity $z$.
Under $\PP_z$ the count typically lies within $O(\sqrt T)$ of $zT$.
Conditioning on $H>h$ favors a higher intensity at small scales. Up to $h=d_zT$,
the predicted shift in the count is $\nu h/d_z$. At $h=d_zT$ the center
reaches $(z+\nu)T=qT$, where $2^{qT}=e^{T+h}$. Beyond this point the
conditional count concentrates near $qT$ on a scale $B<\sqrt T$.

\begin{theorem}[The count given a large value]\label{thm:count-given-height}
There is $\eta>0$ such that for $z\in\lyNb$ and $0\le h\le(d_z+\eta)T$, uniformly in the three models and in $Q$,
\begin{equation}\label{eq:ly-table}
 \PP_{z,h}\bigl(|\omega-m|>ub\bigr)\ll e^{-cu}\quad(u\ge0),\qquad
 (m,b)=\begin{cases}\bigl(zT+\nu h/d_z,\ \sqrt T\bigr),&h\le d_zT,\\ \bigl(qT,\ B\bigr),&h\ge d_zT.\end{cases}
\end{equation}
For $h\ge d_zT$ put $U=qT-\omega$ and $J_z(l)=l^{1+\zeta(z)\nu}$ for $l\ge1$. For a fixed large $l_0$, uniformly
for $l_0\le l\le B$,
\begin{equation}\label{eq:ly-U}
 \PP_{z,h}(0<U\le l)\asymp J_z(l)/J_z(B),\qquad
 \PP_{z,h}(U\le-v)\ll e^{-cv}/J_z(B)\quad(v\ge0),
\end{equation}
and the second bound holds also if $B<l_0$. In both rows $\operatorname{Var}_{z,h}(\omega)\asymp b^2$ as soon as $b$ exceeds
a large absolute constant.
\end{theorem}

\paragraph{The obvious attempt.}
Conditioning on $\Delta>e^h$ changes the law of $\omega$, and the change is measured by the
Laplace transform $\E_{z,h}e^{s\omega}$. By the normalization of the three models this equals
$\E[y^{\omega}1_{H>h}]/(\E z^{\omega}\,\PP_z(H>h))$ with $y=ze^{s}$, which is the ratio of two \emph{tails} at different
intensities, times $e^{(y-z)T}$. So everything is in the tail estimate of Proposition~\ref{prop:ly-in-tail}(a), and the
difficulty is that the estimate is only up to constants. A constant factor in the transform would give nothing:
what is needed is that the constants cancel \emph{exactly} in the ratio, so that $e^{sm}$ times the ratio is bounded.
This is an identity between the rate function $I_*$ and the tilt, and we verify it directly.

\begin{proof}[Proof of Theorem~\ref{thm:count-given-height}]
Choose $\eta,s_0$ so small that the constants of Lemma~\ref{lem:ly-calc} hold and Proposition~\ref{prop:ly-in-tail}(a) applies
at $y=ze^s$, $|s|\le s_0$, for all $h\le(d_z+\eta)T$ ($d_y=d_z+O(s_0)$).

\paragraph{The tilting identity.}
For $|s|\le s_0$ and $y=ze^s$, Lemma~\ref{lem:ly-count} gives
\begin{equation}\label{eq:ly-tilt}
 \E_{z,h}e^{s\omega}=\frac{\E[y^{\omega}\1_{H>h}]}{\E z^{\omega}\,\PP_z(H>h)}\asymp e^{(y-z)T}\frac{\PP_y(H>h)}{\PP_z(H>h)} .
\end{equation}
Put $a_y=B_y^{\zeta(y)\nu(y)}e^{-\nu(y)h}$ and $a_z=B_z^{\zeta\nu}e^{-\nu h}$, so that the tail of Proposition~\ref{prop:ly-in-tail}(a)
is $F\min\{1,a\}$. For $h\le C\log T$ we use $|s|\log T\ll1$. Then both $B$'s are
$\asymp T$, and Lemma~\ref{lem:ly-stab} gives $\log(a_y/a_z)=O(1)$.
Hence $\min\{1,a_y\}\asymp\min\{1,a_z\}$ and
$F_y\asymp F_z\asymp1$; if $h\ge C\log T$ with $C$ large then $a_y,a_z<1$ and the ratio of tails is $(F_y/F_z)\,a_y/a_z$. By
Lemma~\ref{lem:ly-stab}, $B^{\zeta(y)\nu(y)}\asymp B^{\zeta\nu}$ whenever $|s|\log B\ll1$, which holds in all uses below.

\paragraph{Step 1: the row $h\le d_zT$.}
Take $s=\pm T^{-1/2}$ and $m=zT+\nu h/d_z$. For $h\le C\log T$ the exponent is $(y-z)T-sm=O(1)$ and the tail ratio is $\asymp1$. For $h\ge C\log T$
we have $F_y\asymp F_z\asymp1$ (if $h>d_yT$ then $h-d_yT\le d_zT-d_yT=O(\sqrt T)$ and $F_y\asymp1$, $B_y\asymp\sqrt T\asymp B_z$) and $B_y\asymp B_z$, so
\[
 \E_{z,h}e^{s(\omega-m)}\asymp\exp\bigl\{(y-z)T-sm+(\nu-\nu(y))h\bigr\}.
\]
Expanding $y-z=z(s+s^2/2+O(s^3))$ and $\nu(y)-\nu=\nu'(z)(y-z)+O(s^2)$, the terms of order $s$ are
\[
 s\bigl[zT-zT-\nu h/d_z-z\nu'(z)h\bigr]=0,\qquad\text{because }z\nu'(z)=-\nu/d_z\ \text{(Lemma~\ref{lem:ly-calc}(a)),}
\]
and the remaining terms are $O(s^2T+s^2h+s^3T)=O(1)$. Hence $\E_{z,h}e^{\pm(\omega-m)/\sqrt T}\ll1$ and by Markov's
inequality $\PP_{z,h}(\pm(\omega-m)>u\sqrt T)\ll e^{-u}$. This is the first row of \eqref{eq:ly-table}.

\paragraph{Step 2: the Laplace transform of $U$ for $h\ge d_zT$, $s\ge0$.}
Now $h\ge d_zT\ge d_yT$ (as $d_y$ decreases in $y$), so $F_y=(B_y/\sqrt T)e^{-TI_y(q)}$ with $I_y(x)=x\log(x/q_y)-x+q_y$, $q_y=y+\nu(y)$, $B_y^{-1}=B^{-1}+(d_z-d_y)$,
and the same for $z$. In particular $B_y\asymp(B^{-1}+s)^{-1}$ because $d_z-d_y\asymp s$. Multiplying \eqref{eq:ly-tilt} by $e^{-sqT}$,
\[
 L(s):=\E_{z,h}e^{-sU}\asymp\exp\Bigl\{(y-z)T-sqT+(\nu-\nu(y))h+T\bigl(I_z(q)-I_y(q)\bigr)\Bigr\}\,\frac{B_y}{B_z}\,\frac{B_y^{\zeta(y)\nu(y)}}{B_z^{\zeta\nu}} .
\]
The exponent vanishes identically. Indeed $\log(q_y/q_z)=s+(\nu(y)-\nu)\lam$ because $q_y=y2^{\nu(y)}$, hence
$I_z(q)-I_y(q)=q\bigl(s+(\nu(y)-\nu)\lam\bigr)+(z-y)+(\nu-\nu(y))$, and using $q\lam=1+h/T$,
\[
 (y-z)T-sqT+(\nu-\nu(y))h+T(I_z(q)-I_y(q))=(\nu-\nu(y))\bigl[h-qT\lam+T\bigr]=0 .
\]
Since $B_y^{\zeta(y)\nu(y)-\zeta\nu}=\exp(O(s\log B_y))=O(1)$ (for $sB_y\ll 1$ this is $O(\log B/B)$; otherwise $B_y\asymp1/s$), we get
\begin{equation}\label{eq:ly-laplace}
 L(s)\asymp\Bigl(\frac{B_y}{B}\Bigr)^{1+\zeta\nu}\asymp\frac{J_z\bigl(\max\{1,(B^{-1}+s)^{-1}\}\bigr)}{J_z(B)},\qquad0\le s\le s_0 .
\end{equation}

\paragraph{Step 3: consequences for $U$.}
(1) Take $s=s_0$ and Markov: $\PP_{z,h}(U\le-v)\le e^{-s_0v}L(s_0)\ll e^{-s_0v}/J_z(B)$; this also covers $B<l_0$.

(2) For $l_0\le l\le B$ and $s=1/l\le s_0$: $\PP_{z,h}(0<U\le l)\le eL(1/l)$, and $(B^{-1}+1/l)^{-1}\in[l/2,l]$, so the upper bound in \eqref{eq:ly-U}
follows from $J_z(l/2)\ge J_z(l)/2^{1+\zeta\nu}$. For the lower bound take $s=A/l$ with $A$ large. Splitting $L(s)$ according to
$U\le0$, $0<U\le l$, $U>l$, and using $e^{-sU}\le e^{-s_0U}$ for $U\le0$ and $e^{-sU}\le e^{-sl/2}e^{-sU/2}$ for $U>l$,
\[
 \PP_{z,h}(0<U\le l)\ge L(s)-L(s_0)-e^{-A/2}L(s/2).
\]
By \eqref{eq:ly-laplace}, $L(s)\ge c_A J_z(l)/J_z(B)$ since $(B^{-1}+A/l)^{-1}\ge l/(1+A)$, while $L(s/2)\le C_*L(s)$ with $C_*$ independent of $A$
(the arguments of $J_z$ differ by a factor at most $4$), and $L(s_0)\le C J_z(2/s_0)/J_z(B)\le L(s)/4$ once $l\ge l_0(A)$. Choosing $A$ with $e^{-A/2}C_*\le1/4$ and then $l_0$ gives
$\PP_{z,h}(0<U\le l)\ge L(s)/2\gg J_z(l)/J_z(B)$.

\paragraph{Step 4: the negative tilt and the second row of the table.}
Let $s=-s_1/B$ with $s_1>0$ small, $y=ze^s<z$. If $h-d_zT\ge C\sqrt T$ then still $h\ge d_yT$, with $B_y^{-1}=B^{-1}-(d_y-d_z)\asymp B^{-1}$, and the computation of
Step~2 applies verbatim, giving $L(s)\asymp1$. Otherwise $|h-d_zT|\le C\sqrt T$, $B\asymp\sqrt T$, and all of $F_z,F_y,B_z,B_y$ are comparable to $1,1,\sqrt T,\sqrt T$; the
exponent in \eqref{eq:ly-tilt} multiplied by $e^{-sqT}$ is a sum of terms of order $s\,(h-d_zT)=O(1)$, as in Step~1 with $qT=zT+\nu h/d_z+O(\sqrt T)$. Hence
$\E_{z,h}e^{s_1U/B}\ll1$ and $\PP_{z,h}(U\ge uB)\ll e^{-s_1u}$. With the first bound of \eqref{eq:ly-U} (for $B\ge1$)
this gives $\PP_{z,h}(|\omega-qT|>uB)\ll e^{-cu}$ and completes \eqref{eq:ly-table}.

\paragraph{Step 5: the variances.}
The upper bounds $\operatorname{Var}_{z,h}(\omega)\ll b^2$ follow from the exponential tails. \emph{Second row.} Let $b=B\ge l_1$ large. For fixed small $\eps\in(0,1)$, \eqref{eq:ly-U} gives $\PP_{z,h}(0<U\le\eps B)\ge c_1\eps^{\theta}$, where $\theta=1+\zeta\nu$, and $\PP_{z,h}(0<U\le\eps'B)\le C_2\eps'^{\theta}$ for every $\eps'$ with $\eps'B\ge l_0$.
Take $\eps'<\eps$ so small that $C_2\eps'^{\theta}\le c_1\eps^{\theta}/2$ and put $\eps''=\eps'/2$. Then $\PP_{z,h}(\eps'B<U\le\eps B)\ge c_1\eps^\theta/2$ and $\PP_{z,h}(0<U\le\eps''B)\ge c_1\eps''^{\theta}$;
these two sets are at distance $\ge\eps'B/2$, so $\operatorname{Var}_{z,h}(U)\gg B^2$ for $B\ge l_0/\eps''$. \emph{First row.} Let $X=(\omega-m)/\sqrt T$ and $s=-a/\sqrt T$, $a>0$ fixed, so $y<z$ and $d_y\ge d_z$; both transition factors are one, and $1\le B_y/B\ll1+a$, so the ratio of prefactors is
bounded below by a constant depending on $a$. Continuing the expansion of Step~1 to second order,
\[
 \log\E_{z,h}e^{-aX}\ \ge\ \frac{a^2}2\,\kappa(h/T)-O(1)-o_a(1),\qquad \kappa(x)=z-\bigl(z\nu'(z)+z^2\nu''(z)\bigr)x .
\]
Here $\kappa$ is affine, $\kappa(0)=z$, and $\kappa(d_z)=(z(1+\nu'(z)))^2/q$ (differentiate the identity of Step~2 twice at $s=0$), so $\kappa\ge c>0$ on $[0,d_z]$ (at $z=1$: $\kappa(0)=1$, $\kappa(d)=1.2619\ldots$). The same
computation at $2a$ gives $\E_{z,h}e^{-2aX}\ll_a1$. Choose $K$ with $\PP_{z,h}(|X|\le K)>1/2$ and then $a$ large so that $\E e^{-aX}>2e^{a(K+1)}$. Then
$\E[e^{-aX};X<-K-1]\ge e^{a(K+1)}$, and by Cauchy--Schwarz
$\PP_{z,h}(X\le-K-1)\ge e^{2a(K+1)}/\E e^{-2aX}\gg_a1$. The two sets $\{|X|\le K\}$ and $\{X\le-K-1\}$ are at distance $\ge1$ and have probability $\gg1$, so $\operatorname{Var}(X)\gg1$.
\end{proof}

The constants are uniform in the model, in $Q$, in $z\in\lyNb$ and in $h\le(d_z+\eta)T$. The theorem is used immediately below, and we plan to use its Laplace transform \eqref{eq:ly-laplace} in Paper~III~\cite{Paper3}.

\subsection{Which counts carry the mean?}
\label{sec:ly-mean-profile}

Theorem~\ref{thm:count-given-height} describes the count at a fixed height. The mean is dominated by all heights at once, with weights
$\nu e^{\nu h}\PP_z(H>h)\dd h$, so integrating over $h$ gives a statement about counts under the measure weighted by $\Delta^{\nu}$: for $z=1$, $\Delta$ itself, which
is what the mean is made of. For $z\in\lyNb$ define
\begin{equation*}
 \mathcal Q_z(E)=\frac{\E_z[\Delta^{\nu}\1_E]}{\E_z\Delta^{\nu}},\qquad\nu=\nu(z).
\end{equation*}
Under $\mathcal Q_1$ every integer is weighted by its own $\Delta$, so $\mathcal Q_1$ is the law that says which integers carry the mean.

\begin{corollary}[The mean profile]\label{cor:mean-profile}
For fixed $z\in\lyNb$, every subsequential weak limit under $\mathcal Q_z$ of $(H/T,\omega/T)$ is supported on the segment
\[
 \{(x,\ z+\nu x/d_z):\ 0\le x\le d_z\}.
\]
The law of the first coordinate has a density on $(0,d_z)$ which is bounded above and below by constants times $(1-x/d_z)^{\nu\zeta(z)}$, and no atoms at the end points. Moreover
$\omega-zT-\nu H/d_z=O(\sqrt T)$ in $\mathcal Q_z$-probability, uniformly in the three models and in $Q$.
\end{corollary}

For $z=1$, every subsequential limit of $a=\omega/T$ under $\mathcal Q_1$
has density comparable to $(2-a)^\zeta$ on $1<a<2$, by the change of variables
$a=1+x/d$. The exact profile and uniqueness of the limit remain open
for Paper~III~\cite{Paper3}.

\begin{proof}
Since $\Delta^{\nu}=e^{\nu H}=1+\int_0^H\nu e^{\nu h}\,\dd h$, for every bounded $f$,
\begin{equation}\label{eq:ly-mixture}
 \E_z[\Delta^\nu f]=\E_zf+\int_0^\infty w(h)\,\E_{z,h}[f]\,\dd h,\qquad w(h)=\nu e^{\nu h}\PP_z(H>h),
\end{equation}
so $\mathcal Q_z$ is a mixture of $\PP_z$ (mass $1/\E_z\Delta^\nu$) and of the laws $\PP_{z,h}$ with density $w(h)/\E_z\Delta^\nu$.
By Proposition~\ref{prop:ly-in-tail}(a), for $0\le h\le d_zT$ one has $\PP_z(H>h)\asymp\min\{1,B^{\zeta\nu}e^{-\nu h}\}$ and hence $w(h)\asymp\min\{e^{\nu h},B^{\zeta\nu}\}$,
which is $\asymp B^{\zeta\nu}$ for $h\ge C\log T$ and is $\ll B^{\zeta\nu}$ always. Integrating, $\int_0^{d_zT}w\asymp T^{1+\zeta\nu}$. For $d_zT<h\le(d_z+\eta)T$, $w(h)\ll B^{\zeta\nu}F\le T^{\zeta\nu/2}e^{-TI_*(q)}$ with
$TI_*(q)\asymp(h-d_zT)^2/T$, so $\int_{d_zT}^{(d_z+\eta)T}w\ll T^{1/2+\zeta\nu/2}$. For $h>(d_z+\eta)T$ use $\PP_z(H>h)\le e^{-(\nu+\eps)h}\E_z\Delta^{\nu+\eps}$ with
Proposition~\ref{prop:ly-in-tail}(d) and $D(\nu+\eps)=z(2^{\nu+\eps}-1)-\nu-\eps=d_z\eps+O(\eps^2)$: this gives $\PP_z(H>h)\ll T^Ce^{-\nu h}e^{-\eps(h-d_zT-O(\eps T))}$, and for $\eps$ small
the integral of $w$ over $h>(d_z+\eta)T$ is $O(e^{-c\eta T})$. Therefore
\begin{equation}\label{eq:ly-denominator}
 \E_z\Delta^{\nu}\asymp T^{1+\zeta\nu},
\end{equation}
the mass of $\PP_z$ in the mixture is $O(T^{-1-\zeta\nu})$, that of $h\le C\log T$ is $O(\log T/T)$, that of $h\ge d_zT$ is $O(T^{-1/2})$. So the mass is carried by $C\log T\le h\le d_zT$, where $w(h)\dd h/\E_z\Delta^\nu$ has density
$\asymp B^{\zeta\nu}/T^{1+\zeta\nu}$ in $h$, that is density $\asymp((d_z-x)+T^{-1/2})^{\zeta\nu}$ in $x=h/T$.

In this range the excess $H-h$ is tight: for $u\ge0$ and $h+u\le d_zT$, $B$ is decreasing in $h$ and so
$\PP_{z,h}(H>h+u)=\PP_z(H>h+u)/\PP_z(H>h)\ll e^{-\nu u}$; for $h+u>d_zT$ with $h\le d_zT$ use the same with $F\le1$ up to $(d_z+\eta)T$ and the moment bound beyond.
Thus $H=h+O(1)$ under $\PP_{z,h}$, uniformly, and by the first row of Theorem~\ref{thm:count-given-height}
\[
 \omega-zT-\nu H/d_z=(\omega-m)-\nu(H-h)/d_z=O(\sqrt T)
\]
in $\PP_{z,h}$-probability, uniformly in $h$ in this range. By \eqref{eq:ly-mixture} the same holds under $\mathcal Q_z$. Finally let $\phi\ge0$ be continuous on $[0,d_z]$. Extend $\phi$ constantly past $d_z$. Write $\varrho_T(x)\dd x$ for the
mixing measure in $x=h/T$ on $[0,d_z]$. Uniform continuity and the tightness
of $H-h$ on the range carrying the mass allow us to replace $H/T$ by $h/T$, so that $\E_{\mathcal Q_z}\phi(H/T)=\int_0^{d_z}\phi\,\varrho_T\,\dd x+o(1)$.
For $x\ge C\log T/T$ it satisfies
\[
 c\,(d_z-x+T^{-1/2})^{\zeta\nu}\le\varrho_T(x)\le C\,(d_z-x+T^{-1/2})^{\zeta\nu},
\]
so every subsequential limit $\mu$ of the law of $H/T$ satisfies $c(d_z-x)^{\zeta\nu}\dd x\le\dd\mu\le C(d_z-x)^{\zeta\nu}\dd x$ on $(0,d_z)$, with no mass at $0$ or at $d_z$ (the mass outside $[C\log T/T,d_z]$ is $o(1)$ and $\varrho_T$ is bounded). Since $\omega/T-z-\nu H/(d_zT)\to0$ in probability,
the limit of $(H/T,\omega/T)$ is supported on the segment. The comparison with $(1-x/d_z)^{\nu\zeta}$ is a change of constants.
\end{proof}

The constants and the convergence statements are uniform in $Q$ and in the model; the proof uses Theorem~\ref{thm:count-given-height} for $h\le d_zT$ only, and the tail form of
Proposition~\ref{prop:ly-in-tail}. Section~\ref{sec:ly-allcounts} takes the opposite direction (fixed count, moment over the height).

%% ---------------------------------------------------------------------------
\subsection{All counts}
\label{sec:ly-allcounts}

Theorem~\ref{thm:prescribed} treats the counts within $O(\sqrt T)$ of the typical count. The layer formula
\eqref{eq:layers} needs all counts between $T$ and $2T$, and we allow larger counts for the planned Paper~III~\cite{Paper3}. For the first time here
the count $k$ is allowed to be a macroscopic distance from $zT$, and the answer changes its shape twice, at $\tau=z$
and at $\tau=q_*=z+\nu(z)$. We now decrease $\eps_0$ once, so that $|\nu(a)-\nu(b)|\le\eta_1$ for $a,b\in\lyNb^{(2)}$, where $\eta_1$
is the constant of Theorem~\ref{thm:prescribed}.

Fix $z\in\lyNb$ and put $p=\nu(z)$, $q_*=z+p=z2^p$ and $\tau=k/T$. By \eqref{eq:ly-def-R} and Lemma~\ref{lem:ly-calc}, $p\in(1,1.03)$ if $z<1$ and
$p\le1$ if $z\ge1$. We write $\E^{(k)}$ for the expectation under $\PP^{(k)}$.

\begin{theorem}[The moment of order $\nu(z)$ at every count]\label{thm:allcounts}
Fix $C\ge3$. For $z\in\lyNb$ and $\tau=k/T\in[1-\eps_0,C]$, uniformly in the three models, in $Q$, in $z$ and in $k$,
\[
 \E^{(k)}\Delta^{p}\asymp
 \begin{cases}
 R(z-\tau)\,T^{\zeta(\tau)p}, &\tau\le z,\\[2pt]
 \sqrt T\,e^{TI_z(\tau)}\bigl(\sqrt T+(q_*-\tau)T\bigr)^{\zeta(z)p}, &z\le\tau\le q_*,\\[2pt]
 R(\tau-q_*)\,e^{p(k\lam-T)}\,R(\tau-q_*)^{\zeta(z)p}, &q_*\le\tau,
 \end{cases}
\]
with $R(v)=\max\{1,(T^{-1/2}+v)^{-1}\}$ and $I_z$ as in \eqref{eq:ly-count-law}. The implied constants depend only on $\eps_0$ and $C$.
\end{theorem}

Three remarks on the shape. In the first range the count is atypically small, the factors are fewer than the typical ones, and $\Delta$ is what it would be at intensity $\tau$ with a polynomial
correction $R(z-\tau)$ coming from the $p$-th moment being close to the critical one. In the middle range the count is atypically large and the exponential factor $e^{TI_z(\tau)}$ compensates for the
rarity of the count itself; the scale $\sqrt T+(q_*-\tau)T$ is the number of scales that remain after the construction of a large value of $\Delta$ has used the first $t_0=(k-zT)/p$ of
them. In the third range $2^{k}$ is so large that $\Delta\ge2^k/(L+1)$ already, and the only question is how many units of the scale $e^T$ are visible ($R(\tau-q_*)$, between $1$ and $\sqrt T$).

\paragraph{The obvious attempt.}
A tail comparison without the count restriction (as in the proof of Theorem~\ref{thm:prescribed}) loses a factor $T^{-1/2}$ at each stage, and here we cannot afford any loss: the
answer in the middle range is a pure power of $T$ whose exponent is not changed by a $\sqrt T$. The remedy is to keep the count throughout. We write the moment as a sum over the \emph{band} $t$ at which the
largest contribution is produced (the band majorant of Proposition~\ref{prop:ly-in-band}); the prefix before band $t$ contributes the factor $e^{pS_t}$, which is an exponential tilt of the prefix; the tilted prefix is a
Poisson variable of mean $\varsigma t$ for the new intensity $\varsigma=y2^p$, and \emph{its} atom supplies the factor $T^{-1/2}$ that the denominator $\PP_y(\omega=k)\asymp T^{-1/2}e^{-TI_y(\tau)}$ requires. The upper and lower
bounds are two readings of the same tilt: summing the tilted atoms over $t$, and using one tilted prefix at a time.

\begin{lemma}[The moment majorant]\label{lem:ly-majorant}
Let $y\in\lyNb^{+}$, $0<p\le1.05$, and consider the Poisson list of intensity $y$ on $N$ bins, with $S_t$, $Y_t$ as in Proposition~\ref{prop:ly-in-band}. Put $r=N-t$,
$W_t=\sum_{s\ge t}e^{S_s-S_t}Y_s$, and $Z_t=Y_t^p$ if $p\le1$, $Z_t=Y_tW_t^{p-1}$ if $p>1$. Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Delta_{\lyPo}^p\ll\sum_{t=0}^{N}e^{pS_t}Z_t$;
\item $Z_t$ depends only on the bins $\ge t$, and $\|Z_t\|_{1+\eps_*}\ll(1+r)^{\zeta(y)p}$ with $\eps_*=0.07$;
\item for every $\kappa>0$, $\Delta_{\lyPo}^p\ll_\kappa\sum_{t=0}^{N}e^{\kappa(N-t)}e^{pS_t}Y_t^{p}$ if $p>1$ as well (weighted H\"older), and $\Delta_{\lyPo}^p\ll\sum_te^{pS_t}Y_t^p$ if $p\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $g_t=e^{S_t}Y_t$, so $\Delta_{\lyPo}\ll\sum_tg_t$ by \eqref{eq:ly-band}. (a) For $p\le1$, $(\sum g_t)^p\le\sum g_t^p$. For $p>1$ put $\Sigma_t=\sum_{s\ge t}g_s$; since $a^p-b^p\le pa^{p-1}(a-b)$
for $a\ge b\ge0$, $\Sigma_t^p-\Sigma_{t+1}^p\le pg_t\Sigma_t^{p-1}$, and summing over $t$ gives $(\sum g_t)^p\le p\sum_tg_t\Sigma_t^{p-1}=p\sum_te^{pS_t}Y_tW_t^{p-1}$.

(b) $Z_t$ is a function of the bins $\ge t$ because $S_s-S_t$ is, for $s\ge t$. For $p\le1$, $\|Y_t^p\|_{1+\eps_*}=\|Y_t\|_{p(1+\eps_*)}^p\le\|Y_t\|_{6/5}^p\ll(1+r)^{\zeta p}$. For $p>1$ apply H\"older with the exponents
$5/6$ and $1/\gamma=2(p-1)$ in the sum $1/(1+\eps_*)=5/6+2(p-1)\le5/6+0.1<1$: $\|Y_tW_t^{p-1}\|_{1+\eps_*}\le\|Y_t\|_{6/5}\|W_t\|_{1/2}^{p-1}$, where $\|W\|_{1/2}=(\E W^{1/2})^2$.
By subadditivity of $x\mapsto x^{1/2}$ and independence of $S_s-S_t$ (a function of the bins $t,\dots,s-1$) and $Y_s$ (the bins $\ge s$),
\[
 \E W_t^{1/2}\le\sum_{s\ge t}\E e^{(S_s-S_t)/2}\,\E Y_s^{1/2}\ll\sum_{s\ge t}e^{-c_0(s-t)}(1+N-s)^{\zeta/2}\ll(1+r)^{\zeta/2},
\]
since $\E e^{(S_s-S_t)/2}=\exp\{(y(\sqrt2-1)-\frac12)(s-t)\}$, and $y(\sqrt2-1)-\tfrac12\le-0.07$ for $y\le1.02$. Hence $\|W_t\|_{1/2}\ll(1+r)^{\zeta}$ and $\|Z_t\|_{1+\eps_*}\ll(1+r)^{\zeta+\zeta(p-1)}$.

(c) For $p>1$ write $\sum g_t=\sum_te^{-\kappa'r_t}\,e^{\kappa'r_t}g_t$ with $r_t=N-t$ and apply H\"older with $p'=p/(p-1)$:
$(\sum g_t)^p\le(\sum_te^{-\kappa'p'r_t})^{p/p'}\sum_te^{\kappa'pr_t}g_t^p$; put $\kappa=\kappa'p$.
\end{proof}

\begin{lemma}[Localizing the count]\label{lem:ly-local}
Let $y\in\lyNb^{+}$, $0<p\le1.05$, $\varsigma=y2^p$, $D=y(2^p-1)-p$, and let $\eps_1\in(0,1)$. For $t\ge\eps_1T$, $m\in\mathbb Z$, put $m_t=yN+(\varsigma-y)t$ and $\ell=|m-m_t|$. Then
\[
 \E_y^{\lyPo}\bigl[e^{pS_t}Z_t\1_{\{\lyCnt_N=m\}}\bigr]\ll_{\eps_1}\frac{e^{Dt}}{\sqrt T}\,(1+N-t)^{\zeta(y)p}\,e^{-c\min(\ell^2/T,\ \ell)} .
\]
For every $t\ge0$ the left side is at most $C\,e^{Dt}(1+N-t)^{\zeta(y)p}$.
\end{lemma}

\begin{proof}
$S_t$ is a function of the bins $<t$ and $Z_t$ of the bins $\ge t$; let $\lyCnt'=\lyCnt[t,N)$. Since $\lyCnt_t$ is Poisson with mean $yt$, the tilt formula (Lemma~\ref{lem:ly-bern}(d), exact for Poisson variables) gives
$\E_y[e^{pS_t}\1_{\{\lyCnt_t=j\}}]=e^{Dt}\PP_{\varsigma}(\lyCnt_t=j)$. Hence the left side equals $e^{Dt}\E[Z_t\,\PP_\varsigma(\lyCnt_t=m-\lyCnt')]$. The mean of $\lyCnt'$ is $y(N-t)$ and the mean of
$\lyCnt_t$ under $\varsigma$ is $\varsigma t$; their sum is $m_t$. If $|\lyCnt'-y(N-t)|\le\ell/2$ then the required prefix count is at distance $\ge\ell/2$ from its mean and
$\PP_\varsigma(\cdot)\ll T^{-1/2}e^{-c\min(\ell^2/T,\ell)}$ by Lemma~\ref{lem:ly-bern}(a),(b) ($\varsigma t\asymp T$). Otherwise use H\"older: $\E[Z_t\1_{\{|\lyCnt'-y(N-t)|>\ell/2\}}]\le\|Z_t\|_{1+\eps_*}\PP(\cdots)^{\eps_*/(1+\eps_*)}$, the probability is at most $2e^{-c\min(\ell^2/T,\ell)}$ by
Lemma~\ref{lem:ly-bern}(b), and the atom of the prefix is $\ll T^{-1/2}$. In both cases Lemma~\ref{lem:ly-majorant}(b) supplies $(1+N-t)^{\zeta p}$. The last assertion is the same computation with the atom bounded by $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:allcounts}]
Throughout $\delta=\delta'=\eps_0$, and $\eps_1\le\delta/16$ is a small constant chosen below; constants depend on $\eps_0$, $C$ only. For $y>0$ put
\[
 J_y(k)=\E_y\bigl[\Delta^p\1_{\{\omega=k\}}\bigr],\qquad\text{so that}\qquad \E^{(k)}\Delta^p=J_y(k)/\PP_y(\omega=k)\quad\text{for every }y,
\]
and by Lemma~\ref{lem:ly-count}, $\PP_y(\omega=k)\asymp T^{-1/2}e^{-TI_y(\tau)}$.

\paragraph{Step 1: $\tau\le z+\delta$.}
Here Theorem~\ref{thm:prescribed} applies at intensity $\tau\in\lyNb^{(2)}$ with $k=\tau T$ exactly ($K=1$) and the same $p=\nu(z)$, which is within $\eta_1$ of $\nu(\tau)$ by the choice of $\eps_0$.
The number $y_p=p/(2^p-1)$ equals $z$, so $\xi=\min(\tau,z)$. If $\tau\le z$, then $\xi=\tau$, $\Lambda_\xi=0$, and $R=1/(T^{-1/2}+\nu(\tau)-\nu(z))\asymp R(z-\tau)$ since $\nu(\tau)-\nu(z)\asymp z-\tau$:
this is the first row. If $z\le\tau\le z+\delta$, then $\xi=z$, $(\nu(\tau)-p)_+=0$, so $R=\sqrt T$, and $\Lambda_z=T(z-\tau)+k\log(\tau/z)=TI_z(\tau)$, giving $\sqrt Te^{TI_z(\tau)}T^{\zeta(z)p}$; as
$q_*-\tau\ge p-2\delta\ge1/2$ here, $(\sqrt T+(q_*-\tau)T)^{\zeta p}\asymp T^{\zeta p}$, which is the second row.

\paragraph{The tilt for $\tau\ge z+\delta$.}
From now on $\tau\ge z+\delta$. Put
\begin{align*}
 y&=z\ \ (\tau\le q_*),\qquad y=\tau/2^{p}\ \ (\tau\ge q_*);\\
 \varsigma&=y2^{p}=\max\{q_*,\tau\},\qquad D=y(2^p-1)-p=(1-2^{-p})(\tau-q_*)_+ .
\end{align*}
Then \eqref{eq:ly-identity} reads $D+I_y(\tau)=p(\lam\tau-1)+I_\varsigma(\tau)$, and $I_\varsigma(\tau)=I_{q_*}(\tau)$ for $\tau\le q_*$, $I_\varsigma(\tau)=0$ for $\tau\ge q_*$. In particular
\begin{equation}\label{eq:ly-bookkeeping}
 e^{DT}e^{TI_y(\tau)}=e^{p(k\lam-T)}\ \ (\tau\ge q_*),\qquad e^{TI_z(\tau)}=e^{p(k\lam-T)+TI_{q_*}(\tau)}\ \ (\tau\le q_*).
\end{equation}
Also $y\le z+\delta'/2^p\in\lyNb^{+}$ if $\tau\le q_*+\delta'$.

\paragraph{Step 2: the upper bound for $z+\delta\le\tau\le q_*+\delta'$.}
By Proposition~\ref{prop:ly-in-compare}(a), integrating $\PP_y(\Delta>v,\omega=k)$ against $pv^{p-1}\dd v$,
\[
 J_y(k)\le\sum_ba_b\,\E^{\lyPo}_y\bigl[\Delta_{\lyPo}^p\1_{\{\lyCnt_N=k-b\}}\bigr]+O(X^{-1/4}),\qquad a_b=\int u^p\,\dd A(b,u),\ \ \sum_ba_be^{cb}\ll_c1 .
\]
By Lemma~\ref{lem:ly-majorant}(a) it suffices to bound $\sum_t\E[e^{pS_t}Z_t\1_{\{\lyCnt_N=m\}}]$, $m=k-b$. Let $m_t=yN+(\varsigma-y)t$ and $\ell=|k-m_t|$. Summing over $b$ (split at $b=\ell/2$ and use $\sum_{b>\ell/2}a_b\ll e^{-c\ell}$),
Lemma~\ref{lem:ly-local} gives for $t\ge\eps_1T$
\[
 \sum_ba_b\E^{\lyPo}_y\bigl[e^{pS_t}Z_t\1_{\{\lyCnt_N=k-b\}}\bigr]\ll\frac{e^{Dt}}{\sqrt T}(1+N-t)^{\zeta(y)p}e^{-c\min(\ell^2/T,\ell)}.
\]
\emph{The prefixes with $t<\eps_1T$.} Here $k-m_t\ge\delta T/2$ in both cases, and the required prefix count $m-\lyCnt'$ under the tilted law is either at least $\delta T/4$ above its mean
$\varsigma t\le2\eps_1T$, or $\lyCnt'$ exceeds its mean $y(N-t)$ by $\delta T/8$; both have probability $e^{-c_\delta T}$ (Lemma~\ref{lem:ly-bern}(b) and H\"older, as in Lemma~\ref{lem:ly-local}), and
$\sum_ba_b\1_{b>\delta T/4}\ll e^{-c\delta T}$. As $D\le1$, choosing $\eps_1\le c_\delta/2$ makes the total of these prefixes $\ll e^{DT-c_\delta T/2}$.

\emph{The middle range $z+\delta\le\tau\le q_*$.} Here $y=z$, $\varsigma=q_*$, $D=0$, $m_t=zN+pt$, so $\ell=p|t-t_0|+O(1)$ with $t_0=(k-zN)/p$, and $N-t_0=(q_*-\tau)T/p+O(1)$. Put $H'=\sqrt T+(q_*-\tau)T$.
Then $1+N-t\ll H'(1+|t-t_0|/\sqrt T)$, and
\[
 J_z(k)\ll T^{-1/2}\sum_t H'^{\zeta p}\Bigl(1+\frac{|t-t_0|}{\sqrt T}\Bigr)^{\zeta p}e^{-c\min(p^2(t-t_0)^2/T,\,p|t-t_0|)}+e^{-c_\delta T/2}\ll H'^{\zeta p}.
\]
Dividing by $\PP_z(\omega=k)\asymp T^{-1/2}e^{-TI_z(\tau)}$ gives the upper bound of the second row.

\emph{The range $q_*\le\tau\le q_*+\delta'$.} Now $y=\tau/2^p$, $\varsigma=\tau$, $D=(1-2^{-p})(\tau-q_*)\asymp\tau-q_*$, $k-m_t=(\tau-y)(T-t)+O(1)$ with $\tau-y\asymp1$, so $\ell\asymp r=N-t$. Put $\rho=R(\tau-q_*)\asymp\min\{\sqrt T,1/D\}$. Then
\[
 J_y(k)\ll\frac{e^{DN}}{\sqrt T}\sum_{r\ge0}(1+r)^{\zeta(y)p}e^{-Dr-cr^2/T}\ll\frac{e^{DT}}{\sqrt T}\,\rho^{1+\zeta(y)p},
\]
since for $r\le\rho$ the terms are $\ll\rho^{\zeta p}$ and for $r>\rho$ they decay like $e^{-r/(2\rho)}$. As $|y-z|\ll D$ and $\rho\le1/D$ we have $\zeta(y)\log\rho-\zeta(z)\log\rho=O(D\log(1/D))=O(1)$ (Lemma~\ref{lem:ly-stab}).
Dividing by $\PP_y(\omega=k)$ and using \eqref{eq:ly-bookkeeping} gives $\E^{(k)}\Delta^p\ll\rho\,e^{p(k\lam-T)}\rho^{\zeta(z)p}$, the third row.

\paragraph{Step 3: the upper bound for $\tau\ge q_*+\delta'$.}
Now $y=\tau/2^p$ may lie outside $\lyNb^{+}$, but $y_0=z+\delta'/2^{p+1}\in\lyNb^{+}$ and $y_0<y$. Split the Poisson list of intensity $y$ into independent lists of intensities $y_0$ and $y-y_0$. Adding to a list $m$ further points multiplies
$Y_t$ by at most $2^m$ (translation invariance of the supremum and the triangle inequality), and the number of added points in the bins $\ge t$ is Poisson with mean $(y-y_0)(N-t)$. Hence, with $D_0=y_0(2^p-1)-p\ge c(\delta')>0$,
\[
 \E_yY_t^p\ll e^{(D-D_0)r}\,(1+r)^{\zeta(y_0)p},\qquad r=N-t,
\]
by Lemma~\ref{lem:ly-majorant}(b) (at intensity $y_0$, $p\le1.05$, $6/5$ norm) and $\E2^{pM}=e^{(2^p-1)\mu}$ for $M\sim\mathrm{Po}(\mu)$. Fix $0<\kappa<D_0/2$ and use Lemma~\ref{lem:ly-majorant}(c). Tilting the prefix as in Lemma~\ref{lem:ly-local} (now with no $Z_t$ but $Y_t^p$, which is independent of the prefix), for $t\ge N/2$ the prefix atom is $\ll T^{-1/2}$, while for $t<N/2$ we use the bound $1$. Therefore
\begin{align*}
 &\sum_ba_b\E_y^{\lyPo}\Bigl[\sum_te^{\kappa r}e^{pS_t}Y_t^p\1_{\{\lyCnt_N=k-b\}}\Bigr]\\
 &\qquad\ll\sum_te^{\kappa r}e^{D(N-r)}e^{(D-D_0)r}(1+r)^{\zeta p}\,\varpi_t\ \ll\ \frac{e^{DN}}{\sqrt T},\qquad
 \varpi_t=\begin{cases}T^{-1/2},&r\le N/2,\\1,&r>N/2,\end{cases}
\end{align*}
because $e^{-(D_0-\kappa)r}(1+r)^{\zeta p}$ is summable, and for $r>N/2$ it is $\le e^{-cT}$, which absorbs the lost $\sqrt T$. Thus $J_y(k)\ll T^{-1/2}e^{DT}$, and by \eqref{eq:ly-bookkeeping} $\E^{(k)}\Delta^p\ll e^{p(k\lam-T)}$, which is the third row with $R(\tau-q_*)\asymp1$.

\paragraph{Step 4: the lower bound for $z+\delta\le\tau\le q_*+\delta'$.}
\emph{Why a single tilted prefix.} It would be natural to ask for $\Delta\gg e^{S_t}G$ at a single, deterministic $t$. But the weight $e^{pS_t}$ makes the contribution of one $t$ concentrated on the rare event that the prefix count is high, and the typical
value of $S_t$ under the tilt is not controlled by one $t$. The tilted prefixes at times $t,t'$ are nearly independent, so we use \emph{many} $t$ and the inequality $\max_tU_t\ge\sum_tU_t-\sum_{t<t'}\min(U_t,U_{t'})$, valid for nonnegative numbers.

Let $H'=\sqrt T+(q_*-\tau)T$ if $\tau\le q_*$ and $H'=\rho$ if $\tau\ge q_*$. In the second case suppose first $\rho\ge\rho_0$, a large constant. Take integer times
\[
 t\in\lyT:=\begin{cases}[t_0-4\sqrt T,\ t_0-3\sqrt T],&\tau\le q_*,\quad t_0=(k-zT)/p,\\ [T-C_0-2\rho,\ T-C_0-\rho],&\tau\ge q_*.\end{cases}
\]
In both cases $t\gg_\delta T$, the suffix $[t,T-C_0)$ has length $T-C_0-t\asymp H'$, and $Dt=DT+O(1)$ (for $\tau\le q_*$, $D=0$; for $\tau\ge q_*$, $D\rho\ll1$ and $t=T-O(\rho)$).
Work in the completed Bernoulli model at odds $y$. Let $\lyA_t$ be the intersection of the events: the count of all selected sites in the bins $<T-C_0$ is $k-1$; the sites of the bins $<t$ have total length $\le K_0e^t$; the sites of the bins
$[t,T-C_0)$ have total length $\le L/8$, their count is within $A\sqrt{T}$ of its mean $y(T-C_0-t)$ and at least $c_*H'^{\zeta(y)}$ distinct subsets of them have sums in one interval of length $e^t$ (Proposition~\ref{prop:ly-in-suffix},
$R=T-C_0-t$, with $\eps=1/8$). We choose $K_0$ first, then $A$, then $C_0$ so that $K_0e^t\le L/8$. On $\lyA_t$ the selection has $k-1$ sites and total length $\le L/4$; by the pigeonhole argument of Step~3 of the proof of Theorem~\ref{thm:prescribed},
$\Delta_{\lyBe}\ge c\,e^{S_t}H'^{\zeta(y)}$. With $U_t=e^{pS_t}\1_{\lyA_t}$ and $\lyEv$ the set of selections with $k-1$ sites and length $\le L/4$, Proposition~\ref{prop:ly-in-compare}(b) (with $a=y$ and integrating over $v$) gives
\begin{equation}\label{eq:ly-lower-start}
 J_y(k)\ \ge\ c\,\E^{\lyBe}_y\bigl[\Delta_{\lyBe}^p\1_{\lyEv}\bigr]\ \ge\ c\,H'^{\zeta(y)p}\ \E_y^{\lyBe}\max_{t\in\lyT}U_t .
\end{equation}
\emph{First moments.} The prefix bins and the suffix bins are independent. Tilting the prefix by $e^{pS_t}$ replaces its odds by $\varsigma$ and multiplies by $e^{Dt+O(1)}$ (Lemma~\ref{lem:ly-bern}(d) with $r=2^p$); hence
\[
 \E_y U_t=e^{Dt+O(1)}\ \E_{\rm suffix}\Bigl[\1_{\rm suffix\ ok}\ \PP_\varsigma\bigl(\lyCnt[0,t)=j,\ \text{length}\le K_0e^t\bigr)\Bigr],\qquad j=k-1-\lyCnt[t,T-C_0).
\]
On the suffix event the required prefix count $j$ satisfies $|j-\varsigma t|=O(\sqrt T)$: indeed $j-\varsigma t=k-y(T-t)-\varsigma t+O(\sqrt T)$, which is $p(t_0-t)+O(\sqrt T)$ for $\tau\le q_*$ and $(\tau-y)(T-t)+O(\sqrt T)=O(\rho+\sqrt T)$ for $\tau\ge q_*$.
By Lemma~\ref{lem:ly-bern}(a),(c) and Markov, the tilted probability is $\ge cT^{-1/2}$ for $K_0$ large. The suffix event has probability $\ge1/2$ (the three failure probabilities are $\le1/8$ each, the length one by Markov and $C_0$ large). So $\E_yU_t\gg e^{DT}T^{-1/2}$.

\emph{Second moments.} For $t<t+j$ in $\lyT$,
\[
 \min(U_t,U_{t+j})\le\sqrt{U_tU_{t+j}}\le e^{pS_t+(p/2)(S_{t+j}-S_t)}\1_{\{\lyCnt[0,T-C_0)=k-1\}} .
\]
Tilting the bins before $t$ by $2^p$ and the bins $[t,t+j)$ by $2^{p/2}$,
and then using the largest atom of the count of the first $t$ bins given everything after $t$,
\[
 \E_y\min(U_t,U_{t+j})\ll e^{Dt}\exp\bigl\{(y(2^{p/2}-1)-p/2)\,j\bigr\}T^{-1/2}\ll e^{DT-c_2j}T^{-1/2},
\]
where $y(2^{p/2}-1)-p/2=p\bigl(\tfrac{y/z}{2^{p/2}+1}-\tfrac12\bigr)\le-0.04p$ because $y/z\le1+\delta'<(2^{p/2}+1)/2$.

\emph{Conclusion.} Retain from $\lyT$ times at a large fixed spacing $j_0$ so that $\sum_{i\ge1}Ce^{-c_2ij_0}\le c/4$. Then $\sum_{t<t'}\E\min(U_t,U_{t'})\le\frac12\sum_t\E U_t$, and
$\E\max_tU_t\ge\frac12\sum_t\E U_t\gg\#\lyT'\,e^{DT}T^{-1/2}$ with $\#\lyT'\gg\sqrt T$ (for $\tau\le q_*$) or $\gg\rho$ (for $\tau\ge q_*$, $\rho\ge\rho_0$). By \eqref{eq:ly-lower-start}:
for $\tau\le q_*$, $J_z(k)\gg H'^{\zeta p}$, hence $\E^{(k)}\Delta^p\gg\sqrt Te^{TI_z(\tau)}H'^{\zeta p}$; for $\tau\ge q_*$, $J_y(k)\gg e^{DT}\rho^{1+\zeta p}/\sqrt T$ and, by \eqref{eq:ly-bookkeeping} and $G_y(\rho)\asymp G_z(\rho)$,
$\E^{(k)}\Delta^p\gg\rho\,e^{p(k\lam-T)}\rho^{\zeta(z)p}$.
If $\tau\ge q_*$ and $\rho<\rho_0$, no construction is needed: every configuration with $\omega=k$ has total size $\le L$, so cutting the range of subset sums into at most $L+1$ unit intervals gives $\Delta\ge2^k/(L+1)$ and
$\E^{(k)}\Delta^p\ge(2^k/(L+1))^p\gg e^{p(k\lam-T)}$.

\paragraph{Step 5: the lower bound for $\tau\ge q_*+\delta'$.} The same deterministic argument gives $\E^{(k)}\Delta^p\gg e^{p(k\lam-T)}$, which with Step~3 is the third row with $R(\tau-q_*)\asymp1$. This proves the theorem in all ranges.
\end{proof}

The theorem is uniform in the model, in $Q$, in $z\in\lyNb$, and in $k$ with $k/T\in[1-\eps_0,C]$; $C$ only enters through the compactness of $\tau$ in the Poisson estimates. It is used in the next corollary, and we plan to use it in Paper~III~\cite{Paper3} in the form of the layer formula and of
the edge and dense ranges.

\begin{corollary}[The layer formula]\label{cor:layers}
In each of the three models, uniformly in $Q$ and for every $\eps>0$ and $C\ge3$,
\[
 \E[\Delta\1_{\{\omega=k\}}]\asymp(\sqrt T+2T-k)^{\zeta}\qquad(T\le k\le2T),
\]
this is \eqref{eq:layers}. Moreover the conditional mean $\E^{(k)}\Delta$ has order $2^ke^{-T}T^{(1+\zeta)/2}$ for $k=2T+O(\sqrt T)$, and order $2^ke^{-T}$ for $(2+\eps)T\le k\le CT$ (with constants depending on $\eps$ and $C$).
\end{corollary}

\begin{proof}
Take $z=1$, so $p=\nu(1)=1$, $q_*=2$, $\zeta=\zeta(1)$ and $\PP_1=\PP$. For $T\le k\le2T$ the second row of Theorem~\ref{thm:allcounts} gives
$\E^{(k)}\Delta\asymp\sqrt Te^{TI_1(\tau)}(\sqrt T+(2-\tau)T)^{\zeta}$, while Lemma~\ref{lem:ly-count} with $a=1$ gives $\PP(\omega=k)\asymp T^{-1/2}e^{-TI_1(\tau)}$. The product is $(\sqrt T+2T-k)^{\zeta}$. For $k=2T+O(\sqrt T)$ the third row
(or the second, which agrees with it up to a constant there since $TI_2(\tau)=O(1)$) gives $\E^{(k)}\Delta\asymp\sqrt T\,2^ke^{-T}(\sqrt T)^{\zeta}$. For $(2+\eps)T\le k\le CT$ one has $R(\tau-2)\asymp_{\eps,C}1$.
\end{proof}

Uniformity: the model, $Q$, and $k$ in the stated ranges; the constants depend on $\eps$ and $C$ only in the last statement. The corollary is the statement of the introduction: each of the $T$ layers between $T$ and $2T$ contributes about $T^{\zeta}$,
more precisely $(\sqrt T+2T-k)^{\zeta}$; summing over $k$ gives $\sum_{T\le k\le2T}(2T-k)^{\zeta}\asymp T^{1+\zeta}$, in agreement with Theorem~\ref{thm:A} (the layers $k<T$ and $k>2T$ add exponentially less).

%% ---------------------------------------------------------------------------
\subsection{A local estimate for a single count}
\label{sec:ly-joint}

Theorem~\ref{thm:count-given-height} describes the \emph{law} of the count given a large value, and
Theorem~\ref{thm:allcounts} integrates over the height. The estimate of this section is the one underlying both: the
probability of the single event $\{H>h,\ \omega=k\}$, for a macroscopic height $h\ge\delta T$ and counts $k$ in the two ranges specified below.

Which count is cheapest? Under $\PP_y$, building a value $\Delta>e^h$ uses the first $t_*$ scales at the tilted rate $q_*(y)=y+\nu(y)$,
each scale adding $d_y$ to $S_t$, so $t_*=h/d_y$; the remaining $T-t_*$ scales are free and carry the count at the typical rate $y$. The total is
\begin{equation}\label{eq:ly-stationary}
 k=q_*(y)\,t_*+y\,(T-t_*)=yT+\nu(y)\,\frac h{d_y}.
\end{equation}
This is the relation between $(h,k)$ and the tilt $y$ that makes the joint event likely. Put $x=h/T$, $q=(1+x)/\lam$ and $U=qT-k$ as in
Theorem~\ref{thm:count-given-height}, and $\vartheta_y=1/\lam-y$. Then \eqref{eq:ly-stationary} is equivalent to
\[
 T=\frac h{d_y}+\frac{\lam U}{1-\lam y},\qquad\text{and then}\qquad U=\vartheta_y\Bigl(T-\frac h{d_y}\Bigr),
\]
so that $U\ge0$ means $h\le d_yT$, and $T-h/d_y=U/\vartheta_y$ is the number of free scales.

\begin{theorem}[A local estimate for a single count]\label{thm:joint}
Let $z\in\lyNb$, $\delta\in(0,1/10]$ and let $T$ be large. Uniformly in the three models and in $Q$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $C\ge0$. For every $h\ge0$ and every integer $k$ with $k/T\in[1/2,4]$ and $U=qT-k\le C$,
 \[
   \PP_z(H>h,\ \omega=k)\asymp_C T^{-1/2}e^{-TI_z(\tau)},\qquad\tau=k/T .
 \]
\item Let $h\ge\delta T$ and let $k$ be an integer with $U=qT-k\ge0$ such that the equation $T=h/d_y+\lam U/(1-\lam y)$ has a solution $y\in[1-3\eps_0,1+3\eps_0]$
 (it is unique, and \eqref{eq:ly-stationary} holds). Then
 \[
  \PP_z(H>h,\ \omega=k)\asymp_\delta\frac{(1+U)^{\zeta(y)\nu(y)}}{\sqrt T}\,
  \exp\bigl\{(y-z)T+k\log(z/y)-\nu(y)h\bigr\}.
 \]
\end{enumerate}
\end{theorem}

For a larger range of intensities, down to the critical one, the factor $(1+U)^{\zeta(y)\nu(y)}$ is replaced by $G_y(1+U)^{\nu(y)}$ with the scale function $G_y$ of the critical theory; as explained
in Section~\ref{sec:layers}, $G_y(s)\asymp s^{\zeta(y)}$ on $\lyNb^{+}$. For $U\le C$ the two forms agree, because the exponent in~(ii) is then $-TI_z(\tau)+O_C(1)$ (Lemma~\ref{lem:ly-joint-algebra} below). The upper bound in~(ii) uses Proposition~\ref{prop:ly-in-half}(b) (via Lemma~\ref{lem:ly-suffix-count}).

\begin{lemma}[Algebra of the stationary tilt]\label{lem:ly-joint-algebra}
Let $y\in\lyNb^{+}$, $h\ge0$, $T\ge1$, and let $k$ satisfy \eqref{eq:ly-stationary}; put $\tau=k/T$, $\nu=\nu(y)$, $\vartheta=\vartheta_y$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U=\vartheta\,(T-h/d_y)$, and $q_*(y)-\tau=\nu U/(\vartheta T)$.
\item For every $z>0$,
 \[
   (y-z)T+k\log(z/y)-\nu h=-TI_z(\tau)+TI_{q_*(y)}(\tau)-\lam\nu U .
 \]
 If $\tau$ lies in a compact subset of $(0,\infty)$ then $TI_{q_*(y)}(\tau)\asymp U^2/T$.
\item For fixed $h$ and $U$, the function $y\mapsto h/d_y+\lam U/(1-\lam y)$ is strictly increasing on $\lyNb^{+}$ (so $y$ is unique).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) From $q\lam=1+h/T$ we get $\lam U=T+h-\lam k$. Insert \eqref{eq:ly-stationary} and use $\lam\nu-d_y=1-\lam y$: $\lam U=T(1-\lam y)+h(d_y-\lam\nu)/d_y=(1-\lam y)(T-h/d_y)$, and $(1-\lam y)/\lam=\vartheta$. Next, $q_*(y)-\tau=y+\nu-y-\nu h/(d_yT)=\nu(1-h/(d_yT))=\nu U/(\vartheta T)$.

(b) We have $TI_z(\tau)=k\log(\tau/z)-k+zT$. Adding it to the left side gives $yT+k\log(\tau/y)-k-\nu h$, while $TI_{q_*}(\tau)=k\log(\tau/q_*)-k+q_*T$. The difference
is $(y-q_*)T+k\log(q_*/y)-\nu h=-\nu T+\lam\nu k-\nu h=-\nu(T+h-\lam k)=-\lam\nu U$, since $q_*/y=2^{\nu}$. The last assertion is Lemma~\ref{lem:ly-calc}(d) and (a).

(c) $d_y=\lam(y+\nu(y))-1$ has derivative $\lam(1+\nu')$ and $1+\nu'(y)=1-\nu/(yd_y)<0$ on $\lyNb^{+}$ (at $y=1$ it equals $1-1/d=-1.59\ldots$), so $d_y$ decreases and $h/d_y$ increases; $1/(1-\lam y)$ increases for $y<1/\lam$.
\end{proof}

\paragraph{The obvious attempt.}
By Markov's inequality, $\PP_y(H>h,\omega=k)\le e^{-ph}\,\E_y[\Delta^p\1_{\{\omega=k\}}]$ for every $p$. Take $p=\nu(y)$. Theorem~\ref{thm:allcounts} (read at the intensity $y$, in its middle range, for $y$ in the range of that theorem) gives
$\E_y[\Delta^p\1_{\{\omega=k\}}]=\PP_y(\omega=k)\,\E^{(k)}\Delta^p\asymp(\sqrt T+U)^{\zeta p}$, because $(q_*(y)-\tau)T=\nu U/\vartheta_y$ by Lemma~\ref{lem:ly-joint-algebra}(a) and the two exponentials $e^{\pm TI_y(\tau)}$ cancel.
Hence $\PP_y(H>h,\omega=k)\ll e^{-\nu h}(\sqrt T+U)^{\zeta\nu}$, which exceeds the claimed order $T^{-1/2}(1+U)^{\zeta\nu}e^{-\nu h}$ by a factor of at least $\sqrt T$. The loss is
the width of the window of heights that contribute to the moment: $\E[\Delta^p\1_{\{\omega=k\}}]$ is an integral over $h$ of $e^{ph}\PP(H>h,\omega=k)$, which near the optimum is flat on a window of length $\asymp\sqrt T$ (the scale of the Gaussian in
\eqref{eq:ly-quad}). Recovering the factor requires a bound that is local in $h$. The tail event is attacked through the band majorant: the large value is produced at
some scale $t$, and one sums over $t$ \emph{and the prefix count $m$}; the sum over $m$ is geometric, and the sum over $t$ is
controlled not by the prefix (which has an atom $T^{-1/2}$) but by the count of the remaining $U/\vartheta$ scales, which has an atom $U^{-1/2}$ and forces $t$ into a window of length $\sqrt U$.

\begin{lemma}[A sum over scales]\label{lem:ly-sumscales}
Let $\vartheta\in[0.4,1]$, $\zeta'\in[0,1)$, $c>0$, and let $N\ge1$. For an integer $0\le t\le N$ put $R_t=N+1-t$, and for real $\rho$ put $R_\rho=\max\{1,\rho\}$.
With $\Psi_R(D)=\min\{D^2/R,|D|\}$,
\[
 \sum_{t=0}^{N}R_t^{-1/2}\Bigl(\frac{R_t}{R_\rho}\Bigr)^{\zeta'}\exp\bigl\{-c\,\Psi_{R_t}\bigl(\vartheta(R_t-\rho)\bigr)\bigr\}\ \ll_{c,\vartheta,\zeta'}\ 1 ,
\]
uniformly in $N$ and $\rho\in\mathbb R$.
\end{lemma}

\begin{proof}
Write $D_t=\vartheta(R_t-\rho)$. (A) If $R_t\ge2R_\rho$ then $|R_t-\rho|\ge R_t/2$, hence $\Psi_{R_t}(D_t)\ge c'R_t$ and the term is at most $R_t^{\zeta'-1/2}e^{-cc'R_t}$ (note $R_\rho\ge1$); these terms sum to $O(1)$.
(B) If $R_\rho/2\le R_t<2R_\rho$ then $R_t\asymp R_\rho$ and the term is $\ll R_\rho^{-1/2}\bigl(e^{-c'(R_t-\rho)^2/R_\rho}+e^{-c'|R_t-\rho|}\bigr)$, whose sum over the integers $R_t$ in the window is $O(1)$ (a Gaussian sum of width $\sqrt{R_\rho}$ times $R_\rho^{-1/2}$, plus $R_\rho^{-1/2}\sum e^{-c'|x|}$); if $\rho<1$ the window contains at most one integer.
(C) If $R_t<R_\rho/2$ then $\rho=R_\rho>2$, $|D_t|\ge\vartheta R_\rho/2$ and $\Psi_{R_t}(D_t)\ge c'R_\rho$; the term is at most $e^{-cc'R_\rho}$ and there are at most $R_\rho$ of them.
\end{proof}

\begin{lemma}[A suffix band with a prescribed count]\label{lem:ly-suffix-count}
Let $y\in\lyNb^{+}$, let $p_0=1.04$, and consider the Poisson list of intensity $y$ on $N$ bins with $S_t,Y_t$ as in Proposition~\ref{prop:ly-in-band}. For $0\le t<N$ put $r=N-t$, $R=1+r$, $A=R^{\zeta(y)}$,
$W_t=\sum_{s\ge t}e^{S_s-S_t}Y_s$, $Z_t=Y_tW_t^{p_0-1}$ (a function of the bins $\ge t$), and $\lyCnt'=\lyCnt_N-\lyCnt_t$. Then for every integer $n$,
\[
 \E_y\bigl[Z_t\1_{\{\lyCnt'=n\}}\bigr]\ll A^{p_0}R^{-1/2}\exp\bigl\{-c\,\Psi_R(n-yr)\bigr\}.
\]
\end{lemma}

\begin{proof}
Let $b_1=1.19$, $\alpha=1/2$, $b'=\alpha/(p_0-1)=12.5$; then $1/b_1+1/b'=0.920\ldots<1$, and $y(2^{\alpha}-1)-\alpha\le-c_\alpha<0$ for $y\le1.02$. All constants are uniform for the intensity $y'$ in
$\lyNb^{+}$. Write $\mu_n(F)=\E[F\1_{\{\lyCnt'=n\}}]$; this is a measure of total mass $\PP(\lyCnt'=n)\ll R^{-1/2}$ (Lemma~\ref{lem:ly-bern}(a)).

\emph{Step 1: $\mu_n(Y_t^{b_1})\ll A^{b_1}R^{-1/2}$.} Let $r_1=\lceil r/2\rceil$. Apply Proposition~\ref{prop:ly-in-half}(b) to the list of the bins $t,\dots,N-1$ (rescaled by $e^{-t}$) with $D=3$: outside an event $\Omega_0$ of probability $\le e^{-cr}$,
$Y_t\le k_0Y_t^{(1)}+C2^{\lyCnt'}e^{-3r}$, where $Y_t^{(1)}$ is built from the first $r_1$ of these bins. We have
\begin{itemize}
\item $\mu_n\bigl((Y_t^{(1)})^{b_1}\bigr)\le\E[(Y_t^{(1)})^{b_1}]\ \sup_i\PP(\lyCnt^{(2)}=i)\ll A^{b_1}R^{-1/2}$, where $\lyCnt^{(2)}$ is the count of the other $r-r_1$ bins, independent of $Y_t^{(1)}$ (Proposition~\ref{prop:ly-in-band} for $r_1$ bins, as $b_1<6/5$, and Lemma~\ref{lem:ly-bern}(a));
\item $\mu_n\bigl((2^{\lyCnt'}e^{-3r})^{b_1}\bigr)\le e^{-3b_1r}\E2^{b_1\lyCnt'}=e^{-3b_1r+y(2^{b_1}-1)r}\ll e^{-r}\ll R^{-1/2}$;
\item $\mu_n(Y_t^{b_1}\1_{\Omega_0})\le\|Y_t\|_{6/5}^{b_1}\PP(\Omega_0)^{1-5b_1/6}\ll A^{b_1}e^{-c'r}$.
\end{itemize}
\emph{Step 2: $\mu_n(W_t^{\alpha})\ll A^{\alpha}R^{-1/2}$.} By subadditivity, $W_t^\alpha\le\sum_{s=t}^{N}e^{\alpha(S_s-S_t)}Y_s^\alpha$. The bins $[t,s)$ and $[s,N)$ are independent, and the first factor has expectation $e^{-c_\alpha(s-t)}$ without regard to the count. Hence, with $R_s=1+N-s$ and $A_s=R_s^{\zeta}$,
\[
 \mu_n\bigl(e^{\alpha(S_s-S_t)}Y_s^\alpha\bigr)\le e^{-c_\alpha(s-t)}\sup_{n'}\E\bigl[Y_s^\alpha\1_{\{\lyCnt[s,N)=n'\}}\bigr],
\]
and by H\"older and Step 1 (for the bins $\ge s$) $\E[Y_s^\alpha\1]\le\bigl(\E[Y_s^{b_1}\1]\bigr)^{\alpha/b_1}\PP(\cdot)^{1-\alpha/b_1}\ll A_s^{\alpha}R_s^{-1/2}$. Summing over $s$: for $s-t\le r/2$ we have $A_s\le A$, $R_s\ge R/2$, and the sum is $\ll A^\alpha R^{-1/2}$; for $s-t>r/2$ each term is at most $e^{-c_\alpha r/2}$ (as $A_s^{\alpha}R_s^{-1/2}\le1$).

\emph{Step 3: no exponential factor.} H\"older for the measure $\mu_n$ with the exponents $b_1$, $b'$, $(1-1/b_1-1/b')^{-1}$ applied to $Y_t\cdot W_t^{p_0-1}$, where $\|W_t^{p_0-1}\|_{L^{b'}(\mu_n)}=\mu_n(W_t^{\alpha})^{1/b'}$ gives
\[
 \mu_n(Z_t)\le\mu_n(Y_t^{b_1})^{1/b_1}\mu_n(W_t^\alpha)^{1/b'}\mu_n(1)^{1-1/b_1-1/b'}\ll A^{1+\alpha/b'}R^{-1/2}=A^{p_0}R^{-1/2}.
\]
This holds at every intensity of $\lyNb^{+}$ in place of $y$.

\emph{Step 4: the exponential factor.} Let $D=n-yr$. If $R\le R_0$ (a large constant) there is nothing more to prove for $|D|\le R^{2/3}$, and we use Step~3. If $R>R_0$ and $|D|\le R^{2/3}$, put $y'=n/r$, so that $|y'-y|\le R^{-1/3}\cdot C\le\eps_0$.
Changing the intensity of the points of the bins $\ge t$ at the fixed count $n$ multiplies the expectation of every functional by $\exp(-rI_y(y'))$ (the Radon--Nikodym factor $(y/y')^{n}e^{(y'-y)r}$), so by Step 3 at $y'$ and Lemma~\ref{lem:ly-calc}(d)
\[
 \mu_n(Z_t)\le e^{-rI_y(y')}\,\E_{y'}\bigl[Z_t\1_{\{\lyCnt'=n\}}\bigr]\ll e^{-cD^2/r}R^{ \zeta(y')p_0}R^{-1/2},
\]
and $R^{\zeta(y')}\asymp R^{\zeta(y)}$ by Lemma~\ref{lem:ly-stab}, since $|y'-y|\log R\ll R^{-1/3}\log R$. As $|D|\le R^{2/3}\le R$, $D^2/r\asymp\Psi_R(D)$. Finally if $|D|>R^{2/3}$ then $\Psi_R(D)\ge R^{1/3}$; by Lemma~\ref{lem:ly-majorant}(b) at $p=p_0$, $\|Z_t\|_{1+\eps_*}\ll A^{p_0}$, so H\"older gives
$\mu_n(Z_t)\ll A^{p_0}\bigl(R^{-1/2}e^{-c\Psi_R(D)}\bigr)^{\eps_*/(1+\eps_*)}\ll A^{p_0}R^{-1/2}e^{-c'\Psi_R(D)}$, because $R^{1/2}e^{-c''R^{1/3}}\ll1$.
\end{proof}

\begin{lemma}[Upper bound for the Poisson list]\label{lem:ly-joint-upper}
Let $\delta\in(0,1/10]$, $y\in[1-3\eps_0,1+3\eps_0]$, $\nu=\nu(y)$, $\vartheta=\vartheta_y$, and let $N=T+O(1)$. For a real $\tilde h\ge\delta T/2$ and an integer $\tilde k$ put
\[
 \hat t=\frac{\tilde k-yN-\tilde h/\lam}{\vartheta},\qquad R_0=\max\{1,\ N+1-\hat t\}.
\]
Then, for the Poisson list of intensity $y$ on $N$ bins,
\[
 \PP^{\lyPo}_y\bigl(\Delta_{\lyPo}>e^{\tilde h},\ \lyCnt_N=\tilde k\bigr)\ \ll_\delta\ T^{-1/2}R_0^{\zeta(y)\nu}e^{-\nu\tilde h}.
\]
\end{lemma}

\begin{proof}
Let $c_1$ be the constant in the band majorant \eqref{eq:ly-band}, so that $\Delta_{\lyPo}\le c_1\sum_tg_t$, $g_t=e^{S_t}Y_t$; put $p_0=1.04$ (so $\nu<p_0$), $\zeta=\zeta(y)$, and
\[
 H_*=\tilde h-\zeta\log R_0,\qquad w_t=S_t-H_* ,\qquad e^{-\nu H_*}=e^{-\nu\tilde h}R_0^{\zeta\nu}.
\]
The event $E=\{\Delta_{\lyPo}>e^{\tilde h}\}$ is contained in $E_{\rm I}\cup E_{\rm II}$, where $E_{\rm I}=\{w_t>0\text{ for some }t\}$ and $E_{\rm II}=E\cap\{w_t\le0\text{ for all }t\}$. We bound $\PP(E_{\rm I}\cap\{\lyCnt_N=\tilde k\})$ and $\PP(E_{\rm II}\cap\{\lyCnt_N=\tilde k\})$.
Put $\lyCnt_N=\lyCnt_t+\lyCnt'$ and recall that $S_t$ and $\lyCnt_t$ depend on the bins $<t$ and $Z_t,\lyCnt'$ on the bins $\ge t$. The tilt identity of Lemma~\ref{lem:ly-bern}(d) is exact for Poisson counts:
\begin{equation}\label{eq:ly-exact-tilt}
 \PP_y(\lyCnt_t=m)=e^{-\nu S}\,\PP_{q_*}(\lyCnt_t=m),\qquad S=\lam m-t,\quad q_*=y2^{\nu}.
\end{equation}
\emph{Bookkeeping of the count.} For a pair $(t,m)$ write $w=\lam m-t-H_*$ and $D=\tilde k-m-y(N-t)$ for the deviation of the count of the remaining bins. Then $D=-\vartheta(t-c_w)$, with $c_w=\tilde t-\ w/(\lam\vartheta)$ and $\tilde t=\hat t+\zeta\log R_0/(\lam\vartheta)$, that is
\begin{equation}\label{eq:ly-center}
 D=\vartheta\,(R_t-\rho_w),\qquad R_t=N+1-t,\qquad \rho_w=N+1-\hat t-\frac{\zeta\log R_0}{\lam\vartheta}+\frac w{\lam\vartheta}\ \le\ R_0+\frac{|w|}{\lam\vartheta}.
\end{equation}
(Only the inequality $\rho_w\le R_0+|w|/(\lam\vartheta)$ is used below; it follows from $N+1-\hat t\le R_0$ and $\log R_0\ge0$.)

\emph{Small $t$.} Let $c_0=c_0(\delta)>0$ be so small that $\PP_{q_*}(\lyCnt_t\ge\delta T/(4\lam))\le e^{-c'T}$ for $t<c_0T$. For these $t$ both parts below are bounded by $e^{-cT}$ times the target, as follows. In the first part, $w>0$ requires $m\ge H_*/\lam\ge\delta T/(3\lam)$, whose $q_*$-probability is $\le e^{-c'T}$, and the weight $e^{-\nu S}\le e^{-\nu H_*}$. In the second part, the terms with $\lam m-t\le\delta T/4$ have $w\le-\delta T/5$, hence carry the factor $e^{-(p_0-\nu)\delta T/5}$; the terms with $\lam m-t>\delta T/4$ have $m>\delta T/(4\lam)$ and their $q_*$-probability is $\le e^{-c'T}$. In either case the remaining factors are polynomial in $T$ by Lemma~\ref{lem:ly-suffix-count} (with $\Psi\ge0$, $A\le(T+1)^{0.43}$).
So we may and do restrict the sums to $t\ge c_0T$, where $\PP_{q_*}(\lyCnt_t=m)\ll T^{-1/2}$ for all $m$ (Lemma~\ref{lem:ly-bern}(a); the variance is $\asymp t$).

\emph{Part $E_{\rm I}$.} By independence, \eqref{eq:ly-exact-tilt}, $e^{-\nu S}=e^{-\nu(w+H_*)}$, and Lemma~\ref{lem:ly-bern}(e) for the count of the bins $\ge t$ (mean $yr$, so $\Psi_R$ with $R=R_t$),
\begin{align*}
 \PP(E_{\rm I},\lyCnt_N=\tilde k)&\le\sum_{t\ge c_0T}\ \sum_{m:\,w>0}\PP_y(\lyCnt_t=m)\,\PP(\lyCnt'=\tilde k-m)\\
 &\ll e^{-\nu H_*}T^{-1/2}\sum_{i\ge0}e^{-\nu\lam i}\sum_{t}R_t^{-1/2}\exp\{-c\Psi_{R_t}(\vartheta(R_t-\rho_{w_i}))\},
\end{align*}
where $m$ was written as $m=\lceil(t+H_*)/\lam\rceil+i$, so that $w=w_i\in(\lam i,\lam(i+1)]$ and we used $e^{-\nu w}\le e^{-\nu\lam i}$. By Lemma~\ref{lem:ly-sumscales} (with $\zeta'=0$) the sum over $t$ is $O(1)$ for each $i$; the sum over $i$ converges. Hence $\PP(E_{\rm I},\lyCnt_N=\tilde k)\ll T^{-1/2}e^{-\nu\tilde h}R_0^{\zeta\nu}$.

\emph{Part $E_{\rm II}$.} On $E_{\rm II}$, $\sum_tg_t>e^{\tilde h}/c_1$, so by Lemma~\ref{lem:ly-majorant}(a) at $p_0$,
$\1_{E_{\rm II}}\le(c_1/e^{\tilde h})^{p_0}\cdot p_0\sum_te^{p_0S_t}Z_t\1_{\{w_t\le0\}}$. Taking expectations on $\{\lyCnt_N=\tilde k\}$ and splitting at $\lyCnt_t=m$, then using
$\PP_y(\lyCnt_t=m)e^{p_0S}=e^{(p_0-\nu)S}\PP_{q_*}(\lyCnt_t=m)$ and $S=w+H_*$,
\begin{multline*}
 \PP(E_{\rm II},\lyCnt_N=\tilde k)\ll e^{-p_0\tilde h+(p_0-\nu)H_*}\sum_{t\ge c_0T}\ \sum_{m:\,w\le0}e^{(p_0-\nu)w}\,\PP_{q_*}(\lyCnt_t=m)\,\E\bigl[Z_t\1_{\{\lyCnt'=\tilde k-m\}}\bigr]\\
 +e^{-cT}(\ldots).
\end{multline*}
Now $e^{-p_0\tilde h+(p_0-\nu)H_*}=e^{-\nu\tilde h}R_0^{-(p_0-\nu)\zeta}$ and, by Lemma~\ref{lem:ly-suffix-count}, $\E[Z_t\1]\ll R_t^{\zeta p_0}R_t^{-1/2}e^{-c\Psi_{R_t}(D)}$. Write $m=\lfloor(t+H_*)/\lam\rfloor-i$, $i\ge0$, so $w\in[-\lam(i+1),-\lam i]$. Since $R_t^{\zeta p_0}R_0^{-(p_0-\nu)\zeta}=R_0^{\zeta\nu}\,(R_t/R_0)^{\zeta p_0}$, and $R_{\rho_w}\le R_0(1+|w|/(\lam\vartheta))$ by \eqref{eq:ly-center} (recall $R_0\ge1$), so that $(R_t/R_0)^{\zeta p_0}\le(1+|w|/(\lam\vartheta))^{\zeta p_0}(R_t/R_{\rho_w})^{\zeta p_0}$,
\[
 \PP(E_{\rm II},\lyCnt_N=\tilde k)\ll e^{-\nu\tilde h}R_0^{\zeta\nu}T^{-1/2}\sum_{i\ge0}e^{-(p_0-\nu)\lam i}(2+i)^{\zeta p_0}\sum_tR_t^{-1/2}\Bigl(\frac{R_t}{R_{\rho_{w_i}}}\Bigr)^{\zeta p_0}e^{-c\Psi_{R_t}(\vartheta(R_t-\rho_{w_i}))},
\]
and by Lemma~\ref{lem:ly-sumscales} (with $\zeta'=\zeta p_0<0.45$) the double sum converges. Here $p_0-\nu\ge0.01$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
\textbf{(i).} The upper bound is $\PP_z(H>h,\omega=k)\le\PP_z(\omega=k)\ll T^{-1/2}e^{-TI_z(\tau)}$ (Lemma~\ref{lem:ly-count}, with the compact interval $\lyJ=[1/2,4]\ni z,\tau$).
For the lower bound take $c_C=e^{-\lam(C+1)}/4$ and work in the completed Bernoulli model at odds $\tau$. Let $\lyEv_C$ be the set of selections with exactly $k-1$ sites and total length $\le c_CL$. As in the proof of Lemma~\ref{lem:ly-count}, Lemma~\ref{lem:ly-bern}(a),(c) and Markov's inequality show $\PP^{\lyBe}_\tau(\lyEv_C)\ge cT^{-1/2}$ if $C_0$ is large (depending on $C$). On $\lyEv_C$ all $2^{k-1}$ subset sums of the selected sites lie in $[0,c_CL]$, so some unit interval contains at least
$2^{k-1}/(c_CL+1)$ of them. Since $\lam k=T+h-\lam U$ and $L=e^T$, $2^{k-1}/(c_CL+1)\ge e^{h}e^{-\lam(C+1)}/(2c_C)>e^h$. By Proposition~\ref{prop:ly-in-compare}(b) with $y=\tau$, $a=z$ and $v=e^h$,
$\PP_z(H>h,\omega=k)\ge c\,e^{T(\tau-z)+k\log(z/\tau)}T^{-1/2}=cT^{-1/2}e^{-TI_z(\tau)}$.

\textbf{(ii).} \emph{Reduction to $\PP_y$.} Let $p=\nu=\nu(y)$ and $\zeta=\zeta(y)$. By Lemma~\ref{lem:ly-count} (first estimate) in each model $\PP_z(E\cap\{\omega=k\})\asymp(z/y)^ke^{(y-z)T}\PP_y(E\cap\{\omega=k\})$, so the claim is equivalent to
\begin{equation}\label{eq:ly-joint-y}
 \PP_y(H>h,\ \omega=k)\asymp\frac{(1+U)^{\zeta p}}{\sqrt T}\,e^{-ph}.
\end{equation}
If $U\le U_0$ (a constant fixed below), \eqref{eq:ly-joint-y} follows from (i): by Lemma~\ref{lem:ly-joint-algebra}(b) the exponent of the claim in (ii) equals $-TI_z(\tau)+O_{U_0}(1)$ (since $TI_{q_*}(\tau)\asymp U^2/T$), and $(1+U)^{\zeta p}\asymp_{U_0}1$. Hence assume $U\ge U_0$. Put $t_*=h/d_y\ge\delta T/d_y$, $r_*=T-t_*=U/\vartheta$ (Lemma~\ref{lem:ly-joint-algebra}(a)), and $N=T+O(1)$.

\emph{Upper bound.} By Proposition~\ref{prop:ly-in-compare}(a), with $h_1=\delta T/2$ and $s=\log u$,
\[
 \PP_y(H>h,\omega=k)\le\int\PP^{\lyPo}_y\bigl(\Delta_{\lyPo}>e^{h-s},\ \lyCnt_N=k-b\bigr)\,\dd A(b,u)+X^{-1/4}e^{-2h}\1_{\text{integers}} .
\]
The last term is $\ll e^{-cT}$ (indeed $X^{-1/4}=\exp(-e^{T}/4)$), negligible against the right side of \eqref{eq:ly-joint-y}, which is $\ge T^{-1/2}e^{-1.03h}\ge e^{-CT}$. In the integral let $\tilde k=k-b$ and $\tilde h=\max\{h-s,h_1\}$ (monotonicity in $\tilde h$ for $s>h-h_1$).
In Lemma~\ref{lem:ly-joint-upper}, $\hat t(\tilde k,\tilde h)=\hat t(k,h)+(-b+(h-\tilde h)/\lam)/\vartheta\ge\hat t(k,h)-b/\vartheta$, and by \eqref{eq:ly-stationary}, $\hat t(k,h)=t_*+O(1)$ (use $\nu/d_y-1/\lam=\vartheta/d_y$). Hence
$R_0\le\max\{1,\ N+1-t_*+O(1)+b/\vartheta\}\le C(1+U)(1+b)$. The Lemma gives, for $s\le h-h_1$,
\[
 \PP^{\lyPo}_y(\cdots)\ll T^{-1/2}\bigl(C(1+U)(1+b)\bigr)^{\zeta p}e^{-ph}u^{p},
\]
and, for $s>h-h_1$, the same with $e^{-ph_1}$ in place of $e^{-ph}u^p$. Since $p<1.03$ and $\int u^{5/4}e^{b}\,\dd A\le C$,
the first range contributes $\ll T^{-1/2}(1+U)^{\zeta p}e^{-ph}$. In the second range $\int_{u>e^{h-h_1}}(1+b)^{\zeta p}\dd A\ll e^{-(5/4)(h-h_1)}$, so the contribution is $\ll T^{-1/2}(1+U)^{\zeta p}e^{-ph}e^{-(5/4-p)(h-h_1)}$, which is smaller. This proves the upper bound in \eqref{eq:ly-joint-y}.

\emph{Lower bound: the construction.} We work in the completed Bernoulli model at odds $y$ and use $S_t=\lam\lyCnt[0,t)-t$, $\lyCnt[i,j)$ as in the proof of Theorem~\ref{thm:prescribed}.
Let $u_0=h-\zeta\log(1+U)$, $a=u_0+C_1$, $R_1(t)=\lfloor(T-C_0-t)/2\rfloor$, and
\[
 \lyT=\{t\in\mathbb Z:\ t_*-4\sqrt U\le t\le t_*-3\sqrt U\} ,\qquad\#\lyT\asymp\sqrt U .
\]
For $t\in\lyT$ one has $T-C_0-t=r_*+O(\sqrt U)$, so $R_1(t)\asymp U$ (for $U\ge U_0$), and $t\asymp T$. For $t\in\lyT$ let $\lyA_t$ be the intersection of:
\begin{itemize}
\item $\Sigma_t=\{a\le S_t\le a+2\}$, and $\lyL_t$: the total length of the sites selected in the bins $<t$ is at most $C_2e^t$;
\item $\lyG_t$: some interval of length $e^t$ contains the sums of at least $c_*R_1^{\zeta}$ distinct subsets of the sites of the bins $t,\dots,t+R_1-1$ (Proposition~\ref{prop:ly-in-suffix} with $\eps=1/8$);
 $\lyC_t$: $|\lyCnt[t,t+R_1)-yR_1|\le A\sqrt U$; and $\lyL'_t$: the total length of the sites of the bins $[t,t+R_1)$ is at most $L/16$;
\item $\lyD_t$: with $n_t=k-1-\lyCnt[0,t+R_1)$, the number of sites in the bins $[t+R_1,T-C_0)$ equals $n_t$ and their total length is at most $L/16$.
\end{itemize}
The constants are chosen in this order: $C_2$, then $c_*$, then $C_1$ (so that $c_*c\,e^{C_1}/(C_2+2)>1$ with the $c$ of \eqref{eq:ly-strip-joint} below), then $A$, then $U_0$ and $C_0$.

\emph{The strip.} As in \eqref{eq:ly-strip}, by the tilt of Lemma~\ref{lem:ly-bern}(d) with $r=2^{\nu}$, $p_t=\PP(\Sigma_t)=e^{-\nu a+O(1)}\PP_{q_*}(S_t\in[a,a+2])$. Under odds $q_*$ the mean of $S_t$ is $d_yt+O(1)$ and the variance is $\asymp t\asymp T$; now
$a-d_yt=-\zeta\log(1+U)+C_1+d_y(t_*-t)+O(1)=O(\sqrt U)=O(\sqrt T)$, so Lemma~\ref{lem:ly-bern}(a) gives
\begin{equation}\label{eq:ly-strip-joint}
 p_t\asymp e^{-\nu a}T^{-1/2}=e^{-\nu C_1}\,\frac{(1+U)^{\zeta\nu}}{\sqrt T}\,e^{-\nu h}.
\end{equation}
\emph{One visit.} $\PP(\Sigma_t\cap\lyL_t^c)\le p_t/4$ for $C_2$ large, by one-site deletion exactly as in the proof of Theorem~\ref{thm:prescribed}. The events $\lyG_t,\lyC_t,\lyL'_t$ depend only on the bins $\ge t$, hence are independent of $\Sigma_t\cap\lyL_t$; by Proposition~\ref{prop:ly-in-suffix},
Chebyshev and Markov (the expected length in the bins $<t+R_1$ is $\ll e^{t+R_1}\le Le^{-C_0/2}e^{-r_*/2}$) their intersection has probability $\ge3/4$ for $A$, $U_0$, $C_0$ large. On $\Sigma_t\cap\lyC_t$ the required count $n_t$ differs from the mean $y(T-C_0-t-R_1)$ of the last block by
\[
 n_t-y(T-C_0-t-R_1)=k-\frac{t+a}{\lam}-y(T-t)+O(\sqrt U)=\frac{h-a}\lam+O(\sqrt U)=O(\sqrt U),
\]
where we used \eqref{eq:ly-stationary}, $t=t_*+O(\sqrt U)$, $\nu/d_y-1/\lam=\vartheta/d_y$ and $h-a=\zeta\log(1+U)-C_1$. The last block has $\asymp U$ bins, so by Lemma~\ref{lem:ly-bern}(a) its count equals $n_t$ with probability $\ge cU^{-1/2}$, and by (c) and Markov the probability that, in addition, its total length exceeds $L/16$ is at most $48C\,e^{-C_0}U^{-1/2}$, smaller than half of that for $C_0$ large. Therefore
$c\,p_tU^{-1/2}\le\PP(\lyA_t)\le Cp_tU^{-1/2}$.

\emph{What $\lyA_t$ forces.} On $\lyA_t$ the selection has exactly $k-1$ sites and total length $\le C_2e^t+L/8\le L/4$, so it belongs to a set $\lyEv$ as in Proposition~\ref{prop:ly-in-compare}(b). The $2^{\lyCnt[0,t)}$ subsets of the prefix sites have sums in $[0,C_2e^t]$;
combined with the $c_*R_1^{\zeta}$ subsets of $\lyG_t$ (which use disjoint sites) they give $2^{\lyCnt[0,t)}c_*R_1^\zeta$ distinct subsets with sums in an interval of length $(C_2+1)e^t$, hence a unit interval with at least
$\frac{c_*}{C_2+2}e^{S_t}R_1^{\zeta}\ge\frac{c_*c}{C_2+2}e^{C_1}e^{h}>e^h$ of them, because $R_1\ge c(1+U)$.

\emph{Second moment.} For $t<t'=t+j$ in $\lyT$, on $\Sigma_t\cap\Sigma_{t'}$ the count in $[t,t')$ is at least $(j-2)/\lam$ while its mean is $yj\le(1/\lam-0.4)j$; by Chernoff $\PP(\Sigma_t\cap\Sigma_{t'})\le Cp_te^{-cj}$ (the block $[t,t')$ is independent of $\Sigma_t$). Since $\lyD_{t'}$ has conditional probability $\ll U^{-1/2}$ given all bins before $t'+R_1(t')$,
$\PP(\lyA_t\cap\lyA_{t'})\le Cp_te^{-cj}U^{-1/2}$. For $\lyVis=\sum_{t\in\lyT}\1_{\lyA_t}$,
\begin{align*}
 \E\lyVis&\asymp\sqrt U\,p_tU^{-1/2}=p_t,\\
 \E\lyVis^2&\le\E\lyVis+2\sum_{t<t'}\PP(\lyA_t\cap\lyA_{t'})\ll\E\lyVis+\sqrt U\,p_tU^{-1/2}\sum_{j\ge1}e^{-cj}\ll\E\lyVis .
\end{align*}
By Cauchy--Schwarz $\PP(\lyVis>0)\ge(\E\lyVis)^2/\E\lyVis^2\gg p_t$. By Proposition~\ref{prop:ly-in-compare}(b) with $a=y$, $\PP_y(H>h,\omega=k)\ge c\PP(\lyVis>0)\gg p_t$, which by \eqref{eq:ly-strip-joint} is the lower bound in \eqref{eq:ly-joint-y}.
\end{proof}

The constants are uniform in the three models, in $Q$, and in $y\in[1-3\eps_0,1+3\eps_0]$; they depend on $\delta$ and $\eps_0$. The restriction $h\ge\delta T$ is used twice: to make the prefix atoms $\asymp T^{-1/2}$, and to keep $t_*$ of order $T$. For smaller $h$ the relevant statement is Theorem~\ref{thm:prescribed}.

\begin{corollary}[The local law of the count at the crossover]\label{cor:ly-local-law}
There is $\eta>0$ with the following property. Let $z\in\lyNb$, $d_zT\le h\le(d_z+\eta)T$, $B=\sqrt T/(1+(h-d_zT)/\sqrt T)$ as in Proposition~\ref{prop:ly-in-tail}, $\nu=\nu(z)$, $\zeta=\zeta(z)$ and $C\ge1$.
Then, for every integer $k$ with $0\le U=qT-k\le CB$, uniformly in the three models and in $Q$,
\[
 \PP_{z,h}(\omega=k)\asymp_C\frac{(1+U)^{\zeta\nu}}{B^{1+\zeta\nu}}\ \Bigl(=\frac{(1+U)^{\zeta\nu}}{J_z(B)}\Bigr).
\]
\end{corollary}

\begin{proof}
Write $x=h/T$. \emph{The tilt exists and is close to $z$.} Let $F(y)=h/d_y+\lam U/(1-\lam y)$. At $y=z$, $F(z)\ge h/d_z\ge T$. Since $h-d_zT=T/B-\sqrt T$,
$h/d_y-T\le -c_1T/B$ for $y=z-c_2/B$ with $c_2$ large, while $\lam U/(1-\lam y)\le C'B\le C'T/B$ (as $B^2\le T$); so $F(z-c_2/B)<T$ for $c_2=c_2(C)$ and, by Lemma~\ref{lem:ly-joint-algebra}(c), the equation $F(y)=T$ has a unique solution
$y\in[z-c_2/B,z]$; it lies in $[1-3\eps_0,1+3\eps_0]$ because $1/B\ll\eta$ (the condition $h\le(d_z+\eta)T$ gives $B\gg1/\eta$). Moreover $|y-z|\ll1/B$ and $|\nu(y)-\nu|\ll1/B$.

\emph{Numerator and denominator.} Theorem~\ref{thm:joint}(ii) and Lemma~\ref{lem:ly-joint-algebra}(b) give
\begin{multline*}
 \PP_z(H>h,\omega=k)\asymp T^{-1/2}(1+U)^{\zeta(y)\nu(y)}\\
 \times\exp\{-TI_z(\tau)+TI_{q_*(y)}(\tau)-\lam\nu(y)U\},\qquad\tau=k/T=q-U/T .
\end{multline*}
By Proposition~\ref{prop:ly-in-tail}(a) (for $h>d_zT$ the minimum equals $B^{\zeta\nu}e^{-\nu h}$) and Lemma~\ref{lem:ly-calc}(c) in the form $TI_{q_*(z)}(q)+\nu h=TI_z(q)$,
$\PP_z(H>h)\asymp B^{1+\zeta\nu}T^{-1/2}e^{-TI_z(q)}$. The ratio of the two is $B^{-1-\zeta\nu}(1+U)^{\zeta\nu}e^{O(1)}$ once we show that
\[
 \Xi:=T\bigl(I_z(q)-I_z(\tau)\bigr)+TI_{q_*(y)}(\tau)-\lam\nu(y)U=O_C(1),\qquad \bigl|\zeta(y)\nu(y)-\zeta\nu\bigr|\log(1+U)=O_C(1).
\]
The second term is $O(B^{-1}\log B)$ by Lipschitz continuity. For the first,
\[
 T\bigl(I_z(q)-I_z(\tau)\bigr)=T\int_\tau^q\log(s/z)\,\dd s=U\log(q/z)+O(U^2/T),
\]
where $\log(q/z)=\lam\nu+\log(q/q_*(z))$ and
$|\log(q/q_*(z))|\ll|q-q_*(z)|=|h-d_zT|/(\lam T)\ll1/B$.
Hence $\Xi=U\lam(\nu-\nu(y))+O(U/B)+O(U^2/T)+TI_{q_*(y)}(\tau)=O(C)+O(C^2B^2/T)=O_C(1)$, using $TI_{q_*(y)}(\tau)\asymp U^2/T$ (Lemma~\ref{lem:ly-joint-algebra}(b)) and $B^2\le T$.
\end{proof}

The corollary is the local version of the upper-side estimate of Theorem~\ref{thm:count-given-height}: summing it over $0<U\le l$ gives $J_z(l)/J_z(B)$ of \eqref{eq:ly-U}. For $h\le d_zT$ the same computation, with a Taylor expansion of the exponent
around its maximum, gives a local Gaussian law with variance of order $T$; we do not need it, because Theorem~\ref{thm:count-given-height} already gives the concentration (and the variance) there.

%% ---------------------------------------------------------------------------
\subsection{Small values of $\Delta$}
\label{sec:ly-small}

Everything so far concerns large values of $\Delta$ or averages. The lower tail has a different character: Theorem~\ref{thm:lower-one-tree} gives $\Delta\asymp_{\PP}T^{\zeta(z)}$, that is, for every $\eps>0$ a constant $c_\eps$ with $\PP(\Delta<c_\eps T^{\zeta})\le\eps$, but with no information on how fast $c_\eps\to0$.
For the negative moments of $\Delta$ and for Paper~III~\cite{Paper3} we need an explicit rate, and the rate is stretched-exponential.

\begin{theorem}[Small values]\label{thm:small-values}
Fix $K>0$. There are $c,C_K>0$ such that, for $z\in\lyNb$, uniformly in the three models and in $Q$, for $u\ge1$ and every integer $k$ with $|k-zT|\le K\sqrt T$,
\[
 \PP_z\bigl(\Delta<T^{\zeta(z)}/u\bigr)+\PP^{(k)}\bigl(\Delta<T^{\zeta(z)}/u\bigr)\le C_Ke^{-cu^{2/3}} .
\]
Consequently, for every fixed $p>0$,
\[
 \E_z\Delta^{-p}\asymp_{K,p}\E^{(k)}\Delta^{-p}\asymp_{K,p}T^{-\zeta(z)p}.
\]
\end{theorem}

\noindent
The proof uses the one-tree construction of Proposition~\ref{prop:ly-in-tree} below, which is proved in Section~\ref{sec:ly-slots}.

\paragraph{The obvious attempts.}
Independence suggests a cheap argument: the list on $R$ bins contains $m$ independent blocks of $R/m$ bins, each having a $\Delta$ of order $(R/m)^{\zeta}$ with probability $\ge1/2$, and $\Delta$ of the whole list is at least the largest of them, which would give $\exp(-cu^{1/\zeta})$.
This is false for a reason that is worth keeping in mind: a block at scales $[t,t+R/m)$ has its subset sums spread in a window of length $e^t$, not $1$, and the unit window of $\Delta$ sees only a fraction $e^{-t}$ of them. Only the first block is at unit resolution. The multiplicativity of the problem is therefore not
a product of independent probabilities but a construction in which each scale must \emph{collide} with the preceding ones, exactly (to within the unit window). That is what the trees of Section~\ref{sec:constant-factors} do, and the failure probability of a tree is the issue. A tree has many splits, each of which succeeds with a probability that is large but not close enough to one for a union bound;
the cure is to make the failure probability of \emph{one split} exponentially small in the size $b$ of the lowest scale (by repeating a trial many times, with a potential function that controls the collisions between repeated trials), and then to choose $b$ as a power of the target loss $u$.

\begin{proposition}[A tree with a small failure probability]\label{prop:ly-in-tree}
There are constants $C_1\ge1$, $C$, $c_*>0$ and $b_0$ such that for every $y\in\lyNb$, all integers $b\ge b_0$ and $N\ge b$ with
$w:=\lfloor(N/(C_1b))^{\zeta(y)}\rfloor\ge2$ (the condition $N\ge b$ is automatic when $w\ge2$, since then $N\ge2^{1/\zeta(y)}C_1b$), the Poisson list of intensity $y$ (the continuous list, the prime list or the integer list)
restricted to the bins $b,b+1,\dots,N-1$ satisfies:
with probability at least $1-C\exp(-c_*b^{0.31})$ there are at least $w$ distinct subsets of its points whose sums lie in one interval of length one.
\end{proposition}

\noindent
Proposition~\ref{prop:cf-suffix} gives the same conclusion, with $c_bN^{\zeta(y)}$ sets, with failure probability $C_0(\log b)^{-3}$. Here the failure probability is exponentially small in a power of $b$. The proof is in Section~\ref{sec:ly-slots}: it keeps the trees, the clock, the slots and the information estimates of
Section~\ref{sec:cf-lower}, and replaces only the rule by which the correction of one split is chosen. Instead of $O(\log\log X)$ disjoint trials, a split of physical time $X$ makes up to $X^{0.626}$
nested trials, each using \emph{all} earlier points of its slot, and a potential function controls the collisions between the trials.

\begin{lemma}[A Poisson list rarely has small $\Delta$]\label{lem:ly-poisson-small}
There are $c_1,c_2,C>0$ and $D_0$ such that for $y\in\lyNb$, every integer $R\ge1$ and $D\ge D_0$,
\[
 \PP\bigl(\Delta_{\lyPo}<c_1R^{\zeta(y)}D^{-1.3}\bigr)\le C\exp(-c_2D^{0.92}),
\]
for the Poisson list of intensity $y$ on $R$ bins, where the list is the continuous list, the prime list or the integer list.
\end{lemma}

\begin{proof}
Put $b=\lceil D^3\rceil$, $N=\lfloor R/2\rfloor$ and $\zeta=\zeta(y)\le0.42$. If $w=\lfloor(N/(C_1b))^\zeta\rfloor\le1$, then $N<2^{1/\zeta}C_1b+C_1b$, hence $R^\zeta\le C'b^{\zeta}\le C''D^{3\zeta}\le C''D^{1.26}$. Then $c_1R^\zeta D^{-1.3}\le C''c_1D^{-0.04}\le1$ for $c_1$ small and $D\ge D_0$, and the event is empty, since $\Delta_{\lyPo}\ge1$ (the empty subset).
If $w\ge2$, then $\Delta_{\lyPo}\ge w$ with probability at least $1-C\exp(-c_*b^{0.31})$ by Proposition~\ref{prop:ly-in-tree} (restricting the points to the bins $\ge b$ can only decrease $\Delta$). Now $w\ge\frac12(N/(C_1b))^{\zeta}\ge c\,R^{\zeta}D^{-3\zeta}\ge cR^\zeta D^{-1.26}\ge c_1R^\zeta D^{-1.3}$, and $b^{0.31}\ge D^{0.93}\ge D^{0.92}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:small-values}]
\emph{The lower tail.} Let $v=c_1R^{\zeta(z)}D^{-1.3}$ with $R=\lceil N/2\rceil$, $N=T+O(1)$; and if $v\le1$ both events $\{\Delta<v\}$ are empty, as $\Delta\ge1$. For $v>1$ we use Proposition~\ref{prop:ly-in-compare}(a), second inequality, together with the monotonicity
$\Delta_{\lyPo}\ge\Delta^{(1/2)}_{\lyPo}$ (the $\Delta$ of the points in the first $R$ bins), and write $\lyCnt^{(1)},\lyCnt^{(2)}$ for the counts of the two halves, which are independent.
For the unconditioned law, summing over $k$ (the integer error $\sum_k\eps_X(v)\le LX^{-1/4}$ is negligible),
\[
 \PP_z(\Delta<v)\le\int\PP_z^{\lyPo}\bigl(\Delta^{(1/2)}_{\lyPo}<v\bigr)\,\dd A(b',u')+LX^{-1/4}\ll\exp(-c_2D^{0.92}),
\]
because $A$ has finite total mass and Lemma~\ref{lem:ly-poisson-small} applies to the list on $R$ bins. For the prescribed count, keeping the count as in Step~4 of the proof of Theorem~\ref{thm:prescribed},
\[
 \PP_z(\Delta<v,\omega=k)\le\int\PP_z^{\lyPo}\bigl(\Delta^{(1/2)}_{\lyPo}<v\bigr)\sup_i\PP\bigl(\lyCnt^{(2)}=i\bigr)\,\dd A+LX^{-1/4}\ll T^{-1/2}\exp(-c_2D^{0.92}),
\]
by Lemma~\ref{lem:ly-bern}(a) (the second half has mean $\asymp T$) and independence of the halves. Dividing by $\PP_z(\omega=k)\gg_KT^{-1/2}$ (Lemma~\ref{lem:ly-count}) gives the same bound for $\PP^{(k)}$ with a constant depending on $K$.

\emph{Choice of the parameters.} We have $R^{\zeta}\ge c_3T^{\zeta}$. Given $u\ge u_0:=D_0^{1.3}/(c_1c_3)$ put $D=(c_1c_3u)^{1/1.3}\ge D_0$; then $v=c_1R^{\zeta}D^{-1.3}\ge T^{\zeta}/u$, so $\{\Delta<T^{\zeta}/u\}\subseteq\{\Delta<v\}$, and
$\exp(-c_2D^{0.92})=\exp(-c\,u^{0.92/1.3})\le\exp(-cu^{2/3})$ because $0.92/1.3=0.707\ldots>2/3$ and $u\ge1$. For $u<u_0$ the claim holds after enlarging $C_K$.

\emph{Inverse moments.} Write
\[
 \E\bigl[(T^{\zeta}/\Delta)^p\bigr]=\int_0^{\infty}pu^{p-1}\PP\bigl(\Delta<T^{\zeta}/u\bigr)\dd u\le1+\int_1^\infty pu^{p-1}C_Ke^{-cu^{2/3}}\dd u\ll_{K,p}1,
\]
which is the upper bound (for $u\le1$ the probability is at most $1$).
For the lower bound, $\Delta\asymp_{\PP}T^{\zeta(z)}$ under both laws (Proposition~\ref{prop:ly-in-tail}(c) and Theorem~\ref{thm:prescribed}(i)), so for a constant $M_K$, $\PP(\Delta\le M_KT^{\zeta})\ge1/2$ and $\E\Delta^{-p}\ge\frac12(M_KT^{\zeta})^{-p}$.
\end{proof}

The exponent $2/3$ is not optimal and is not meant to be: it is the exponent that the loss $D^{1.3}$ allows. For intensities down to the critical one a further factor from the critical blocks enters; near one that factor is a constant and the loss comes entirely from the choice $b=D^3$ of the first scale.

%% ---------------------------------------------------------------------------
\subsection{The slot construction: proof of Proposition~\ref{prop:ly-in-tree}}
\label{sec:ly-slots}

Throughout this subsection $z=y\in\lyNb$; by the choice of $\eps_0$ we have $\lyNb^{+}\subseteq\lyZ$, the closed interval of intensities of Section~\ref{sec:constant-factors}, so that every
statement of Section~\ref{sec:cf-lower} applies. Let $\zeta_*>0$ be the minimum of $\zeta$ on $\lyZ$ and $K_{\lyZ}\ge1$ a bound for the constants $K_z$ of (F4) in Section~\ref{sec:constant-factors}
(Proposition~\ref{prop:gr-scaling}\ref{gr-sc-lim} gives $\zeta_*>0$). The proof has four parts: the reduction to the suffix model of Definition~\ref{def:cf-suffix}, the new rule for one decision,
its failure probability, and the survival of the leaves.

\paragraph{Reduction to the suffix model.}

\begin{proposition}[The suffix model with a small failure probability]\label{prop:ly-slot}
There are constants $C_1\ge1$, $b_0$, $C$ and $c_{**}\in(0,1]$, depending only on $\lyZ$, such that for every $z\in\lyZ$, every lattice spacing $\lyDl\in[0,1]$, every integer $b\ge b_0$ and every integer
$N\ge b$ with $w:=\lfloor(N/(C_1b))^{\zeta(z)}\rfloor\ge2$, the suffix model of Definition~\ref{def:cf-suffix} with intensity $z$ on the bins $b\le j<N$ has, with probability at least
$1-C\exp(-c_{**}b^{0.31})$, at least $w$ distinct sets of points whose sums lie in one interval of length $2b^{-3}$.
\end{proposition}

\begin{proof}[Proposition~\ref{prop:ly-slot} implies Proposition~\ref{prop:ly-in-tree}]
Take $C_1,b_0,c_{**}$ of Proposition~\ref{prop:ly-slot} and $c_*=c_{**}$; the constant $C$ is the constant $C'$ at the end of the proof.
\emph{The continuous list} is the suffix model with $\lyDl=0$ (the density $1/\xi$ on $[e^j,e^{j+1})$ has total mass one), and the claim is Proposition~\ref{prop:ly-slot}.
\emph{The integer list.} In the bin $j$ its points are the integers $j'\in[e^j,e^{j+1})$ with means $y/j'$; the suffix model with $\lyDl=1$ puts the means $y/(j'h_j)$ there, with $h_j=\sum_{j'\in[e^j,e^{j+1})}1/j'=1+O(e^{-j})$.
The two mean measures of the bin differ by a signed measure of total variation $y|h_j-1|=O(e^{-j})$, and two Poisson processes whose mean measures differ by a signed measure of total variation $\|\nu\|$ can be coupled so as to differ with probability at most $\|\nu\|$ (couple the points count by count).
Over the bins $j\ge b$ the probability is $O(e^{-b})$, and when the coupling succeeds the sets are the same sets of points. Their sums are integers lying in an interval of length $2b^{-3}<1$, hence equal.
\emph{The prime list.} In the bin $j$ the points are $\log\ell$, $\ell$ an odd prime with $\log\ell\in[e^j,e^{j+1})$, with means $y/\ell$. Cut $[e^j,e^{j+1})$ into intervals $J$ of lengths between $j^{-4}$ and $2j^{-4}$ ($O(e^jj^4)$ of them).
By (N1) of Section~\ref{sec:tr-lists} with $x=e^{u}$, $\sum_{\ell:\log\ell\in J}1/\ell=\int_J\dd\xi/\xi+O(e^{-3j})$ for each $J$. Poisson variables with the two sets of means differ in total variation by at most the difference of the means, so the counts in the intervals can be coupled except with probability
$O(\sum_{j\ge b}e^jj^4e^{-3j})=O(e^{-b})$. Replace the point $\log\ell\in J$ by a point drawn from the density $\propto1/\xi$ on $J$, independently. This gives a coupling of the prime list with a list $\mathcal S$ such that, outside an event of probability $O(e^{-b})$ (the failure of the coupling of the interval counts), the interval counts agree, so that $\mathcal S$ is the suffix model with $\lyDl=0$, whose points are those of the prime list moved inside their intervals, each by less than $2j^{-4}$; and $\mathcal S$ has the law of the suffix model also outside this event, by construction (the marginal law of the counts is that of independent Poisson variables of means $y\int_J\dd\xi/\xi$).
On the coupling event the total displacement is at most $2\sum_{j\ge b}m_jj^{-4}$, where $m_j$ is the number of points of the bin $j$ of $\mathcal S$, independent Poisson variables of mean $y$; since $\E\exp(\lambda\sum_jm_jj^{-4})=\exp(y\sum_j(e^{\lambda j^{-4}}-1))$, the choice $\lambda=2b^3$ (for which $\lambda j^{-4}\le2/b$, so that $\sum_{j\ge b}(e^{\lambda j^{-4}}-1)\le4b^3\sum_{j\ge b}j^{-4}=O(1)$) gives that the total displacement exceeds $1/4$ with probability at most $\exp(-b^3/4+C)$.
Otherwise every subset sum has moved by less than $1/4$, and sums that lay in an interval of length $2b^{-3}$ lie in an interval of length $1/2+2b^{-3}<1$.
In all three cases the failure probabilities add up to at most $C\exp(-c_{**}b^{0.31})+O(e^{-b})+\exp(-b^3/4+C)$, which is at most $C'\exp(-c_{**}b^{0.31})$ with an absolute constant $C'$, since $c_{**}\le1$ and $b^{0.31}\le b$.
\end{proof}

\paragraph{The tree, the clock and the slots.}
Fix $z,\lyDl,b,N$ as in Proposition~\ref{prop:ly-slot}, with $b\ge b_0$ and $b_0$ very large, as in Section~\ref{sec:cf-lower} (the numerical requirements below, such as $X^{.001}\ge4300$ for $X=X_v\ge6b$, hold once $\log b_0\ge10^4$). Put $\overline N=N/2$,
\[
 x_0=\Bigl(\frac N{25K_{\lyZ}b}\Bigr)^{\zeta(z)},\qquad k=\lfloor x_0\rfloor=\Bigl\lfloor\Bigl(\frac{\overline N}{12.5\,K_{\lyZ}\,b}\Bigr)^{\zeta(z)}\Bigr\rfloor,\qquad C_1=25K_{\lyZ}\,2^{1/\zeta_*}.
\]
Then $(N/(C_1b))^{\zeta(z)}=x_0\,2^{-\zeta(z)/\zeta_*}\le x_0/2$, so $w\ge2$ and $2w\le x_0$ give $2w\le k$ ($2w$ is an integer), in particular $k\ge4$ and $k/2\ge w$.
In Section~\ref{sec:cf-lower} the integer $N$ is taken large depending on $b$; it enters the construction only through $\overline N$ and $k$, and ``$N$ large'' is used there only for $k\ge2$ and in the last line of the proof of Proposition~\ref{prop:cf-suffix} ($k/2\ge c_bN^{\zeta(z)}$), which are replaced here by $k\ge4$ and $k/2\ge w$. Every physical time of the tree is at most $f(\overline N)\le\overline N<N$, and $X_v\ge6b$ for every split (Lemma~\ref{lem:cf-slots}(a) and its proof), so all the bins used (ordinary points, slots, buffers) lie in $[b,N)$.
We use, without change, the objects of Section~\ref{sec:cf-lower}: the number $\rho_0=\overline N\beta_k(z)\ge12.5b$ (\eqref{eq:cf-rho0}, which uses only $k\ge2$ and (F4)), a minimizing chronology on a tree with $k$ leaves, the activation times $T_v$ and
the deterministic estimates of Lemma~\ref{lem:cf-tree}, the warp $f$, the physical times $X_v=f(T_v)$ and Lemma~\ref{lem:cf-warp}, the auxiliary times, the retention rule and the reference law of Definition~\ref{def:cf-reference},
the arrows, the reach and Lemma~\ref{lem:cf-reach}, the rounded activations $\hat X_v$, the blocks, classes, colours and slots, with Lemma~\ref{lem:cf-slots} and the table of exponents after it, and the information Lemma~\ref{lem:cf-info}.
These are statements about the tree, the clock, the reference kernels and the placement of the slots; none of them depends on the way in which a correction is chosen. In the suffix model, which is in force, every bin carries independent
Poisson counts of mean $z$ and labels with density $1/\xi$ (if $\lyDl=0$) or mass proportional to $1/\xi$ on $\lyDl\Z$ (if $\lyDl>0$) in $[e^j,e^{j+1})$; slot bins are \emph{fresh} in the sense of Section~\ref{sec:cf-lower} (Lemma~\ref{lem:cf-slots}(d) and the paragraph after the table).

Fix a split $v$ and write $X=X_v$, $S=\hat X_v$ (the first bin of the slot of $v$), $\epsilon=X^{-3}$ and $\kappa=\max(\lyDl,\epsilon)$. The \emph{history} at $v$, the sum $Z$, the law $r_v$ of $Z$ given the history, and the notion of a \emph{good} history \eqref{eq:cf-good}
are those of Section~\ref{sec:cf-lower}. Recall that a history is good if $|Z|\le X^4e^S$ on the support of $r_v$ and $r_v(\mathcal G)\ge1/2$ for the set $\mathcal G$ of $Z$ with $r_v([Z-4\kappa,Z+4\kappa])\le e^{-S+X^{.946}}$.
We write $r'$ for the restriction of $r_v$ to $\mathcal G$ (a measure of mass at least $1/2$, not renormalized).

\paragraph{The rule for one decision.}
The decision at $v$ is the same kind of object as in Section~\ref{sec:cf-lower}: it chooses the ordinary differences at the retained points of $v$ and signs $\sigma\in\{-1,0,1\}$ on points of the slot of $v$, giving to the leaves below the two children of $v$ the bits $(\1_{\{\sigma=-1\}},\1_{\{\sigma=1\}})$. What changes is the way the signs and the points of the slot are chosen.
Fix the parameters (all depending on $X$)
\[
 \begin{aligned}
 &Q_0=\lceil X^{.31}\rceil,\quad g=\lceil\log(100Q_0)\rceil,\quad D_1=\lceil X^{.946}\rceil,\quad \Theta=\lceil X^{.32}\rceil,\\
 &\lyLev=\lfloor D_1/\Theta\rfloor+1,\quad a_i=2D_1+(i-1)\Theta\ \ (1\le i\le\lyLev),
 \end{aligned}
\]
so that $100Q_0\le e^g<100eQ_0$, $a_{\lyLev}\le3D_1$ and $\lyLev\ge X^{.626}/2$. For $X$ large, $\Theta\ge3Q_0(g+3)$, since $\Theta/Q_0\ge X^{.01}/2$ and $g=O(\log X)$. Let $t_1=\lceil X^{.947}\rceil-g-1$; the rule uses only the bins $S,\dots,S+t_1+g$ of the slot, which lie in the slot because the slot has $\lceil s^{.948}\rceil\ge X^{.947}+g+2$ bins ($s\ge X/2$ for $b$ large, since the blocks have length $O(s^{.998})$; Lemma~\ref{lem:cf-slots}(a)).
\begin{itemize}
\item \emph{The walk.} For $j\ge S$ let $n_j$ be the number of points in the bins $S,\dots,j-1$ and $R_j=(\log3)\,n_j-(j-S)$. The increments of $R$ are $(\log3)m_j-1$, $m_j$ the Poisson count of the bin $j$; since $z\log3-1\ge0.098$, $R$ has positive drift. (This walk $R_j$ is not to be confused with the total difference $R_w$ of a split, which appears in Lemma~\ref{lem:ly-density} and in the last proof.)
\item \emph{Passages.} Put $j_0=S$ and $j_i=\min\{j\ge j_{i-1}+g+2:\ R_j\ge a_i\}$ for $i\ge1$.
\item \emph{The trial $i$} is made at $j_i$ if $j_i$ exists and $j_i\le S+t_1$. Its \emph{word} consists of \emph{all} the points of the bins $S,\dots,j_i-1$, each with an independent uniform coefficient $\sigma_p\in\{-1,0,1\}$. The bins $j_i,\dots,j_i+g-1$ get coefficient $0$.
The \emph{special bin} is $L_i=j_i+g$: if it contains \emph{exactly two} points, take them in their given random order $U_1,U_2$ (independent of the labels), with coefficients $+1$ and $-1$; otherwise the trial is \emph{void}. For fixed labels let
 \[
  P_i=\Pr\Bigl\{\Bigl|Z+\sum_p\sigma_py_p+U_1-U_2\Bigr|\le\epsilon\Bigr\}\quad(P_i=0\text{ for a void trial}),
 \]
 the probability being over the ordinary word (hence $Z$) and the coefficients.
\item \emph{The rule.} Accept the first trial $i$ with $P_i\ge X^{-5}e^{-L_i}$ (as in \eqref{eq:cf-pay}), and then sample the ordinary word and the coefficients \emph{jointly, conditionally on the success event} $\{|Z+\sum\sigma_py_p+U_1-U_2|\le\epsilon\}$. If no trial is accepted, the split \emph{fails}: its ordinary word is sampled from the reference kernels without conditioning and its correction is zero.
\end{itemize}
All the coefficients of points outside the word of the accepted trial and its special points vanish. The decision uses the history, the counts and labels of the slot bins up to $L_i$ for the accepted $i$ (and the special points only through $P_i$ and the success event), and not the test \eqref{eq:cf-good}, which is used only in the analysis.
If the trial $i$ is accepted and the signs come out as prescribed, then the sums of the leaves below the two children of $v$ differ by $|Z+\sum\sigma_py_p+U_1-U_2|\le\epsilon$, and the point $U_1$ (bits $(0,1)$) distinguishes the two sets of leaves.

\emph{Why this rule.} The rule of Section~\ref{sec:cf-lower} makes $O(\log\log X)$ trials on disjoint blocks of bins, each succeeding with probability at least $c_4$, which gives the failure probability $(\log X)^{-4}$ and uses the independence of the trials. Here the trials share the points: a trial at a later passage uses the whole slot below it, whose word has $3^{n_j}$ values, more than the number of possible sums of size $e^{j}$, and one has to rule out that pairs of words with nearly equal sums make every trial unlikely to succeed.
The potential $C_j$ below measures this, and the positive drift of the walk $R$ keeps it under control.

\paragraph{The quantities.} For $j\ge S$ let $\mathcal F_j$ be generated by the history at $v$ and the counts and labels of the slot bins $S,\dots,j-1$ (and the random order of the points in their bins); by freshness the counts and labels of the bins $\ge j$ are independent of $\mathcal F_j$. The passage $j_i$ is a stopping time for $(\mathcal F_j)$, and $\mathcal F_{j_i}$ contains the outcome of all trials $i'<i$ (they use only bins $<j_{i'}+g+1\le j_i$). Let $y_p$ be the labels and put, for $j\ge S$ and a good history,
\[
 B_j=\Pr\Bigl\{\Bigl|Z-Z'+\sum_{p\le n_j}(\sigma_p-\sigma'_p)\,y_p\Bigr|\le2\epsilon\Bigr\},\qquad C_j=\frac{e^{j}B_j}{\kappa},
\]
where $Z,Z'$ are independent with the law $r'$ (a measure of mass $\ge1/2$: $B_j$ is computed with $r'\times r'$) and $\sigma,\sigma'$ are independent uniform ternary vectors, all independent of the labels $y_p$ of the points of the bins $S,\dots,j-1$, which are fixed. $B_j$ and $C_j$ are $\mathcal F_j$-measurable, and $B_j>0$ (it is at least $3^{-n_j}\,(r'\times r')\{|Z-Z'|\le2\epsilon\}$, taking $\sigma=\sigma'$), so that $0<C_j<\infty$.
Write $V_i$ for the event that the passage $j_i$ is \emph{valid}: $j_i$ exists, $j_i\le S+t_1$, and every bin among $S,\dots,j_i-1$ contains at most $Q_0$ points. Note $V_{i+1}\subseteq V_i$.

\emph{Observation \textup{(O)}.} If every bin of $[S,j)$ has at most $Q_0$ points, then $R$ rises by at most $(\log3)Q_0-1<1.1Q_0$ per bin on $[S,j]$. Since $\Theta\ge3Q_0(g+3)$, it follows by induction on $i$ that on $V_i$ the passage $j_i$ is the \emph{first} $j\ge S$ with $R_j\ge a_i$,
that $a_i\le R_{j_i}<a_i+1.1Q_0$, and that $j_{i}-j_{i-1}>g+2$ (indeed $R_{j'}<a_{i-1}+1.1Q_0(g+3)<a_i$ for $j_{i-1}\le j'<j_{i-1}+g+3$).

\begin{lemma}[A trial at a valid passage]\label{lem:ly-hit}
Fix $X$ large and a good history. There is an absolute $c_5>0$ such that on $V_i$,
\[
 \Pr\bigl\{P_i\ge X^{-5}e^{-L_i}\bigm|\mathcal F_{j_i}\bigr\}\ \ge\ \frac{c_5}{Q_0\,C_{j_i}} .
\]
\end{lemma}

\begin{proof}
Write $j=j_i$, $L=L_i$ and $n=n_j$. On $V_i$ every bin of $[S,j)$ has at most $Q_0$ points. Since $R_j\ge a_i\ge2D_1$ while $R_j\le(\log3)n_j\le1.1Q_0(j-S)$ and $Q_0\le2X^{.31}$, we have $j-S\ge2D_1/(1.1Q_0)\ge X^{.63}$.

\emph{The count event.} The bins $j,\dots,j+g$ are independent of $\mathcal F_j$, and the special bin has exactly two points with probability $q=z^2e^{-z}/2>0.18$. We condition on this event.

\emph{The window.} For $Z\in\mathrm{supp}\,r_v$ and a choice of coefficients the \emph{target} $\tau=-Z-\sum\sigma_py_p$ satisfies
\[
 |\tau|\le X^4e^S+Q_0\sum_{j'=S}^{j-1}e^{j'+1}\le X^4e^S+1.6Q_0e^{j}\le1.7Q_0e^{j}<e^{L}/10,
\]
since $e^{j-S}\ge e^{X^{.63}}\gg X^4$ and $e^{L}=e^{j+g}\ge100Q_0e^{j}$. The window estimate \eqref{eq:cf-window}, established in the proof of Lemma~\ref{lem:cf-trial} for every target on the lattice with $|\tau|<e^L/2$, gives for every such target $0.1\kappa e^{-L}\le\Pr\{|U_1-U_2-\tau|\le\epsilon\}\le C\kappa e^{-L}$ (the lattice case included: $Z$ and all labels lie on the lattice).
Let $P'\le P_i$ be $P_i$ computed with $r'$ in place of $r_v$. Averaging over $Z$ (mass $\ge1/2$) and the coefficients,
\[
 \E\bigl[P'\bigm|\mathcal F_j,\text{special bin has two points}\bigr]\ge0.05\,\kappa e^{-L}.
\]

\emph{The second moment.} Take two independent copies $(Z,\sigma)$, $(Z',\sigma')$ of the ordinary sum and the coefficients, with $Z,Z'\sim r'$. If both succeed, then $|Z-Z'+\sum(\sigma_p-\sigma'_p)y_p|\le2\epsilon$ (the special terms cancel) and, given the copies, $|U_1-U_2-\tau|\le\epsilon$, which has probability at most $C\kappa e^{-L}$. Hence
\[
 \E\bigl[P'^2\bigm|\mathcal F_j,\text{two points}\bigr]\le C\kappa e^{-L}B_j .
\]

\emph{Conclusion.} By the Paley--Zygmund inequality, given $\mathcal F_j$ and the count event, $P'\ge\frac12\E P'\ge0.025\,\kappa e^{-L}\ge X^{-5}e^{-L}$ (recall $\kappa\ge X^{-3}$) with probability at least $(\E P')^2/(4\E P'^2)\ge c\,\kappa e^{-L}/B_j=c\,e^{-g}/C_j$, and $e^{g}<100eQ_0$.
Multiplying by $q$ gives the claim.
\end{proof}

\begin{lemma}[Visits of the walk]\label{lem:ly-visits}
There is an absolute $C_{\rm vis}$ such that, for every stopping time $l\ge S$ of $(\mathcal F_j)$ and every $\mathcal F_l$-measurable real $u$, almost surely on $\{l<\infty\}$ the expected number of $t\ge1$ with $R_{l+t}\in[u,u+1)$, given $\mathcal F_l$, is at most $C_{\rm vis}$.
\end{lemma}

\begin{proof}
By the strong Markov property at the stopping time $l$ (the bins $\ge l$ are independent of $\mathcal F_l$), given $\mathcal F_l$ the process $W_t=R_{l+t}-R_l$ is a random walk with independent increments $(\log3)m-1$, $m\sim$ Poisson of mean $z\ge0.9999$. Two points of $[u,u+1)$ differ by less than $1$, so by the strong Markov property at the first entrance of $R$ into $[u,u+1)$ after $l$,
the expected number of visits is at most $1+\sum_{t\ge1}\Pr(W_t\in(-1,1))\le1+\sum_{t\ge1}\Pr(n_t<(t+1)/\log3)$, where $n_t$ is Poisson of mean $zt$. The terms with $t<100$ are at most $1$ each. For $t\ge100$, $\rho=(t+1)/(zt\log3)\le0.92$ and $\rho\log\rho-\rho+1\ge0.003$, so the Poisson lower tail $\Pr(\mathrm{Poi}(\mu)\le\rho\mu)\le e^{-\mu(\rho\log\rho-\rho+1)}$ bounds the terms with $t\ge100$ by $e^{-0.0029t}$.
\end{proof}

\begin{lemma}[The drift inequality]\label{lem:ly-drift}
There is an absolute $C_*$ with the following property. Let $l\ge S$ be a stopping time of $(\mathcal F_j)$ and $a$ an $\mathcal F_l$-measurable random variable. On the $\mathcal F_l$-measurable event $A=\{l<\infty,\ a\ge R_l+2Q_0(g+2)\}$ put $j=\min\{j'\ge l+g+2:\ R_{j'}\ge a\}$, and let $V$ be the event that $A$ holds, $j<\infty$ and every bin among $l,\dots,j-1$ has at most $Q_0$ points. Then, almost surely on $A$,
\[
 \E\bigl[C_j\1_V\bigm|\mathcal F_l\bigr]\ \le\ C_*+e^{R_l-a}\,C_l .
\]
\end{lemma}

\begin{proof}
By the strong Markov property at $l$ the bins $\ge l$ are independent of $\mathcal F_l$. Condition also on the counts of all the bins, which determine $j$, $V$ and the numbers $n_{j'}$, $R_{j'}$; only the labels of the points of the bins $l,\dots,j-1$ (the \emph{new} points) are random. Write $\delta_p=\sigma_p-\sigma'_p$, a variable with $\Pr(\delta_p=0)=1/3$ and $|\delta_p|\le2$, so that
$B_j=\Pr\{|Z-Z'+\sum_{p\le n_j}\delta_py_p|\le2\epsilon\}$. Split according to the last new point at which $\delta_p\ne0$.

\emph{No new point with $\delta_p\ne0$.} Independence of the new $\delta_p$ from the rest gives the contribution $3^{-(n_j-n_l)}B_l$ (with $B_l$ computed with the old points, which are fixed).

\emph{The last new point $p^*$ with $\delta_{p^*}\ne0$, in the bin $q$ ($l\le q<j$).} The event that $\delta_p=0$ for the new points after $p^*$ and $\delta_{p^*}\ne0$ has probability at most $3^{-(n_j-p^*)}$, and given $Z,Z',\delta$ and all labels but $y_{p^*}$, the inequality confines $y_{p^*}$ to an interval of length at most $4\epsilon$. The label has density at most $e^{-q}$ in the continuous case, so the interval has mass at most $4\epsilon e^{-q}\le4\kappa e^{-q}$; in the lattice case each lattice point has mass at most $C\lyDl\,e^{-q}$ and the interval contains at most $4\epsilon/\lyDl+1$ lattice points, so its mass is at most $C(4\epsilon+\lyDl)e^{-q}\le5C\kappa e^{-q}$. In both cases the probability is at most $C\kappa e^{-q}$. Summing over the at most $m_q$ points of the bin $q$, whose
exponents $n_j-p^*$ differ by $0,1,\dots,m_q-1$, gives at most $\frac32\,C\kappa e^{-q}3^{-(n_j-n_{q+1})}$. Thus the expectation over the new labels is
\[
 \E\bigl[B_j\bigr]\le3^{-(n_j-n_l)}B_l+C\kappa\sum_{q=l}^{j-1}e^{-q}3^{-(n_j-n_{q+1})}.
\]
Since $R_{j'}-R_{j''}=(\log3)(n_{j'}-n_{j''})-(j'-j'')$, we have $e^{j-l}3^{-(n_j-n_l)}=e^{R_l-R_j}$ and $e^{j-q}3^{-(n_j-n_{q+1})}=e\,e^{R_{q+1}-R_j}$; therefore
\[
 \E[C_j\mid\mathcal F_l,\text{counts}]\le e^{R_l-R_j}C_l+C\sum_{q=l}^{j-1}e^{R_{q+1}-R_j}.
\]
On $V$ we have $R_{q'}<a$ for all $l<q'<j$: for $q'<l+g+2$ because $R_{q'}\le R_l+1.1Q_0(g+2)<a$, and for $q'\ge l+g+2$ by the definition of $j$. Together with $R_j\ge a$ this gives $e^{R_l-R_j}\le e^{R_l-a}$ and, the term $q=j-1$ being $1$,
\[
 \sum_{q=l}^{j-1}e^{R_{q+1}-R_j}\le1+\sum_{q'>l}e^{R_{q'}-a}\1_{\{R_{q'}<a\}}\le1+\sum_{u\ge0}e^{-u}\,\#\{q'>l:\ R_{q'}\in[a-u-1,a-u)\}.
\]
Taking expectations given $\mathcal F_l$ and using Lemma~\ref{lem:ly-visits} for each interval $[a-u-1,a-u)$ (its left end is $\mathcal F_l$-measurable) gives $\E[\cdots]\le1+C_{\rm vis}\sum_ue^{-u}$. Dropping the indicator of $V$ in the nonnegative right side gives the claim with $C_*=C(1+2C_{\rm vis})$.
\end{proof}

\begin{lemma}[One decision, given a good history]\label{lem:ly-split}
For $b$ large, fix a good history at $v$. The probability, over the counts and labels of the slot of $v$, that no trial is accepted is at most $\exp(-c_6X^{.31})$, with $c_6>0$ absolute.
\end{lemma}

\begin{proof}
\emph{Initial value.} Since $r'\le r_v$, for $Z\in\mathcal G$ we have $r'([Z-2\epsilon,Z+2\epsilon])\le e^{-S+X^{.946}}$, so $B_S\le e^{-S+X^{.946}}$ (there are no points yet) and $C_S\le e^{X^{.946}}/\kappa\le X^3e^{D_1}$.

\emph{The contraction.} Let $K_1=K_*Q_0$ with $K_*$ fixed below and put $\Psi_i=\1_{V_i\cap\{\text{trials }1,\dots,i-1\text{ rejected}\}}(K_1+C_{j_i})$, where a trial is \emph{rejected} if it is void or $P_{i}<X^{-5}e^{-L_{i}}$. Note $V_{i+1}\subseteq V_i$ and that the rejections of the trials $<i$ are $\mathcal F_{j_i}$-measurable.
For $i=1$ apply Lemma~\ref{lem:ly-drift} with $l=S$, $a=a_1=2D_1$: $\E[\Psi_1]\le K_1+C_*+e^{-2D_1}C_S\le K_1+C_*+1$.
For $i\ge1$ apply it with the stopping time $l=j_i$ and $a=a_{i+1}$ on $V_i$: there $R_l<a_i+1.1Q_0$ by (O), so, since $\Theta\ge3Q_0(g+3)\ge9Q_0$, $a-R_l\ge\Theta-1.1Q_0\ge Q_0(3g+7.9)\ge2Q_0(g+2)$ (so $V_i\subseteq A$) and $a-R_l\ge\Theta-1.1Q_0\ge\Theta/2$, whence $e^{R_l-a}\le e^{-\Theta/2}\le1/2$; and $j_{i+1}=\min\{j'\ge l+g+2:R_{j'}\ge a\}$ is the passage of Lemma~\ref{lem:ly-drift}, with $V_{i+1}\subseteq V$. By Lemma~\ref{lem:ly-hit} the trial $i$ is rejected with conditional probability at most $1-c_5/(Q_0C_l)$, so, dropping the rejection indicator in the term with $C_{j_{i+1}}$ and the validity indicator in the term with $K_1$,
\[
 \E\bigl[\1_{V_{i+1}}\1_{\{\text{trial }i\text{ rejected}\}}(K_1+C_{j_{i+1}})\bigm|\mathcal F_l\bigr]\le K_1\Bigl(1-\frac{c_5}{Q_0C_l}\Bigr)+C_*+\frac{C_l}2 .
\]
With $K_1=K_*Q_0$, $\chi=C_l$ and $c'\le\min\{1/4,1/K_*\}$, the right side is at most $(1-c'/Q_0)(K_1+\chi)$ as soon as $C_*+c'K_*\le\chi/4+K_*c_5/\chi$; and $\chi/4+K_*c_5/\chi\ge\sqrt{K_*c_5}$, so it suffices to take $c_5\le1$ (decreasing $c_5$ keeps Lemma~\ref{lem:ly-hit} true), $K_*$ with $\sqrt{K_*c_5}\ge C_*+1$ (hence $K_*\ge C_*+1$), and $c'=\min\{1/4,1/K_*\}$.
Hence $\E\Psi_{i+1}\le(1-c'/Q_0)\E\Psi_i$, and since $\Psi_{\lyLev}\ge K_1\1_{V_{\lyLev}\cap\{\text{trials }<\lyLev\text{ rejected}\}}$ and $K_1\ge C_*+1$,
\[
 \Pr\bigl(V_{\lyLev}\cap\{\text{trials }1,\dots,\lyLev-1\text{ rejected}\}\bigr)\le\frac{\E\Psi_{\lyLev}}{K_1}\le2\Bigl(1-\frac{c'}{Q_0}\Bigr)^{\lyLev-1}\le2\exp\bigl(-c''X^{.316}\bigr),
\]
because $\lyLev-1\ge X^{.626}/3$ and $Q_0\le2X^{.31}$.

\emph{When the passages are not valid.} Let $\mathcal C$ be the event that every bin $S,\dots,S+t_1$ has at most $Q_0$ points, and $\mathcal D$ the event $R_{S+t_1}\ge a_{\lyLev}$. On $\mathcal C\cap\mathcal D$ all the passages $j_1<\dots<j_{\lyLev}$ exist, are at most $S+t_1$, and $V_{\lyLev}$ holds. Indeed $j_1$ exists and is at most $S+t_1$, since $R_{S+t_1}\ge a_{\lyLev}\ge a_1$ and $S+t_1\ge S+g+2$; all the bins of $[S,j_1)$ are capped, so $V_1$ holds. Let $V_i$ hold, $i<\lyLev$. By the cap and (O), $R_{j'}<a_i+1.1Q_0(g+3)<a_{i+1}$ for $j_i\le j'\le\min\{j_i+g+2,S+t_1\}$; since $R_{S+t_1}\ge a_{\lyLev}\ge a_{i+1}$ we must have $S+t_1>j_i+g+2$, so $j_{i+1}=\min\{j\ge j_i+g+2:R_j\ge a_{i+1}\}$ exists and is at most $S+t_1$, and all the bins before it lie in $[S,S+t_1]$ and are capped: $V_{i+1}$ holds. Hence
\[
 \Pr(\text{no trial accepted})\le\Pr(\mathcal C^c)+\Pr(\mathcal D^c)+\Pr\bigl(V_{\lyLev}\cap\{\text{trials }<\lyLev\text{ rejected}\}\bigr).
\]
A Poisson variable of mean $z\ge0.9999$ exceeds $Q_0$ with probability at most $e^{-Q_0}$, so $\Pr(\mathcal C^c)\le Xe^{-X^{.31}}$. For $\mathcal D$, $R_{S+t_1}<a_{\lyLev}\le3D_1$ means that the number of points in $t_1$ bins is less than $(t_1+3D_1)/\log3\le0.911\,z\,t_1$, which for the Poisson lower tail has probability at most $e^{-0.002t_1}\le e^{-X^{.946}}$. Altogether
the probability is at most $2Xe^{-X^{.31}}+2e^{-c''X^{.316}}\le\exp(-c_6X^{.31})$.
\end{proof}

\paragraph{Elimination of the earlier equations, and good histories.}
The history at $v$ is good except with a small probability. This was proved in Section~\ref{sec:cf-lower} by Lemmas~\ref{lem:cf-density}, \ref{lem:cf-info} and~\ref{lem:cf-goodhist}; of these only Lemma~\ref{lem:cf-density} involves the rule for a decision. We restate it for the rule above.
Fix $v$, $X=X_v$, $m=\lfloor X^{.9}\rfloor$, the set $\mathcal W$ of the high splits of $\mathcal R(v)$ other than $v$ (Lemma~\ref{lem:cf-slots}), the \emph{primary data} $\mathfrak d$, the \emph{record}, the reference law $\PP_{\rm ref}$ with the prospective words, and the event $G$, all as in Section~\ref{sec:cf-lower}, except that the index $i_w$ of the accepted trial of $w$ ranges over $\{1,\dots,\lyLev\}\cup\{\mathrm{fail}\}$.

\begin{lemma}[Elimination of the earlier equations for the slot rule]\label{lem:ly-density}
For $b$ large let $E$ be an event that depends only on: the counts, auxiliary times and labels of the points of the ordinary bins; the ordinary words of the splits of $\mathcal W$ on their retained points in bins $j\ge m$; and the prospective words at $v$. Then, for the actual law $\PP$ of the restricted algorithm run with the rule above,
\[
 \PP(E\cap G)\le\exp\bigl(X^{.944}\bigr)\,\PP_{\rm ref}(E).
\]
\end{lemma}

\begin{proof}
Steps (2) and (3) of the proof of Lemma~\ref{lem:cf-density} (the relaxation \eqref{eq:cf-relax} of the constraints, the structural facts (C1)--(C3), and the summation of the discarded variables, which uses only that the complete kernel of a low split sums to one) concern the kernels $K_w$ of the reference law and the placement of the signs in the equations of the ancestors; they do not involve how the signs are chosen and apply without change. Steps (1), (4) and (5) use the rule, and we repeat them.

\emph{(1) The kernels.} Fix the primary data $\mathfrak d$. The counts determine the passages $j_{wi}$, the special bins $L_{wi}=j_{wi}+g$, whether a special bin contains exactly two points, and the number of points of each word. If the trial $i$ of $w$ is the first acceptable one, the decision at $w$ has the kernel
\[
 Q_w=K_w(\mathbf d_w\mid\cdot)\,\rho_{wi}(\sigma_w)\,\1\{|R_w|\le\epsilon_w\}/P_{wi},
\]
where $\rho_{wi}$ is the uniform law on the ternary coefficients of the points of the word of the trial, with the two special signs prescribed, $R_w$ is the total difference at $w$ after the correction (it includes all determined shifts), and $P_{wi}$ is the probability of the success event, so that $K_w\rho_{wi}\1_{\{\mathrm{success}\}}/P_{wi}$ is the law conditioned on success.
Since $P_{wi}\ge X_w^{-5}e^{-L_{wi}}$ by acceptability, pointwise
\[
 Q_w\le\widetilde Q_{w,i}:=K_w(\mathbf d_w\mid\cdot)\,\rho_{wi}(\sigma_w)\,X_w^5e^{L_{wi}}\1\{|R_w|\le\epsilon_w\},
\]
for every past, and on failure $Q_w\le K_w(\mathbf d_w\mid\cdot)\1\{\sigma_w=0\}$. We drop the indicators of the acceptability of earlier trials, whose only role was to select $i$. The density of the actual record, given $\mathfrak d$, is then at most the sum over lists $\mathfrak i=(i_w)_w$ of $\prod_wQ_w$, with $Q_w$ replaced by $\widetilde Q_{w,i_w}$ for $w\in\mathcal W$ and kept exact for the low splits.
There are at most $(\lyLev+1)^{|\mathcal W|}\le(X+1)^{X^{.043}}$ lists.

\emph{(4) The distinguished labels.} For a high split $w$ that succeeds with $L_w\ge m$, let $\lambda_w$ be the label of the special point $U_1$ of its accepted trial. It is the label of a point of the bin $L_w$ in the slot of $w$, hence (Lemma~\ref{lem:cf-slots}(c)) of no other high slot. It occurs with coefficient $+1$ in the relaxed constraint of $w$ and in no other equation of the same decision: the points of the word lie in the bins $<j_w$ and the other special point $U_2$ has its own label. By (C3) it occurs in the relaxed constraint of another $u\in\mathcal W$ only if $u$ is an ancestor of $w$.
So the constraints are triangular in the order of the decisions, and we integrate the distinguished labels one at a time, starting with the last decision, holding all other labels fixed ($U_2$ and the labels of the points of the words included: which points carry a nonzero coefficient depends only on the counts). The constraint of the current split is then the only remaining factor containing its label, and it confines $\lambda_w$ to an interval of length $4X^2e^m$ by \eqref{eq:cf-relax}.
A label of the bin $L_w$ has density at most $e^{-L_w}$, or mass at most $C\lyDl\,e^{-L_w}$ per lattice point, so the integral is at most $C(4X^2e^m+\lyDl)e^{-L_w}\le CX^2e^{m-L_w}$, which cancels the factor $e^{L_w}$ of $\widetilde Q_{w,i}$ and leaves $CX^2X_w^5e^m$. For a split with $L_w<m$ there is no constraint, and the factor is $X_w^5e^{L_w}\le X_w^5e^m$.

\emph{(5) The total.} After the integration nothing depends on the signs, since $\sum_\sigma\rho_{wi}(\sigma)=1$, and what remains is $\PP_{\rm ref}(E)$. Hence
\[
 \PP(E\cap G)\le(X+1)^{|\mathcal W|}\prod_{w\in\mathcal W}\bigl(CX^2X_w^5e^m\bigr)\,\PP_{\rm ref}(E)\le\exp\bigl(O(X^{.043}(m+\log X))\bigr)\PP_{\rm ref}(E),
\]
using $|\mathcal W|\le X^{.043}$ and $X_w\le X^{1.0005}$; and $m\le X^{.9}$, $.9+.043=.943<.944$.
\end{proof}

\begin{corollary}[A split fails rarely]\label{cor:ly-fail}
For $b$ large, every split $v$ of the tree fails with probability at most $\exp(-c_7X_v^{.31})$, in the full algorithm, with $c_7>0$ absolute.
\end{corollary}

\begin{proof}
The decisions of $\mathcal R(v)$ in the full algorithm have the law of the restricted algorithm (Section~\ref{sec:cf-lower}, the paragraph after the table of exponents). The proof of Lemma~\ref{lem:cf-goodhist} uses the rule only through Lemma~\ref{lem:cf-density}, and with Lemma~\ref{lem:ly-density} in its place (the constant $e^{X^{.944}}$ is the same) it shows that the history at $v$ is good except on an event of probability at most $C\exp(-cX^{.945})$, apart from $G^c$, which has probability $O(\exp(-cX^{1.01}))$.
Given a good history, Lemma~\ref{lem:ly-split} applies to the \emph{restricted} history, by freshness of the slot, and gives failure probability at most $\exp(-c_6X^{.31})$. The sum is at most $\exp(-c_7X^{.31})$.
\end{proof}

\paragraph{The leaves.}

\begin{proof}[Proof of Proposition~\ref{prop:ly-slot}]
Run the construction with the rule above for every split, and call a leaf \emph{kept} if no split on the path from the root to it fails. A leaf lies below the splits $u_0,u_1,\dots$ (the bottom split first), and $X_{u_i}\ge6b\,(5/3)^i$ by Lemma~\ref{lem:cf-warp}(a) and $X_{u_0}\ge f(\rho_0)>6b$ (\eqref{eq:cf-rho0}, as in the proof of Lemma~\ref{lem:cf-slots}(a)). By Corollary~\ref{cor:ly-fail},
\[
 \Pr\{\text{a given leaf is lost}\}\le\sum_{i\ge0}\exp\bigl(-c_7(6b)^{.31}(5/3)^{.31i}\bigr)\le2\exp\bigl(-c_7(6b)^{.31}\bigr)
\]
for $b$ large, without any independence between splits. By Markov's inequality the number of lost leaves exceeds $k/2$ with probability at most $4\exp(-c_7(6b)^{.31})$, so at least $k/2\ge w$ leaves are kept with probability at least $1-4\exp(-c_7(6b)^{.31})\ge1-C\exp(-c_{**}b^{.31})$, where $C=4$ and $c_{**}=\min\{1,6^{.31}c_7\}$.

The kept leaves give distinct sets with nearly equal sums exactly as in the proof of Proposition~\ref{prop:cf-suffix}. Each leaf $\ell$ determines the set $A_\ell$ of the points at which its bit is $1$. For a kept leaf, along the path from the root to $\ell$ the sum of the leaf below a child equals the sum of the leaf below the parent when the path goes left, and differs from it by $R_u$ with $|R_u|\le\epsilon_u=X_u^{-3}$ when it goes right ($R_u$ is final when $u$ has decided: ancestors do not change the differences of their descendants); so the sums of all kept leaves differ from the sum of the leftmost leaf of the root by at most $\sum_iX_{u_i}^{-3}\le b^{-3}$, and lie in one interval of length $2b^{-3}$.
Two kept leaves $\ell\ne\ell'$ have distinct sets: at their lowest common ancestor $u$, which succeeded, the special point $U_1$ of the accepted trial belongs to the sets of the leaves below one child and not to those below the other (its bits are $(0,1)$), and no other split using the same slot has leaves below $u$ (Lemma~\ref{lem:cf-slots}(b)).
\end{proof}

\noindent
The exponents used in this subsection, besides those of the table in Lemma~\ref{lem:cf-slots}, are $Q_0=X^{.31}$, $\Theta=X^{.32}$, $D_1=X^{.946}$ and the deadline $X^{.947}<X^{.948}$; they satisfy $.946-.32=.626$ (the number of levels), $.626-.31=.316>.31$, $.946-.31=.636>.63$, and $.9+.043=.943<.944<.945<.946$. Further, $.31<.32$ (so $\Theta/Q_0\ge X^{.01}/2$ exceeds $3(g+3)=O(\log X)$) and $.946<.947<.948$ (the gaps $.001$ give $X^{.001}\ge4300$, which is what the estimates for the events $\mathcal D$ and for the length of the slot need), and $(5/3)^{.31}>1$ in the sum over the ancestors of a leaf.

%% ---------------------------------------------------------------------------
\subsection{Concluding remarks}
\label{sec:ly-summary}

Three results of this section motivate the planned analysis in Paper~III~\cite{Paper3}. First, the layer formula of Corollary~\ref{cor:layers} (and the two statements next to it at $k=2T+O(\sqrt T)$ and $(2+\eps)T\le k\le CT$), which is the quantitative content of ``the mean is carried by the layers $T\le\omega\le2T$''.
Second, the relation \eqref{eq:ly-stationary} between a height $h$, the count $k$ and the tilt $y$ (Theorem~\ref{thm:count-given-height}, Corollary~\ref{cor:mean-profile}, Theorem~\ref{thm:joint}): under the $\Delta$-biased law the pair $(\log\Delta/T,\ \omega/T)$ lives on the segment $k=zT+\nu h/d_z$, $0\le h\le d_zT$, and the fluctuations around it are of order $\sqrt T$.
Third, Theorem~\ref{thm:small-values}, which says that the experiment in which $\Delta$ is divided by $T^{\zeta}$ has a limit law without mass at zero.
The proofs have used only the tools collected in Sections~\ref{sec:ly-inputs} and~\ref{sec:ly-small}: the quoted statements of Sections~\ref{sec:transfer}--\ref{sec:constant-factors}, and the comparison with the count kept (Proposition~\ref{prop:ly-in-compare}), the half-cut (Proposition~\ref{prop:ly-in-half}) and the one-tree construction (Proposition~\ref{prop:ly-in-tree}).
% --- end chapters/46-layers-p2.tex ---

% --- begin chapters/80-appendix-status.tex ---
\appendix
\section{Formal verification concordance}
\label{app:status}

The table below maps formally verified results of Paper~II to their
declarations in the namespace \texttt{Rigidity}, checked in Lean~4.34.1
against Mathlib revision~\texttt{d13f23b7} using only the standard axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
NanoDa independently checked the exported declarations. We also replayed
the synthesis and summary modules with \texttt{leanchecker}.
Results not listed here---namely Section~\ref{sec:sh-intensity}
(intensity-$z$ sharp comparison and Lemma~\ref{lem:sh-z-scalar}), the tail
transition (Theorem~\ref{thm:tail-transition}) and weak tail
(Theorem~\ref{thm:exponents}(c)), Section~\ref{sec:growing} (growing
multiplicities and intensity $z\ne1$), Proposition~\ref{prop:balanced-z} and all
$z\ne1$ extensions in Section~\ref{sec:constant-factors}, the full-range
Pareto lower bound ($1\le u\le e^{dT/2}/T^{\zeta}$), and
Section~\ref{sec:layers} (layer means, prescribed counts, joint estimates, and
small-value tails)---are proved in the text without Lean formalization.

\begingroup\small
\setlength{\tabcolsep}{5pt}
\renewcommand{\arraystretch}{1.22}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{6.0cm}>{\raggedright\arraybackslash}p{5.3cm}@{}}
\toprule
Result & Claim & Lean declaration\\
\midrule
\endfirsthead
\toprule
Result & Claim & Lean declaration\\
\midrule
\endhead
\bottomrule
\endfoot
\multicolumn{3}{@{}l}{\emph{Main theorems (\S\ref{sec:intro})}}\\
\addlinespace[2pt]
Thm~\ref{thm:A} & exponents $\zeta$ and $1+\zeta$, weak tail, and mean upper bound (all three models, $z=1$) & \texttt{growth\_\allowbreak main}, \texttt{endpoint\_\allowbreak upper\_\allowbreak three}\\
Thm~\ref{thm:A} & constant-factor lower bounds $\Delta\gg_{\PP}T^{\zeta}$, $\E\Delta\gg T^{1+\zeta}$ ($z=1$) & \texttt{endpointMain\_\allowbreak proof}\\
Thm~\ref{thm:B} & Conjecture~2 of~\cite{FGK} in the three models & \texttt{conjectureTwo\_\allowbreak proof}, \texttt{fgk\_\allowbreak and\_\allowbreak growth}\\
Thm~\ref{thm:C}(i), \eqref{eq:pareto} & full-range Pareto upper bound $\PP(\Delta>uT^{\zeta})\ll1/u$ & \texttt{paretoUpper\_\allowbreak of\_\allowbreak weakTail}, \texttt{paretoUpper\_\allowbreak proof} (predicate \texttt{weakTail})\\
Thm~\ref{thm:C}(i), \eqref{eq:pareto} & bounded-$u$ Pareto lower bound $\PP(\Delta>uT^{\zeta})\gg1/u$ & \texttt{paretoBounded\_\allowbreak proof}, \texttt{paretoLowerBounded\_\allowbreak of\_\allowbreak suffix}\\
\addlinespace[5pt]
\multicolumn{3}{@{}l}{\emph{From separation to the three models (\S\ref{sec:transfer})}}\\
\addlinespace[2pt]
Thm~\ref{thm:exponents}(a)--(b) & $\Delta=T^{\zeta+o(1)}$ in probability; $\E\Delta=T^{1+\zeta+o(1)}$ & \texttt{growth\_\allowbreak main}, \texttt{normal\_\allowbreak three}, \texttt{mean\_\allowbreak exponent}, \texttt{mean\_\allowbreak lower}, \texttt{mean\_\allowbreak upper}\\
Thm~\ref{thm:exponents}, Conj.~2 & upper bound $T^{\zeta+\eps}$ in the three models & \texttt{conjectureTwo\_\allowbreak proof}\\
Prop~\ref{prop:tr-annular} & discrete form of the annular estimate & \texttt{haar\_\allowbreak label\_\allowbreak mean}\\
\addlinespace[5pt]
\multicolumn{3}{@{}l}{\emph{Constant factors (\S\ref{sec:constant-factors})}}\\
\addlinespace[2pt]
Thm~\ref{thm:upper-all-scales} & upper bound at all scales ($z=1$) & \texttt{endpoint\_\allowbreak upper\_\allowbreak three}, \texttt{exch\_\allowbreak windows}\\
Thm~\ref{thm:lower-one-tree} & lower bound from one tree ($z=1$) & \texttt{endpointMain\_\allowbreak proof}, \texttt{lower\_\allowbreak order\_\allowbreak at\_\allowbreak scale}, \texttt{calendar\_\allowbreak suffix}, \texttt{end\_\allowbreak lower}, \texttt{end\_\allowbreak mean\_\allowbreak lower}\\
Cor~\ref{cor:pareto} & full-range upper and bounded-$u$ lower Pareto bounds & \texttt{paretoUpper\_\allowbreak proof}, \texttt{paretoBounded\_\allowbreak proof}, \texttt{paretoLowerBounded\_\allowbreak of\_\allowbreak suffix}\\
\end{longtable}
\endgroup

\noindent
The unit-intensity results across all three models are packaged in the modules
\path{ParetoBounded.lean}, \path{JointModels.lean}, \path{Part2Glue.lean},
\path{RareTransfer.lean}, and \path{StripPigeonhole.lean} under
\path{formal/Rigidity/}.
% --- end chapters/80-appendix-status.tex ---
% --- begin chapters/81-appendix-notation.tex ---
\section{Notation}
\label{app:notation}

The table fixes one meaning for each recurring symbol in Paper~II and names the
section where it is introduced. Notation shared with Paper~I~\cite{Paper1}
($\calA$, $\beta_k$, $s_k$, $\zeta$, $\sharpconst$, $\pressure_S$, $\lam$,
$c$, $\gamma$, $\cone$, $\delta_0$, $\sigma_0$) keeps the same meaning.

\begingroup\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{7.8cm}>{\raggedright\arraybackslash}p{3.9cm}@{}}
\toprule
symbol & meaning & where; other names\\
\midrule
\endhead
\multicolumn{3}{@{}l}{\emph{Models and scales}}\\
$\Delta$ & largest number of divisors (cycle subsets, monic divisors) with a common size in a window of ratio $e$ & \S\ref{sec:intro}\\
$\omega$ & number of distinct prime factors, cycles, or irreducible factors & \S\ref{sec:intro}\\
$X$, $L$, $T$ & size bound; $L=\log X$ (integers) or letters (permutations) or degree (polynomials); $T=\log L$ & \S\ref{sec:tr-models}\\
$Q$ & size of the finite field $\F_Q$ & \S\ref{sec:tr-models}\\
$\PP_z$, $\PP^{(k)}$ & law weighted by $z^{\omega}$; law given $\omega=k$ & \S\ref{sec:intensity}, \S\ref{sec:layers}\\
$\calZ$ & closed interval $[1-\eta,1+\eta]\subset\{|z-1|\le10^{-4}\}$ of intensities (here $\eta$ is distinct from the FGK constant~\cite{FGK}) & \S\ref{sec:constant-factors}\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Intensity-$z$ thresholds and constants}}\\
$\beta_m(z)$, $s_m(z)$ & equal-sum and separation thresholds at intensity $z$ & \S\ref{sec:intensity}\\
$\zeta(z)$, $\nu(z)$, $d_z$ & exponent at intensity $z$; positive root of $z(2^{\nu}-1)=\nu$; $(z+\nu(z))\log2-1$ & \S\ref{sec:intensity}\\
$\gamma_z$, $\xi_z$, $\shlo(z)$, $\shhi(z)$ & $z\log3-1$; $\log(2/(e^{1/z}-1))$; ratio bounds at intensity $z$ (in \S\ref{sec:constant-factors}: $\gamma$, $q_z$, $t_z$, $U_z$, with $a_0=\shlb=\log(3/2)$) & \S\ref{sec:sh-intensity}, \S\ref{sec:constant-factors}\\
$K_z$ & sharp separation constant at intensity $z$, $24.65<K_z<24.72$ & \S\ref{sec:sh-intensity}\\
$d$ & $2\log2-1=0.3862\ldots$, drift of the critical count & \S\ref{sec:intro}\\
$\alpha$ & $1/\zeta(z)$ in \S\ref{sec:constant-factors} & \S\ref{sec:constant-factors}\\
$\calL(x)$ & $1+\log x$ & \S\ref{sec:growing}\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Tails, counts, and layers}}\\
$h$, $B$, $F$ & height $\log v$ of $\{\Delta>v\}$; tail scales across $h=dT$ & \S\ref{sec:tr-tail}, \S\ref{sec:gr-tail}\\
$q$, $\vartheta_y$ & $q=(1+h/T)/\lam$ and $\vartheta_y=1/\lam-y$ & \S\ref{sec:layers}\\
$\cfSur_S(p)$ & surplus $z\pressure_S(p)-\sum_{v\in S}p_v$ of an ancestral set (written $F^z_S(p)$ in \S\ref{sec:sh-intensity}) & \S\ref{sec:sh-intensity}, \pI{\S6}\\
$\eps_0$ & small radius for the neighbourhood of intensity one in \S\ref{sec:layers} & \S\ref{sec:ly-laws}\\
$\lyNb$, $\lyZ$, $\lyJ$ & intensity neighbourhoods and compact parameter interval in \S\ref{sec:layers} & \S\ref{sec:layers}\\
\bottomrule
\end{longtable}
\endgroup
% --- end chapters/81-appendix-notation.tex ---

% --- begin bibliography-p2.tex ---

% --- end bibliography-p2.tex ---

\begin{thebibliography}{dlBT25}
\itemsep2pt
\bibitem{AKM} R.~Arratia, F.~Kochman and V.~S.~Miller,
\emph{Extensions of Billingsley's theorem via multi-intensities},
\arxiv{1401.1555}.
\bibitem{dlBT} R.~de~la~Bret\`eche and G.~Tenenbaum,
\emph{Two upper bounds for the Erd\H os--Hooley Delta-function},
Sci.\ China Math.\ 66 (2023), no.~12, 2683--2692; \arxiv{2210.13897}.
\bibitem{dlBT25} R.~de~la~Bret\`eche and G.~Tenenbaum,
\emph{Note on the mean value of the Erd\H os--Hooley $\Delta$-function},
Acta Arith.\ 219 (2025), no.~4, 379--394; \arxiv{2309.03958}.
\bibitem{Dudley} R.~M.~Dudley, \emph{Real Analysis and Probability},
Cambridge Studies in Advanced Mathematics 74, Cambridge University Press, Cambridge, 2002.
\bibitem{Erdos48} P.~Erd\H os, \emph{On the density of some sequences of integers},
Bull.\ Amer.\ Math.\ Soc.\ 54 (1948), 685--692.
\bibitem{FGK} K.~Ford, B.~Green and D.~Koukoulopoulos,
\emph{Equal sums in random sets and the concentration of divisors},
Invent.\ Math.\ 232 (2023), 1027--1160; \arxiv{1908.00378}.
\bibitem{FKT} K.~Ford, D.~Koukoulopoulos and T.~Tao,
\emph{A lower bound on the mean value of the Erd\H os--Hooley Delta function},
Proc.\ London Math.\ Soc.\ (3) 129 (2024), no.~1, e12618, 18~pp.;
doi:10.1112/plms.12618; \arxiv{2308.11987}.
\bibitem{HT} R.~R.~Hall and G.~Tenenbaum, \emph{Divisors},
Cambridge Tracts in Mathematics 90, Cambridge University Press, Cambridge, 1988.
\bibitem{Hooley} C.~Hooley, \emph{On a new technique and its applications to the theory of numbers},
Proc.\ London Math.\ Soc.\ (3) 38 (1979), 115--151.
\bibitem{KT} D.~Koukoulopoulos and T.~Tao,
\emph{An upper bound on the mean value of the Erd\H os--Hooley Delta function},
Proc.\ London Math.\ Soc.\ (3) 127 (2023), 1865--1885; \arxiv{2306.08615}.
\bibitem{MT84} H.~Maier and G.~Tenenbaum, \emph{On the set of divisors of an integer},
Invent.\ Math.\ 76 (1984), 121--128.
\bibitem{MT09} H.~Maier and G.~Tenenbaum, \emph{On the normal concentration of divisors, II},
Math.\ Proc.\ Cambridge Philos.\ Soc.\ 147 (2009), no.~3, 513--540.
\bibitem{Mertens} F.~Mertens, \emph{Ein Beitrag zur analytischen Zahlentheorie},
J.\ Reine Angew.\ Math.\ 78 (1874), 46--62.
\bibitem{Rosen} M.~Rosen, \emph{Number Theory in Function Fields},
Graduate Texts in Mathematics 210, Springer, New York, 2002.
\bibitem{Strassen} V.~Strassen, \emph{The existence of probability measures with given marginals},
Ann. Math. Statist. 36 (1965), 423--439.
\bibitem{Tenenbaum} G.~Tenenbaum, \emph{Introduction to Analytic and Probabilistic Number Theory},
3rd ed., Graduate Studies in Mathematics 163, American Mathematical Society, Providence, RI, 2015.
\bibitem{Wirsing} E.~Wirsing, \emph{Das asymptotische Verhalten von Summen \"uber multiplikative Funktionen},
Math. Ann. 143 (1961), 75--102.
\bibitem{Paper1} H.~Yoon,
\emph{The concentration of divisors I: equal subset sums, separation thresholds, and the Erd\H os--Hooley exponent},
companion paper~I, 2026.
\bibitem{Paper3} H.~Yoon,
\emph{The concentration of divisors III: layered means and almost periodic limiting profiles},
companion paper~III, in preparation, 2026.
\end{thebibliography}
\end{document}